\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,graphicx}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage{longtable}
\usepackage[dvipsnames]{xcolor}
\usepackage[hypertexnames=false,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lilemma}{Lemma}

\newtheorem{litheorem}[lilemma]{Theorem}

\theoremstyle{definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\disc}{disc}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\cC}{\mathcal C}\newcommand{\cD}{\mathcal D}
\DeclareMathOperator{\Hom}{Hom}\DeclareMathOperator{\FPdim}{FPdim}\DeclareMathOperator{\Rep}{Rep}\renewcommand{\Vec}{\operatorname{Vec}}
\DeclareMathOperator{\Irr}{Irr}\DeclareMathOperator{\Tr}{Tr}
\numberwithin{equation}{section}
\hypersetup{bookmarksnumbered=true,bookmarksdepth=2}
\usepackage{fancyhdr}
\allowdisplaybreaks[2]
\hypersetup{pdftitle={Grothendieck rings of complex fusion categories: rank 7},pdfauthor={Sébastien Palcoux}}
\title{Grothendieck rings of complex fusion categories:\\rank 7}
\author{S\'ebastien Palcoux}
\date{\small\itshape GPT-6.3 Astra assisted with the research and preparation of this manuscript.\\
Complete human verification is pending.}
\ifdefined\pdfglyphtounicode
  \InputIfFileExists{glyphtounicode-cmex.tex}{}{}
\fi
\begin{document}
\maketitle
\begin{abstract}
There are exactly $33$ Grothendieck rings of complex fusion
categories of rank seven, up to based isomorphism. Of these,
$17$ are integral, five are strictly weakly integral and
eleven have irrational global Frobenius--Perron dimension.
Every complex fusion category of rank seven admits a spherical
structure and has a pseudo-unitary Galois conjugate.
Each ring has a unitary realization, $18$ admit a braided
realization and seven occur for modular categories.
The sharp upper bounds on global Frobenius--Perron dimension,
simple Frobenius--Perron dimension and fusion multiplicity
are $560+392\sqrt2$, $14+6\sqrt5$ and $19$, respectively.

We compare the ordinary and signed orders of the sphericalization
using local trace forms, induction and prime-power rotations.
The Frobenius divisibility theorem of Burciu, Palcoux and Shen
restricts the integral dimension lists.
For a quadratic Perron character it also bounds the height as
soon as one coordinate has both a fixed and a varying part.
We use this bound in the two- and three-pair cases
and a signed divisor calculation in the one-pair case.
We use independent constructions for the three rings of largest global dimension.
\end{abstract}

\begingroup\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0pt}{2.2em}}
\small\tableofcontents
\makeatother\endgroup
\clearpage
\section{The classification}\label{sec:programme}

Let $\mathcal C$ be a complex fusion category with seven simple
objects $X_0=\mathbf1,X_1,\ldots,X_6$. We classify the tensors
\[
        N_{ij}^k=[X_iX_j:X_k]
\]
up to simultaneous permutations of the labels fixing zero.
Equivalently we classify the based rings $K_0(\mathcal C)$.
Module categories are finite semisimple unless stated otherwise.
Write $d_i=\FPdim X_i$, $D=\sum_i d_i^2$,
$K=\Q(D)$, $d=[K:\Q]$ and $\mu=\max_{i,j,k}N_{ij}^k$.
Integrality means $d_i\in\Z$ for all $i$, and weak integrality
means $D\in\Z$. This continues the series
\cite{R2,R3,R4,R5,R6}. The counts in ranks two through seven
are $2,5,15,17,61,33$. Including the rank-one ring, this gives
$134$ based rings through rank seven.

\begin{theorem}[Rank seven]\label{thm:r23-classification}
Every complex fusion category of rank seven has a pseudo-unitary
Galois conjugate and admits a spherical structure.
Exactly $33$ based rings occur. They are the entries of
Table~\ref{tab:r22-realized}. Their distribution is
\[
\begin{array}{l|rrrrrrr|r}
  d&1&2&3&4&5&6&7&\text{total}\\\hline
  \text{commutative}&20&7&1&1&1&0&0&30\\
  \text{noncommutative}&2&1&0&0&0&0&0&3\\\hline
  \text{all}&22&8&1&1&1&0&0&33 .
\end{array}
\]
Among the $22$ weakly integral rings, $17$ are integral.
\end{theorem}

\begin{corollary}[Sharp bounds]\label{cor:r23-bounds}
Each maximum is attained by a unique ring. The row numbers
refer to Table~\ref{tab:r22-realized}.
\[
\begin{array}{l|cr|cr}
 &\text{All rings}&\text{Row}&\text{Commutative rings}&\text{Row}\\\hline
 D&560+392\sqrt2&31&560+392\sqrt2&31\\
 \max_i d_i&14+6\sqrt5&33&11+8\sqrt2&31\\
 \mu&19&33&12&32
\end{array}
\]
The numbers at each exact maximum multiplicity are
\[
\begin{array}{c|rrrrrrrrr}
  \mu&1&2&3&4&5&6&10&12&19\\ \hline
  \#&13&10&2&2&1&1&2&1&1 .
\end{array}
\]
\end{corollary}

The numbering of the rings is the same as in
\href{https://hexagonmath.org/2612.01766v3}{version~3}.
This revision uses the noncommutative classification
\cite{R7NC}, the Fibonacci Hecke Morita class
\cite{MoritaDraft} and the independent spider construction
\cite{Spider}. Their use is specified in
Sections~\ref{sec:nc-sector} and~\ref{sec:quadratic-models}.
The new calculations are in the accompanying \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/tree/7ab30b82726fc46669bf592c4d589b83044e5cc2/manuscripts/revised/verification/rank7-v4/checks}{\nolinkurl{checks}}
directory. Links to retained calculations refer to the pinned
source of the original manuscript.
\subsection{The list of based rings}\label{sec:r22-realized}

Table~\ref{tab:r22-realized} lists the $33$ realized based rings in
order of maximum multiplicity $\mu=\max N_{ij}^k$, then of global
Frobenius--Perron dimension $D$. Write $L_n=n/(4\sin^2(\pi/n))$.
The group $D_n$ has order $n$. The Frobenius actions are faithful.
Here $\mathcal E_r$ is the $C_2$-equivariantization of
$\Vec_{C_8}^{\omega_1}$ by multiplication by $r$.
At dimension $48$ use $G=Q_8\rtimes S_3$ and the Chern-class
cocycle $\omega$ of Proposition~\ref{prop:r7int48}.

{\small
\setlength{\tabcolsep}{3.3pt}
\renewcommand{\arraystretch}{1.055}
\begin{longtable}{@{}r r l >{\raggedright\arraybackslash}p{.37\linewidth} >{\raggedright\arraybackslash}p{.29\linewidth}@{}}
\caption{The $33$ rank-seven Grothendieck rings}\label{tab:r22-realized}\\
\toprule
No. & $\mu$ & $D$ & Realization & Model reference \\
\midrule
\endfirsthead
\multicolumn{5}{l}{\textit{Table~\thetable\ continued}}\\
\toprule
No. & $\mu$ & $D$ & Realization & Model reference \\
\midrule
\endhead
\bottomrule
\endfoot
1 & 1 & $7$ & $\Vec_{C_7}$ & \cite[\S 5]{VS} \\ 
2 & 1 & $12$ & $\operatorname{TY}(C_6)$ & \cite[Thm.~3.2]{TY} \\ 
3 & 1 & $16$ & $\Rep(D_{16})$ & \cite[Thm.~2.2]{Poland} \\ 
4 & 1 & $16$ & $\Rep(\mathrm{SD}_{16})$ & \cite[Thm.~2.2]{Poland} \\ 
5 & 1 & $16$ & $\mathcal E_{-1}$ & Section~\ref{sec:sixteen-models} \\ 
6 & 1 & $16$ & $\mathcal E_{3}$ & Section~\ref{sec:sixteen-models} \\ 
7 & 1 & $22$ & $\Rep(D_{22})$ & \cite[Thm.~2.2]{Poland} \\ 
8 & 1 & $16+8\sqrt2$ & $\mathrm{SU}(2)_6$ & \cite[\S VII.A, nos.~3--4]{NRW} \\ 
9 & 1 & $16+8\sqrt2$ & Odd-product twist of $\mathrm{SU}(2)_6$ & Thm.~\ref{thm:graded7}, \cite[\S VII.A, nos.~2, 5]{NRW} \\ 
10 & 1 & $28$ & $\mathrm{SO}(7)_2$ & \cite[\S3]{ACRW}, \cite[\S VII.A]{NRW} \\ 
11 & 1 & $28$ & Odd-product twist of $\mathrm{SO}(7)_2$ & Prop.~\ref{prop:weak-two}, \cite[\S 5]{VS} \\ 
12 & 1 & $L_{14}$ & $\operatorname{Ad}(\mathrm{SU}(2)_{12})$ & \cite[\S 5]{VS} \\ 
13 & 1 & $L_{15}$ & $\operatorname{Ad}(\mathrm{SU}(2)_{13})$ & \cite[\S VII.A, no.~8]{NRW} \\ 
\addlinespace[2pt]
14 & 2 & $24$ & $\Rep(H_{24})$ of Izumi--Kosaki & \cite[Thm.~14.40(VI)]{R22IK}, Prop.~\ref{prop:two-matrix-actions} \\ 
15 & 2 & $24$ & $\Rep(\mathrm{SL}_2(3))$ & \cite[Thm.~2.2]{Poland} \\ 
16 & 2 & $24$ & Equivariantization $\mathcal U_0$ & Prop.~\ref{prop:weak-one} \\ 
17 & 2 & $24$ & Equivariantization $\mathcal U_1$ & Prop.~\ref{prop:weak-one} \\ 
18 & 2 & $39$ & $\Rep(C_{13}\rtimes C_3)$ & Prop.~\ref{prop:integral-odd-seven} \\ 
19 & 2 & $52$ & $\Rep(C_{13}\rtimes C_4)$ & \cite[Thm.~2.2]{Poland} \\ 
20 & 2 & $60$ & $\mathcal C(A_5,1,A_4,1)$ & Prop.~\ref{prop:two-matrix-actions} \\ 
21 & 2 & $48+32\sqrt2$ & $\mathrm{PSU}(3)_5$ & \cite[\S VII.A, no.~9]{NRW} \\ 
22 & 2 & $120$ & $\Rep(S_5)$ & \cite[Thm.~2.2]{Poland} \\ 
23 & 2 & $L_{22}/2$ & $(\mathrm{SU}(2)_{20})^{\mathrm{loc}}_{1\oplus V_{20}}$ & \cite[Thms.~7.1--7.2]{KO}, Prop.~\ref{thm:oddquintclassification} \\ 
\addlinespace[2pt]
24 & 3 & $55$ & $\Rep(C_{11}\rtimes C_5)$ & Prop.~\ref{prop:integral-odd-seven} \\ 
25 & 3 & $360$ & $\Rep(A_6)$ & \cite[Thm.~2.2]{Poland} \\ 
\addlinespace[2pt]
26 & 4 & $48$ & $\mathcal C(G,1,S_3)$ & Prop.~\ref{prop:r7int48} \\ 
27 & 4 & $48$ & $\mathcal C(G,\omega,S_3)$ & Prop.~\ref{prop:r7int48} \\ 
\addlinespace[2pt]
28 & 5 & $42$ & $\Rep(C_7\rtimes C_6)$ & \cite[Thm.~2.2]{Poland} \\ 
29 & 6 & $30+6\sqrt{15}$ & Near-group category $C_6+6$ & \cite[Prop.~6, Table~2]{EG} \\ 
30 & 10 & $540+240\sqrt5$ & $A_3$ Hecke dual on ten simples & Thm.~\ref{thm:r23-hecke-dual} \\ 
31 & 10 & $560+392\sqrt2$ & Unitary $A_2$ spider model & Thm.~\ref{thm:r22-forty-realized} \\ 
32 & 12 & $96+48\sqrt3$ & Dihedral extension of $\Rep(D_{12})$ & Thm.~\ref{thm:r10-dihedral-corank}, \cite[\S13.1]{IzumiNear} \\ 
33 & 19 & $540+240\sqrt5$ & $A_3$ Hecke dual on two simples & Thm.~\ref{thm:r23-hecke-bridge} \\ 
\end{longtable}}

The first $13$, $23$ and $25$ entries exhaust multiplicities at most
one, two and three, respectively, by
Corollary~\ref{cor:r23-bounds}.
The rings of $\Rep(Q_{16})$ and $\Rep(D_{16})$ coincide. The quintic ring also
has the model $\mathrm{PSO}(10)_3$ of \cite[\S VII.A, no.~10]{NRW}.
There are $17$ integral and $5$ strictly weakly integral entries,
$8$ of quadratic global degree and one each of degrees three, four
and five.
 \clearpage
\subsection{Recognition by tensor squares}\label{sec:recognition}

The list admits a short test for identifying a ring, once one
knows it comes from a fusion category. Let
\[
 W=\bigoplus_{i=0}^6 X_i^{\otimes 2},
 \qquad m_j=\dim\Hom(\mathbf1,W^{\otimes j})\quad (j\ge1).
\]
Thus $m_1$ counts the self-dual simple objects and
$m_2=\dim\operatorname{End}(W)$, since $W$ is self-dual.

\begin{proposition}\label{prop:recognition}
Among the entries of Table~\ref{tab:r22-realized}, the pair
$(m_1,m_2)$ determines the based ring. So does the single
integer $m_3$.
\end{proposition}
\begin{proof}
Put $w_k=\sum_i N_{ii}^k$, so $w_{k^*}=w_k$. We obtain
\[
 m_1=w_0,\quad m_2=\sum_k w_k^2,\qquad
 m_3=\sum_{i,j,k}w_i w_j w_k N_{ij}^k .
\]
The results, in three blocks of eleven rows, are as follows.
\begin{center}
\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rrrr@{\qquad}rrrr@{\qquad}rrrr@{}}
\toprule
No. & $m_1$ & $m_2$ & $m_3$ & No. & $m_1$ & $m_2$ & $m_3$ & No. & $m_1$ & $m_2$ & $m_3$\\
\midrule
1 & 1 & 7 & 49 & 12 & 7 & 119 & 5537 & 23 & 5 & 165 & 18755 \\
2 & 3 & 30 & 324 & 13 & 7 & 140 & 8260 & 24 & 1 & 55 & 3025 \\
3 & 7 & 64 & 736 & 14 & 5 & 58 & 1186 & 25 & 7 & 400 & 129892 \\
4 & 5 & 48 & 608 & 15 & 3 & 52 & 1168 & 26 & 7 & 96 & 2808 \\
5 & 5 & 56 & 704 & 16 & 7 & 80 & 1400 & 27 & 5 & 88 & 2776 \\
6 & 3 & 40 & 576 & 17 & 5 & 72 & 1368 & 28 & 3 & 55 & 1849 \\
7 & 7 & 79 & 1093 & 18 & 1 & 39 & 1521 & 29 & 3 & 66 & 2916 \\
8 & 7 & 84 & 1680 & 19 & 5 & 95 & 3227 & 30 & 7 & 1154 & 1161216 \\
9 & 5 & 68 & 1552 & 20 & 5 & 85 & 3859 & 31 & 3 & 1124 & 1241872 \\
10 & 7 & 85 & 1747 & 21 & 3 & 100 & 8720 & 32 & 7 & 224 & 32504 \\
11 & 5 & 77 & 1715 & 22 & 7 & 161 & 14721 & 33 & 5 & 1093 & 1159257 \\
\bottomrule
\end{tabular}
\end{center}
The only repeated values of $m_2$ are $55$ and $85$, both
separated by $m_1$. All values of $m_3$ are distinct.
In fact just the $49$ square coefficients give a single
distinguishing integer $m_2+7m_1$.
It is $\dim\Hom(W,W\oplus\mathbf1^{\oplus7})$.
Inspection shows that $7$ is the least nonnegative $a$ for
which $m_2+a m_1$ separates the rows.
\end{proof}

There is also a character formula, valid at any rank. For a
simple module $V$ of the complexified ring write $n_V,f_V$
for its dimension and formal codegree. For the linear
anti-involution $\vee$ of duality let $\epsilon_V=1,-1,0$
according as $V$ admits a nondegenerate symmetric, alternating,
or no invariant bilinear form. These signs are for modules of
the algebra. Then
\begin{equation}\label{eq:squares}
                 m_j=\sum_V n_V\epsilon_V^j f_V^{j-1}.
\end{equation}
Indeed $\sum_i X_i\otimes X_i^\vee$ is the inverse tensor of
the trace pairing of Section~\ref{sec:common}. In matrix units
its $V$-term is $f_V\sum_{a,b}E_{ab}\otimes E_{ba}$. Applying
$\vee$ on the second factor and multiplying gives zero for a
nonselfdual block. Otherwise write $A^\vee=B A^{\mathsf t}B^{-1}$
with $B^{\mathsf t}=\epsilon_V B$. The product on this block
is $f_V B^{\mathsf t} B^{-1}$. Thus $W$ acts by
$\epsilon_V f_V$, and taking the unit coefficient gives
\eqref{eq:squares}. For example, in row $31$ only the dimension
pair and the four-row contribute, giving
$m_3=1120^2-2\cdot6272+4^2=1241872$.

\subsection{Proof of the classification}\label{sec:r23-proof}

We use two tests on a putative tensor. First, the ordinary and
signed quotients of the sphericalization must have the same
reduction modulo two. Their formal codegrees lie in the same
field $K$, and the two lists of character rows must satisfy
simultaneous induction identities. These constraints apply
before one knows whether a category has a pivotal structure.
Secondly, once a spherical structure is available, the center
of the category itself gives stronger bounds. Its induction
and rotation matrices retain information on each individual
simple. In degrees three through seven the first test gives
a positive conjugate or an exclusion. In degree two it first
gives a spherical structure. The second test then serves both
for positivity and for reconstruction. Section~\ref{sec:common}
fixes the conventions for both tests.

\begin{proof}[Proof of Theorem~\ref{thm:r23-classification}]
The positive dimension character has at most seven conjugates
and its field contains $D$. Thus $d\le7$. Cyclotomicity makes
$K$ totally real abelian.

\emph{Integral dimension and gradings.}
If $d=1$, $D$ is a rational algebraic integer.
Proposition~\ref{prop:r23-graded-descent} gives pseudo-unitarity.
Theorems~\ref{thm:integral-complete} and~\ref{thm:strict-dim}
give the $17+5$ tables. If $D$ is irrational and a nontrivial
faithful grading exists, the same proposition gives a
pseudo-unitary conjugate and Theorem~\ref{thm:graded7} gives
rows $8,9$, both of degree two.

\emph{Noncommutative multiplication.}
Rows $14,20$ have already been counted. For irrational $D$,
Theorem~\ref{thm:perfectone} gives just row $33$ and descent.
Henceforth assume trivial
universal grading and commutative multiplication.

\emph{Degrees at least three.}
Theorems~\ref{thm:septic} and~\ref{thm:r15-no-sextic} exclude
degrees seven and six. Theorems~\ref{thm:unrestricted-quintic}
and~\ref{thm:q23-all-quartic} give descent and precisely
rows $23$ and $13$, respectively. In degree three
Theorem~\ref{thm:r14-spherical-cubic-positive} and
Corollary~\ref{cor:r15-cubic-nonsimple} give descent and
row $12$.

\emph{Quadratic dimension.}
By Theorem~\ref{thm:r23-uniform-quadratic} there is a spherical
structure. Write $r_0$ for the number of rational formal
codegrees counted with multiplicities. Since all seven
codegrees belong to $K$ and include $D$ and its conjugate,
$r_0=1,3$ or $5$. Theorem~\ref{thm:r16-quadratic-minimum-three}
rules out $r_0=1$. Lemma~\ref{lem:r23-rational-spherical}
then gives a positive conjugate. The signed and ordinary
orders now agree for the spherical lifts. Lemma~\ref{lem:r23-ud-two}
excludes codegree two and Theorem~\ref{thm:r20-three-positive-closed}
excludes three.

For $r_0=3$ Theorem~\ref{thm:r23-five-twenty-unique} gives
row $30$, realized in Theorem~\ref{thm:r23-hecke-dual}. For $r_0=5$,
if four codegrees coincide Theorem~\ref{thm:q-repeated}
gives rows $29$ and $31$. The latter is realized in
Theorem~\ref{thm:r22-forty-realized}. Otherwise,
when at most one codegree is four,
Theorem~\ref{thm:r23-single-positive} gives row $21$.
With two or more fours we obtain only row $32$ by
Theorem~\ref{thm:r23-double-four-positive}, with realization in
Theorem~\ref{thm:r10-dihedral-corank}.

In every case the positive spherical structure of the
pseudo-unitary conjugate transports back to a spherical
structure on $\mathcal C$. Tensor multiplicities are unchanged
under this transport. The models in Table~\ref{tab:r22-realized}
give the reverse inclusion. Proposition~\ref{prop:recognition}
separates all entries. Alternatively, one may use $(D,a,b)$,
where $a$ and $b$ count the self-dual simples and self-dual
invertibles respectively, including the unit. The only ties
in $D$ are
\[
\begin{array}{r|l|l}
 D &\text{rows}&(a,b)\ \text{in the same order}\\\hline
 16&3,4,5,6&(7,4),(5,4),(5,2),(3,2)\\
 24&14,15,16,17&(5,1),(3,1),(7,4),(5,2)\\
 28&10,11&(7,2),(5,2)\\
 48&26,27&(7,4),(5,2)\\
 16+8\sqrt2&8,9&(7,2),(5,2)\\
 540+240\sqrt5&30,33&(7,1),(5,1)
\end{array}
\]
The counts can be read from the squares containing the unit
and those equal to it. Rows $3,4$ and $4,5$ show that
both counts matter.
\end{proof}

For the commutative quadratic rings, $c_K$ denotes the conductor
of $K$ and $r_0$ counts the rational formal codegrees.
Parenthesized exponents denote repetition.
\[
\begin{array}{r|r|r|l}
 \text{rows}&c_K&r_0&\text{rational codegrees}\\\hline
 8,9&8&3&4,8,8\\
 30&5&3&4,5,20\\
 21&8&5&4,8,8,16,16\\
 29&60&5&6^{(5)}\\
 31&8&5&4,7^{(4)}\\
 32&12&5&4,4,6,6,12
\end{array}
\]

\begin{proof}[Proof of Corollary~\ref{cor:r23-bounds}]
For each tensor write $(N_i)_{jk}=N_{ij}^k$.
The strictly positive dimension vector is an eigenvector
of $N_i$ with eigenvalue $d_i$ and of $\sum_i N_i N_i^{\mathsf t}$
with eigenvalue $D$. Thus one takes largest real roots of
integral characteristic polynomials. In row $31$ the largest
simple dimension has polynomial $x^2-22x-7$ and in row $33$
it has polynomial $x^2-28x+16$. The corresponding bound for
row $30$ is $11+5\sqrt5$. The remaining rows have $D\le360$
and hence $d_i\le\sqrt{360}$. Comparing all entries of
Table~\ref{tab:r22-realized} gives the indicated maxima and
counts. The inventory test uses rational root isolation for
the comparisons and computes the maxima of all $33$ tensors.
\end{proof}

\subsection{Consequences of the list}
\begin{corollary}\label{cor:rank-seven-structure}
The simple rings are precisely rows
$1,13,21,23,25,30,31,33$. Apart from the pointed ring in row
one, these are also precisely the perfect rings. Exactly
fourteen rings have nontrivial universal grading.
\end{corollary}
\begin{proof}
A fusion subring is a subset containing the unit, closed
under duals and containing every summand of every product of
its basis elements. Simplicity means there is no such subset
strictly between the unit and the entire basis. Check the
$2^6$ subsets containing the unit for each tensor. Perfection
means there is no nonidentity invertible, detected by
$X_i X_i^*=\mathbf1$. The least closed subset containing
the supports of all $X_i X_i^*$ is the adjoint subring.
It is proper exactly in rows $1$--$6$, $8$--$11$ and
$14$--$17$. These data are included in
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/catalogues/rank7.json}{\nolinkurl{realized_rings.json}}.
\end{proof}

\begin{corollary}[Simple generators]\label{cor:generators}
Every rank-seven complex fusion category has a unique maximal
proper fusion subcategory. Each simple outside it generates the entire category.
A simple generator $X$ with $[XY:Z]\le1$ for all simple $Y,Z$
exists in exactly $19$ rings, namely rows $1$--$15$ and $20$--$23$.
For these the sharp bounds are $D\le L_{22}/2$ and $\mu\le2$.
The sharp dimension bound on such an $X$ is
$1/(2\sin(\pi/30))$.

For any simple generator $X$ let $a(X)$ be the least $n\ge0$
such that $X^k$ contains every simple of its universal degree
for all $k\ge n$. The sharp bounds, by order of the grading
group, are
\[
\begin{array}{c|rrr}
 |U(\mathcal C)|&1&2&7\\\hline
 X=X^*&12&5&\text{--}\\
 X\ne X^*&8&5&0 .
\end{array}
\]
\end{corollary}
\begin{proof}
In each of the $33$ lists of subrings the union of the proper ones
is itself a proper subring. The labels outside the union are
precisely the simple generators. Test their seven-by-seven
multiplication matrices for entries in $\{0,1\}$. The maximum
of their Perron roots occurs at $X_3$ in row $13$, i.e.\ label $6$ of $\mathrm{SU}(2)_{13}$,
of dimension $\sin(7\pi/15)/\sin(\pi/15)$. Compare the largest
real roots of the simple dimension polynomials in the \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/catalogues/rank7.json}{catalogue},
as for Corollary~\ref{cor:r23-bounds}.

For the $107$ generator labels, start with $\{\mathbf1\}$ and
iterate left multiplication by $X$ on supports. Once the support
fills a component it continues to do so by reciprocity. In the
ungraded case the last thresholds are $12$ at $X_6$ in row $13$
and $8$ at $X_5,X_6$ in row $21$. For order two, $X_1,X_5$
of rows $8,9$ attain five. In row $1$ every component is a
singleton. The self-dual bounds are also the general ones of
\cite[Theorem~5.1]{GelGen}.
\end{proof}

\begin{corollary}[Fusion graphs]\label{cor:fusion-graphs}
Up to based isomorphism there are $70$ pairs consisting of a ring
and a simple tensor generator $X$. They give $64$ directed
multigraphs with the tensor unit marked. Put $M_{ij}=[XX_i:X_j]$,
$c_j=\Tr(M^j)$, $b_j=[X^j:\mathbf1]$, and let $a$ count the
self-dual simples. Then
\[
     h=\Tr((I+M)^4)=7+4c_1+6c_2+4c_3+c_4
\]
determines the marked graph, and $ah$ determines the pair.
Degree four is minimal even for recovering the ring from $a$
and the traces of polynomials in $M$.

The triple $(c_1,c_2,c_4)$ also determines the graph.
Each of $(a,c_2,c_4)$, $ac_6$ and $(a,b_{14})$ determines
the ring. In place of $b_{14}$ one can use all $b_j$ through
$j=13$. Both return cutoffs are sharp.
\end{corollary}
\begin{proof}
Split the $107$ generators into orbits under based automorphisms.
The index in the \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/tables.pdf}{companion tables} lists one record per orbit.
Count closed walks of length four after adding a loop at each
vertex to obtain $h$. There are $70$ values of $ah$. The only
ties in $h$, also the only ties in $(c_1,c_2,c_4)$, are as
follows, where $(n,i)$ means label $i$ in row $n$.
\[
\begin{array}{ccc}
 (3,4)\sim(5,4)&(4,5)\sim(6,5)&(8,3)\sim(9,3)\\
 (14,3)\sim(15,3)&(16,6)\sim(17,6)&(26,6)\sim(27,6).
\end{array}
\]
In each tie one of the $6!$ permutations fixing zero identifies
the matrices. The pairs $(3,4)$ and $(8,1)$ have $a=7$ and
$(c_1,c_2,c_3)=(0,12,0)$ but $c_4=40,32$ respectively.
Compute $b_j=(M^j)_{00}$ by multiplying the unit row successively
by $M$. Grouping the records by each stated ring test gives
one ring per group. The checks are in \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/catalogue.py}{\nolinkurl{catalogue.py}}.

For sharpness, $(8,1)$ and $(13,6)$ both have $a=7$, zero odd
returns through eleven and even returns $1,2,5,14,42,132$
through twelve. Their thirteenth returns are zero and one.
But $b_{13}$ alone vanishes for both $(8,3)$ and $(10,5)$,
with $a=7$. Even all returns with $a$ fail to recover the
generator orbit in just one case. The only tie through thirteen
is $(22,4),(22,5)$. Since $b_0=1$ in both cases, applying
Cayley--Hamilton to the direct sum of the two matrices shows
that their returns agree forever.
\end{proof}

The labels L1, L2, $\dots$ mark results recalled from
\emph{Local integrality and Brauer theory for modular categories}.
The absolute norm of an algebraic integer here means the absolute
value of the norm from the field it generates. Passing to a
larger number field leaves its prime divisors unchanged.
For a spherical category the Frobenius--Schur exponent is the
least common multiple of the orders of the twists in its center.
The ordinary and signed orders are the two quotients of the
Grothendieck ring of the sphericalization in which the negative
lift of the unit becomes $1$ and $-1$, respectively. Their
formal codegrees are the denominators $f_V$ in the expression
$\sum_V\Tr_V/f_V$ for the unit coefficient in terms of simple
module traces, as detailed in Section~\ref{sec:two-orders}.

\begin{lilemma}[Prime divisors and sphericity, {\cite[Corollary~5.17]{LI}}]
\label{li:primes}
For a complex fusion category, the absolute norms of $D$ and of
the intrinsic global dimension $E$ (the sum of squared norms)
have the same prime divisors. They include every prime dividing
the norm of a formal codegree of either order. If the category
is spherical, this common set consists of exactly the primes dividing its
Frobenius--Schur exponent. If the norm of $D$ is odd, a
spherical structure exists.
\end{lilemma}

\begin{corollary}\label{cor:r15-all-odd-norm}
Exactly five rings have odd norm of $D$, namely rows
$1,13,18,23,24$. In these and only these rings every
spherical realization has odd Frobenius--Schur exponent.
In this class the largest $D$ is $11/(4\sin^2(\pi/22))$
and the largest multiplicity is three.
\end{corollary}
\begin{proof}
Use the constant coefficients of the minimal polynomials of
$D$ in the inventory. For the two nonrational entries the
norms are $50625$ and $161051$, respectively. The assertion
on the exponent follows from Lemma~\ref{li:primes}.
\end{proof}

\begin{corollary}[Unitary models]\label{cor:unitary-realizations}
All $33$ based rings admit unitary realizations. Exactly the
$17$ integral rings admit group-theoretical realizations.
\end{corollary}
\begin{proof}
Group-theoretical categories are integral
\cite[Corollary~8.43]{ENO}. For the converse in this rank,
use finite groups, Proposition~\ref{prop:two-matrix-actions}
and the subgroup-algebra models of
Proposition~\ref{prop:r7int48}. For the latter take
circle-valued cocycles and unitary trivializations on the subgroups.
This is possible by averaging real cochains, after taking
logarithms of absolute values. The subgroup algebra is a
$Q$-system with normalized comultiplication, and relative
tensor products are images of orthogonal averaging projections.

For the five strictly weakly integral rings use
Propositions~\ref{prop:weak-one} and~\ref{prop:weak-two}.
The Tambara--Yamagami associators are permutations, phases
and normalized Fourier matrices. The actions preserve the
unitary structure and the twists can again be taken
circle-valued. Equivariant structures can be made unitary
by averaging the inner products on multiplicity spaces.

The standard $\mathrm{SU}(n)_k$ categories are unitary by
Wenzl and Xu \cite[Theorem~4.2]{RowellUnitary}. Take full
fusion subcategories for rows $12,13,21$. For row $23$ the
order-two boson in the even subcategory gives the regular
algebra of $\Rep(C_2)$. Its module tensor product again uses
the orthogonal averaging projection. Theorem~\ref{thm:graded7}
covers rows $8,9$. For rows $29$--$33$ use
Lemma~\ref{lem:c6-unitary},
Theorem~\ref{thm:r23-hecke-dual} for $30,33$,
Theorem~\ref{thm:r22-forty-realized} for $31$ and
Theorem~\ref{thm:r10-dihedral-corank} for $32$.
\end{proof}

The conclusion concerns existence for each based ring. For
example, applying a Galois automorphism moving $L_{15}$ to
the unitary model of row $13$ changes the intrinsic global
dimension while preserving the based ring. This gives a
realization that is not pseudo-unitary. At rank six even
existence can fail, by Schopieray's example \cite[Theorem~1]{NonPU}.

\begin{corollary}[Fiber functors]\label{cor:fiber}
Exactly fourteen rings admit a realization with a fiber functor,
or equivalently as representations of a semisimple Hopf algebra.
They are all integral rows except $5,6,27$.
\end{corollary}
\begin{proof}
Use reconstruction \cite[Theorem~5.3.12]{EGNO}.
The vector-space dimensions give the Perron character.
Moreover if a line $g$ of order $l$ fixes a simple $X$ on
the left then $l\mid d_X$. Indeed, choose a basis for $g$
and rescale an isomorphism $X\to g\otimes X$ so that its
underlying matrix $M$ satisfies $M^l=1$, by simplicity.
For $0<j<l$ the partial trace of the iterated map belongs
to $\Hom(\mathbf1,g^j)=0$. This is the ordinary trace of
$M^j$ in the chosen basis, since the antipode is involutive
by Larson--Radford \cite[after Conjecture~2.8]{ENO}.
Thus every $l$th root occurs equally often. In rows $5,6,27$
a line of order four fixes a simple of dimension two, two
and six, respectively.

Group representations cover eleven rows. Row $14$ has the
explicit Kac algebra of Proposition~\ref{prop:two-matrix-actions}.
For row $20$ restrict the equivariance of the matrices there
to the regular subgroup generated by a five-cycle. The first
row then gives a $C_5$-graded vector space with the usual
graded product. Forget the grading. For row $26$ forget the
equivariant structure and quaternion grading in the untwisted
model of Proposition~\ref{prop:r7int48}.
\end{proof}

\subsection{Braided realizations}\label{sec:braidings}

Write $e$ for the Frobenius--Perron dimension of the symmetric
center, the full subcategory of objects with trivial double
braiding against every object. Thus $e=1$ means nondegenerate,
and $e=D$ means symmetric.

\begin{corollary}\label{cor:premod}
Exactly $18$ of the $33$ based rings admit a braiding.
Seven occur for modular categories, eleven for symmetric
categories, and five for braidings with $1<e<D$.
All possibilities are as follows. A row absent from this table
has no braided realization.
\[
\begin{array}{l|l@{\qquad}l|l}
 \text{Rows}&\text{Possible }e&\text{Rows}&\text{Possible }e\\\hline
 1&1,7&8,9,10,13,21,23&1\\
 3&2,4,8,16&12&2\\
 4&4,8,16&15&12,24\\
 7&2,22&18,19,22,24,25,28&D
\end{array}
\]
In particular the sharp bounds for braided categories are
$D\le360$ and $\mu\le5$. For nonsymmetric braidings the sharp
bounds are $D\le L_{22}/2$ and $\mu\le2$, both attained in
row $23$. Requiring $1<e<D$ lowers the sharp dimension bound
to $L_{14}$ in row $12$, with $\mu=2$ still attained in row $15$.
\end{corollary}

We give a proof from the fusion rules. Compare the modular
list in \cite[\S VII.A]{NRW} and the results for near-integral
categories in \cite[\S4.2]{DongNear}.

\begin{proof}
Transport the braiding to a pseudo-unitary conjugate and use
the positive spherical structure. This preserves transparency.
A symmetric category has the based ring of a finite group by
Deligne's theorem \cite[Corollary~9.9.25]{EGNO}. The eleven finite group models of
Theorem~\ref{thm:integral-complete} give the symmetric entries.
Noncommutativity rules out rows $14,20,33$.

\emph{Tests.}
The double braiding of a line $g$ with a simple $X$ is scalar,
equal to $\theta_{gX}/(\theta_g\theta_X)$ by balancing. These
scalars give a character of the universal grading by the
hexagon, so all lines centralize the adjoint subcategory.
A transparent line fixing a simple has twist one. For a
nondegenerate braiding one needs
\[
 \#\{\text{lines}\}=|U(\cC)|,\qquad
 \{f_V:V\in\Irr(K_0(\cC)\otimes\C)\}=\{D/d_i^2\}_i
\]
as multisets in the second equality. Indeed the multiplicity
of $D$ is the number of grading characters by equality in
the Perron bound, and the modular columns give the codegrees
by Verlinde. The grading group is abelian here.

A transparent Tannakian subcategory $\Rep(H)$ writes
$\cC=\mathcal A^H$ for a braided action, with
$\FPdim\mathcal A=D/|H|$ \cite[Theorem~4.18 and
Propositions~4.22, 4.26]{DGNOaction}.
A simple over an orbit of $t$ simples of common dimension $x$
has dimension $t b x$, where $b$ is the degree of an irreducible
projective stabilizer representation. For cyclic stabilizers
there is one lift per character. The center of $\cC$ in the
symmetric sense is $(\mathcal A')^H$, since forgetting is
braided and dominant. Thus $\mathcal A$ is nondegenerate if
we have divided by the entire symmetric center.

\emph{Realizing the indicated values.}
Row $1$ has a nondegenerate bicharacter braiding on $C_7$.
The indicated quantum group models give braidings for
$8,10,12,13,21,23$. For row $10$ use the unitary modular
category $\mathrm{SO}(7)_2$ with the rules of \cite[\S3]{ACRW}.
For $9$ the parity subcategory in
Theorem~\ref{thm:graded7} is exactly the centralizer of the
diagonal boson. Its quotient is the category of local modules
in the modular product and is nondegenerate
\cite[Corollary~3.30]{R7DMNO}.
For rows $3,4,15$ take the full subcategory of
$\Rep(G)\boxtimes\mathrm{Semion}$ pairing the universal
$C_2$-grade with the corresponding semion label. Then $e=D/2$.
For rows $3,4,7$ use the equivariantization of $\Vec_{C_n}$
by $r=-1,3,-1$ with $n=8,8,11$ respectively. The braiding
$\exp(2\pi i ab/n)$ is invariant since $r^2=1\bmod n$.
Its radical has order $2,2,1$, giving $e=4,4,2$.

For $e=2$ in row $3$ instead take the metric group $C_8$
with $q(a)=\exp(\pi i a^2/8)$. On representatives $0\le a<8$
use associator $(-1)^{a\lfloor(b+c)/8\rfloor}$ and braiding
$\exp(\pi i ab/8)$. Inversion lifts to a braided involution
with tensorator $(-1)^{a s(b)}$, $s(b)=1_{b\ne0}$. Indeed
replacing each $a$ by $-a+8s(a)$ changes the associator
by the coboundary and the braiding by the commutator of
this tensorator, whose square under composition is trivial.
The two fixed lines give four self-dual lifts since the
tensorator is one at $(4,4)$. The three other orbits are
self-dual, giving row $3$.

\emph{The simple and graded rings.}
In a simple ring any nonsymmetric braiding must be nondegenerate.
This settles rows $1,13,21,23,25,30,31$ by the known realizations
and the following failures. At row $25$ codegree eight would
give $d_i^2=45$. At rows $30,31$ codegree four would require
$D/4$ to be a square in $K$, the field of the simple dimensions.
In row $30$ a square root of $135+60\sqrt5$ would have rational
part squaring to $60$ or $75$, and in row $31$ the norm is
$392$. For row $12$ the only proper nontrivial subring consists
of the two lines, which are transparent by trivial grading.

In rows $8$--$11$ any nontrivial symmetric center must contain
the nonidentity line $g$, by the subrings. It would be a boson
as it fixes a simple. In $8,9$ dividing by it splits label
$3$ into two objects of squared dimension $1+\sqrt2/2$,
not algebraic integers. In $10,11$ the three fixed doublets
split into six lines, and the two odd simples give one of
dimension $\sqrt7$. The resulting Tambara--Yamagami ring on
$C_7$ cannot be braided by \cite[Theorem~1.2]{Siehler}.
This also excludes row $2$ on $C_6$ and rows $5,6$, which
contain this type of subring on $C_4$. Finally in row $11$
the doublets lie in the adjoint subcategory and are fixed by
$g$, so $\theta_g=1$. On odd simples $gX=X^*$, forcing
transparency by balancing, a contradiction.

\emph{The other representation rings.}
For $18,19,24,28$ all $h$ lines are transparent by trivial
grading, with twist one since they fix every nonlinear simple.
These lines form $\Rep(C_h)$. Each nonlinear simple has
dimension $h$ and comes from a free orbit, since a nontrivial
cyclic stabilizer gives several lifts permuted transitively by
the lines. Thus $\mathcal A$ is pointed cyclic of prime order
$D/h$. A nontrivial symmetric bicharacter on this group
has isometries only $\pm1$, impossible for free orbits of
size $h>2$. Hence the braiding is symmetric.
At row $22$ the sign is transparent and fixes the simple of
dimension six. If the braiding were nonsymmetric, the sign
and unit would be the whole symmetric center by the subrings.
The quotient would be modular of dimension $60$ with a simple
of dimension four from the free pair. But $60/16$ is not
integral. At row $7$ the subrings leave only the stated choices.

For $15$ the three lines are transparent since the grading
has order two. At $e=3$ the modular quotient would have four
lines and one doublet. The triple is fixed by the lines, so
its image is a free orbit of three lines. The doublets are
permuted by the lines and lie over one fixed doublet.
This violates the grading test, since the adjoint subring
consists of the four lines. This leaves only $12$ and $24$.

In $3,4$ the only issue left by the two tests and the
subrings is $e=2$ in row $4$. Any transparent involution
is a boson since it fixes the adjoint doublet. The quotient
would be modular and integral of dimension eight. A doublet
would force four lines and one doublet as above, since it
also has the two distinct images of the four lines.
Thus the quotient is a metric group $V$ of order eight.
The acting involution $r$ has fixed group $\{0,t\}$ by the
number of lines upstairs. Since the upstairs lines are
self-dual, the dual pair comes from free orbits. Thus $r\ne-1$.
Then $\operatorname{im}(1+r)=\{0,t\}$, so
\[
 \ker(1+r)=\operatorname{im}(1-r)=t^\perp
\]
by the orders and invariance of the polar form $b$.
This group of order four is cyclic, since its elements of
order two are fixed by $r$. Writing $t=2y$ in it gives
$q(t)=q(y)^4=b(y,t)=1$. But for every $x$ outside this group,
$q(x)=q(rx)=q(t-x)$ now implies $b(t,x)=1$, a contradiction.

\emph{One simple outside a subcategory.}
In rows $16,17,26,27,32$ an involution $g$ fixes both
doublets and the largest simple $X$. The doublets are in
the adjoint subcategory, so $\theta_g=1$. All lines are also
in that subcategory, so $g$ is transparent by balancing.
Divide by $\langle g\rangle$. The four lines give two
lines and the doublets split into four more. The remaining
simples $U,V$, of dimension $d_X/2$, are exchanged by the
acting involution.

Here and in row $29$ we thus have six lines and at most two
other simples. A line $a$ of order three fixes each of the
latter, so belongs to the adjoint subcategory and centralizes
all lines. On each nonlinear simple the monodromy with $a$
is $\theta_a^{-1}$. It has cube one since $a^3=1$ and square
one by taking the product with the dual. Thus $a$ is a
transparent boson. Dividing by $\langle a\rangle$ splits
each nonlinear simple into three of a third its dimension.
This would give an algebraic integer of norm $-1/3$ in
rows $16,17,32$, or $-2/3$ in row $29$.

At $26,27$ this last quotient is pointed of order eight.
Its group $A$ is abelian and the acting $C_3=\langle r\rangle$
has two fixed points and two orbits of length three. Put
$W=(1-r)A$, of order four. The images of $UU^*$ and $VV^*$
are supported in $W$, since differences within an orbit
lie there. Hence at most one of $U,V$ can occur in these
products, as only one three-element orbit fits in $W$.
At least one occurs since both products have dimension nine
and each line occurs at most once. But the involution exchanges
the two products and swaps $U,V$, so their combined support
cannot contain just one of the two.
\end{proof}

\begin{corollary}\label{cor:proper-centers}
Every nonsymmetric braided fusion category of rank seven has
Tannakian symmetric center. For $e=2,4,8,12$, the center is
respectively
\[
  \Rep(C_2),\quad\Rep(C_2^2),\quad\Rep(D_8),\quad\Rep(A_4).
\]
\end{corollary}
\begin{proof}
For each simple $Y$ of such a center, some simple $X$
satisfies $[YX:X]>0$. Indeed
the lines fix a simple, the central doublet at $e=8$ occurs
in $XX^*$ for an exterior doublet, and the triple at $e=12$
occurs in its own square. Balancing gives $\theta_Y=1$ in
the positive conjugate. Thus the center is Tannakian there
and hence also before Galois transport. At $e=2,4$ the group
is read off from the lines. At $e=12$ it has three linear
characters, so it is the unique nonabelian semidirect product
of a group of order four by $C_3$.

At $e=8$ the group is $D_8$ or $Q_8$. The quotient is pointed
of order two, so its nonidentity simple is fixed. Its stabilizer
cocycle must be nontrivial, as a linear lift would give a
line outside the center. But every projective representation
of $Q_8$ linearizes. For lifts $P,Q$ of its generators rescale
$P$ to obtain $QPQ^{-1}=P^{-1}$, then $Q$ to obtain $Q^2=P^2$.
These are defining relations of $Q_8$.
\end{proof}

\begin{corollary}\label{cor:joint}
Every entry of Corollary~\ref{cor:premod} is realized by a
unitary braided category. For each indicated value of $e$
in an integral row, the category can simultaneously be chosen
with a unitary fiber functor.
\end{corollary}
\begin{proof}
The constructions above use unitary braidings, tensorators
and associators. For the integral models the ordinary forgetful
functors suffice except in two constructions.

For the semion construction the central involution giving the
grading is $u^2$ for an element $u$ of order four. Take the square
of the order-eight rotation for $u$ in rows $3,4$, and an
element of order four in $Q_8$ for row $15$. On $u$-eigenspaces
labelled by $a,b\in C_4$ use the ordinary forgetful functor
with tensorator $(-1)^{a\lfloor b/2\rfloor}$, with residues
in $[0,3]$. Its coboundary is the semion associator $(-1)^{abc}$.

For row $3$ at $e=2$, write $T_Y$ for the equivariant involution
on a $C_8$-graded space $Y$. It sends degree $b$ to $[-b]_8$.
Put $\epsilon_a=a\bmod 2$, $a*b=[a+(-1)^a b]_8$ and
$\lambda(a,b)=\exp(-\pi i\epsilon_a[-b]_8/8)$, using least
nonnegative residues. On homogeneous tensors put
\[
 J_{X,Y}(x_a\otimes y_b)
 =\lambda(a,b)x_a\otimes T_Y^{\epsilon_a}y_b.
\]
This defines a unitary tensorator for the vector-space functor.
Indeed $T_{Y\otimes Z}$ acts on degrees $b,c$ by
$(-1)^{b s(c)}T_Y\otimes T_Z$. Thus coherence, automatic for
even $a$, reduces for odd $a$ to
\[
 \frac{\lambda(a,b)\lambda(a*b,c)}
      {\lambda(b,c)\lambda(a,b*c)}
 =(-1)^{\lfloor([-b]_8+[-(-1)^b c]_8)/8\rfloor+b s(c)}.
\]
This follows on substituting $[-t]_8=8s(t)-t$ for $0\le t<8$.
The file \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/arithmetic_certificate/group_models.py}{\texttt{group\_models.py}} also checks both
tensorators and the metric associator, hexagons and action
on all degrees.
\end{proof}

\subsection{Bounds and verification}\label{sec:verification}

The reciprocal equation alone permits $1+u^n,1+u^{-n}$
for $u=3+2\sqrt2$ and arbitrarily large $n$. The proof
assumes no bound on multiplicities or global dimension.
Sections~\ref{sec:common}--\ref{sec:r15-local} compare both
orders before descent. Section~\ref{sec:compression} bounds
combinations of rotations. By the Frobenius divisibility
theorem of Burciu, Palcoux and Shen \cite[Theorem~1.1]{BPS},
the global dimension divided by the positive square root
of any simple squared norm is an algebraic integer.
In the weakly integral case, or after passage to a
pseudo-unitary Galois conjugate, this gives $d_i\mid D$.
This separates the case of overlapping supports in
Lemma~\ref{lem:fd-plane}. For an unbounded last codegree
we work one dimension higher in \eqref{eq:four-product}.
The determinant argument in Lemma~\ref{lem:q23-588-spin}
uses four orthogonal rows at once.

The \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/tree/7ab30b82726fc46669bf592c4d589b83044e5cc2/manuscripts/revised/verification/rank7-v4}{GitHub repository} provides a
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/raw/7ab30b82726fc46669bf592c4d589b83044e5cc2/manuscripts/revised/verification/rank7-v4-reproduction.zip}{verification archive} for the finite calculations.
Unpack it and run \mbox{\texttt{python3 -BES verify.py -{}-jobs 3}}
in the \texttt{rank7-v4} directory with Python~3.10 or later.
The \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/tree/7ab30b82726fc46669bf592c4d589b83044e5cc2/manuscripts/revised/verification/rank7-v4/checks}{\nolinkurl{checks}} directory contains the new programs.
The \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/tree/7ab30b82726fc46669bf592c4d589b83044e5cc2/manuscripts/revised/verification/rank7-v4/baseline}{\nolinkurl{baseline}} directory contains the original
calculations and the $33$ multiplication tables in
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/7ab30b82726fc46669bf592c4d589b83044e5cc2/manuscripts/revised/verification/rank7-v4/baseline/realized_rings.json}{\nolinkurl{realized_rings.json}}. The
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/7ab30b82726fc46669bf592c4d589b83044e5cc2/manuscripts/revised/verification/rank7-v4/README.md}{verification~guide} describes a second set
of checks and gives a concordance with version~3.
Ce Shen's \href{https://github.com/shencebebetterme/FrobeniusDivisibility/blob/f5c46d34e294cb97c82d3e4ba534defc249f2cbd/formalization.yaml}{Lean~formalization} covers
the divisibility theorem used above. The rank-seven
classification rests on the arguments here and on exact
finite calculations.

As a separate check on the answer, \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/7ab30b82726fc46669bf592c4d589b83044e5cc2/manuscripts/revised/verification/rank7-v4/checks/local.py}{\nolinkurl{checks/local.py}}
verifies $d_X\mid\FPdim\langle XX^*\rangle$ on all $231$ labels
using the multiplication matrices. For the $i$th matrix $N_i$
and the minimal polynomial $f_i$ of its Perron root take
$\bigcap_i\ker f_i(N_i)$ over $\Q$. Its dimension equals the
largest degree of the $f_i$ in each ring. Thus it is spanned over
$\C$ by the distinct conjugate dimension vectors. Restrict
$(\sum_{j\in\langle XX^*\rangle}N_j^2)N_X^{-1}$ to this space,
taking the inverse there. Its characteristic polynomial is
integral. The necessity argument does not assume this catalogue.
 \section{Induction before and after spherical descent}
\label{sec:common}
\subsection{The two based orders}\label{sec:two-orders}
We use \cite[\S3]{R6} with the following conventions.
For rank $r$ write $D=\FPdim\cC$, $E=\dim\cC$, the sum of
squared norms. In the sphericalization the two lifts of $X$
have Perron dimension $d_X$ and opposite spherical dimensions
$\pm e_X$, where $e_X^2$ is its squared norm. The corresponding
totals are $2D,2E$ \cite[Theorem~2.3 and Proposition~5.14]{ENO}.
Setting the negative unit lift $\varepsilon$ equal to $+1,-1$
gives the ordinary and signed orders of rank $r$. The first
is $K_0(\cC)$, the second has signs depending on the chosen
lifts. We take $e_X>0$ unless specified. Multiplicities $a,b$
of opposite lifts contribute $a+b,a-b$, hence the orders
agree modulo two. A spherical structure amounts to choosing
one lift per simple closed under products and duality. Indeed
the pivotal maps give such a choice, and conversely forgetting
on such a subcategory is an equivalence.

The unit coefficient $\tau$ gives the inner product
$\tau(xy^*)$, with conjugate-linear duality. For simple modules
$V$ of dimensions $n_V$ the formal codegrees are defined by
$\tau=\sum_V\Tr_V/f_V$. Thus $\sum n_V/f_V=1$ and
$\sum n_V^2=r$ by semisimplicity. A character row means a
scalar character $\chi$. Its squared norm is $f_\chi$.
In a commutative order normalized rows form a unitary matrix,
so
\begin{equation}\label{eq:common-inversion}
      N_{ij}^k=\sum_\chi \chi(X_i)\chi(X_j)
                              \overline{\chi(X_k)}/f_\chi .
\end{equation}

\begin{lilemma}[{\cite[proofs of Corollary~5.12 and Theorem~5.15]{LI}}]
\label{li:trace}
In either order, or a spherical Grothendieck ring, the central
primitive idempotent is $\sum_X\Tr_V(X^*)X/f_V$ over splitting
scalars. At a prime where $f_V$ is a unit the corresponding
factor over complete splitting integers is a matrix order
split off with simple reduction absent from all other
simple reductions.
\end{lilemma}
Codegrees are totally positive algebraic integers and
$d$-numbers, with Galois invariant ideals \cite{OstrikD}.
Indeed in the sphericalization the codegrees are $2f_V$
by the two lift formula for $\tau$.

Use $F$ for forgetting from the center and $I$ for its right
adjoint, also denoting multiplicity vectors. We have
$FI(X)=\bigoplus_U UXU^*$ over simples
\cite[Proposition~2.4]{Ostrik}. Write $\chi_V$ for the scalar
action of central classes, $e_A$ for the vector of a central
simple, and $S$ for the normalized matrix with one label
dualized as in \cite[\S1]{DLNG}.

\begin{lilemma}[{\cite[(5.1)--(5.2)]{LI}}]\label{li:induction}
The induction labels $A_V$ are indexed by modules of the
two orders. With $S_{11}=1/(2E)$,
\begin{equation}\label{eq:induct}
 [I(\mathbf1):A_V]=n_V,\quad \theta_{A_V}=1,\quad
 \dim A_V=E/f_V,\quad S_{Y,A_V}=\chi_V(FY)/(2f_V).
\end{equation}
For a spherical category itself use its own $E,f_V$ and omit
the factors two. In both settings
\begin{equation}\label{eq:induction-transform}
             S I(X)=\sum_V\Tr_V(X)e_{A_V}.
\end{equation}
\end{lilemma}

Thus $f_V\mid E$ and traces belong to $\Q(\zeta_N)$ for
Frobenius--Schur exponent $N$ \cite[Proposition~5.7]{NgCong}.
The Perron and spherical characters have codegrees $D,E$.
The second labels the vacuum. For the translate $A$ by
$\sigma$ of this label, symmetry gives
$\chi_V(FA)/f_V=\sigma(E/f_V)/\sigma(E)$, so
\begin{equation}\label{eq:common-column}
                    \chi_V(FA)=f_V/\sigma(f_V).
\end{equation}
If $\sigma$ fixes $D$, then $FA$ contains the unit and has
Perron dimension one. Hence every $f_V$ belongs to the totally
real abelian field $K=\Q(D)$. The signed dimension field
contains $K$ since it contains $E$ and $E/D$.

Let $T$ or $\Theta$ denote the diagonal twist. The unitary
center representation $\rho$ of $\mathrm{SL}_2(\Z/N)$
\cite[Proposition~2.12]{ENO}, \cite[Theorem~6.7]{NgCong}
sends the Weyl element to $S$, with $S^2=C$ (duality) and
$STS=T^{-1}ST^{-1}$. Subscripts $p,p'$ denote the local
factor at $p$ and the prime-to-$p$ part.

\begin{lilemma}[{\cite[proof of Theorem~5.1 and (5.13)]{LI}}]
\label{li:insertion}
For $n\ge1$ let $\nu_n^Y(X)$ be the trace of rotation on
$\Hom(FY,X^n)$, whose $n$th power is $\theta_Y^{-1}I$.
The class $\nu_n^Y=\sum_X\nu_n^Y(X)X$ is central and
\begin{equation}\label{eq:insertion}
 \nu_n^Y(X)=(ST^n I(X))_Y,\quad
 \nu_n^Y=\sum_Z S_{Y,Z}\theta_Z^n[FZ],\quad
 (ST^n S)_{Y,A_V}=\chi_V(\nu_n^Y)/f_V
\end{equation}
using the actual codegree, doubled for the sphericalization.
\end{lilemma}
We omit $Y$ at the vacuum. Then $\nu_2(X)$ is a sign on
self-duals and zero otherwise. Since $C$ commutes with $S,T$,
$\nu_n^{Y^*}(X^*)=\nu_n^Y(X)$.

For a unit $a$ modulo $N$ write $\sigma_a(\zeta_N)=\zeta_N^a$,
$D(a)=\operatorname{diag}(a,a^{-1})$. By
\cite[(4-4), Theorem~II(iv) and Remark~4.5]{DLNG}
and conjugating \eqref{eq:induct},
\begin{equation}\label{eq:diagonal-induction}
 \sigma_a(S)=S\rho(D(a))^{-1},\qquad
 \rho(D(a))e_{A_V}=e_{A_{\sigma_a^{-1}V}} .
\end{equation}
A \emph{positive conjugate} is a transport of scalars
giving $\sigma(E)=D$, equality in Perron domination. It has
the positive spherical structure \cite[Proposition~8.23]{ENO}.
Transport back preserves the tensor and sphericality.
The unit constraints give a central lift $J$ of $\varepsilon$
of dimension $-1$, trivial self-braiding and twist $-1$.
Thus $I(\varepsilon)=JI(1)$ is disjoint from $I(1)$ by signs
of dimensions.
\begin{lemma}[Simultaneous induction]\label{lem:common-induction}
Write $U_\sigma$ for the class of $FA$ in \eqref{eq:common-column}
and $V_\sigma$ for that of the forgotten induction label of
$\sigma\circ\FPdim$. In either order $U_\sigma$ is a unit, and,
with $L=V_1$,
\[
 \chi_V(L)=\frac{f_V\FPdim(FA_V)}D,\qquad
 \chi_V(U_\sigma^{-1}V_\sigma)=\sigma(\chi_V(L)).
\]
The entries $\chi_V(L)$ are totally positive algebraic integers.
When both dimension characters generate $K$, put $\alpha=E/D$,
$s=\Tr_K(1/D)$ and $t=\Tr_K(1/E)$. If $\sigma$ fixes the
complementary signed codegrees, then
\[
                 \Tr_K(\sigma(\alpha)/E)\in s+\Z_{\ge0}.
\]
If all those codegrees are rational then $s\le t$, with equality
only if $\chi_V(L)=1$ on each complementary signed module.
\end{lemma}
\begin{proof}
The determinant of multiplication by $U_\sigma$ is one by
\eqref{eq:common-column}, since Galois permutes the factors
with their multiplicities $n_V^2$. The formulas follow from
symmetry in \eqref{eq:induct}. Indeed
\[
 \frac{\chi_V(V_\sigma)}{f_V}
 =\sigma\!\left(\frac{\FPdim(FA_V)}D\right)
 =\sigma\!\left(\frac{\chi_V(L)}{f_V}\right),
\]
so division by $\chi_V(U_\sigma)=f_V/\sigma(f_V)$
gives the second formula. Positivity follows on every
Galois translate of $V$ and integrality from the order.
In the signed quotient the unit coefficient of $L$ is one.
Indeed $FA_V$ contains $n_V$ units and no $\varepsilon$ by
the disjoint supports just observed.
The signed dimension orbit contributes $s$ to this unit
coefficient. The translated column has the same complementary
contribution when $\sigma$ fixes its weights, so its unit
coefficient is $1-s+\Tr_K(\sigma(\alpha)/E)$. This is a positive
integer. When the complementary weights are rational, they are
constant on Galois orbits. On each orbit the mean evaluation
is at least one by AM--GM. Thus the complement contributes at
least $1-t$, with the stated equality condition.
\end{proof}

\begin{lemma}[Dimension fields and equality, {\cite[Proposition~5.20]{LI}}]
\label{lem:common-fields}
Let $\mathcal G$ consist of the functions on simple objects with
values in $\{\pm1\}$ whose values multiply on every summand of a
product. The Galois groups over $K$ of the ordinary Perron and
signed dimension character fields both embed in $\mathcal G$.
In particular with trivial universal grading each field is $K$,
and $D$ occurs just once as an ordinary codegree. For either
quotient and every cyclotomic automorphism $\sigma$,
\[
 n_Vf_V\le D,\qquad
 f_V/\sigma(f_V)\le D/\sigma(D),\qquad
 E/D\le \sigma(E/D).
\]
If $\sigma$ fixes $E/D<1$, the constituents of $U_\sigma$
project into a proper fusion subcategory. If the simple Perron
dimensions of a proper subcategory of rank $b$ generate $L_0$,
then $[L_0:\Q]\le\min(b,r-b)$.

We also use the following equality case. A real signed
character attaining the Perron bound in absolute value on every
simple gives a spherical section.
\end{lemma}
\begin{proof}[Proof of the equality case]
For each simple choose the lift on which the character is positive.
This choice respects duals, since duality conjugates the values of
a scalar character. On a product of chosen lifts the character
attains the sum of the Perron dimensions of all summands. Equality
in the triangle inequality thus forces every summand to be a
chosen lift. This gives a spherical structure as in
Section~\ref{sec:two-orders}.
\end{proof}

For any object of the sphericalization with classes $x_+,x_-$
in the two orders, one has
$\|x_+\|^2-\|x_-\|^2\in4\Z_{\ge0}$. Indeed each pair of lift
multiplicities $a,b$ contributes $(a+b)^2-(a-b)^2=4ab$.
\begin{lemma}\label{lem:matrix-arithmetic}
For a commutative order above, or one with one matrix block
of size two and otherwise scalar blocks, let $K_j$ be the fields
of the scalar factors over $\Q$, with codegrees $f_j$.
Then
\[
          \prod_j \frac{N_{K_j/\Q}(f_j)}{|\disc(K_j)|}
                   \in(\Q^\times)^2 .
\]
\end{lemma}
\begin{proof}
The absolute determinant of $\tau(xy)$ in the simple basis
is one. On $K_j$ use the trace form with weight $1/f_j$.
The possible matrix factor has rational codegree by uniqueness
and its absolute determinant is square, even for a nonsplit
rational form. Before scaling the reduced trace, the identity
has square length two and on a traceless basis $X,Y,Z$ the
determinant is $-\Tr([X,Y]Z)^2/2$. This follows on
$E_{11}-E_{22},E_{12},E_{21}$ after splitting, then by basis change.
\end{proof}
 \subsection{Projected orders and folded induction}\label{sec:sixdescentrational}

\begin{lemma}\label{lem:projectedorder}
In either quotient $B$ of the sphericalization let $\chi$ be a
duality-invariant scalar character with totally real field $K$ and
formal codegree $H$. For $A=\chi(B)$ and $M=\ker(\chi|_B)$,
\[
 N_{K/\Q}(H)=\disc(K)[\mathcal O_K:A]^2\det\operatorname{Gram}(M),
\]
with the based metric and determinant one in dimension zero.
\end{lemma}
\begin{proof}
The scalar factor $K$ is orthogonal to $M_\Q$, and its metric is
$\Tr_{K/\Q}(xy/H)$ by character orthogonality. Extend a basis of
$M$ by lifts of a basis of $A$ and project the lifts orthogonally
to $K$. This preserves the full Gram determinant one.
\end{proof}

Return to the center of the sphericalization and the sign $J$.
Put $\kappa_Y=S_{J,Y}/S_{1,Y}$. The two sectors
$\kappa_Y=+1,-1$ are called ordinary and signed.
Indeed $X\mapsto S_{X,Y}/S_{1,Y}$ is a character, and
$J^2=1$. On induction labels $\kappa_{A_V}=\chi_V(\varepsilon)$
by \eqref{eq:induct}. The same character identity and balancing
give
\[
 S_{JY,Z}=\kappa_Z S_{Y,Z},\qquad
 \theta_{JY}=\kappa_Y\theta_Y ,
\]
using $J^*=J$ and $\dim J=\theta_J=-1$. Thus
\eqref{eq:diagonal-induction} permutes $J$-translates
in the same way, since the factors $\kappa_Z$ are rational.
All $J$-orbits have size two by the dimension signs. On each use
$Y_\pm=(e_Y\pm e_{JY})/\sqrt2$, choosing the induction label as
representative when present. For $a,b=\pm1$,
\[
 \langle Y_a,S Z_b\rangle
   =\tfrac12(1+a\kappa_Z)(1+b\kappa_Y)S_{Y,Z},
 \qquad \Theta Y_a=\theta_Y Y_{a\kappa_Y}.
\]
Thus $S$ exchanges the signed plus and ordinary minus spaces,
preserves the other two spaces, and has entries $2S_{Y,Z}$
in the corresponding blocks.

For either sector $\mathcal B$,
\[
 \sum_{W\in\mathcal B}2S_{A_V,A_W}n_W
     =\tau([FA_V]_{\mathcal B})=n_V,
\]
since $FA_V$ contains $n_V$ units and no $\varepsilon$.
Each nonzero folded block therefore maps the sum of its induction
vectors weighted by $n_W$ to the corresponding sum. There is no
component elsewhere by unitarity, since both squared norms are $r$.

Suppose both quotients are commutative and their dimension fields
coincide. For a complementary row $\rho$
of rational codegree $f$, the entries $2fS_{A_\rho,Y}$ are one on
the signed dimension orbit. On the ordinary dimension orbit they are
the conjugates of $\rho(V)=f\FPdim(FA_\rho)/D$, with $V$ the
forgotten ordinary Perron label of Lemma~\ref{lem:common-induction}.
If the character field meets the dimension field in $\Q$, these
are one positive integer $u$ repeated throughout.

\begin{proposition}\label{prop:codimoneboth}
If each quotient has just its $m$ dimension conjugates and one
rational row, the rational codegrees are at least $2(m+1)/3$.
\end{proposition}
\begin{proof}
For either rational label $B$ the remaining entries of its scaled
row $2fS_{B,Y}$ on signed and ordinary induction labels are
$f-m$ and $f-mu$. In $(S\Theta S)_{B,B}=S_{B,B}$ the signed terms
cancel in pairs and half the squared norm lies in each sector.
The ordinary induction labels and their translates have twist one.
Taking real parts yields
\[
 2S_{B,B}\ge 2\big(mu^2+(f-mu)^2\big)/f^2-1.
\]
For $B$ signed this is $f(4u-1)\ge2(m+1)u^2$.
For $B$ ordinary it is $3f\ge2(m+1)u$. Both give the claim.
\end{proof}
 \begin{lemma}\label{lem:r23-ud-two}
Suppose both orders are commutative of rank $r>3$ and both
dimension characters have field $K=\Q(D)$ of degree $k\ge2$.
No ordinary codegree is two. A signed codegree two forces
$k=2$ and $s=\Tr_K(1/D)=1/2$.
\end{lemma}
\begin{proof}
A two-row is unique in its sector by the reciprocal sum, so its
character is integer-valued. For its induction label $A$ write
$b_Y=4S_{Y,A}$, an integer by the induction formula. On
representatives of the $J$-pairs in each sector, the squared sum
of the entries is four, by unitarity and orthogonality against
$JA$. The sum on the $r$ induction positions of each sector
is two by the unit coefficient of the forgotten $A$.
The $k$ ordinary Perron entries are equal positive integers by
reciprocity and conjugation, hence all one. At the $k$ signed
dimension labels the entries are likewise one. This leaves
$k=2,3$ by the squared norm and sum.

Twists coincide on ordinary $J$-pairs and are opposite on signed
ones. Thus $STS=T^{-1}ST^{-1}$ gives
$\sum_{Y\ {\rm ordinary}/J} b_Y^2\theta_Y=2b_A$.
At $k=3$ the remaining induction entries in each sector
include a $-1$, exhausting the norm. This gives $b_A=2$,
impossible. At $k=2$ any further nonzero induction entries
in a sector consist of $1,-1$.
Further ordinary induction entries would exhaust the norm and force
$b_A=2$, impossible. In particular $b_A\ge0$ by the real part.
If $b_A=1$, then $A$ is signed and the signed induction support
consists of the dimension pair, $A$ and one negative entry at $C$.
By orthogonality against the vacuum and $J$,
$\sum_{Y\ {\rm signed}/J} b_Y S_{0Y}=0$.
This says $\Tr_K(1/E)+1/2-1/f_C=0$, impossible since the reciprocal mass
at $A,C$ alone would exceed one. Hence $b_A=0$. All ordinary
exterior entries of $b$ are supported at twist $-1$ by the first
moment.

If $A$ is ordinary, pair $b$ with the column of the ordinary Perron
label $P$, first directly and then with twist weights. The two
results are $0$ and $b_P=1$ by orthogonality and $STS$.
In the first sum the signed part vanishes separately by
orthogonality against $JP$, and in the second it cancels on
$J$-pairs. The ordinary induction terms double upon adding. This gives
$2S_{P,P}+2S_{P,P'}=1/2$. But $2S_{P,A}=1/2$ already, and
the $r$ strictly positive ordinary induction entries of $2S$
in this row sum to one.

If $A$ is signed, instead pair with the vacuum column on all ordinary
labels, including the translates. The unweighted sum is zero by
orthogonality against the vacuum and $J$. The twist-weighted sum
equals $4(STS)_{0A}=1$ since the signed terms cancel.
Adding gives $2s=1$.
\end{proof}
\subsection{Local factors of the orders}\label{sec:local-factors}
A block of a completed commutative order is a local direct factor.
After extension to complete splitting integers the \emph{geometric}
blocks group precisely the characters with identical reductions.

For either commutative order $A$ write
$A_\Q=\prod_i K_i$, $\mathcal O=\prod_i\mathcal O_{K_i}$,
with differents $\mathfrak D_i$ and codegrees $f_i$. Use the
perfect trace pairing
$\tau(xy)=\sum_i\Tr_{K_i/\Q}(x_i y_i/f_i)$.
The conductor $(A:\mathcal O)$ is the largest ideal of
$\mathcal O$ contained in $A$.

\begin{lilemma}[Conductors and local factors, {\cite[Proposition~6.1 and Lemma~6.2]{LI}}]
\label{li:conductor}
The sum of the reciprocal codegrees in a geometric block is
locally integral, being the unit coefficient of its idempotent.
One has
\[
 (A:\mathcal O)=\prod_i f_i\mathfrak D_i^{-1},\qquad
 |\disc(\mathcal O)|[\mathcal O:A]^2=\prod_i N_{K_i/\Q}(f_i).
\]
Globally and locally, the intersection of $A$ with any set of
factors, zero elsewhere, is the trace dual of its projection
there. In a local block, if one projection is the full valuation
ring and the conductor there is its maximal ideal, there are
exactly two factors, both with this property. The block is the
fiber product of their valuation rings over their common residue
field, i.e.\ the pairs with equal reductions.

Normalize $v_p(p)=1$. After a sufficiently large unramified
extension at $p$, index the factors by inertia orbits, of sizes
$e_i$ and different exponents $d_i'$. The conductor exponents are
$c_i=e_iv_p(f_i)-d_i'\ge0$. At $c_i=0$ the whole block is the
valuation ring of this factor. At $c_i=1$ the two-factor
description above applies, with $c_j=1$ also on the other orbit.
\end{lilemma}

In particular $|\disc(K_i)|\mid N_{K_i/\Q}(f_i)$. Already
over $\Z_p$ a rational row with $v_p(f)=1$ projects onto $\Z_p$,
so its block has just one partner field, totally ramified
with maximal projected order.
 \subsection{Reciprocal mass}\label{sec:ordinarymass}
\begin{lemma}\label{lem:ordinarymass}
Suppose a rank-$r$ complex fusion category has Perron character field $K=\Q(D)$ of degree $k<r$. If every ordinary formal codegree outside the Perron orbit is rational, then
\[
 s=\Tr_K(1/D)\ \ge\ 1-\frac{3(r-k)}{2r}.
\]
More precisely, writing $n_j$ for the complementary module dimensions and $f_j$ for their codegrees, there are real $w_j\ge1/f_j$ such that
\[
 t=\sum_j n_jw_j,\qquad t^2+k\sum_j w_j^2\le 3t/2 .
\]
\end{lemma}
\begin{proof}
Use the normalized modular matrix of the center of the sphericalization, its canonical order-two label $J$, and the convention of Lemma~\ref{lem:common-induction}. On ordinary induction labels write $M_{ij}=2S_{A_i,A_j}$. Symmetry and the primitive trace decomposition give
$\sum_j M_{ij} n_j=\tau([FA_i]_+)=n_i$. The summand with index $j$ is the trace weight $n_j/f_j$ times the central character evaluation $\chi_j(FA_i)$. Here a central character denotes the scalar on the simple module.
Let $v$ on these indices be the indicator of the $k$ Perron translates and let $V$ be the forgotten induction label for the Perron character. By reciprocity the entries in column $h$ of this orbit are $h(\chi_j(V)/f_j)$. The quotient lies in $K$ because it is $\FPdim(FA_j)/D$. The element $\chi_j(V)$ is totally positive and integral. Thus
$(Mv)_j=k w_j$, where $w_j=\Tr_K(\chi_j(V)/f_j)/k\ge1/f_j$ on a rational-codegree block. On the Perron square, translating one row permutes the entries because $\chi_{g}(V)/g(D)=g(\chi_{1}(V)/D)$. Thus $Mv$ is constant on the orbit. Its value is $1-t$ since $M$ is symmetric and $Mn=n$.

In the full center use the unit-normalized pair sums $(e_{A_i}+e_{JA_i})/\sqrt2$ for the Perron orbit and denote their sum by $z$. The labels and their translates are distinct, self-dual and have twist one. The ordinary-sector signs give the two entries of $Sz$ at $A_j,JA_j$ equal to $(Mv)_j/\sqrt2$, and signed-sector entries vanish. These facts follow from the sphericalization simple-current identities, as in Section~\ref{sec:sixdescentrational}. Since $Sz$ is real, taking real parts of the $z,z$ entry of $STS=T^{-1}ST^{-1}$ gives $2\|Mv\|^2\le \|z\|^2+\langle Mv,v\rangle$. This is $2k(1-t)^2+2k^2\sum w_j^2\le k+k(1-t)$. Finally $\sum n_j^2=r-k$ gives $\sum w_j^2\ge t^2/(r-k)$, and $1-s=\sum n_j/f_j\le t$.
\end{proof}

\begin{lemma}\label{lem:kernelcount}
For the ordinary Perron character, its integral kernel $M$ in Lemma~\ref{lem:projectedorder} satisfies $\det\operatorname{Gram}(M)\ge 1+\operatorname{rank}M$.
\end{lemma}
\begin{proof}
Take a matrix of integral basis rows for $M$ in the simple basis and fix any nonzero maximal minor with column set $B$. For each $b\in B$ one can replace $b$ by a column outside $B$ and still obtain a nonzero minor. Otherwise every column except $b$ would lie in the span of $B\setminus\{b\}$. A rational linear functional on the columns annihilating this hyperplane would give a row supported just at $b$. Such a row cannot lie in the kernel since $d_b>0$. These minors and the original one have distinct column sets. Cauchy--Binet gives the assertion by summing their integer squares.
\end{proof}
 \subsection{The rational trace form of an odd Galois orbit}
\begin{lemma}\label{lem:oddGaloistransfer}
Let $K/\Q$ be a totally real Galois extension of odd degree $n$, and let $F\in K$ be a totally positive $d$-number. As rational quadratic forms,
\[
 x\longmapsto\Tr_{K/\Q}(x^2/F)\quad\simeq\quad n\langle N_{K/\Q}(F)\rangle .
\]
\end{lemma}
\begin{proof}
For the local classification, odd-degree descent and the local-to-global principle we use \cite{Lam}. Write $u=N(F)$. At a rational odd prime $p$ choose a place $P$ of $K$ above $p$. After scalar extension to $K_P$ the form on the left is diagonal with the $n$ entries $1/h(F)$. They have equal valuations by the $d$-number property. Extract a common uniformizer power $t$ to write these entries $tw_h$ with all $w_h$ local units. Nonsingular unit forms over the non-dyadic local field $K_P$ are determined by dimension and determinant squareclass, by classification over the residue field and lifting of isometries. Since $n$ is odd,
\[
 \mathop{\perp}_{h}\langle w_h\rangle\simeq n\langle\prod_hw_h\rangle .
\]
Rescaling gives $n\langle u\rangle$ since $t^{n-1}$ and $u^2$ are squares. Both comparison forms are defined over $\Q_p$, and the local degree $[K_P:\Q_p]$ is odd, so Springer's odd-degree theorem descends their isometry. Their rational determinants agree up to squares: the discriminant of an odd-degree Galois extension is a square since its permutation group consists of even permutations. Both real signatures are positive definite. Hilbert reciprocity gives equality of the remaining dyadic Hasse invariants, and Hasse--Minkowski gives the asserted rational isometry.
\end{proof}

For example, in the doubly-cubic rank-seven row let $u=N(D)$, $v=N(H)$ and let $q$ be the remaining rational codegree. Applying the lemma to both scalar factors, the orthonormal based form becomes
\[
 7\langle1\rangle\simeq3\langle u\rangle\perp3\langle v\rangle\perp\langle q\rangle .
\]
The determinant gives $q\sim uv$ in squareclasses. The four-square identity and Lagrange's theorem give $4\langle u\rangle\simeq4\langle1\rangle$ and likewise for $v$. Adding $\langle u,v\rangle$ to both sides and cancelling seven unit lines gives $\langle u,v\rangle\simeq\langle1,q\rangle$. In particular the quaternion algebra $(u,v)$ is split.

In the quintic case let $v,w$ be the diagonal entries of the rational metric on the two-dimensional complement. They are $f,g$ for two integer-valued rows. For a quadratic pair in $L=\Q(\sqrt m)$ with common codegree $k$ they are $2k,2k|m|$ up to squares, since the metric is $x\mapsto\Tr_{L/\Q}(xx^*)/k$ with positive duality. The determinant identity and the lemma give
\[
  7\langle1\rangle\simeq5\langle vw\rangle\perp\langle v,w\rangle ,
 \qquad 3\langle1\rangle\simeq\langle vw,v,w\rangle .
\]
Therefore the even Clifford algebras $(-1,-1)$ and $(-v,-w)$ are isomorphic over $\Q$. In the quadratic case the latter is equivalently $(-2k,-|m|)$. These tests apply to the ordinary or the signed order whenever the distinguished quintic codegree is a totally positive $d$-number, independently of a spherical realization.
 \section{Prime-power rotations and spherical descent}
\label{sec:r15-local}
\subsection{Reduction of characters and prime-power rotations}
Let $\mathcal D$ be a spherical fusion category with exponent $N$.
Use its own codegrees $f_V$, twice the quotient codegrees if
$\mathcal D$ is a sphericalization. Fix a complete discrete
valuation ring at $p$ splitting the fusion algebra in both
characteristics. The decomposition matrix $(d_{VB})$ records
the multiplicity of a simple residue module $B$ as a composition
factor of the reduction of a stable lattice in $V$. Equivalently
$d_{VB}$ is the rank on $V$ of a lift of a primitive idempotent
at $B$. Write $h_B=\sum_Vd_{VB}e_{A_V}$.

\begin{lilemma}[Decomposition columns, {\cite[Theorem~5.11 and Corollary~5.12]{LI}}]
\label{li:decomp}
The local factor at $p$ fixes $h_B$, so $Sh_B$ is supported on
twists of order prime to $p$. A codegree $f_V$ is a $p$-unit
if and only if some decomposition column is supported just on
$V$. Equivalently the local factor fixes $e_{A_V}$, or again
every twist on the support of $Se_{A_V}$ has order prime to $p$. Thus the primes occurring
in the twist orders on this support are exactly those dividing
the norm of $f_V$.
\end{lilemma}

For the splitting of a matrix factor use Lemma~\ref{li:trace}.
That criterion also applies in each quotient with its own
codegrees.

\begin{lilemma}[Prime powers and coprime rotations, {\cite[Proposition~5.13]{LI}}]
\label{li:frobenius}
For $q=p^j$, $j\ge1$, and any central simple $Y$ one has
\[
 \theta_Y\chi_V(\nu_q^Y)^q\equiv f_V^{q-1}\chi_V(FY)\pmod{p}
\]
in the algebraic integers. Let $h$ be a rational linear combination
of the $e_{A_V}$ and $n\ge1$. If $l$ is prime to $N$ and agrees
with $n$ modulo every twist order on the support of $Sh$, then
for $\sigma=\sigma_{l^{-1}}$ one has
\[
              (ST^nSh)_Y=\sigma\big(\theta_Y^{-1}(Sh)_Y\big).
\]
\end{lilemma}

Let $P$ have twist one. For $h=e_{A_V}$, Lemma~\ref{li:decomp}
allows the choice of $l$ in Lemma~\ref{li:frobenius} whenever
$n$ is prime to the
norm of $f_V$, obtaining
\begin{equation}\label{eq:coprime}
       (ST^nS)_{P,A_V}=\sigma(S_{P,A_V}),\qquad
       \chi_V(\nu_n)=f_V/\sigma(f_V).
\end{equation}
For rational $f_V$ the first value is $1/f_V$ throughout the
vacuum orbit. When $(n,N)=1$ use $l=n$ for all columns.
Thus $\nu_n$ is the forgotten $\sigma$-translate of the vacuum
by \eqref{eq:common-column}. For $h=h_B$ let $\varsigma_p$ be
inverse Frobenius on the prime-to-$p$ roots in $\mu_N$ and
the identity on the $p$-part. We obtain
\begin{equation}\label{eq:rotation-block}
 \sum_V d_{VB}\frac{\chi_V(\nu_p^P)}{f_V}
      =(ST^pSh_B)_P=\varsigma_p((Sh_B)_P).
\end{equation}

\subsection{Prime columns in the center}\label{sec:prime-columns}
For the canonical representation of the center write $S_p,T_p$
for the local Weyl and twist matrices at $p$. Thus
$S=S_p S_{p'}$ and $T_p$ records the $p$-parts of the twists.
A geometric $p$-block is a fiber of the reduction of the characters
$X\mapsto S_{iX}/S_{i\mathbf1}$ at the chosen place. The principal
block contains the vacuum. Write $D_p(u)$ for the action of
$\operatorname{diag}(u,u^{-1})$ in the local factor.

\begin{litheorem}[Local action, {\cite[Theorem~2.3, Corollary~2.4 and Lemma~2.6 with its proof]{LI}}]
\label{li:local}
The prime-to-$p$ factor acts by matrices invertible over the
local integers at $p$. The geometric blocks are the connected
components of the support graph of $S_p$, and their projections
commute with the entire $p$-local action. On each block the
prime-to-$p$ part of the twist is constant.

For $p^a$ the $p$-part of $N$, $S_p$ is symmetric, integral
away from $p$, and defined over $\Q(\zeta_{p^a})$. In the
canonical representation there is no extra scalar in
\[
   \sigma_u(S_p)=D_p(u)S_p=S_pD_p(u)^{-1}
      \qquad(u\in(\Z/p^a)^\times).
\]
Here $\sigma_u$ raises $\zeta_{p^a}$ to its $u$th power and
$D_p(u)$ is a signed permutation preserving each block.
\end{litheorem}

If $u,v$ have twist one, $Su$ has $p$-power twist support and
$Sv$ prime-to-$p$ twist support, then $Su=S_pu$ and $v^*Su=v^*u$.
Indeed the upper and lower unipotents away from $p$ fix $u$,
and those at $p$ fix $v$.

\begin{lilemma}[Prime-power columns, {\cite[(5.12)]{LI}}]
\label{li:column}
If the norm of $f_V$ is a power of $p$, then $A=A_V$ lies in
the principal geometric block of the center. Moreover
\[
          Se_A=S_pe_A,\qquad
          \sum_W d_{WB}S_{A_W,A}=d_{VB}
\]
for each simple residue module $B$.
\end{lilemma}

Write $v=v_p$ with $v(p)=1$ and $v(0)=+\infty$. In a block
$B$ the defect of a label, the defect of the block and the set
of height-zero labels are respectively
\[
 \delta_i=-v(S_{\mathbf1,i}),\qquad d_B=\max_{i\in B}\delta_i,
 \qquad B^0=\{i\in B:\delta_i=d_B\}.
\]
In the principal block $d_B=v(\dim\mathcal D)$ and $B^0$
consists of the labels of $p$-unit dimension, since
$S_{\mathbf1,i}=\dim i/\dim\mathcal D$.

\begin{litheorem}[Defects and twists, {\cite[Theorems~3.2, 3.10 and Corollary~3.11]{LI}}]
\label{li:defects}
For $i,j$ in the same block $B$,
\[
   v((S_p)_{ij})\ge-\delta_i,\qquad
   v((S_p)_{ij})=-\delta_i\quad\Longleftrightarrow\quad j\in B^0 .
\]
In particular a height-zero row has support $B$. For any scalar
$\gamma$ with $v(\gamma)=d_B$, the reduction of
$\gamma S_p|_B$ has rank one and support $B^0\times B^0$.

If a nonempty set $H$ of labels has coordinate projection
commuting with $S_{p'}$, it meets $B^0$ precisely when, for a
fixed $i\in B$, some $X\in H$ has $S_{iX}/S_{i\mathbf1}$ a
$p$-unit. In particular, for each occurring $p$-part $u$ of a
twist the principal block contains a label of twist exactly $u$
whose dimension has minimum valuation among all labels with
twist of $p$-part $u$.
\end{litheorem}

\begin{lemma}\label{lem:prime-column}
Suppose $f_V=p$ and the character of $V$ is rational.
Put $A=A_V$ and $\beta=pSe_A$. Its nonzero entries are integers prime
to $p$, indexed precisely by the labels of $p$-unit dimension
in the principal geometric block of the center. Their twists
are exactly the $p$-parts of twists of all labels of $p$-unit
dimension. If $\beta_A\ne0$, the support is the whole block,
and $v_p(\dim\mathcal D)=1$.
\end{lemma}
\begin{proof}
The entries are the integral central scalars $\chi_V(FY)$.
Their squares sum to $p^2$ and the vacuum entry is one,
so a nonzero entry is a $p$-unit. The defect of $A$ is one
since $S_{1,A}=1/p$. Hence by Lemma~\ref{li:column} and
Theorem~\ref{li:defects} the support of $\beta=pS_p e_A$
is precisely the height-zero part of the principal block.
The projection onto labels with a prescribed $p$-part of the
twist commutes with $S_{p'}$ since it is a spectral projection
of $T_p$. Apply the same theorem at the vacuum. The support
has only $p$-power twists, giving the twist assertion.
If it includes $A$, then $A$ has height zero,
so its local column is full on the block and its defect is
that of the vacuum.
\end{proof}

\subsection{Comparing the two orders at two}
Use quotient codegrees again. At two the ordinary and signed
orders $R,T$ have the same residue algebra. Their decomposition
matrices $D_R,D_T$ stack to give that of the sphericalization.
\begin{litheorem}[Dyadic transfer, {\cite[Theorem~5.15]{LI}}]
\label{li:transfer}
For each simple residue module $B$ one has
\begin{equation}\label{eq:transfer}
 D_R^{\mathsf t}D_R=D_T^{\mathsf t}D_T,\qquad
 Q_B:=\sum_{V\ {\rm ordinary}}\frac{d_{VB}}{f_V}
    =\sum_{V\ {\rm signed}}\frac{d_{VB}}{f_V}.
\end{equation}
Reduction matches the dyadic-unit rows preserving module
dimension and formal codegree. For each $B$ the
sums of $d_{VB}[FA_V]_T$ over the ordinary and signed
modules also agree.
\end{litheorem}

\begin{lilemma}[Second indicators at two, {\cite[Corollary~5.16]{LI}}]
\label{li:indicators}
The two lifts of each self-dual simple are self-dual with
opposite second indicators. Let $z$ be the sum in $T$ of the
lifts of positive second indicator. Then $z$ is central and,
with $\varsigma_2$ as in \eqref{eq:rotation-block},
\[
 \sum_{V\ {\rm signed}}d_{VB}\frac{\chi_V(z)}{f_V}=\varsigma_2(Q_B),
 \qquad
 \sum_B(\dim B)\frac{\varsigma_2(Q_B)^2}{Q_B}
        \le |\{X\in\Irr\mathcal C:X^*\cong X\}|.
\]
\end{lilemma}

\begin{theorem}\label{thm:r15-odd-norm-spherical-descent}
Suppose the norm of $D$ is odd. Then the category admits a
spherical structure. Let $m$ count the ordinary one-dimensional
characters whose
codegrees are outside the Galois orbit of $D$. If the signed
dimension character has more than $m$ conjugates, a Galois
conjugate of the category is pseudo-unitary. In particular
this holds if that orbit has size greater than $r-[\Q(D):\Q]$.
\end{theorem}
\begin{proof}
By Lemma~\ref{li:primes} the category is spherical and all
codegrees of both orders have odd norm. Theorem~\ref{li:transfer}
matches the signed dimension orbit with distinct ordinary
scalar characters.
One matched codegree is conjugate to $D$, so $E$ is conjugate
to $D$, giving a positive conjugate. The final bound follows
by counting the ordinary Perron orbit.
\end{proof}

\begin{remark}
The orbit hypothesis in the last assertion matters even at rank
four. Take the Deligne product of a Fibonacci category and its
Yang--Lee conjugate, with $\phi=(1+\sqrt5)/2$. Its intrinsic dimension
is $(2+\phi)(2+\phi')=5$ and its Frobenius--Perron dimension is
$(2+\phi)^2$, of norm $25$. All Galois conjugates retain intrinsic
dimension five. Its based ring also has the positive realization
given by the product of two Fibonacci categories.
\end{remark}
\subsection{A restriction on three-rows}
\begin{theorem}[Scalar characters of codegree three, {\cite[Theorem~6.13]{LI}}]\label{thm:r15-cubic-three-exclusion}
Suppose $r\ge5$ and $D$ is irrational. If either order has a
scalar character of formal codegree three, each has exactly one
such character, necessarily rational. Both dimension characters
generate $K=\Q(D)$, which is quadratic. Three splits or
ramifies in $K$ and $v_3(D)=v_3(E)=1$ at every place above
three. If the category is
spherical, it has a pseudo-unitary conjugate.
\end{theorem}

Here a scalar character means a one-dimensional character.
Neither order need be commutative. We use the local description
of this character in Section~\ref{sec:q-three}.

\subsection{Local traces and dyadic transfer}

\begin{lemma}\label{lem:r21-translate-local-mass}
Let $R$ be the commutative ordinary order with Perron
character field $K=\Q(D)$ of degree $k$. Fix a place over a
rational prime $p$ in a splitting field, and a geometric residue block
$B$. Suppose its Perron rows are indexed by $S\subseteq G=\operatorname{Gal}(K/\Q)$.
Suppose that all complementary formal codegrees in $B$ are rational
and let $b$ be their reciprocal sum. Put $s=\Tr_K(1/D)$. Then
\[
             b+\sum_{i\in S}1/(igD)\in\mathcal O_{\bar\Q_p}
             \quad(g\in G),\qquad |S|s+kb\in\Z_p .
\]
\end{lemma}
\begin{proof}
The residue idempotent $e_B$ belongs to the completed order over the
local splitting integers. The simultaneous induction unit $U_g$ of
Lemma~\ref{lem:common-induction} evaluates to $f/g(f)$ on a
row of formal codegree $f$. Apply the based trace to $e_B U_g$ and
sum over $g$.
\end{proof}
 \subsection{Signs of self-duals and rational signed codegrees}
\begin{lemma}\label{lem:symmetricend}
In a pivotal fusion category over $\C$, a self-dual simple $Z$ occurring
with odd multiplicity in $Y\otimes Y^*$ has second indicator $+1$.
\end{lemma}
\begin{proof}
Write $j$ for the pivotal structure. The map
$j_Y\otimes 1_{Y^*}:Y\otimes Y^*\longrightarrow (Y\otimes Y^*)^*$
equals its pivotal transpose, since $j_Y^*j_{Y^*}=1$.
On the $Z$-isotypic component a self-duality is the tensor product of
a nondegenerate form on the multiplicity space and a fixed
self-duality on $Z$. If the latter has sign $-1$, symmetry forces
the form on the multiplicity space to be alternating. Its dimension
must then be even.
\end{proof}

\begin{lemma}[Spherical descent, {\cite[Proposition~5.19]{LI}}]
\label{lem:quadraticrationaldescent}
Suppose $[\Q(D):\Q]\le3$ and all signed formal codegrees
outside the signed dimension-character orbit are rational.
Then the category has a pseudo-unitary Galois conjugate.
No commutativity assumption is needed.
\end{lemma}

\subsection{Inducing invertible objects}
\begin{lemma}[Induction of an invertible]\label{lem:invertible-induction}
In a spherical fusion category of Frobenius--Perron dimension
$D$ let $P$ be the Perron induction
label and $q_Y=S_{P,Y}=\FPdim(FY)/D$. For every label $Q$
in the modular Galois orbit of the vacuum or of $P$, the only
invertible in $FQ$ is the unit, with multiplicity one.
If an invertible $g$ of order $a$ fixes a simple, all twists
on $I(g)$ lie in $\mu_a$, each with total $q$-weight $1/a$,
counting multiplicities. Moreover $\nu_j(g)=\mathbf1_{a\mid j}$
for $j>0$.
\end{lemma}
\begin{proof}
For $Q$ as stated, all $S_{Q,A_V}$ are positive. Indeed
the vacuum and Perron rows are positive on induction,
and a Galois translate permutes those entries by
\eqref{eq:induct} applied on either side. For any invertible
$g$ of order $a$, trace decomposition gives
\[
 [FQ:g]=\sum_V S_{Q,A_V}\Tr(g^{-1}|_V),\qquad
 \sum_V S_{Q,A_V}\dim V=[FQ:1]=1 .
\]
The first integer can be positive only at equality in
$\Re\Tr(g^{-1}|_V)\le\dim V$ for every $V$.
Then $g$ acts trivially everywhere, so $g=1$.

Put $n=I(g)$. By \eqref{eq:induction-transform} and
\eqref{eq:insertion},
\[
       \sum_Y n_Y q_Y=1,\qquad
       \sum_Y n_Y q_Y\theta_Y^j =\nu_j^P(g)\quad (1\le j\le a).
\]
The space $\Hom(FP,g^j)$ is zero for $j<a$ and is a line
at $j=a$. The rotation has finite order, so the last sum at
$a$ has modulus one. Thus $\theta_Y^a$ is constant on the
support of $n$. A fixed simple makes $I(g)$ overlap $I(1)$
by $FI(1)=\sum_X XX^*$, forcing that constant to be one.
Compare \cite[Proposition~2.2 and Example~2.3]{SWY}.
Fourier inversion gives the weights. At the vacuum we obtain
$\nu_j(g)=\dim(g)=1$ for positive multiples of $a$, since
$g$ fixes a simple of nonzero dimension. Other indicators
vanish by $g^j\ne1$.
\end{proof}

\begin{theorem}\label{thm:r12-c3-fixed}
Let $G=\langle g\rangle$ be a nontrivial cyclic subgroup of the invertible
objects of a complex fusion category. Suppose at least two simple
classes lie outside $G$ and left multiplication by $g$ fixes
\emph{every} simple class outside $G$. Then the category is weakly integral.
\end{theorem}
\begin{proof}
Put $a=|G|$, write $r$ for the rank, and suppose $D=\FPdim(\cC)$ is
irrational. Duality gives the same fixed classes on the right. In the
sphericalization use the positive-dimensional lift $t$ of $g$. The
positive lifts of the invertibles form a group, and $t$ fixes each lift
of every exterior class on both sides, by the sign of its dimension.
Thus $t$ is central in the based ring upstairs and has order $a$.
Write $m=I(1)$, $n=I(t)$ for their multiplicity vectors in the center,
$J$ for the central sign object, and $+$ for the ordinary sector,
the positive eigenspace of $S^{-1}JS$. We have $Sm=m$ and
$\|m\|^2=\|n\|^2=2r$, while $\langle m,n\rangle=2(r-a)$ by
$FI(t)=\sum_U UtU^*$. The supports of $m$ and $Jm$ are disjoint by
the opposite signs of the dimensions of their constituents.
By \eqref{eq:induction-transform}, $Sn$ is supported on $m$,
with entries $m_L\lambda_L$ there, where $\lambda_L$ is the
scalar action of $t$ on the corresponding module. Projection
on the two eigenspaces of $J$ after applying $S$ therefore gives
\[
 \|n_+\|^2=\|m_+\|^2=r,\qquad \langle m_+,n_+\rangle=r-a .
\]

Each nontrivial character $\chi$ of $G$ extends by zero on the exterior.
Indeed its one-dimensional summand in $\C[G]$ annihilates the exterior
on either side. Its ordinary induction label $B_\chi$ has multiplicity
one and upstairs codegree $2a$. Let $P$ denote the ordinary Perron
induction label and write $q_Y=S_{P,Y}=\FPdim(FY)/(2D)>0$.
By Lemma~\ref{lem:invertible-induction} the only invertible
in $FP$ is the unit, so $2a q_{B_\chi}=\chi(FP)=1$.
The modular Galois orbit $\mathcal P$ of $P$ misses $n$
and has at least $[\Q(D):\Q]\ge2$ labels.

The same lemma gives total $q$-weight $1/a$ at each
$\xi\in\mu_a$ in $n$. Since the only invertible in $F(JP)$
is $\varepsilon$, the spaces $\Hom(F(JP),t^j)$ vanish for
$1\le j\le a$. By \eqref{eq:insertion}, all Fourier moments
on $\mu_a$ with weights $n_Y S_{JP,Y}=n_Y\kappa_Y q_Y$ vanish.
Thus
\[
       \sum_{Y\in+,\ \theta_Y=\xi} n_Yq_Y=1/(2a).
\]
No $B_\chi$ occurs in $n$: one copy would exhaust the twist-one mass
of this sector and give $\langle m_+,n_+\rangle=1$, whereas $r-a\ge2$.
Remove from $m_+$ all $a-1$ such labels and the Perron orbit, which
is disjoint from them because its characters take value one at $g$.
Calling the remainder $m_0$, we obtain
\[
              \|n_+-m_0\|^2=a+1-|\mathcal P|.
\]
Each of the $a-1$ nonidentity twists costs at least one in this
integral squared norm. At twist one the difference is also nonzero.
Indeed $m_+$ has $q$-mass $1/2$ by evaluating $Sm=m$ at $P,JP$,
so $m_0$ has mass $1/(2a)-\sum_{Q\in\mathcal P}q_Q$.
Thus the norm is at least $a$, contradicting $|\mathcal P|\ge2$.
\end{proof}

\begin{lemma}[Two transpositions]\label{lem:q-negative-fours}
Suppose a spherical category with commutative ring of rank
seven has an invertible $g$ acting by two transpositions.
Let $A,B$ denote the two induction labels of characters
negative on $g$, and put $M=I(1)$, $N=I(g)$,
$z=e_A+e_B$, $w=N_A+N_B$. Then
\[
 SM=M,\quad SN=M-2z,\quad STN=TN,\quad
 \|N\|^2=7,\quad\langle M,N\rangle=3,\quad
 \sum_{\theta_Y=1} N_Y^2=5-w.
\]
Moreover $w\le1$, $N$ is constant on induction Galois
orbits, and the union of the Perron and spherical dimension
orbits has at most three labels.
\end{lemma}
\begin{proof}
The two negative characters count the two transpositions.
Use \eqref{eq:induction-transform} for $SM,SN$, hence the
norm and inner product. By Lemma~\ref{lem:invertible-induction},
$N$ misses both orbits and $T^2N=N$. In $N=S(SN)$ the vector
$SN$ is rational, so constancy follows from \eqref{eq:induct}.
Since $TSN=SN$, applying
$STS=T^{-1}ST^{-1}$ to $SN$ gives $STN=TN$.
Thus $\langle N,TN\rangle=\langle SN,TN\rangle=3-2w$,
giving the sum of squares. This excludes $w=3$.
At $w=2$ the three shared copies must be distinct, yet
$q_A+q_B=1/2$ by $2Sz=M-N$ at $P$, exhausting the twist-one
weight without the third copy. Finally the $3-w$ shared
copies outside $A,B$ require two distinct labels, since
$w+(3-w)^2>5-w$ for $w=0,1$. Since $g$ fixes a simple,
both dimension characters take value one at $g$. Thus neither
dimension orbit meets any of these four labels.
\end{proof}
 \subsection{Local compressions}\label{sec:borel}
For related rotation bounds see \cite[\S5]{R6}. Separate prime
powers in a unitary representation of $\mathrm{SL}_2(\Z/N)$,
working on tensor products of local irreducibles and inflating
the level as needed. At $p^n$ write $U(t),L(t)$ for the upper
and lower unipotents, $D(a)=\operatorname{diag}(a,a^{-1})$,
$T=U(1)$ and $R_m=ST^mS=D(-1)L(-m)$. Brackets denote restriction to
the $U(1)$-fixed space of diagonal character $\lambda$ of
conductor $p^e$, followed by orthogonal projection onto the
corresponding space of inverse character. Let $E_j$ project
onto the invariants of the kernel of reduction modulo $p^j$,
with $E_0$ projecting onto all group invariants.

\begin{lilemma}[Local compressions, {\cite[Lemma~6.19 and its proof]{LI}}]
\label{li:shell}
If $p\nmid m$ one has $[R_m]=\lambda(m)[S]$.
For a source vector $v$,
\begin{equation}\label{eq:r23-local-kernel}
 E_j v=\operatorname{avg}_{t\in(p^j)} L(t)v,\qquad
 [S]=[S]E_j\qquad(j\ge\max(1,e)).
\end{equation}
Here it suffices that both spaces be fixed by $U(p^j)$,
with the same diagonal types.
For trivial type on the full upper triangular subgroup,
\begin{equation}\label{eq:r23-local-unramified}
 [S]=\big((p+1)E_0-E_1\big)/p,\qquad [R_p]E_1=E_1.
\end{equation}
At $p=2,3$ averaging $R_{ph}$ over nonzero residues $h$
therefore gives
\begin{equation}\label{eq:r23-shell}
 \frac{[R_p]+[R_{-p}]}2=\frac{pE_1-E_2}{p-1}.
\end{equation}
The joint eigenvalue pairs of $[S]$ and this average belong to
\[
 \mathcal A_p=\{(1,1),(-1/p,1),(0,-1/(p-1)),(0,0)\}.
\]
Finally, for $e\ge2$ at any prime we have
\begin{equation}\label{eq:r23-gauss}
 [R_{\pm p}]\text{ supported on }E_{e+1}-E_e,\qquad
 \|[R_{\pm p}]\|\le p^{1-e/2}\min\{1,2/(p-1)\}.
\end{equation}
In the global representation let $\eta$ have conductor $d$.
With the same compression from type $\eta$ to type $\bar\eta$,
$\|[lS+mR_2]\|\le H_\eta(l,m)$ for $l,m\in\C$, where
\[
 \sqrt d\,H_\eta(l,m)=
  \begin{cases}
   \displaystyle\max_{(a,b)\in\mathcal A_2}
                      |al+b\eta(2)m|,&d\text{ odd},\\
   \max\{|l|,2|m|\},&4\mid d .
  \end{cases}
\]
Here $\eta(2)$ denotes the value of the primitive character
modulo $d$ at two when $d$ is odd.
\end{lilemma}
\begin{lemma}[Three moments on the invariant space]\label{lem:joint-rotations}
In any unitary congruence representation, compress
$S,V=ST^2S,U=\Re(ST^3S)$ to the vectors fixed by the full
upper triangular group. Here $\Re$ denotes Hermitian part.
These compressions are commuting self-adjoint operators.
Their joint spectrum lies in the convex hull of
\[
 (1,1,1),\quad(-1/2,1,-1/2),\quad(-1/3,-1/3,1),
 \quad(1/6,-1/3,-1/2),\quad(0,-1,0).
\]
Equivalently, the following inequalities hold in the order
of Hermitian forms, so also on every subspace of these invariants.
For $\epsilon=\pm1$,
\begin{equation}\label{eq:integral-moments}
 -\tfrac12(I+\epsilon V)\preceq U+\epsilon S\preceq I+\epsilon V,
 \qquad -7S\preceq 2I+2V+U,\quad 5S\preceq 2I+2V+U .
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{eq:r23-local-unramified}, \eqref{eq:r23-shell}
and Bruhat, the global operators are products of commuting
self-adjoint local factors. Their eigenvalues are
$(ace,bce,ade)$ with $(a,b)\in\mathcal A_2$,
$(c,d)\in\mathcal A_3$ and $-1/5\le e\le1$ from all other
primes. Substitution at both endpoints gives the inequalities.
Intersecting triples of the six bounding planes and retaining
feasible points gives just the five indicated vertices.
Each is attained. The first four use the trivial or the
nonconstant summand on the projective line at two and at
three. For the last use the orthogonal complement of the
level-two functions in the permutation representation on
$\mathbb P^1(\Z/4)$, taking the projection of the point mass
at infinity.
\end{proof}
 \section{Small subcategories and gradings}
\label{sec:nonintegral-grading}
Throughout this section $d_X=\FPdim(X)$. We call a fusion
subcategory \emph{nonintegral} if some simple dimension is not an
integer. For $Y$ in a subcategory let $M_Y$ be the matrix of its
left action on the exterior simples, with entry $[Yi:j]$ in row $i$,
column $j$. Rigidity gives $M_{Y^*}=M_Y^{\mathsf T}$.

\begin{lemma}\label{lem:small-modules}
Let $\mathcal B$ be a proper nonintegral fusion subcategory of a
rank-seven complex fusion category. Its exterior is indecomposable
as a $\mathcal B$-module. Up to labeling, the following list covers
all possible actions. Each has nontrivial invertibles.

\begin{enumerate}
\item For $\operatorname{Ad}(\mathrm{SU}(2)_6)$ write $g,X$ for
labels $6,4$. On exterior simples $x,y,z$ one has
$d_x=\sqrt2\,d_y=\sqrt2\,d_z$, with $g$ swapping $y,z$ and
\[
             M_X=\begin{pmatrix}1&1&1\\1&0&1\\1&1&0\end{pmatrix}.
\]
\item In rank five the two exterior simples $P,Q$ are fixed by
all invertibles. Write $\phi=(1+\sqrt5)/2$. The possibilities are
\begin{equation}\label{eq:small-rank2}
\begin{array}{c|c|c|c}
K_0(\mathcal B)&X& M_X&d_Q/d_P\\\hline
\operatorname{Ad}(\mathrm{SU}(2)_8)&
  \text{label }4&\left(\begin{smallmatrix}0&2\\2&2\end{smallmatrix}\right)&\phi\\
R(G,4),\ G=C_4\text{ or }C_2^2&
  \text{noninvertible}&\left(\begin{smallmatrix}0&2\\2&4\end{smallmatrix}\right)&1+\sqrt2
\end{array}
\end{equation}
In the first row labels $2,6$ both act by
$\left(\begin{smallmatrix}1&1\\1&2\end{smallmatrix}\right)$.
Here $R(G,4)$ denotes the near-group rule $X^2=\sum_{g\in G}g+4X$.
\end{enumerate}
\end{lemma}

\begin{proof}
Each indecomposable component contains the dimension character
and all its Galois conjugates, by its positive dimension vector and
rationality of the action matrices. Thus each component has at least
two simples. This eliminates rank six and proves indecomposability
in ranks four and five. We use the lists in \cite{R2,R3,R4} and
\cite[Table~1]{R5}.

A Fibonacci subring or the adjoint level-five ring is impossible.
Its rational algebra is a field of degree two or three acting on a
space of dimension seven. The remaining rank-three possibilities
are near-group rings on $C_2$ with parameter $m=0,2$. On each
exterior component, the noninvertible matrix $M$ vanishes off
the invariant subspace for $C_2$, and there satisfies the irreducible
polynomial $t^2-mt-2$. So the number of orbits is even. A two-simple
component requires two fixed points, and its symmetric matrix with
trace $m$ and determinant $-2$ would have off-diagonal square two
or three. A four-simple component with two orbits has two pairs.
Then $M$ is constant on each two-by-two block, so the determinant
on invariants is divisible by four, again impossible. With four
fixed points every off-diagonal entry of $M$ is positive.
Indeed a path from $i$ to $j$ gives a product in $\mathcal B$
carrying $i$ to an object containing $j$. For $i\ne j$ only the
noninvertible can contribute. But $(M-mI/2)^2=(2+m^2/4)I$ leaves room at most for
all off-diagonals one and zero diagonal in $M-mI/2$, incompatible
with orthogonality.

At rank four the $C_3$ near-group rules with $m=0,3,6$ would
likewise require an even number of orbits on three points. The
Fibonacci products were excluded above, and the quartic dimension
of $\operatorname{Ad}(E_8)$ exceeds the available field degree.
At adjoint level seven the symmetric matrix for label six would
have characteristic polynomial $t^3-3t-1$. Trace zero forces
zero diagonal, hence even determinant. For the Haagerup ring take
the self-dual simple of dimension $(1+\sqrt{13})/2$. Its regular
polynomial is $t(t-1)(t^2-t-3)$, directly from the rules in
\cite[Table~2]{GrossmanSnyder}. On three points the remaining
eigenvalue is $\epsilon=0$ or $1$. Thus the matrix has trace
$1+\epsilon$, squared norm $7+\epsilon$ and determinant
$-3\epsilon$. With diagonal $100$ or $110$ all off-diagonals are
one, giving determinant one or zero respectively. With diagonal
$200$ there are two unit edges, giving determinant $0$ or $-2$.

The other rank-four rules have basis $1,g,X,gX$, with $g^2=1$,
$X^2=h+m(X+gX)$ and $(h,m)=(1,1),(g,1),(1,2)$ for adjoint
level six, the principal even part of $S'$ and that of $2D2$.
On $g$-invariants $M_X$ satisfies $t^2-2mt-1=0$, so $g$ must
be a transposition. On the rational anti-invariant line $h=g$
is impossible. Otherwise $M_X$ is symmetric and commuting with
$g$ gives
\[
      M_X=\begin{pmatrix}a&b&b\\b&c&e\\b&e&c\end{pmatrix},
      \qquad a+c+e=2m,\quad (c-e)^2=1,\quad
      (a-m)^2+2b^2=m^2+1 .
\]
Since $b>0$ this gives only the stated matrix, allowing exchange
of $X,gX$.

In rank five the adjoint rings of $\mathrm{SU}(2)_9$ and
$\mathrm{SU}(3)_4$ have dimension fields of degrees five and
three. The two strictly weakly integral entries and the
$C_2$-equivariantization of the $C_3+6$ ring have simple dimension
field $\Q(\sqrt3)$. A symmetric integral matrix on two points
cannot have such an irrational eigenvalue, since its discriminant
is a sum of two squares. Apply this to $Y+Y^*$ with $d_Y$ irrational.
In the remaining cases the exterior dimensions are distinct
(otherwise the action has integral row sums equal to every $d_Y$),
so all invertibles fix both. The self-dual $X$ in the two displayed
rows has dimension $1+\sqrt5$ or $2+2\sqrt2$. The corresponding
symmetric two-by-two matrices have trace two or four and determinant
$-4$, giving precisely the indicated actions. At level eight the
square of label four is the sum of all five labels and the two
remaining labels differ by the invertible. The dimension ratios
follow by taking the positive eigenvectors.
\end{proof}

\begin{proposition}\label{prop:cyclic-twist-exclusion}
The row $R(C_4,4)$ in Lemma~\ref{lem:small-modules} is impossible.
More generally, if a group $G$ of four invertibles satisfies
$Pg=P$, $gX=X$ for all $g\in G$ and $PX=2Q$ for simples $P,X,Q$,
then $G$ is noncyclic.
\end{proposition}
\begin{proof}
In the stated near-group application the smaller exterior object
$P$ and the larger $Q$ are self-dual, so duality supplies the
required right action on $P$.
Insert $g$ between $P,X$ using isomorphisms $P\to Pg$ and
$gX\to X$. These four invertible endomorphisms are independent.
Indeed $P\to Pg$ corresponds to $g^{-1}\to P^*P$ by rigidity.
The mates of the insertions therefore lie in the distinct summands
$\Hom(X,g^{-1}X)$ of $\Hom(X,P^*PX)$, and each is nonzero.
Products are scalar multiples of the corresponding insertions
for the product in $G$, by simplicity. They span
$\operatorname{End}(PX)=M_2(\C)$ by dimension. In a cyclic group
one insertion would generate this noncommutative algebra.
\end{proof}
 \subsection{Noninteger dimension with a faithful grading}

\begin{lemma}\label{lem:small-bicharacter}
In a categorification of $R(C_2^2,4)$ choose isomorphisms
$l_g:gX\to X$, $r_h:Xh\to X$. The scalars defined by
\[
 l_g(1_g\otimes r_h)= b(g,h)\,r_h(l_g\otimes1_h)
       \colon gXh\longrightarrow X
\]
form a nondegenerate bicharacter.
\end{lemma}
\begin{proof}
Rescaling the isomorphisms leaves $b$ unchanged. Composing two left
identifications gives a scalar multiple of the identification for
their product, so moving a right identification past both proves
multiplicativity in $g$. The other variable is similar.

For $h\ne1$ insert $h$ between the two factors of $X^2$ by
$T_h=(1_X\otimes l_h)(r_h^{-1}\otimes1_X)$. Rescale this
endomorphism to an involution, since two insertions give the
identity up to scalar by $h^2=1$. Use sphericality in rank five \cite[Theorem~1.1(1)]{R5}. The partial trace over the first strand
factors through the trace of $r_h^{-1}$, a map $1\to h$, so
$\operatorname{tr}(T_h)=0$. If $h$ is in the right radical of $b$,
transport of $1_g\otimes T_h$ by $l_g\otimes1_X$ gives $T_h$
for every $g$. Its four invertible summands thus carry the same
sign $t$, by translation. All invertibles have spherical dimension
one since they fix $X$. Hence $0=4t+ds$, where $s$ is the integer
trace on the multiplicity space of $X$ and $d^2=4+4d$.
Irrationality of $d$ gives the contradiction.
\end{proof}

\begin{theorem}\label{thm:graded7}
A rank-seven complex fusion category of noninteger Frobenius--Perron
dimension with a nontrivial faithful grading has universal grading
group $C_2$. Its based ring is that of $\mathrm{SU}(2)_6$ or the
ring obtained by multiplying each odd--odd product by label $6$.
Both rings have unitary realizations, dimension $16+8\sqrt2$
and maximum fusion coefficient one.
\end{theorem}
\begin{proof}
Components of a faithful grading have equal dimension. The neutral
category therefore has noninteger dimension. Lemma~\ref{lem:small-modules}
applies, and its indecomposability forces one nonneutral component.
This holds for the universal grading as well.

At adjoint level eight the neutral category is spherical
by \cite[Theorem~1.1(1)]{R5}, hence pivotal. Its ring is $K_4$ in \cite[Theorem~A.3]{EOSemi},
so the category is the even $A_9$ category at a primitive twentieth
root of unity. Its Brauer--Picard group has order two by
\cite[Theorem~1.1]{ENOHomotopy} and
\cite[Lemma~4.13, $N=4$]{EdieBP}. The two bimodules are the regular
one of rank five and the odd part of the full $A_9$ category of
rank four. The primitive twentieth roots are conjugate, and
scalar transport preserves bimodule equivalences and ranks.
Each component is an invertible neutral bimodule
\cite[Theorem~6.1]{ENOHomotopy},
which excludes rank two.

In the near-group row, $G=C_2^2$ by
Proposition~\ref{prop:cyclic-twist-exclusion}. The exterior
simples are self-dual, so reciprocity and the grading give
$P^2=\sum_g g$, $PX=XP=2Q$, $PQ=QP=2X$. Insert elements
of $G$ at either cut of $PXP=4X$, obtaining operators $E_g,F_h$.
Each family spans a copy of $M_2(\C)$ by the proof of that
proposition. Their products form a basis. Indeed under adjunction
\[
 \operatorname{End}(PXP)\simeq\Hom(X,P^*P X P P^*)
     =\bigoplus_{g,h}\Hom(X,gXh)
\]
the mate of each product belongs to its indicated line and
is nonzero by invertibility. Each family has nondegenerate
commutator form, since its radical gives central basis elements.
The mixed commutator is $b(g,h)$ by moving the two identifications
past each other on $X$. In binary notation the full form thus has
matrix
\[
   \begin{pmatrix}J&B\\ B^{\mathsf T}&J\end{pmatrix},
   \qquad J=\begin{pmatrix}0&1\\1&0\end{pmatrix},
   \qquad B\in\mathrm{GL}_2(\F_2)
\]
by Lemma~\ref{lem:small-bicharacter}. But $B^{\mathsf T}JB=J=J^{-1}$.
The Schur complement vanishes, producing a nonscalar central
basis element in $M_4(\C)$.

At adjoint level six duality on the odd part fixes $x$ and can
only exchange $y,z$. It determines all remaining products by duality
and $[uv:i]=[iv^*:u]$ for odd $u,v$ and even $i$. Ordinary
$\mathrm{SU}(2)_6$ realizes the all-self-dual choice, with $x,y,z$
of labels $3,1,5$. For the other, take its product with the pointed
modular category of $C_4$ with quadratic form
$q(j)=\exp(\pi i j^2/4)$, restricting to pairs $(u,j)$ of matching
parity. The pair $(g,2)$ is a transparent boson, since both twists
are $-1$ and both monodromies against $(u,j)$ are $(-1)^j$.
De-equivariantize by this $C_2$. Tensoring by $(g,2)$ acts freely
on simples, so free induction gives one simple per orbit by
adjunction and dominance. Represent even orbits at coordinate
zero and odd ones at coordinate one. Odd--odd products acquire the
factor $g$, which exchanges $y,z$. This construction is unitary.
Indeed the regular function algebra is a commutative $Q$-system,
and on induced modules the balanced product is the image of the
orthogonal averaging projection for the two actions. The product
rules give the stated bounds.
\end{proof}
 \begin{proposition}\label{prop:r23-graded-descent}
Every weakly integral fusion category is pseudo-unitary.
Every complex rank-seven fusion category admitting a nontrivial
faithful grading has a pseudo-unitary Galois conjugate.
All these categories admit spherical structures.
\end{proposition}
\begin{proof}
For weak integrality use \cite[Propositions~8.23--8.24]{ENO}.
Otherwise Theorem~\ref{thm:graded7} gives neutral ring
$\operatorname{Ad}(\mathrm{SU}(2)_6)$. Choose lifts of
positive spherical dimension. The neutral lines $1,g$ have
dimension one and the remaining neutral simples $X,gX$
have the same dimension $x$, since multiplication by the
chosen lift of $g$ interchanges them. The neutral rule
$X^2=1+X+gX$ gives $x^2=1+ax$ with $a=0,\pm2$
in the signed order. If $a=0$, the neutral category has
intrinsic dimension four. Yet $4/(8+4\sqrt2)=1-\sqrt2/2$ has
norm $1/2$, contradicting integrality of the dimension of the
Perron induction label in the neutral sphericalization.
Thus $x^2$ is conjugate to $(1+\sqrt2)^2$. After Galois
transport the neutral component is pseudo-unitary.

Choose the lifts of positive spherical dimension anew after
transport. For instance, if $a=-2$, the original dimension
$\sqrt2-1$ goes to $-1-\sqrt2$ and the other lift is needed.
On the neutral component these positive dimensions equal the
Perron dimensions by domination and equality of the sums of squares.
For a neutral simple $Y$ let $P,P'$ be the left multiplication
matrices of its chosen lift in the two orders, with source rows.
Write $d,e$ for the positive dimension columns. Then
$P-P'\ge0$ entrywise, $d^{\mathsf t}P=d_Yd^{\mathsf t}$
by duality and $P'e=d_Ye$. Hence
$d^{\mathsf t}(P-P')e=0$, forcing equality of the matrices.
Thus for each simple $Z$ and neutral $Y$,
\[
 [\widetilde Z\widetilde Z^*:\varepsilon\widetilde Y]
   =[\widetilde Y\widetilde Z:\varepsilon\widetilde Z]=0 .
\]
Since $ZZ^*$ is neutral, $e_Z^2=d_Z^2$ for every $Z$.
This proves pseudo-unitarity after transport. A spherical
structure then transports back.
\end{proof}
 \section{Integral categories}\label{sec:integral-window}
Write $D=\FPdim(\cC)$ and use the positive spherical structure
\cite[Propositions~8.23--8.24]{ENO}. Every induction label $A_V$
has integral dimension $D/f_V$, by forgetting. Thus $f_V$
is an integer dividing $D$. Each $f_V\ge2$. In the commutative
case we use
\begin{equation}\label{eq:small-S}
 f_\chi S_{A_\chi,Z}=\chi(FZ),\qquad
 (SI(X))_{A_\chi}=\chi(X),\qquad
 \chi(\nu_n^A)=f_\chi (ST^nS)_{A_\chi,A}.
\end{equation}
By \eqref{eq:induction-transform}, $SI(X)$ vanishes off
the induction labels and has the indicated entries.
The last follows from \eqref{eq:insertion}, with rotation on
$\Hom(FA,X^{\otimes n})$ for $A$ central simple.
For $A=1$ these are ordinary indicators. In particular
\begin{equation}\label{eq:small-coprime}
             \chi(\nu_n)=1\quad\text{if }(f_\chi,n)=1
\end{equation}
by \eqref{eq:coprime}.

We recall two consequences of equivariantization
\cite[Theorem~4.18]{DGNOaction}. A Tannakian $\Rep(G)$ in
$Z(\cC)$ embedding on forgetting gives $\cC=\mathcal A^G$.
Simple objects are supported on simple orbits in $\mathcal A$,
with one label per irreducible projective representation of the
stabilizer. Indeed, equivariance transports the multiplicity space
around the orbit, leaving precisely this stabilizer action, with
multiplier given by the choices of simple identifications. For
cyclic $G$ of prime order $p$ a free orbit gives a single simple
of $p$ times the underlying simple dimension and a fixed point
gives $p$ simples of unchanged dimension, permuted regularly by the
character lines.

When $U(\cC)=1$, central lifts of invertibles are unique if they
exist. Their ratios are lines over the unit, hence tensor
automorphisms of the identity, trivial by the universal grading. Thus a tensor
autoequivalence $t$ preserving a subgroup of lines supporting
a central $\Rep(C_p)$ preserves this central subcategory. Transporting modules over
the regular function algebra along $t$ and an algebra identification
with its image descends $t$ to $\mathcal A$. It conjugates the
deck transformations by the induced automorphism of $C_p$, seen
on translations of the algebra. In particular inversion on
characters gives inversion on the deck group. If $t^2\simeq1$
the square of the descended action on simple classes is a deck
transformation, since the choices differ by translations.

\subsection{The noncommutative integral rings}
\label{sec:integral-matrix}

\begin{proposition}\label{prop:integral-matrix}
The noncommutative integral cases in rank seven are rows
$14$ and $20$. In rank six the only such ring is pointed
on $S_3$.
\end{proposition}
\begin{proof}
Apply \cite[Theorem~1.6]{ABDP}. At rank seven the two
dimensions are $24,60$, and the models in
Table~\ref{tab:r22-realized} have noncommutative multiplication.
\end{proof}
\subsection{Odd global dimension}

\begin{lemma}\label{lem:odd-eleven}
An odd-dimensional integral category of rank at most eleven
has commutative ring. Its only self-dual simple is the unit.
\end{lemma}
\begin{proof}
Commutativity follows from \cite[Theorem~1.8]{ABDP}. All
codegrees are odd divisors of $D$. Thus \eqref{eq:coprime}
gives $\nu_2=1$, so the nonunit simples form dual pairs.
\end{proof}
\begin{proposition}\label{prop:integral-odd-seven}
For odd $D$ the integral rings in rank seven are rows $1,18,24$.
An integral category of rank six has even dimension.
\end{proposition}
\begin{proof}
By \cite[Theorem~1.7]{ABDP} the rank-seven rings are the
representation rings of $C_7$, $C_{13}\rtimes C_3$ and
$C_{11}\rtimes C_5$. Here the actions are faithful.
Lemma~\ref{lem:odd-eleven} gives the rank-six assertion.
\end{proof}
\subsection{A tensor involution and codegree two}

\paragraph{Lifting a cyclic group.}
We give the argument of \cite[Lemma~10.3]{PW8}
in the form needed here. Suppose a cyclic group $G=\langle g\rangle$
of $a>1$ lines fixes all $r-a\ge2$ remaining simples.
By Theorem~\ref{thm:r12-c3-fixed} work in the positive structure.
Put $M=I(1)$ and $N=I(g)$. By adjunction and centrality of
$g$ in the ring,
\[
 \|M\|^2=\|N\|^2=r,\qquad (M,N)=r-a .
\]
Every nontrivial character of $G$ extends by zero on the
exterior. Its idempotent annihilates all exterior basis
elements. The corresponding induction label of dimension $D/a$
occurs once in $M$ and is absent from $N$, since it would
exhaust the twist-one mass there by
Lemma~\ref{lem:invertible-induction}, giving $(M,N)=1$.
Remove these $a-1$ labels and the unit from $M$, obtaining $M_0$.
Then
\[
            \|N-M_0\|^2=a,\qquad \dim M_0=D/a-1.
\]
All $a-1$ nonidentity twists in $\mu_a$ occur in $N$.
The twist-one difference has dimension one. Each part uses
exactly one integral square. Thus the twist-one part of $N$
is $M_0+L$ for a line $L$ over $g$. No other line over the
unit exists, since it would occur in $M_0$ and hence in $N$.
Thus $L^a=1$ and balancing gives a central Tannakian lift.

In the quotient every nonunit orbit is free. Indeed a nontrivial
cyclic stabilizer gives several lifts permuted transitively by
the character lines. In particular the quotient rank is
$1+a(r-a)$. When $a=2$ the calculation also gives
$[FZ:1]=[FZ:g]$ for every label $Z$ in $M_0$.

\begin{lemma}\label{lem:small-odd}
Let $t$ be a tensor autoequivalence of a complex fusion category,
$t^2\simeq_\otimes\mathrm{Id}$, fixing only the unit among
simple classes. The category is pointed on an abelian group of
odd order, and $t$ acts by inversion.
\end{lemma}
\begin{proof}
The trace of $t$ on the complexified ring is one. Each fixed
matrix summand contributes a nonnegative square, since its
automorphism is conjugation by a matrix which can be scaled
to square to one. Exchanged summands contribute zero.
The Perron character and each distinct Galois conjugate already
contribute one each. Thus all dimensions are rational, hence
integral. Their squared sum is odd by pairing.

Choose a monoidal isomorphism $\phi:t^2\to\mathrm{Id}$.
On simples write $\phi_{tX}=c_X t(\phi_X)$. By monoidality
these scalars multiply on all summands, hence factor through
the universal grading, of odd order by equal component
dimensions. Naturality on $\phi_X$ gives $c_{tX}=c_X^{-1}$.
Replacing $\phi_X$ by $c_X^m\phi_X$ for $2m\equiv1$ modulo
the order of $c$ gives a coherent $C_2$-action.

With at most one nonunit orbit the conclusion on dimensions
follows at once, since a common nonunit dimension divides one
by $YY^*$. Otherwise pass to the equivariantization. Its
lines $1,g$ fix all exterior simples $X$, of dimensions $2d_Y$
for orbit representatives $Y$. Its dimension $D$ is twice an
odd number. Every label of $M_0$ above has even dimension by
forgetting, hence odd codegree. By \eqref{eq:coprime} the
central indicator class $\nu_2$ acts as one on these blocks.
The two remaining central directions are the regular element
$R$ and $1-g$. Thus
\[
 \nu_2=1+bR+c(1-g),\qquad b+c=0,\qquad b-c=1
\]
by the two line indicators. For every exterior simple we
get $\nu_2(X)=d_X/2=d_Y$, forcing $d_Y=1$.

On the resulting group of simples the map
$x\mapsto x^{-1}t(x)$ is injective by fixed-point-freeness.
It is onto, and $t$ inverts its image. This gives commutativity.
\end{proof}

\begin{proposition}\label{thm:integral-codegree-two}
In rank $r\ge4$, a formal codegree two forces the based ring of
$\Rep(\widehat H\rtimes C_2)$ for an abelian group $H$ of
order $2r-3$, with inversion action. In rank seven this is
$\Rep(D_{22})$.
\end{proposition}
\begin{proof}
The reciprocal equation and the Perron summand make the
character scalar and unique, hence rational. Its norm and
Perron orthogonality give the row $1-g$ for a line $g$.
The primitive idempotent $(1-g)/2$ gives $g^2=1$ and shows
that $g$ fixes the exterior on both sides. Lift as above and
apply Lemma~\ref{lem:small-odd} in the quotient. Forgetting
sends the exterior simples to inverse-pair sums in $\Z H$.
Their products determine the exterior coefficients, and
rigidity gives both line coefficients. These are the asserted
rules. More generally for even $a$ the involution of the free
cyclic action above gives a pointed abelian quotient. For
$a=4$, $r=7$ it has order $13$, giving row $19$ by the same
orbit calculation.
\end{proof}
\subsection{An arithmetic reduction using the induction labels}
\label{sec:small-arithmetic}
It remains to reconstruct commutative integral rings of rank
$r=7$ with even $D$ and $f_\chi\ge3$.
Index Galois orbits of
characters by $i$ with $i=0$ for the Perron character. Write
$m_i,f_i,w_i$ for orbit size, common codegree and row sum.
Thus $w_0=d$ is the dimension row. Each $w_i$ is integral and
\[
 w_i(1)=m_i,\qquad w_i\cdot w_j=\delta_{ij}m_if_i,\qquad
 \sum_i w_i/f_i=\mathbf1,\qquad t=\sum_i w_i\ge0 ,
\]
where $\mathbf1$ is the unit basis vector, and $t$ gives the
regular traces. For $i>0$ the set
$\{X:w_i(X)=m_i d_X\}$ spans a proper fusion subcategory by
$|\chi(X)|\le d_X$ and positivity of the structure constants.
Each proper subcategory has dimension dividing $D$ and
occurring at an earlier rank. The lower-rank classifications
\cite{R2,R3,R4,R5,R6} give the following lists in ranks
one through five,
\begin{equation}\label{eq:small-subrings}
 \{1\},\quad \{2\},\quad \{3,6\},\quad \{4,10,12\},\quad
 \{5,8,14,20,21,24,60\},
\end{equation}
and in rank six,
\begin{equation}\label{eq:small-six-window}
 \{6,12,18,24,36,60,72,168\}.
\end{equation}
For subcategories of ranks five and six also check the entire
multiset of dimensions against these classifications. In
particular $(1,1,2,3,3,12)$ is impossible at dimension $168$.
This removes the former all-self-dual candidate at $7224$.
The different type $(1,3,3,6,7,8)$ at $168$ is allowed.
Its extension at $7224$ fails the joint rotation test below.
Let $E_i=\sum_{\chi\in i}A_\chi$, $R_i=F E_i$. For $\psi\in j$
put $v_{ij}=D(SE_i)_{A_\psi}$. This is well-defined, since
Galois acts on the rows $S_{A_\chi,-}$ by permuting $\chi$ by
\eqref{eq:small-S}, and likewise on columns. The entry is rational,
and \eqref{eq:small-S} and symmetry give
\[
 v_{ij}\in(D/f_j)\Z,\qquad m_jv_{ij}=m_iv_{ji},\qquad
 v_{i0}=m_iD/f_i .
\]
Character inversion now yields the following constraints for
$i>0$.
\begin{align*}
 D R_i&=\sum_jv_{ij}w_j,\quad 0\le R_i\le t,\quad
 R_i\in\Z^r,\quad \sum_jm_jv_{ij}=m_iD,\\
 2\sum_jm_jv_{ij}^2&\le m_iD(D+v_{ii}),\qquad
 2\sum_{i>0}(D/f_i)R_i(X)\le Dd_X \quad (X\ne1).
\end{align*}
Indeed $\sum_i R_i=FI(1)$ has coefficients $t$ and
$R_i(1)=m_i$. For the first quadratic bound apply $STS$ between
two copies of $E_i$. The induction labels contribute
$L=\sum_jm_jv_{ij}^2/D^2$, all other terms have total modulus
at most $m_i-L$ by unitarity, and the result is $m_iv_{ii}/D$.
For the last bound $\nu_1(X)=0$ allows at most half the mass of
$I(X)$ at twist one. At a line $X$ fixing a simple we sharpen
the right side to $2D/\operatorname{ord}(X)$ by
Lemma~\ref{lem:invertible-induction}.

The script \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/7ab30b82726fc46669bf592c4d589b83044e5cc2/manuscripts/revised/verification/rank7-v4/checks/integral.py}{\nolinkurl{checks/integral.py}} tests the $v$-rows by
ranging each off-diagonal $v_{ij}$ with $i,j>0$ over multiples
of $m_iD/\gcd(m_if_j,m_jf_i)$ satisfying
$m_jv_{ij}^2<m_iD^2$ (the vacuum entry is nonzero).
This step size follows since $v_{ij}$ is a multiple of both
$D/f_j$ and $m_i D/(m_j f_i)$. The unit equation determines
the diagonal. Then choose one
possible row for each $i$, imposing weighted symmetry and the
last bound simultaneously.

\paragraph{From codegrees to products.}
Enumerate sorted codegrees with these lower bounds and reciprocal sum one,
each dividing the largest $D$, requiring $D$ even for $r\ge6$.
At remainder $u/v$
with $k>1$ slots take $v/u<f\le kv/u$ and solve the last slot
directly. Distinguish the Perron character and partition the
multiplicities of the remaining codegrees arbitrarily. We use
the following steps in \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/7ab30b82726fc46669bf592c4d589b83044e5cc2/manuscripts/revised/verification/rank7-v4/checks/integral.py}{\nolinkurl{checks/integral.py}}.

\begin{enumerate}
\item Order the blocks $i>0$ by $m_if_i$. Enumerate the $r-1$
nonunit coordinates of each $w_i$ by the norm and orthogonality
equations. Use rational elimination against preceding rows, range
over the free variables inside the norm bound, and solve the
last quadratic exactly. We can order columns with identical
prefixes and take the first nonzero entries positive, since
permutations and sign changes preserve these equations. The
unit vector identity recovers $d$ and fixes the signs, discarding
zero dimensions. Require $d_X\mid D$ by
\cite[Theorem~1.1]{BPS}. Test $t\ge0$, the equality subcategories and
$w_i\cdot\nu_2=m_i$ for odd $f_i$. Here use $\nu_2(1)=1$ and
values $0,\pm1$ elsewhere, disallowing zero at singleton columns
of $(w_i)_i$ since duals have identical columns.
\item Try all involutions $a\mapsto a^*$ fixing the unit and
preserving these columns. Put $T_{abc}=[1:X_a X_b X_c]$,
symmetric and invariant under simultaneous duality. Take the
unit at index zero. For each nonunit $a,b$ form the list of
integer slices $x_c=T_{abc}$ using
\[
 x_0=\delta_{a,b^*},\qquad
 0\le x_c\le\min(d_a,d_b,d_c),\qquad
 w_i\cdot x=w_i(a)w_i(b)\quad (m_i=1).
\]
Here $w_0=d$ is included. If $d_b\le d_c$, then
$x_c d_c\le d_a d_b$ gives $x_c\le d_a$. Use symmetry
for the other bounds. Eliminate the coordinates of largest dimensions
first and enumerate the free coordinates in these intervals.
For $b=a^*$ demand $x\le t$ since $\sum_a T_{aa^*c}=t(c)$.
Also $w_i\cdot x$ is zero or at least $m_i$, by AM--GM on
the conjugate absolute squares.
\item Match the slices on common triples, trying the shortest
remaining list first. Check the trace sums, associativity of
$N_{ab}^c=T_{abc^*}$ and the identities
$w_i^2=f_i w_i,\ Cw_i=f_iw_i$ for the Casimir matrix
$C=\sum_a N_aN_a^{\mathsf T}$. Indeed $w_i/f_i$ is an idempotent
by character inversion, and $C$ has eigenvalue $f_i$ on all its
rows. Associativity is equivalent to commutation of the left
multiplications. Entries involving the unit follow from its
rule and symmetry of $T$. Identify tables by sorting nonunit indices on dimension,
self-duality and regular trace, minimizing lexicographically
over permutations within ties.
\end{enumerate}

The orbits can now be recovered without field arithmetic.
Project $\mathbf1$ to the $f$-eigenspace of $C$ by interpolation
and multiply by $f$, giving the sum $w$ of all rows of codegree
$f$. To split $w/f$, enumerate integral vectors $u$ with
$1\le u(1)=m\le w(1)/2$, $|u(X)|\le m d_X$,
$u\cdot u=u\cdot w=mf$, $Cu=fu$, $u^2=fu$ in the ring.
Then $u/f$ is a rational subidempotent, by character inversion
and the dot product with $w$. All sums of orbits of size $m$
inside $w$ are tested. Remove a minimal one and iterate until
no splitting is possible.

With these orbits and the actual duality, impose the same
$\nu_2$ test, using $+1$ for an involution fixing a simple.
Finally apply the simultaneous $v$-test with the fixed-line
bounds. Here are the successive counts.
\[
\begin{array}{rrrrrrr}
\text{lists}&\text{splits}&\text{rows}& d_X\mid D&t&
 \text{subcat.}&\nu_2\\\hline
7924&18078&25121&6934&3370&1733&1581\\[3pt]
 {*}&T&\text{classes}&\text{subrings}&\nu_2&v\\\hline
668&394&86&86&75&38
\end{array}
\]
Here $*$ counts row systems with a choice of duality admitting
nonempty slice lists, and $T$ counts tensors before identification.
\paragraph{Using second and third rotations together.}
At rank seven, for each of the $92$ simultaneous choices above,
form
\[
 A_{ij}=m_jv_{ij},\qquad
 B^{(p)}_{ij}=(p-1)D\,\Re\langle E_j,ST^pS E_i\rangle,\quad p=2,3.
\]
Thus $A$ is the analogous matrix for $S$. These are symmetric.
The $E_i$ are fixed by the full upper triangular group.
Indeed $T$ fixes the induction labels and the diagonal action
permutes each orbit by \eqref{eq:small-S} and the modular
Galois action. We give the complete enumeration of $B=B^{(p)}$.

Put $b=p-1$, $Y_i=b\Re\nu_p^{E_i}$ and $c_i(X)=\langle X^p,R_i\rangle$.
Rotation on $\Hom(R_i,X^p)$ has order dividing $p$ by triviality
of the insertion twist \cite[Lemmas~2.5 and~2.7]{NgCong}, so
\[
 Y_i(X)\in\{-c_i(X),-c_i(X)+p,\ldots,bc_i(X)\}.
\]
In fact $Y_i(X)$ is $p$ times the fixed-space dimension minus
$c_i(X)$. For a line $g$ of order $p$ fixing a simple,
$Y_i(g)=b w_i(g)$ by $T^pI(g)=I(g)$. At $p=3$ a line of
order two fixing a simple gives $Y_i(g)=2R_i(g)$ by
$T^3I(g)=TI(g)$ and the first rotation.

For $\psi\in j$, the value $\psi(\nu_p^{E_i})/f_j$ equals
$w_i(\nu_p^{A_\psi})/f_i$ by \eqref{eq:small-S} and symmetry.
It is unchanged on replacing $\psi$ by its dual since
$E_i$ is self-dual and $S^2$ commutes with the rotation
matrix. Hence $\psi(Y_i)=b\Re\psi(\nu_p^{E_i})$ is rational,
by the same rotation integrality for $A_\psi$. It is therefore
an integer constant on $j$. With $a_i=m_iD/f_i$ this gives
\[
 B_{ij}=a_j\psi(Y_i)\in\operatorname{lcm}(a_i,a_j)\Z,\qquad
 DY_i=\sum_j (B_{ij}/m_j) w_j,\qquad \sum_j B_{ij}=bDm_i.
\]
Here $Y_i(1)=b m_i$. If $p\nmid f_i$ or $p\nmid f_j$, then
$B_{ij}=bA_{ij}$ by \eqref{eq:coprime} on the orbit sums.
Otherwise $pD/f_j\mid B_{ij}$ and likewise on interchanging
$i,j$. Indeed $f_j B_{ij}/D=w_j\cdot Y_i\equiv
-\langle w_j^p,R_i\rangle\equiv0\bmod p$, since the ring is
commutative and $w_j^2=f_jw_j$.

Start with the prescribed rows, then the vacuum by the displayed
choices for $Y_0$, then increasing codegree. Try the remaining
off-diagonals by divisibility and symmetry, recovering the
diagonal by the row sum. Use $\sum_j B_{ij}^2/m_j\le b^2D^2m_i$
by unitarity and check the conditions on $Y_i$ by inversion.
This gives $1145$ triples $(A,B^{(2)},B^{(3)})$.
Use the first pair of inequalities of \eqref{eq:integral-moments}
for both signs with forms
\[
 (I,S,V,U)=\big(D\,\operatorname{diag}(m_i),A,B^{(2)},B^{(3)}/2\big).
\]
Positive semidefiniteness by integer Schur complements leaves
$91$ triples on $18$ tables.

Compare the canonical tensors directly with the integral models
constructed below. Eleven agree. The other seven have dimensions
\[
              96,\ 112,\ 112,\ 136,\ 156,\ 160,\ 160 .
\]
At each repeated dimension the two tables have respectively seven and
five self-dual simples. We check the data used in the exclusions on
the reconstructed tensors themselves. The divisibility test
already excludes the former candidates of dimensions $240,560$,
since $9\nmid240$ and $15\nmid560$, respectively.

The eleven models are rows $3$--$6,15,19,22,25$--$28$ of
Table~\ref{tab:r22-realized}. We distinguish the other seven
tensors by $D$ and the number of self-dual simples.
For comparison with earlier tabulations see \cite[\S7.3]{ABDP}.

\subsection{Deciding the integral candidates}
\paragraph{Cyclic actions.}
At $D=96,112,160$ the maximal codegree is unique in each of
the five tables, so no nontrivial cyclic grading exists
(multiply $d$ by a grading character). These categories
are solvable by \cite[Theorem~1.6]{ENOW}, and hence
$\cC=\mathcal A^{C_2}$ by their two invertibles. Reading off
the pairs interchanged by the sign and the fixed classes gives
the following quotient data.
\[
\begin{array}{r|c|c|c|r}
 D&\#\text{ self-dual upstairs}&\text{type of }\mathcal A&
 \text{fixed dimensions}&h\\\hline
 96&7&(1^3,3^5)&1,3&3\\
 112&7,5&(1^7,7)&1,7&7\\
 160&7,5&(1^5,5^3)&1,5&5
\end{array}
\]
Every component of any grading of $\mathcal A$ must contain
a line, since $h^2\nmid D/2$. The group order therefore divides
$h$, and order $h$ is impossible since $D/(2h)\not\equiv1
\bmod h^2$. Solvability gives $\mathcal A=\mathcal P^{C_h}$
with $\mathcal P$ of dimension $16$ or $8$. A nonunit fixed
point downstairs would have dimension $h$, impossible by
the Frobenius property for solvable categories
\cite[Theorems~1.5--1.6]{ENOW}. Hence $\mathcal P$ is pointed on a group
$P$ with a fixed-point-free automorphism $a$ of order $h$.

The involution of $\mathcal A$ inverts its $h$ lines since it fixes
only the unit among them. It descends to $b\in\operatorname{Aut}(P)$
with $bab^{-1}=a^{-1}$ and $b^2\in\langle a\rangle$. Thus
$b^2=1$. Exactly one nonidentity $a$-orbit is preserved by $b$.
On that orbit $b$ acts as a reflection, so $|C_P(b)|=2$.

In fact $|C_P(b)|^2=|P|$. Take a characteristic central series
with elementary abelian factors, for example by iterating the
involutions and identity of the center in successive quotients.
On each factor $W$ the action of $a$ is fixed-point-free since
each stable coset of $2$-power size contains a fixed point. Over
$\overline{\F}_2$ the involution $b$ exchanges reciprocal eigenspaces
of $a$, giving $\ker(b-1)=\operatorname{im}(b-1)$ of half dimension.
Every fixed point in the preceding quotient therefore lifts to
$|W|^{1/2}$ fixed points. Indeed for a lift $u$ its defect
$u^{-1}b(u)\in W$ is fixed by $b$ and hence can be removed by a
change of lift. Multiplying the counts proves the contradiction.

\paragraph{Central subcategories.}
We use the following argument also in smaller rank. For
$\Rep(G)\subset Z(\cC)$ Tannakian, $|G|\mid D$ since the
local modules over its regular algebra have dimension
$D^2/|G|^2$ \cite[Corollary~3.32]{R7DMNO}. On forgetting, its image is
$\Rep(K)$ with $K\le G$, and the functor is restriction. Indeed
the connected \'etale algebra given by the right adjoint at the
unit is the function algebra on a transitive $G$-set $G/K$,
and the image is its module category
\cite[Lemma~3.5]{R7DMNO}. By adjunction
$L=\operatorname{Ind}_K^G(1)$ consists of the induction labels
in $\Rep(G)$, each once. Their dimensions are at most
$\sqrt{|G|}$.

Let $\mathcal B$ be a proper subcategory. Take all induction labels
other than the unit of dimension at most $\sqrt D$, supposing
each has dimension at most the least exterior dimension and
its character agrees on $\mathcal B$ with the dimension character.
Then they generate such a Tannakian category with image inside
$\mathcal B$. Indeed their restrictions contain the unit and hence
no exterior simple. Each label centralizes every $Z$ with
$FZ\in\mathcal B$, since its $S$-entry equals the product of
dimensions divided by $D$ by \eqref{eq:small-S}. This is the
centralization criterion in positive dimension. The generated
subcategory is therefore symmetric, with trivial twist by
balancing, hence Tannakian.

Order the simples by dimension. In the two remaining cases the
first $s$ span $\mathcal B$, of dimension $m$. The small labels above have common dimension
$a$, with count $k$. These data include the character agreement,
checked on the aggregate row by positivity.
\[
\begin{array}{c|r|rr|rr}
 D&\#\text{ self-dual}&s&m&a&k\\\hline
 136&7&5&8&8&2\\
 156&5&6&12&12&1
\end{array}
\]
In all cases $[G:K]=1+ka$ and this action is faithful since
its constituents generate. For $k=2$,
$|G|\ge1+2a^2=129$ gives $|G|=136$ and $|K|=8$. For $k=1$
the permutation representation has endomorphism dimension two,
so the action is doubly transitive and $a\mid |K|$. No proper
subcategory of $\mathcal B$ has dimension a multiple of $a$
in those rows. Thus always $\mathcal B=\Rep(K)$, $|K|=m$.

For $D=136,156$ the index $p=[G:K]$ is respectively
$17,13$. No divisor of $m$ other than one is $1\bmod p$.
Thus $G$ has a normal Sylow $p$-subgroup, regular on $G/K$.
The faithful action embeds $K$ into $\operatorname{Aut}(C_p)$,
impossible since $\mathcal B$ is not pointed.

This leaves precisely the eleven even commutative models
with all codegrees at least three listed above.
 \section{Strict weak integrality}\label{sec:strict}

\begin{lemma}\label{lem:local-fp}
If $XX^*$ belongs to a fusion subcategory $\mathcal B$
admitting a pseudo-unitary Galois conjugate, then
$d_X\mid\FPdim(\mathcal B)$ in the algebraic integers.
\end{lemma}
\begin{proof}
Transport the ambient category by the same field automorphism.
Perron dimensions depend only on the fusion rules.
Apply the local theorem \cite[Theorem~1.4]{BPS} there with
$\mathcal E=\mathcal B$, using
$\sqrt{\FPdim(XX^*)}=d_X$. This refinement is useful in
other settings. The classification below needs only the global
Theorem~1.1 of the same paper.
\end{proof}
\begin{theorem}\label{thm:strict-dim}
In rank seven there are exactly five strictly weakly integral
based rings. All are commutative and have nontrivial invertibles.
Their dimension grading has order two, and the possibilities,
with $\mathcal B$ the integral part and $N=\FPdim(\mathcal B)$,
are as follows.
\[
\begin{array}{c|r|c|r|c}
 \operatorname{rank}(\mathcal B)& N &
 \text{exterior dimensions}&D&\text{number}\\\hline
 6&6&\sqrt6&12&1\\
 6&12&2\sqrt3&24&2\\
 5&14&\sqrt7,\sqrt7&28&2
\end{array}
\]
\end{theorem}
\begin{proof}
Use the faithful dimension grading by squareclasses
\cite[Theorem~3.10]{GN}. Each nontrivial component has
simple dimensions $a_i\sqrt{s}$ with positive integral $a_i$
and squarefree $s>1$, so $N=s\sum a_i^2$. The group is elementary
abelian of order two or four. In the latter case the neutral rank
is at most four. At ranks three and four, two singleton components
would have identical degree. At smaller ranks $N\le2$ allows at
most one nontrivial degree. Thus the group is $C_2$.

Use the lists in \eqref{eq:small-subrings}. Neutral rank at most
three gives $N\le6$ for at least four exterior simples. At rank
four $N=4,10,12$ and the only possible sum is $12=2(1+1+4)$.
The three lines of the rank-four category of dimension twelve
fix both objects of dimension $\sqrt2$, impossible by the
dimension of their products with their duals.
The remaining calculation uses the integral lists in ranks
five and six \cite{R5,R6} and the two induction pairings
of \cite[proofs of Lemmas~6.1--6.2]{Wang}. We give the details
to keep the argument independent of any larger-rank classification.

Write $q$ for the neutral dimension vector, $N=q^tq$,
$m=7-\operatorname{rank}(\mathcal B)$ and $\sqrt{s}\,a$ for
the exterior dimensions. At $m=1$ the action is by $q$ and
rigidity gives the exterior square $\sum q_i X_i$. The only
noncommutative neutral candidate is pointed on $S_3$, excluded
by the Tambara--Yamagami classification \cite{TY}. At $m=2$
the neutral ring is commutative. Its exterior action matrices
and their transposes have the same Perron line, hence
\[
 M_i=\lambda_i I+(q_i-\lambda_i)aa^t/(a^ta)
\]
for an integer character $\lambda\ne q$ by indecomposability.
The right action is the same by duality. Indeed $M_{i^*}=M_i^t=M_i$
and the exterior duality permutation $P$ fixes $a$. Rigidity
gives the coefficients of $X_i$ in exterior products by the
symmetric matrix $M_iP$. Thus the full ring is commutative.

Enumerate $s\,a^ta=N$, taking $s>1$ squarefree and $a$
positive and sorted. As $D=2N$ we have a pseudo-unitary category.
By \cite[Theorem~1.1]{BPS} each $4N^2/(sa_j^2)$ is a rational
algebraic integer. This removes the same two cases as
Lemma~\ref{lem:local-fp}, namely $(N,s,a)=(20,2,(1,3))$
and $(60,6,(1,3))$, giving $800/9$ and $800/3$ at $a_j=3$.
At $m=2$ try
$|\lambda_i|\le q_i$ with $\lambda\perp q$ and the character
equations, requiring nonnegative integral $M_i$ and
$q_i(M_i)_{jl}\le sa_ja_l$ by dimension.

\paragraph{Paired rows.}
Let $v_Y$ be the restriction column of $Y\in\Irr Z(\mathcal B)$
in the neutral basis and let $\sigma$ be the involution of this
center from the grading. Put $G_{ij}=\operatorname{Tr}(L_iL_j^t)$
for neutral multiplication matrices and
$K=qq^t$ at $m=1$, $K=qq^t+\lambda\lambda^t$ at $m=2$. Then
\[
             G=\sum_Y v_Yv_Y^t,\qquad K=\sum_Y v_Yv_{\sigma Y}^t .
\]
Indeed adjunction gives the first identity and its analogue
$G+K$ for the full center on neutral objects. The extra trace
comes from the exterior action. The even center is the
equivariantization of $Z(\mathcal B)$ by $\sigma$
\cite[Theorems~3.3, 3.5]{GNN}. Fixed objects contribute two
copies of a column and two-cycles give one sum. This proves
the second identity. After subtracting whole orbits, both
residual matrices must be entrywise nonnegative and their sum
and difference positive semidefinite.

Both induced units are multiplicity-free. Thus an orbit
meeting the neutral induced unit is fixed, or has just one
member there. The number fixed is $K_{00}=m$, including the
unit. The dimensions $b$ of the neutral induction labels are
$N/f$ for the eigenvalues $f$ of $G$, by the Casimir formula.
Remove the unit. Try every choice of the extra fixed label
when $m=2$. For each remaining dimension $b$ take columns
$v,w$ with nonnegative integer entries,
\[
 q^tv=q^tw=b,\quad v_0=1,\qquad
 w=v\ \text{if fixed},\quad w_0=0\ \text{otherwise}.
\]
Require the two unit columns exhausted and the residual tests
after each orbit. These columns are twist-one by transport.
For each $i>0$ their total $A_i=\sum_Y b_Y(v_Y)_i$, counting
each chosen label once, satisfies
\[
 A_i\le Nq_i(q_i+1)/(3q_i+1),\qquad
 A_i\le Nq_i/3\quad(i\ne i^*).
\]
Indeed the remaining twists in neutral induction of $X_i$ have
moments $Nq_i-A_i,-A_i,N\nu_2(X_i)-A_i$ in degrees zero,
one and two. Apply Cauchy--Schwarz to their real parts
\cite[Lemma~4.1]{Wang}.

The exact search \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/7ab30b82726fc46669bf592c4d589b83044e5cc2/manuscripts/revised/verification/rank7-v4/checks/strict.py}{\nolinkurl{checks/strict.py}} gives $19$
dimension records, $17$ after divisibility, $18$ actions and
four actions with paired rows. At $m=1$ they are the neutral
rings of $C_6,D_{12},\operatorname{Dic}_3$ with $N=6,12,12$.
At $m=2$ only $\Rep(D_{14})$ remains, with $a=(1,1)$,
$s=7$ and $\lambda$ evaluation at a reflection. The two
choices of $P$ yield the last two rings.
The realizations in Propositions~\ref{prop:weak-one}
and~\ref{prop:weak-two} complete the proof.
\end{proof}
 \subsection{Realizations by actions on pointed and Tambara--Yamagami categories}
\label{sec:sixteen-models}

\begin{proposition}\label{prop:r7int48}\label{prop:weak-one}
The four remaining tables at $16$ and both tables at $48$
have group-theoretical realizations. The same twist construction
gives both strictly weakly integral models at $24$. The remaining
singleton case at $12$ is realized by $\operatorname{TY}(C_6)$.
\end{proposition}
\begin{proof}
We use an action of $H$ on a fusion category $\mathcal T$,
a grading of the crossed product $\mathcal T\rtimes H$ by a
semidirect product $\Gamma$ projecting onto $H$, a central
involution $z$ in the kernel and a two-dimensional representation
$V$ of $\Gamma$ with $V(z)=-I$ and $\det(V|_H)=\operatorname{sgn}$.
On $C_2$ the sign denotes its nontrivial character.

\begin{enumerate}
\item At $16$ take $\mathcal T=\Vec_{C_8}$ and let $H=C_2$
act by $r=-1$ or $3$. Use $\Gamma=C_8\rtimes H$,
$z$ the element of order two in $C_8$ and $V$ induced from a
faithful character of $C_8$.

\item At $48$ take $\mathcal T=\Vec_{Q_8}$ and $H=S_3$.
Let a three-cycle act by $i\mapsto j\mapsto k\mapsto i$ and
a transposition send $i,j,k$ to $-j,-i,-k$. These satisfy the relations of $S_3$.
Use $\Gamma=Q_8\rtimes H$ and $z=-1$. The faithful irreducible
of $Q_8$ extends to $V$ since its class is invariant and
$H^2(S_3,\C^\times)=0$. In fact for projective lifts $R,T$
of the three-cycle and a transposition rescale $R$ to give
$TRT^{-1}=R^{-1}$. Now $R^3$ is a scalar equal to its inverse,
so a sign gives $R^3=1$. Rescale $T$ to get $T^2=1$.
A transposition acts nonscalarly,
hence has determinant $-1$.

\item At $24$ take
$\mathcal T=\operatorname{TY}(C_3)\boxtimes\Vec_{C_2}$.
For any cyclic group used here choose the standard nondegenerate
symmetric bicharacter and the positive square root in the
Tambara--Yamagami construction \cite{TY}. Let $H=C_2$ act by
\[
                (Y,j)\longmapsto(\bar Y,j+|Y|),
\]
where $|Y|$ is Tambara--Yamagami parity, and the bar inverts
the $C_3$ labels and fixes the odd simple. This is a tensor
involution. Inversion preserves the bicharacter and relabels
the summands of the odd square, preserving the associator
formulas \cite[Proposition~4.8]{GNN}, and the second coordinate changes by an additive
degree. Grade by
$\Gamma=(C_2\times C_2)\rtimes H$ via $(|Y|,j,h)$, with
the displayed shear. This is dihedral of order eight. Take
$z=(0,1,0)$ and the plane representation $V$. The deck
generator is a reflection.
\end{enumerate}

Twist the associator of the crossed product by the pullback of
the class corresponding under
$H^3(\Gamma,\C^\times)\simeq H^4(\Gamma,\Z)$ to
\[
    e\,c\left(c_2(V)-\operatorname{infl}_H^\Gamma c_2(V|_H)\right),
    \qquad e=0,1,
\]
where $c=r$ at $16$ and $c=1$ elsewhere. This class is trivial
on $H$ so we can retain the tensor copy of $\Vec_H$. Conjugation
by its lines gives an action of $H$ on the twisted neutral part
for the deck grading. Its composition maps come from multiplication
of the lines, so coherence is the associator pentagon. Take the
equivariantization for this action. In the pointed cases it is
group-theoretical by Morita equivalence with the pointed crossed
product. At $48$ this is the model
$\cC(Q_8\rtimes S_3,\omega,S_3)$, where $\omega$ represents
the chosen class.

On $\langle z\rangle\times H$ put $x=c_1(\lambda)$ for the
first sign and $y=c_1(\operatorname{sgn})$ for the second.
Tensoring $V|_H$ with $\lambda$ shifts its two Chern roots by
$x$, giving restricted class $e(x^2+xy)$ since $c$ is odd.
A representative is
\[
 ((z^a,h),(z^b,k),(z^d,l))\longmapsto
             (-1)^{e(a+\sigma(h))bd},\qquad
             (-1)^{\sigma(h)}=\operatorname{sgn}(h).
\]
Indeed the integral Bocksteins of the two degree-one characters
modulo two are $x,y$, and the square of the first character
is the reduction of $x$. The choice of trivialization on $H$
has no effect since $H^2(H,\C^\times)=0$.

A coboundary on this subgroup is a tensor gauge change, so
use the displayed representative. The action retains the original relabeling,
with tensorator multiplied by $(-1)^{e\sigma(h)ab}$ on
$z$-grades $a,b$, and unchanged composition maps. To check
this, form the crossed product with these maps. The neutral
associator contributes $(-1)^{eabd}$ and the tensorator gives
the remaining factor in the displayed cocycle. This recovers
the conjugation action, since the tensor equivalence of a
crossed product with this presentation sends $(X,h)$ to
$X\otimes h$.

At $16$ the two fixed residues $0,4$ each give two lifts.
A lift at $4$ squares to $\operatorname{sgn}^e$, so the line group is
$C_2^2$ or $C_4$. Each free orbit gives one two-dimensional
simple. They are all self-dual for $r=-1$, whereas for $r=3$
the orbits $\{1,3\}$ and $\{5,7\}$ are dual to each other.
In Table~\ref{tab:r22-realized} this gives rows $3,4$ at $e=0$
and $5,6$ at $e=1$, in the order $r=-1,3$. At $e=0$ these are the
dihedral and semidihedral representation rings by dualizing
$C_8$. Denote the second pair by $\mathcal E_r$. For them
the restriction of the twisting class to $C_8$ is
$r^2 c_1(\lambda_8)^2=c_1(\lambda_8)^2$ for the standard
faithful character $\lambda_8$, so the underlying pointed
category has the generator cocycle $\omega_1$.

At $48$ the six noncentral quaternion elements form one free
orbit. At $24$ the two odd simples form one free orbit. They
give respectively one exterior simple of dimension $6$ or
$2\sqrt3$. In both cases the rest gives the same ring,
\[
   (a,\pi)(b,\rho)=
      (a+b,\pi\otimes\rho\otimes\operatorname{sgn}^{eab}),
      \qquad a,b\in C_2,\quad \pi,\rho\in\Rep(S_3).
\]
At $48$ these are the two fixed classes with their $S_3$-labels.
At $24$ at each $z$-grade we have the ordinary equivariantization
of $\Vec_{C_3}$ by inversion, namely $\Rep(S_3)$, and the
tensorator supplies exactly the sign shown. For $e=0,1$ these
are the rings of $D_{12}=S_3\times C_2$ and
$\operatorname{Dic}_3=C_3\rtimes C_4$, respectively. In the
second group multiply the inflated $S_3$-labels by a faithful
character of $C_4$ to obtain the other half. A singleton
exterior determines the rest of the ring by reciprocity and
dimension. At $48$ the line groups distinguish rows $26,27$
in that order. Denote the $24$-dimensional models in rows
$16,17$ by $\mathcal U_0,\mathcal U_1$.
\end{proof}

\begin{proposition}\label{prop:weak-two}
Both dualities in dimension $28$ occur.
\end{proposition}
\begin{proof}
Equivariantize $\operatorname{TY}(C_7)$ by inversion as above,
using for the square of the involution either the identity or
the parity sign natural isomorphism. Both are coherent since
inversion preserves parity. The even ring is the representation
ring of $D_{14}$. On the odd simple the equivariant structure
has scalar $u$ with $u^2=1$ or $u^2=-1$, giving two lifts in
either case. Since relabeling fixes the unit summand in its
square, the dual has scalar $u^{-1}$. This gives the two rings.
\end{proof}

\subsection{The integral list}
\begin{proposition}\label{prop:two-matrix-actions}
The two noncommutative integral rings have unitary
group-theoretical models on equivariant matrices. Both
contain $\Rep(A_4)$ on the diagonal.
\end{proposition}
\begin{proof}
For a transitive finite $G$-set $\Omega=G/H$, take matrices
of Hilbert spaces $(M_{ab})_{a,b\in\Omega}$ with unitary
$G$-equivariance and product
$(MN)_{ac}=\bigoplus_b M_{ab}\otimes N_{bc}$.
This is the dual of $\Vec_G$ on $\Omega$ up to the convention
for composition, since a module endofunctor is precisely such
a matrix. Its simples correspond to irreducible stabilizer
representations at representatives of ordered-pair orbits.
A simple's dimension is the total dimension in one row.
A full fusion subcategory is again group-theoretical
by \cite[Proposition~8.44]{ENO}.

In both examples let $1,\chi,\chi^2,T$ be the diagonal
simples of dimensions $1,1,1,3$. The remaining simples
$U_i$ have dimension $2$ or $4$, with subscripts in $C_3$.
Their rules are
\[
 \chi U_i=U_i\chi^{-1}=U_{i+1},\qquad
 TU_i=U_iT=\sum_r U_r,\qquad
 U_i U_j=\chi^{i-j}+T+\epsilon\sum_r U_r ,
\]
where $\epsilon=0,1$ at dimensions $24,60$, respectively.

At $24$ take $G=\mathrm{GL}_2(3)$ and $H=\mathrm{SL}_2(3)$.
Keep the objects on which $-I$ acts by $+1$ on diagonal fibers
and $-1$ on off-diagonal fibers. These signs multiply under
concatenation on the two-point set, giving a fusion subcategory.
The stabilizer is $H$ throughout. Identify either orbit by
its fiber in the first row. The product on these fibers is
$X\otimes \sigma^{|X|}Y$, where $|X|$ is zero on the diagonal
and one off it, and $\sigma$ acts by conjugation by
$\operatorname{diag}(-1,1)$. This element carries the first
row to the second, conjugating the stabilizer action.

Now $H=Q_8\rtimes C_3$ with quotient by $\{\pm I\}$
isomorphic to $A_4$. The odd irreducibles are
$U_i=\chi^i U_0$, where the unique two-dimensional irreducible
of $Q_8$ extends to $H$ since the quotient is cyclic.
Choose the extension of determinant one, unique since squaring
permutes the twists. Its ordinary square is $1+T$ by restriction
to $Q_8$, where it is the sum of the four linear characters.
The involution $\sigma$ fixes $U_0$ and inverts $\chi$, since
it inverts the upper unipotent generator of the quotient.
This gives the displayed rules, and hence the ring in row $14$.

In particular a Kac algebra for row $14$ is $\C[H]$ as a
$*$-algebra, with its usual counit and, for $g\in H$,
$e_\pm=(1\pm(-I))/2$,
\[
 \Delta(g)=e_+g\otimes g+e_-g\otimes\sigma(g),\qquad
 S(g)=e_+g^{-1}+e_-\sigma(g^{-1}).
\]
Indeed $\sigma$ fixes the central sign and has order two.
Writing $e_0=e_+$ and $e_1=e_-$, both iterated coproducts are
\[
  \sum_{a,b\in C_2} e_a g\otimes e_b\sigma^a(g)
                        \otimes\sigma^{a+b}(g),
\]
since $\Delta(e_c)=\sum_{a+b=c}e_a\otimes e_b$.
The idempotents split each tensor product by the two parities
of the first factor, giving precisely the preceding rule.
The displayed antipode then satisfies both identities and
squares to the identity.

At $60$ take $A_5$ on five letters with stabilizer $A_4$.
The off-diagonal stabilizer is $C_3$, on which $\chi$ restricts
faithfully. Exchanging the endpoints by a double transposition
inverts this subgroup, so the two line actions are inverse
and every $U_i$ is self-dual. Since $T$ restricts to the regular
representation, reciprocity gives the diagonal part of $U_iU_j$.
On a fixed off-diagonal pair the three intermediate points are
freely permuted by $C_3$, giving the regular representation again.
This proves the formula for row $20$.
\end{proof}

\paragraph{Checking the labels.}
The script \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/arithmetic_certificate/group_models.py}{\nolinkurl{group_models.py}} computes each integral model
and compares all $343$ coefficients with its \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/catalogues/rank7.json}{catalogue entry}.
For ordinary group representations it forms the class algebra
modulo a prime $p\equiv1\bmod |G|$ and diagonalizes a separating
element. At a class $C$ the eigenvalue of its sum is
$z_C=|C|\psi(C)/\psi(1)$ for an irreducible character $\psi$.
The character table stays invertible after reduction, by
orthogonality, so all characters appear. Recover $\psi(1)^2$
from $|G|/\sum_C z_C z_{C^{-1}}/|C|$ and use character inner
products. Degrees squared and multiplicities are below $p$,
so no lifting ambiguity occurs. The check at $24$ also verifies the Kac algebra identities
on the group basis and applies $\sigma$ on the indicated fibers.

\begin{theorem}\label{thm:integral-complete}
There are seventeen integral rings in rank seven, listed here
by their row numbers in Table~\ref{tab:r22-realized}.
Together with Theorem~\ref{thm:strict-dim} they give twenty-two
weakly integral rings. Precisely rows $14,20$ are noncommutative.
The sharp bounds on dimension and multiplicity are $360$ and five.
\[
\begin{array}{rllr}
 D&\text{rows}&\text{models}&\max N_{ij}^k\\\hline
 7&1&\Vec_{C_7}&1\\
 16&3,4,5,6&\Rep(D_{16}),\ \Rep(\mathrm{SD}_{16}),\
                 \mathcal E_{-1},\mathcal E_3&1\\
 22&7&\Rep(D_{22})&1\\
 24&14,15&\text{Kac algebra of Proposition~\ref{prop:two-matrix-actions}},
                 \ \Rep(\mathrm{SL}_2(3))&2\\
 39&18&\Rep(C_{13}\rtimes C_3)&2\\
 42&28&\Rep(C_7\rtimes C_6)&5\\
 48&26,27&\text{Proposition~\ref{prop:r7int48}}&4\\
 52&19&\Rep(C_{13}\rtimes C_4)&2\\
 55&24&\Rep(C_{11}\rtimes C_5)&3\\
 60&20&\cC(A_5,1,A_4,1)&2\\
 120&22&\Rep(S_5)&2\\
 360&25&\Rep(A_6)&3
\end{array}
\]
\end{theorem}
\begin{proof}
For the odd and noncommutative cases use
Propositions~\ref{prop:integral-odd-seven} and~\ref{prop:integral-matrix}. The reductions above leave
exactly the indicated commutative even candidates, realized
by Proposition~\ref{prop:r7int48} or the displayed ordinary
representations. The groups have seven conjugacy classes
\cite[Theorem~2.2]{Poland}, using faithful actions in the
semidirect products. The moments of
Proposition~\ref{prop:recognition} distinguish the rings.
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/arithmetic_certificate/group_models.py}{The script} reads the maxima from the tensors.
At $42$ the degree-six simple squares to the regular object
of the lines plus five copies of itself. In the strict cases
all dimensions are less than four and
$N_{ij}^k\le\min(d_i,d_j,d_k)$ by reciprocity.
\end{proof}
 \section{Induction and rotation estimates}\label{sec:compression}
\subsection{A constant Fourier coefficient}
\label{sec:r23-quartic-moments}

We use the estimates below with $r=7$. Suppose the two orders
have rank $r$ and the two dimension characters have common
field $K=\Q(D)$ of degree $1<k\le r$. We allow matrix factors.
Count each simple module once and write $\psi$ for its trace
divided by its dimension, so on the center $\psi$ is its
scalar character. Use the notation of
Section~\ref{sec:sixdescentrational} for the center of the
sphericalization $\mathcal S$. Let $e$ denote its spherical
dimension character and $z$ the signed class of the sum of
the lifts of positive second indicator in Lemma~\ref{li:indicators}.
For $G=\operatorname{Gal}(K/\Q)$ set
\[
 \begin{array}{lll}
 p_h=1/h(D), & q_h=1/h(E),&y_h=h(e(z)/E),\\
 s=\sum_h p_h,&t=\sum_h q_h,&Q=\sum_h y_h.
 \end{array}
\]
Write $P_h,O_h$ for the signed and ordinary dimension labels,
respectively. For all remaining ordinary labels $i$ put
$u_i=\Tr_K(1/f_i)/k$ and set
\[
       L=s^2+k\sum_i u_i^2,\qquad m=r-k,\qquad
       M_0=k(1-s)(2-(1+k/m)(1-s))\quad (k<r).
\]
We use $V=ST^2S$. In the center of a positive spherical category
itself use a single order, set $E=D$ and $z=\sum_X\nu_2(X)X$,
and omit signs on the labels. Here we assume the dimension
character has field $K$.

Put $p=1/D$, $q=1/E$, $y=e(z)/E$. On each signed module,
or each module in the single order, write $g_\psi$ for its
codegree and put $b_\psi=\psi(z)/g_\psi$. For a character $\eta$
of $G$, use the unnormalized transform
$\widehat x=\sum_{h\in G}\eta(h)h(x)$ on $K$, extended by
linearity to complex combinations of columns. Its conductor
$d$ is the conductor of $u\mapsto\eta(\sigma_u|_K)$.
Define
\[
 O_\eta=\frac1k\sum_{\psi\ \mathrm{ordinary}}
                 |\widehat{1/f_\psi}|^2,\qquad
 T_\eta=\frac1k\sum_{\psi\ \mathrm{signed}}
                 |\widehat{1/g_\psi}|^2,\qquad
 v_\eta=\frac1{\sqrt{k}}\sum_h\eta(h)e_{P_h}.
\]
For a single order use $O_\eta$ and $v_\eta$, with $P_h=O_h$.
Let $\Pi$ project orthogonally onto the induction coordinates,
including also the $J$-translates
of ordinary induction labels in the sphericalization.

\begin{litheorem}[Fourier bounds, {\cite[Theorem~6.20 and its proof]{LI}}]
\label{li:fourier}
The scalars $b_\psi$ belong to $K$. For $l,m\in\C$, with
$H_\eta$ as in Lemma~\ref{li:shell},
\[
           \|\Pi(lS+mV)v_\eta\|\le H_\eta(l,m),
           \qquad O_\eta\ge|\widehat p|^2 .
\]
In the sphericalization one has
\[
 d(2O_\eta+T_\eta)\le4,\qquad
 d\max(O_\eta,T_\eta)\le\gcd(d,4),\qquad
 \sqrt d\,|\widehat q|+dO_\eta\le2 .
\]
In a single order $dO_\eta\le1$.
\end{litheorem}

\begin{lilemma}[Constant coefficient, {\cite[Proposition~6.22 and its proof]{LI}}]
\label{li:constant}
For the trivial character put $P=O_{\mathrm{triv}}$. Then
$t=\Tr_K q$ and $Q=\Tr_K y$ satisfy
\[
 \begin{gathered}
 P\ge k/r,\qquad t+Q\ge3P-1,\qquad
              1\ge Q\ge2|t-k/r|+2k/r-1,\\
 1-t\le2(1-P),\qquad 2(1-t)^2\le(1-P)(3+Q-4t).
 \end{gathered}
\]
The root-of-unity estimate used here is that the mean of the
conjugates of $\xi+\xi^2$ is at least $-1$. For $\xi$ of odd
order $n>1$ it is $2\mu(n)/\varphi(n)$, with $\mu$ the
M\"obius function and $\varphi$ Euler's totient. At twice an odd
order it is zero, and at multiples of four $\xi$ alone has
mean zero. On the subspace fixed by the diagonals and $T^2$,
both $I+\Re(V\pm2S)$ are positive semidefinite as Hermitian
forms, where $\Re$ denotes the Hermitian part.
\end{lilemma}

\begin{lemma}\label{lem:upper-moments}
In either setting with $k<r$,
\begin{equation}\label{eq:common-moment}
 1-t\le 2(1-L)\le2M_0/k,\qquad
 1\ge Q\ge1-4(1-t)+\frac{2(1-t)^2}{1-L}.
\end{equation}
Here $b_\psi=\psi(z)/g_\psi\in K$ by Theorem~\ref{li:fourier}.
If $Q=1$ then $\Tr_K(b_\psi)=0$ at every label outside
the signed (or single) dimension
orbit. In particular its evaluation on $z$ is zero whenever
its character field meets $K$ in $\Q$.
In the positive center, the real part of the expectation of
$ST^3 S$ on the normalized sum of the $P_h$ is at least $2L-1$.
It equals $s$ when all complementary codegrees are integers
prime to three.
\end{lemma}
\begin{proof}
We identify the coordinates in Theorem~\ref{li:fourier},
a calculation valid also at $k=r$. For a signed module,
Lemma~\ref{li:insertion} gives
\[
 V_{Y,A_\psi}=\frac1{2g_\psi}
          \sum_{X\in\Irr\mathcal S}\nu_2^Y(X)\psi(X),\qquad
 \nu_2^Y(X)=\Tr(\text{rotation on }\Hom(FY,X^2)).
\]
At $Y=1$ the two lifts have opposite indicators and opposite
evaluations, while $\Hom(\varepsilon,X^2)=0$ since
$X^*,\varepsilon X$ have opposite dimensions. By symmetry and
$VJ=JV$ this gives
\[
 S_{P_h,A_\psi}=h(1/g_\psi)/2,\qquad
 V_{P_h,A_\psi}=h(b_\psi),\qquad V_{P_h,JA_\psi}=0.
\]
Indeed the twist-one insertion at $A_\psi$ has integral
second indicators, so translation by $h$ acts only on the
dimension weights. At twist $-1$ divide by $i$ before
translating the zero entry \cite[Lemma~2.7]{NgCong}.
On ordinary targets of the sphericalization $S$ has the same
formula and $V$ vanishes.
In the single order omit $J$ and the factor two.

Write $z_\pm$ for the normalized sums of $(P_h)_\pm$, both
the normalized sum of the $P_h$ in the single order.
The squared coordinates of $Sz_+$ give rational weights by
field trace, with mass $L$ on induction. Indeed the ordinary
entries in the minus basis are $s/\sqrt k$ on the Perron orbit
and $\sqrt k\,u_i$ elsewhere. For the complementary labels
$\sum_i n_i^2=m$ and $\sum_i n_i u_i=1-s$ by the based trace.
Thus $L=O_{\mathrm{triv}}$. The first two twist moments are $t,Q$ by
$STS=T^{-1}ST^{-1}$ and the entries above. Lemma~\ref{li:constant}
gives \eqref{eq:common-moment}, since Cauchy--Schwarz yields
$L\ge s^2+k(1-s)^2/m=1-M_0/k$, and $t<1$ by positivity of the
complementary signed mass, so $L<1$.
Equality $Q=1$ gives $Vz_+=z_+$ by unitarity, proving the
trace assertion.

In the positive center use $\Re(\theta^3)\ge-1$ off the
induction mass $L$. Under the coprimality condition all entries
from $P_h$ to a complementary label for $ST^3S$ are $1/f_i$
by \eqref{eq:coprime}. The induction sum weighted by module dimensions is invariant,
giving $1-\sum_i n_i/f_i=s$.
\end{proof}

\begin{lemma}\label{lem:r23-two-vacuum-moments}
In either setting one has
\[
       t+Q\ge 3L-1\ge 3k/r-1,\qquad
       Q\ge\max\{2t-1,4k/r-2t-1\}=2|t-k/r|+2k/r-1 .
\]
For $k<r$ one may use $3L-1\ge2-3M_0/k$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{li:constant} with $P=L$ and use the estimate
for $L$ in the proof of Lemma~\ref{lem:upper-moments}.
\end{proof}

\subsection{The nonconstant Fourier coefficients}
We now take $\eta\ne1$. The operator bounds apply to every
unitary congruence representation. The arithmetic estimates
use the two settings above, still allowing $k=r$.

\begin{lemma}[Projection, first bound from {\cite[Lemma~6.17]{LI}}]\label{lem:common-projection}
Let $\pi$ be a unitary representation of $\mathrm{SL}_2(\Z/N)$,
$S$ its Weyl matrix and $P_l$ the orthogonal projection onto
the fixed space of the upper
unipotent of parameter $l$. If $P_l z=z$ and the diagonals
act on $z$ by a character of conductor $d$, then
\[
                   \|P_l S z\|^2\le\frac{(d,l^2)}d\,\|z\|^2 .
\]
In particular in the sphericalization one has
\begin{equation}\label{eq:common-projection}
 dO_\eta\le(d,2),\qquad dT_\eta\le(d,4),\qquad
 d(2O_\eta+T_\eta)\le4,\qquad
 \sqrt d\,|\widehat q|+dO_\eta\le2 .
\end{equation}
In the positive center $dO_\eta\le1$.
\end{lemma}
\begin{proof}[Proof of the specializations]
For $l=1$ the sharp local norm is due to Schopieray
\cite[Lemma~4.1]{SchopierayBlock}. To specialize the projection
bound, apply Theorem~\ref{li:fourier}. For odd $d$ we have
$dO_\eta\le1$ and for even $d$ use $2dO_\eta\le4$, giving
\eqref{eq:common-projection}.

We record the two-column calculation for later use. In the
sphericalization the twist-one projection counts the ordinary
induction labels twice, including their $J$-translates, and
the signed labels once. The $S$-entry from $P_h$ at $A_V$
is $h(1/f_V)/2$, regardless of $\dim V$. On the two
twist-one Fourier sources
$v=k^{-1/2}\sum_h\eta(h)e_{P_h}$ and
$u=k^{-1/2}\sum_h\eta(h)(O_h)_-$, with conjugate targets,
the entries of $S$ are $\widehat q/2,\widehat p/\sqrt2,0$
at $vv,vu,uu$ respectively. Keeping the entire ordinary minus
induction space gives the squared off-diagonal norm $O_\eta/2$.
These are compressions of norm at most $1/\sqrt d$ by the
projection bound at $l=1$. Thus also
$d|\widehat q|^2\le(2-dO_\eta)(2-d|\widehat p|^2)$, since
$\sqrt d\,|\widehat q|\le2-dO_\eta$ and
$O_\eta\ge|\widehat p|^2$.
\end{proof}

\begin{lemma}\label{lem:quartic-cross-moments}
For complex $l,m$ the compression of $lS+mV$ from the
twist-one diagonal type $\eta$ to its inverse has norm
at most $H_\eta(l,m)$ of Lemma~\ref{li:shell}. At $l=a$,
$m=1$ the sphericalization satisfies
\begin{equation}\label{eq:all-modes}
  \frac{|a|^2}2 O_\eta+
  \frac1k\sum_{\psi\ {\rm signed}}
       \left|\tfrac a2\widehat{1/g_\psi}+\widehat{b_\psi}\right|^2
                         \le H_\eta(a,1)^2 .
\end{equation}
In particular $\tfrac{|a|^2}2|\widehat p|^2+
|\tfrac a2\widehat q+\widehat y|^2\le H_\eta(a,1)^2$.
In the positive center the corresponding bound is
\[
 \frac1k\sum_{\psi}
  \left|a\widehat{1/g_\psi}+\widehat{b_\psi}\right|^2
                             \le H_\eta(a,1)^2 ,
\]
where $g_\psi=f_\psi$ and $b_\psi=\psi(z)/f_\psi$.
\end{lemma}

\begin{proof}
Use Lemma~\ref{li:shell} and Theorem~\ref{li:fourier}.
By \eqref{eq:diagonal-induction} the diagonal $D(u)$ takes
$P_h$ to $P_{\sigma_u^{-1}h}$, so
$k^{-1/2}\sum_h\eta(h)e_{P_h}$ has type $\eta$.
On induction the image has inverse type since
$\widehat{\sigma_u x}=\eta(\sigma_u|_K)^{-1}\widehat x$.
The entries in the proof of Lemma~\ref{lem:upper-moments}
give the displayed squared norms on these coordinates,
including ordinary translates in \eqref{eq:all-modes}.
Keeping only the ordinary and signed dimension orbits gives
the two-term bound.
\end{proof}

\paragraph{The direction of the phase.}
The positive models in rows $13$ and $23$ detect the distinction
between $\eta(2)$ and its inverse. In row $13$ the square of label
six at level thirteen contains every simple once. In row $23$ the
square of $A_2$ contains each of $A_0,\ldots,A_4$ once, and $P_+,P_-$
are dual to one another. Thus by Lemma~\ref{lem:symmetricend} all
self-dual simples have second indicator one. Put
$(d,\theta,m)=(15,\pi/15,7)$ and $(11,\pi/22,5)$ respectively.
The sine dimensions give
\[
 dp=4\sin^2\theta,\qquad
 dy=4\sin\theta\sum_{j=0}^{m-1}\sin((2j+1)\theta)
       =4\sin^2(m\theta).
\]
The inverse of two modulo $d$ acts on $p$ by sending it to $y$
(use the odd lift modulo $22$ in the second case).
Hence $\widehat y=\eta(2)\widehat p$. Choose $\eta(2)=\mathrm i$
and $e^{2\pi\mathrm i/5}$ respectively. These are primitive even
characters of conductor $d$. The primitive Gauss sum gives
$\sqrt d\,|\widehat p|=1$, since $dp$ is two plus or minus the
sum of a primitive $d$th root and its inverse. Replacing $\eta(2)$
by its inverse in $H_\eta$ and taking $a=-\overline{\eta(2)}$
would imply $|\eta(2)-\overline{\eta(2)}|\le3/2$ by the dimension
orbit alone, false in both examples.

\begin{lemma}[Three rotations]\label{lem:three-rotations}
Let $\eta$ be an even diagonal character of conductor $d$.
For complex $l,m,a,b$ put $w=a+b$ and $r=|a|+|b|$.
When $3\Vert d$ suppose $a=b$. The compression of
\[
     lS+mV+aR_3+bR_{-3},\qquad R_j=ST^jS ,
\]
between twist-one diagonal types $\eta,\bar\eta$ has norm
at most
\begin{equation}\label{eq:three-bound}
 \begin{cases}
 \displaystyle\max\left\{\frac r{\sqrt d},
      \max_{k=1,-1/3}H_\eta(kl+w\eta(3),km)\right\}&3\nmid d,\\
 \displaystyle\max\left\{r\sqrt{\frac{(d,9)}d},H_\eta(l,m)\right\}&3\mid d .
 \end{cases}
\end{equation}
In particular at the quadratic character of conductor five
the bound for $(11S+2V)/3+R_3$ is $2/\sqrt5$.
On diagonal invariants of twist one we have
$\Re(S-R_3)\le 2I/3$ in the sense of Hermitian forms.
\end{lemma}
\begin{proof}
Separate the ternary factor. When unramified, $[S]$ at
three has eigenvalues $1,-1/3$ on the two parts of $E_1$,
where $[R_{\pm3}]$ acts by one. Off $E_1$ only the last
two terms can contribute. At the other primes the two
compressions of $R_{\pm3}$ are both that of $S$ multiplied
by $\eta(3)$ by Bruhat and evenness. Apply
Lemma~\ref{lem:quartic-cross-moments} away from three.
When $3\Vert d$ the local character is quadratic and odd.
The first two terms are still supported on $E_1$. There
$R_3,R_{-3}$ coincide locally, but the phases away from
three are now opposite. This gives cancellation on $E_1$
and a bound $r\sqrt{3/d}$ elsewhere by contraction and
Lemma~\ref{lem:common-projection}. At $9\mid d$ the same
separation and bound $3r/\sqrt d$ follow directly from
\eqref{eq:r23-local-kernel} and \eqref{eq:r23-gauss}.
This proves \eqref{eq:three-bound}. The assertion at five
uses $\eta(2)=\eta(3)=-1$.

For the last assertion the common unramified factor away
from three has spectrum in $[-1/2,1]$ by
\eqref{eq:r23-local-unramified}. At three the real part of
the difference has eigenvalues $0,-4/3,1/2$ by
\eqref{eq:r23-shell}. Taking the product proves the bound.
\end{proof}

\begin{lemma}[An unramified prime]\label{lem:unramified-prime}
Let $P_\eta$ project to the twist-one space of diagonal
character $\eta$, of conductor $d$. For any prime $p\nmid d$,
write $U_p=ST^p S$. Then
\begin{equation}\label{eq:unramified-prime}
 \big\| P_{\bar\eta}
   (2pS-(p-1)\overline{\eta(p)}U_p)P_\eta\big\|
                    \le (p+1)/\sqrt d .
\end{equation}
More precisely, for unit vectors in these source and target
spaces write $a,b$ for the matrix coefficients of $S$ and
$\overline{\eta(p)}U_p$, respectively. Then
\begin{equation}\label{eq:unramified-disk}
                   |pa+b|+p|a-b|\le(p+1)/\sqrt d .
\end{equation}
In particular, if $b=0$, then $|a|\le(p+1)/(2p\sqrt d)$.
\end{lemma}
\begin{proof}
Away from $p$ the two compressions coincide by Bruhat, with
common norm at most $1/\sqrt d$. At $p$ use
\eqref{eq:r23-local-unramified} and decompose source and
target according to $E_0,E_1-E_0,I-E_1$. This gives
\[
             a=x-y/p,\qquad b=x+y+z,\qquad
             |x|+|y|+|z|\le1/\sqrt d
\]
by Cauchy--Schwarz on the three pairs of component norms.
Since $pa+b=(p+1)x+z$ and $p(a-b)=-(p+1)y-pz$,
\[
       |pa+b|+p|a-b|\le(p+1)(|x|+|y|+|z|),
\]
which proves \eqref{eq:unramified-disk}.
Adding $pa+b$ and $p(a-b)$ gives
\eqref{eq:unramified-prime} by duality.
\end{proof}
\begin{lemma}[The dyadic contribution, {\cite[Corollary~6.21]{LI}}]
\label{lem:r23-two-vacuum-layers}
In the sphericalization
\[
 \sqrt d\big(|\widehat q|+|\widehat y|\big)
     \le \begin{cases}2 & d\text{ odd},\\
                 2-dO_\eta & 4\mid d .\end{cases}
\]
For odd $d$ there exists $h\in[dO_\eta,1]$ such that
for any complex $B,C$, with $A=|B+\eta(2)C|$ and
$A'=\max\{|B-\eta(2)C|,|C|\}$,
\[
 \sqrt d\,|B\widehat q+C\widehat y|\le hA+(1-h)A',\qquad
 \frac d k\sum_{\psi\ {\rm signed}}
    |B\widehat{1/g_\psi}+C\widehat{b_\psi}|^2
                       \le hA^2+(1-h)(A')^2.
\]
In particular $\sqrt d\,|\widehat q-\overline{\eta(2)}\widehat y|
\le2(1-dO_\eta)$.
\end{lemma}
For odd $d$ the sum estimate takes $|B|=|C|=1$ with the
two summands in phase. The last estimate takes $B=1$ and
$C=-\overline{\eta(2)}$, giving $A=0$ and $A'=2$.
 \section{Global dimensions of degree at least five}\label{sec:septic}

Write $k=[K:\Q]\ge5$, $K=\Q(D)$, and $p_i=1/i(D)$,
$q_i=1/i(E)$ for $i\in\operatorname{Gal}(K/\Q)$. Their sums
are $s,t$. Both dimension-character fields equal $K$, since each
contains $D$ and has degree at most seven. In particular the fields
are totally real and cyclic, and both quotients are commutative since
their dimension orbits leave dimension at most two.
All complementary codegrees are rational integers. Indeed they
belong to $K$ by \eqref{eq:common-column} and at degree five have at
most two conjugates. We use induction for $E/D$ integral,
all codegrees dividing $E$, and the units $H/i(H)$ in the image
order at $H=D,E$. Their simultaneous columns are one on the
complementary characters. Also $s\le t$ by
Lemma~\ref{lem:common-induction}. At odd $N(D)$ we work in the positive
spherical conjugate supplied by
Theorem~\ref{thm:r15-odd-norm-spherical-descent}. The categorical
Cauchy theorem gives odd exponent, and at inverse Frobenius
$\sigma$ over two we have
\begin{equation}\label{eq:upper-odd-pair}
 D(p_1+p_\sigma)=1+\sum_X d_X\nu_2(X)
       \le 2+\sqrt{6(D-1)}
\end{equation}
by \cite[Theorem~3.9]{Cauchy}, \eqref{eq:coprime}
at $n=2$, and Cauchy--Schwarz.
Here $d_X=\FPdim X$ and the subscript $1$ denotes the identity.

We will bound products by majorization. For an increasing positive
list $x$ write $S_j(x)$ for the sum of its $j$ smallest entries.
Lower bounds $S_j(x)\ge b_j$, $b_0=0$, with positive increasing
increments $a_j=b_j-b_{j-1}$ give $\prod x_j\ge\prod a_j$.
Indeed $\log x_j-\log a_j\ge (x_j-a_j)/x_j$ and summation by
parts gives a nonnegative sum.

\begin{lemma}\label{prop:quinticprimeclusters}
At a prime $p$ inert in a prime degree $k\ge5$, if
$v_p(H)=e>0$ for $H=D$ or $E$ then $e\ge2$ and the image order
has residue field $\F_p$. If also $p\ne k$ and $k\nmid p-1$ then
$v_p(\Tr(1/H))=-e$.
\end{lemma}
\begin{proof}
Recall that any residue class of characters at a common prime
supports an idempotent of the order after complete local scalar
extension. Choose an integral linear combination separating the
distinct residue characters, enlarging the residue field to avoid
finitely many hyperplanes. Hensel factorization and Bezout yield
the idempotents. In particular each class has integral reciprocal
mass by its unit coefficient.

The image in $\F_{p^k}$ is a subfield. If full, the $k$
dimension-character reductions are distinct. At least one is then
alone, impossible by its reciprocal mass. Thus the residue field
is $\F_p$, so the index is divisible by $p^{k-1}$.
Lemma~\ref{lem:projectedorder} gives $ke\ge2(k-1)$.
The residues of $H/i(H)$ now define a homomorphism to
$\F_p^\times$, trivial if $k\nmid p-1$. Thus $p^e/H$ has
nonzero scalar residue, of nonzero trace if $p\ne k$.
\end{proof}

\begin{theorem}\label{thm:septic}
No rank-seven complex fusion category has $k=7$.
\end{theorem}
\begin{proof}
The six nontrivial characters have a common odd conductor $c\ge29$,
since its prime factors are $1\bmod7$ or contribute $49$.
The next possibility after $29$ is at least $43$.
We have $s=1$, $N(D)\ge c^6$ by Lemma~\ref{lem:projectedorder},
and $\sum(p_i-1/7)^2\le6/(7c)$ by Parseval and
Lemma~\ref{lem:common-projection}. Thus
$7S_j(p)\ge j-\sqrt{6j(7-j)/c}$ by Cauchy--Schwarz on a
centered indicator. In particular $S_2(p)>.08$. If
$1/D\ge.001$, lower bounds for the seven sums in thousandths
are $1,80,200,340,500,690,1000$. The product of their increments
after rescaling exceeds $29^{-6}$. Hence $D>1000$ and $c=29$
by the singleton bound at $43$. Two is inert as
$2^4\not\equiv1\bmod29$. Even norm contradicts the preceding
lemma since $s=1$. At odd norm $\sigma\ne1$, so
\eqref{eq:upper-odd-pair} gives $.08D<2+\sqrt{6(D-1)}$,
impossible at $D>1000$.
\end{proof}
 \subsection{The quintic field}\label{sec:quinticfields}

\begin{theorem}\label{thm:unrestricted-quintic}
At $k=5$ every realization has a pseudo-unitary Galois conjugate.
There is precisely one based ring, that of local modules of
$1\oplus V_{20}$ in $\mathrm{SU}(2)_{20}$. Its global Perron
dimension is $11/(4\sin^2(\pi/22))$ and its greatest fusion
multiplicity is two.
\end{theorem}

\begin{lemma}\label{lem:quintfour}
In both quotients the two complementary codegrees are at least four.
\end{lemma}
\begin{proof}
For either complementary label $B$ of codegree $f$ the entries
$2fS_{B,Y}$ on each induction sector sum to $f$ and have squared
norm at most $f^2$. The five dimension entries are one or a common
positive integer by Section~\ref{sec:sixdescentrational}, since
the complementary fields have degree at most two. Thus $f\ge3$.
At $f=3$ all five entries are one. In each sector the two remaining
entries sum to $-2$ with total squared modulus at most four, so
have nonpositive real parts. In
$S_{B,B^*}=\sum_Y\theta_Y|S_{B,Y}|^2$ the signed terms cancel
and the ordinary twist-one mass is at least $(5+2)/18$, including
the translates by $J$. Thus $\Re S_{B,B^*}\ge14/18-1/2>0$,
a contradiction.
\end{proof}

Let $c$ be the conductor, common to all four nontrivial characters.
It is odd. For either vector $x=p,q$ of sum $u$,
\begin{equation}\label{eq:five-sums}
  5S_j(x)\ \ge\ ju -
   \begin{cases}
    4/\sqrt c & j=1,4,\\
    2\sqrt{5/c} & j=2,3 .
   \end{cases}
\end{equation}
Indeed each nontrivial Fourier coefficient has modulus at most
$1/\sqrt c$ by Lemma~\ref{lem:common-projection}, and the four moduli of the
two-point Fourier multipliers sum to
$4(\cos(\pi/5)+\cos(2\pi/5))=2\sqrt5$.

\begin{lemma}\label{thm:quinticfields}
The possible conductors reduce to $11,25,31,41$.
\end{lemma}
\begin{proof}
A conductor prime contributes $25$ at five or a prime $1\bmod5$
elsewhere by the structure of the local unit groups.
At $c\ge71$ we have $s\ge1/2$, and at $c=61$ we have
$s\ge11/20$ unless both ordinary codegrees are four.
In either range the five sums for $p$ are bounded below in
thousandths by $5,90,190,300,500$. This gives a product greater
than $61^{-4}$, contradicting $c^4\mid N(D)$.
At $61$ two is inert and $s=1/2$ contradicts
Lemma~\ref{prop:quinticprimeclusters}. At the four remaining
conductors two is again inert, as $2^{\varphi(c)/5}$ has residue
$4,16,2,10$ respectively.
\end{proof}

\subsubsection*{Odd norm}

\begin{proposition}\label{thm:oddquintclassification}
At odd norm the based ring is that of local modules of
$1\oplus V_{20}$ in $\mathrm{SU}(2)_{20}$.
\end{proposition}
\begin{proof}
In the positive conjugate let $f\le g$ denote the ordinary
complementary codegrees. Both divide $D$, so are odd and at
least five. Write $P$ for the conductor prime.
Galois invariance of $(D)$ gives
$N(D)=n^5 P^j$ with $0\le j<5$ and $f,g\mid n$, since $P$ is
totally ramified and all other primes are unramified.

The table gives upper bounds at any $s\ge s_0$. For
$m=2(s_0-\sqrt{5/c})/5$, one has $mH>2+\sqrt{6H}$ by squaring,
so $D<H$ by \eqref{eq:upper-odd-pair} and \eqref{eq:five-sums}.
The entries in parentheses are lower bounds for $1000S_j(p)$
at $j=2,3,4,5$. Prepending $1/H$ to the rescaled list and
multiplying increments gives the last column.
\[
\begin{array}{c|c|r|r|r}
 c&s_0&H&\text{four bounds}& N(D)<\\\hline
 \ge25&3/5&1700&(61,181,319,600)&6\,100\,000\\
 11&31/45&175000&(5,143,309,688)&4\,100\,000\,000\\
 11&39/55&31200&(13,155,326,709)&260\,000\,000\\
 11&5/7&23700&(16,158,330,714)&159\,000\,000\\
 11&7/9&3600&(41,196,381,777)&8\,000\,000
\end{array}
\]

If $c\ge25$, then $N(D)/c^4<16$ and hence $n$ has no prime
factor other than $P$. Since $n<23$, necessarily $c=25$ and
$f=g=5$. We exclude this pair at both $25$ and $11$.
If its two characters are rational, each takes integer values
of absolute value at most two. Five is totally ramified or inert,
so the dimension rows have one residue character at five.
Both remaining rows must meet it, since neither $1/5$ nor $2/5$
is integral at five. Congruence modulo five forces equality.
For a conjugate quadratic pair the squared norm of their
difference is ten, divisible by the absolute field discriminant.
Thus the field is $\Q(\sqrt5)$. By the binary form consequence of
Lemma~\ref{lem:oddGaloistransfer}, $(-10,-5)$ must be Hamilton's
algebra, whereas their Hilbert symbols at five are $-1,+1$.

We are left with $c=11$. Five and seven are inert.
Lemma~\ref{prop:quinticprimeclusters} excludes $(5,7)$ by
$v_7(s)=-1$, forces $25\mid n$ at $f=5$ and $49\mid n$ at
$f=7$. In the case $(5,9)$ this gives $225^5\mid N(D)$.
At $f=5,g\ge11$ it gives $25^5 11^4\mid N(D)$.
These and $49^5$ exceed the respective bounds above.
Finally $f\ge9$ gives $n<25$ and $11\mid n$, since otherwise
$N(D)\ge9^5 11^4$. Thus $n=f=g=11$.

At eleven the dimension rows have one residue and both remaining
rows must meet it. Accordingly $D/h(D)\equiv1$ for a generator
$h$ by the simultaneous columns. Writing
$b_i=\zeta_{11}^{2^i}+\zeta_{11}^{-2^i}$ for $i\bmod5$,
take $h(b_i)=b_{i+1}$. Then $\pi=2-b_0$ generates the prime
and $h(\pi)=4\pi-\pi^2$. Hence $4^j\equiv1\bmod11$, so $j=0$.

The periods $b_i$ form an integral basis since their trace Gram
matrix is $11I-2J$ with $J$ the all-ones matrix. Write the
integral element $y=11/D=-\sum v_i b_i$. We have
$\sum v_i=\Tr y=9$, while Parseval for $p$ gives
$\Tr(y^2)\le(81+44)/5=25$.
Thus $11\sum v_i^2-162\le25$, forcing a permutation of
$(1,2,2,2,2)$. Hence $y=2+b_i=b_{i-1}^2$.
Maximality of $D$ selects $i=4$.

The absolute regular trace discriminant, the product of the
codegrees, is $11^7$. The maximal-order index formula forces the
complementary algebra to be $\Q(\sqrt{-11})$. Consequently the
character rows consist of the five dimension rows and a nonreal
pair $\chi,\bar\chi$. Duality has trace five, so there is just
one dual pair $Z,Z^*$ of distinct simples.
Subtracting the mutual character inner product from the squared
norm gives $|\chi(Z)-\overline{\chi(Z)}|^2=11$.

Put $b=b_3$ and $u_X=b\,d_X$. Column orthogonality gives
$\Tr(u_X^2)+2|\chi(X)|^2=11$. Nonzero integers of $K$ with
square-trace at most eleven are $\pm1,\pm b_i$. Indeed the inverse
Gram diagonal is $3/11$, so all period coefficients are $0,\pm1$,
and $11\sum x_i^2-2(\sum x_i)^2$ gives the list.
On the five self-duals $\chi(X)$ is integral, forcing
$u_X=\pm b_i$ and $\chi(X)=\pm1$. All five periods are used
because orthogonality forbids a repetition up to sign.
On $Z,Z^*$ one has $|\chi(Z)|^2\ge11/4$, forcing
$u_Z=u_{Z^*}=\pm1$. Positivity fixes the signs of the $u_X$.
Orthogonality to the unit gives
$2\Re\chi(X)=-\Tr(bu_X)$ for $X\ne1$. This determines the whole
table up to exchanging conjugate rows, hence determines multiplication.

For existence take the algebra $1\oplus V_{20}$ at level $20$.
By \cite[arXiv version, Theorems~1.17--1.18, 4.5, 7.1--7.2]{KO}
the simple local modules are $A_i$ from
$\{V_{2i},V_{20-2i}\}$ for $0\le i\le4$ and the two splittings
$P_\pm$ of $V_{10}$. Indeed the twist on the two summands
$V_j,V_{20-j}$ agrees exactly at even $j$.
The global dimension is $22/(8\sin^2(\pi/22))=11/(2+b_4)$,
of degree five and norm $11^5$.
With $T_5=P_++P_-$ and $T_i=A_{\min(i,10-i)}$ otherwise,
the products are
\[
 \begin{aligned}
 A_iA_j&=\sum_{r=|i-j|}^{i+j}T_r,&
 A_iP_\epsilon&=\sum_{r=5-i}^{4}A_r+P_{(-1)^i\epsilon},\\
 P_+P_-&=A_0+A_2+A_4,&
 P_\epsilon^2&=A_1+A_3+P_{-\epsilon}.
 \end{aligned}
\]
The first uses free modules, the last two are the fixed-point
products of \cite[Theorem~7.2]{KO}, and the mixed product follows
by reciprocity. The greatest coefficient is two, attained in $A_4^2$.
\end{proof}
\subsubsection*{The even-norm signed order}

Assume $N(D)$ even, and write $f,g$ for the two signed
complementary codegrees. Put $e=v_2(E)\ge d=v_2(D)>0$.
For $H=D,E$ write $w_H=2^{v_2(H)}/H$. By
Lemma~\ref{prop:quinticprimeclusters} we have $d\ge2$,
$w_H\equiv1\bmod2$ and $v_2(\Tr(1/H))=-v_2(H)$.

\pagebreak\begin{lemma}\label{lem:upper-five-even}
The signed complementary rows $a,b$ are integral, all simples
are self-dual, and after ordering we have
\[
 f=2^e F,\qquad g=2^h G,\qquad F,G\ \text{odd},\qquad
 e\ge3,\quad 0\le h<e,\quad 2\mid h .
\]
Moreover $(-f,-g)\simeq(-1,-1)$ over $\Q$, and
\[
 F(G+1)+2^{e-h}G\equiv4\bmod8.
\]
Hence $G\equiv1\bmod4$ if $e-h=1$, the gap two is impossible,
and $G\equiv3\bmod8$ if $e-h\ge3$.
In particular $g=4$ with $e=3$, or $g\ge11$.
\end{lemma}
\begin{proof}
Since $f,g\mid E$ and $v_2(1-1/f-1/g)=-e$, exactly one
valuation equals $e$. Thus both rows are rational and all
characters are real, giving self-duality. The regular
discriminant $N(E)fg$ is square since the rational algebra is
$K\times\Q^2$. Thus $h$ is even. The quaternion condition follows
from Lemma~\ref{lem:oddGaloistransfer} and its binary form consequence.

Let $x$ denote the signed dimension row. Column orthogonality with
the unit, multiplied by $2^e$ and reduced modulo two, gives
$x\equiv a$ since the five dimension rows have the same reduction.
If $e=2$, then $h=0$. The rows $a,b$ are independent modulo two
as their weights have different parities and both begin with one.
Thus they span the projection kernel over $\Z_2$.
Lemma~\ref{lem:projectedorder} gives index $2^4$ locally, so the
image equals $\Z_2+2(\mathcal O_K\otimes\Z_2)$.
Consequently the six nonunit entries of $u=(x-a)/2$ span
$\F_{32}/\F_2$ on reduction. Since
\[
 a\cdot u=-f/2,\qquad b\cdot u=0,\qquad
 u\cdot u=(E+f)/4\equiv0\bmod2,
\]
the restrictions of $a,b$ and the all-ones vector give three
relations, the last by Frobenius. Their restrictions must be
dependent. The restriction of $a$ has weight three since
$4\mid f$ and $a_1=1$. The restricted $b$ has even weight and
dot product one with the restricted $a$. Thus it is all ones.
This gives $g\equiv7\bmod8$, so $-g$ is a dyadic square,
contradicting the quaternion condition.

For either $H$ with $v=v_2(H)\ge3$ write $w_H=1+2z$.
The simultaneous column $U_i$ has field coordinate $i(w_H)/w_H$
and complementary entries one. Multiply the integral unit
coefficient of $(U_i-1)(U_j-1)$ by $2^{v-2}$ and reduce to get
\[
 \Tr_{\F_{32}/\F_2}
 \big((i(\bar z)-\bar z)(j(\bar z)-\bar z)\big)=0 .
\]
The trace-zero space is nondegenerate and irreducible under the
cyclic group of order five since $\Phi_5$ is irreducible modulo two.
The span of the differences is stable and totally isotropic,
so zero. Hence $w_H$ is a rational scalar modulo four.

Expanding at this scalar gives $N(w_E)\equiv\Tr(w_E)+4\bmod8$.
The square discriminant gives $N(w_E)\equiv FG\bmod8$, and
$\Tr(w_E)=2^e-1/F-2^{e-h}/G$. This proves the congruence.
At gap two it would give $G\equiv7\bmod8$, again making $-g$
a dyadic square. The other assertions follow by reduction.
\end{proof}

\begin{lemma}\label{lem:upper-five-descent}
If there is no pseudo-unitary conjugate, then $c=11$ and both
orders have complementary codegrees $8,4$.
\end{lemma}
\begin{proof}
Maximize $E$ by Galois transport. Write $\alpha=E/D$,
$0<\alpha_1<1$ and $A=\Tr\alpha$. First $A\ge25$. Put $x=\alpha/2^{e-d}$.
If $e>d$ then $x$ is integral and $x\equiv1\bmod2$.
At $e=d$, $x$ is a rational odd scalar modulo four by
the proof of Lemma~\ref{lem:upper-five-even}.
If $x\equiv1\bmod m$ with $m=2$ or $4$, respectively,
then $j$ embeddings of $x$ exceed one with $1\le j\le4$.
By AM--GM on them,
\[
   m^5\le|N(x-1)|<((\Tr x-j)/j)^j,
   \qquad A>2^{e-d}j(1+m^{5/j})>25.
\]
At residue minus one, $u=(\alpha+1)/4$ is a totally positive
nonrational integer of trace at least eight. Indeed
$x|x-1|<((5x+35)/42)^{11}$ for $x>0$, as seen at the two
maxima of $x|x-1|/(x+7)^{11}$ at $1/3,7/3$.
Taking products and using AM--GM gives
$1\le|N(u(u-1))|<((\Tr u+35)/42)^{55}$.
Thus $A\ge27$ in this case.

Suppose now that $c\ge25$ or $t\ge29/40$. Always $t\ge5/8$.
By \eqref{eq:five-sums}, the four largest entries of $q$ in
increasing order exceed $.01,.055,.08,.124$. Thus
$E>2000$ since $N(E)\ge8^5 c^4$. For $q_1=1/E$ the smallest
entry, we have $q_1/t<.0008$. The next three entries divided
by $t$ exceed $.027,.113,.155$ respectively. These follow by
subtracting $q_1$ from the lower bounds for $S_2,S_3,S_4$
and dividing by $t,2t,3t$, using
$t\sqrt c\ge(29/40)\sqrt{11}$.
Since $s\le t$, the largest entry and largest pair sum of $p/t$
are at most $.533,.773$ by applying \eqref{eq:five-sums}
to the complements. Summing by parts in order of increasing
$q_i$, we obtain
\[
 A=\sum_i p_i/q_i
 <1+.533/.027+.240/.113+.227/.155<25 .
\]
This contradiction leaves $c=11$, $t<29/40$ and hence $g=4$,
$f<40$ with $v_2(f)=3$. The value $24$ fails the quaternion
condition at three. Thus $f=8$. The unit coefficient of $V$ gives
$1-s=r/8+r'/4$ with positive integers $r,r'$. Since $s\ge1/2$
and equality violates Lemma~\ref{prop:quinticprimeclusters},
we have $s=t=5/8$. The only two integers at least four with
reciprocal sum $3/8$ are $4,8$.
\end{proof}

Use the notation $z,Q,L$ of Lemma~\ref{lem:upper-moments}
with $k=5$. The complementary rows have character fields of
degree at most two, disjoint from $K$.

\begin{proposition}\label{prop:quintic-folded-second}
At quintic degree and even norm there is a pseudo-unitary
conjugate, and in it neither complementary codegree is four.
\end{proposition}
\begin{proof}
First exclude $8,4$ in both orders, even before descent.
Here $s=t=5/8$, $L=25/32$, and Lemma~\ref{lem:upper-moments}
gives $Q\ge11/14$. But
$1-Q=a(z)/8+b(z)/4$ by the unit coefficient of $z$.
Both row sums are even by their squared norms, so $Q=1$ and
$a(z)=b(z)=0$. The dimension rows and $a$ have the same
reduction modulo two. The remaining row $b$ joins them, since
otherwise its singleton reciprocal mass $1/4$ is nonintegral.
Hence $(a+b)/2$ is integral of squared norm three. Its sum is
odd, contradicting vanishing on $z$. By
Lemma~\ref{lem:upper-five-descent} this proves descent.

Now use the positive conjugate. Its signed quotient identifies
with the ordinary one by the positive spherical section, so the
conditions of Lemma~\ref{lem:upper-five-even} apply. If $g=4$,
let $A,B$ be the two complementary labels in the positive center.
Put $w=(1/f,1/4)^\top$, let $C$ be the $S$-block on $A,B$ and
write $r=4S_{BB}\in\Z$. Then $S_{AB}=-(1+r)/4$ by the induction
row sum. Unitarity and $S\Theta S=\Theta^{-1}S\Theta^{-1}$ give
\[
  I+C-2(C^2+5ww^\top)\succeq0.
\]
Indeed it is the Gram sum over off-induction columns with weights
$1+\Re\theta_Y$. Its $BB$ entry is $(1-r^2)/4$.
At $r=-1$ this vanishes while the off-diagonal entry
$-10/(4f)$ is nonzero. Thus $r=0,1$ and
$1\ge S_{AA}\ge5/4-5/f$. This gives $f\le20$ and hence
$f=8$ by $v_2(f)=3$, already excluded.
\end{proof}

We now have $s\ge69/88$ in the positive conjugate.
By \eqref{eq:five-sums} and $N(D)\ge 8^5c^4$ we have
$D>2000$ as in Lemma~\ref{lem:upper-five-descent}.
For $c\ge25$ the singleton bound gives
$s\le5/D+4/\sqrt c<.803$, forcing $f=8$, $g=11$ and $c=25$.
But eleven is inert at this conductor. The $11$-row must join
the dimension residue class since $1/11$ and $1/11+1/8$ are
nonintegral at eleven. Hence $D/i(D)$ reduces to one there,
so $\Tr(1/D)$ has valuation $-v_{11}(D)\le-2$ by the proof of
Lemma~\ref{prop:quinticprimeclusters}, whereas $s=69/88$.
Thus $c=11$ throughout.
\subsubsection*{A dimension gap at eleven}

Continue with a positive conjugate at even norm. Put
$k_*=\max(24,f,g)$, $\ell=\operatorname{lcm}(f,g)$.
The prime three is inert at conductor eleven, so
Lemma~\ref{prop:quinticprimeclusters} implies
$9\mid\ell$ if $3\mid\ell$, by the valuation of $s$.
The least reciprocal is $1/D<.0005$. Subtract this bound from
\eqref{eq:five-sums} at $s\ge69/88$.
In increasing order the four remaining reciprocals have partial
sums at least those of $(43,156,185,398)/1000$.
Thus $D/N(D)>.00049$ by majorization, and every non-Perron
codegree is at most $k_*$.

\begin{lemma}\label{lem:upper-five-gap}
One has $D<90000\,k_*^2$.
\end{lemma}
\begin{proof}
Suppose otherwise and set $U=S\Theta^3S$, $W=\Re U_{11}$.
Put $x=5^{-1/2}\sum_i e_{P_i}$ for the sum on the vacuum
orbit, and $Z=\Re\langle x,Ux\rangle$. We first prove
\begin{equation}\label{eq:upper-five-third}
 5W\ge 2.3s+1.25Q+Z-2.595
            -5\big(2.3/D+1.25\sqrt{7/D}\big).
\end{equation}
For a nontrivial character of the group of order five let
$\xi=\chi(2)$, so $\chi(3)=\xi^3$. Compress
$2.3S+1.25S\Theta^2 S+U$ between the vacuum Fourier vector and
the opposite mode. By Lemma~\ref{lem:three-rotations} the modulus is at most
\[
  \frac1{\sqrt{11}}\max |2.3ac+1.25bc\xi+ae\xi^3|,
\]
where $(a,b)\in\mathcal A_2$ and
$(c,e)\in\{(1,1),(-1/3,1),(0,1)\}$. The last pair represents
the norm bound off $E_1$.
The entries on $P_i,P_j$ are translates by $ij$ of the entries
at $1,1$. For $U$ this follows by the generalized indicator
formula as in Lemma~\ref{lem:upper-moments}, lifting automorphisms
of $K$ to fix $\Q(\zeta_3)$, since the third rotation at a
twist-one insertion has cube one. Thus the compressions give the
Fourier coefficients. For $\Re\xi=(-1\pm\sqrt5)/4$, the squared
maxima before division by eleven are respectively
$116/25-27\sqrt5/80$ and $3103/800+111\sqrt5/160$ by substitution.
The four modulus bounds sum to less than $2.595$. Fourier inversion
and $|(S\Theta^2 S)_{11}|\le\sqrt{7/D}$ give
\eqref{eq:upper-five-third}.

Put $v=1-s$, $w=1-L=2v-v^2-5(f^{-2}+g^{-2})$.
By Lemmas~\ref{lem:upper-moments} and
\ref{lem:r23-two-vacuum-moments} we have
$Q\ge2s-1$ and $Z\ge1-2w$.
If $3\nmid fg$, then $Z=s$ and $Q\ge.65$.
Indeed $s\ge.825$ except possibly at $f=8$ with $g$ odd,
since even $g$ there have the form $4G$ with $G\equiv1\bmod4$.
In this exception $b(z)=1$ by \eqref{eq:coprime}, so
$Q=1-a(z)/8-1/g$. Thus $a(z)\le2+8/g$ is at most two
by parity, giving $Q>.659$.
Here $s>.784$, and $s>.846$ at $f\ge16$.

If $3\mid fg$, either $f\ge72$ or $g\ge27$ since
$9\mid\ell$ and $v_2(g)$ is even.
At $f\ge16$ we get $v\le1/72+1/11<.105$, so $Z>.58$.
At $f=8$ we have $s>.8379$ and $w<.213$ by substituting
$g=27$, since $w$ increases with $1/g$ in this range.
In \eqref{eq:upper-five-third} use
$2.3/D+1.25\sqrt{7/D}<.0005$. Substitution gives $W>.149$
at $f=8$, and $W>.19$ at $f\ge16$.

The trace of third rotation has real part at most
$\dim\Hom(1,X^3)=N_{XX}^X$. For each simple $X$,
\[
 \nu_3(X)=\sum_i U_{1,i}\rho_i(X),\qquad
 N_{XX}^X=\sum_i \rho_i(X)^3/f_i ,
\]
where the sums run over all seven induction labels and the first
formula follows from the indicator formula and character inversion.
After projection to induction, $Ue_1$ has squared norm at most
$(1+4/11)/5=3/11$. Indeed each nonconstant Fourier line of
the vacuum orbit maps after projection to its opposite line
with norm at most $1/\sqrt{11}$ by
Lemma~\ref{lem:three-rotations} applied to $U$ alone.
For a complementary label $B$, $U_{B,1}\in\Q(\zeta_3)$
by its rational character. Thus $U_{B,P_i}=U_{B,1}$ by
\eqref{eq:insertion} with insertion $B$.
The constant mode costs at most one, and the images are orthogonal.
Using $\sum_i\rho_i(X)^2/f_i=1$, the terms off the Perron label
have absolute sum at most $\sqrt{3k_*/11}$ and $\sqrt{k_*}$
in the two formulas, respectively. Consequently
\[
             d_X^3/D-Wd_X+1.53\sqrt{k_*}\ge0 .
\]
Set $\rho=.141$ for $f=8$ and $.167$ otherwise,
$h=\sqrt{\rho D}$ and $b_0=\sqrt h$.
The polynomial is negative at $b_0,h$. Indeed after division by
the argument, the positive terms at $b_0$ sum to
$\sqrt{\rho/D}+1.53\sqrt{k_*}/(\rho D)^{1/4}<.145$, and at $h$
to $\rho+1.53\sqrt{k_*}/h<\rho+.003$.

Convexity thus excludes $[b_0,h]$.
The simples with dimensions below $b_0$ form a proper fusion
subcategory, since $b_0^2=h$ and $7h<D$.

Every nonunit generates. In fact a rational dimension would give
$sd_X^2\le1$ by column orthogonality, forcing invertibility.
A nontrivial invertible acts by an involution with at most two
transpositions since all five dimension rows give eigenvalue one.
One transposition yields a row of codegree two, and two
contradict Lemma~\ref{lem:q-negative-fours}.
Thus every nonunit dimension has
degree five. A proper subcategory generated by its object and
its nonempty complement would each support an integral action
with this eigenvalue by rigidity, requiring at least ten labels.

All six nonunit dimensions now exceed $h$. This contradicts
$6\rho>1$ for $f\ge16$. For $f=8$ write $d_X=h+y_X$ there.
The nonunit entries of $a$ have squared norm seven, odd sum and
modulus at most two. Hence $|\sum a_X y_X|\ge h-1$ gives
$\sum y_X\ge(h-1)/2$ and $\sum y_X^2\ge(h-1)^2/7$.
Thus $D\ge1+6h^2+h(h-1)+(h-1)^2/7>D$ at the assumed height.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:unrestricted-quintic}]
It remains to exclude the even-norm positive case. We have
$\ell\ge2g\ge22$, $8\mid\ell$ and $k_*\le\ell$. Thus
\[
 .00049\,N(D)<90000\,k_*^2,\qquad
 \ell^5\mid N(D),\qquad 11^4\mid N(D).
\]
If $11\nmid\ell$ then $.00049\cdot11^4\ell^3<90000$,
impossible at $\ell\ge24$. Write $\ell=88m$, so $m\le6$.
For $p=3,5$ dividing $m$, inertness gives
$p^5\ell^5\mid N(D)$ by Lemma~\ref{prop:quinticprimeclusters},
again impossible. Thus $\ell=2^e11$ with $3\le e\le5$.

If $G=1$ then $h\ge4$ is even, so $e=5,h=4,F=11$,
contrary to the congruence in Lemma~\ref{lem:upper-five-even}.
Thus $G=11$ and $e-h\ge3$. If $F=11$ both rows have the
same reduction at eleven, since the dimension orbit has only
one and neither row can stand alone. Thus $121\mid\|a-b\|^2=f+g$, forcing $e-h=5$.
But the square discriminant then gives $11\ell^5\mid N(D)$
by parity at eleven, impossible for $\ell=352$.
Hence $F=1$. At $e\ge4$ one has $k_*\le\ell/7$,
too small in the displayed bound. Thus $(f,g)=(8,11)$.

Now $N(D)/88^5<21$. This integer is odd since $v_2(D)=3$,
a square by the regular discriminant, and its valuations away
from eleven are multiples of five by the $d$-number property.
It must be one. Thus $u=88/D$ is an integral unit of trace $69$.
The dyadic calculation in Lemma~\ref{lem:upper-five-even} gives
$u$ scalar modulo four, hence $u=1+4z$ with $\Tr z=16$.
Writing $e_2$ for the second elementary symmetric function,
\[
 1=N(u)\equiv1+4\Tr z+16e_2(z)\pmod{64},
\]
so $8\mid\Tr(z^2)$. Write $z=-\sum t_i b_i$ in the period
basis used in Proposition~\ref{thm:oddquintclassification}.
Then $\sum t_i=16$ and $8\mid T=\sum t_i^2$ since
$\Tr(z^2)=11T-512$. But $z=22/D-1/4$, so Parseval gives
\[
 256\le 5\Tr(z^2)\le256+4\cdot22^2/11,\qquad
 256\le 5T\le272 .
\]
No multiple of eight lies in the resulting interval for $T$.
This excludes even norm. Proposition~\ref{thm:oddquintclassification}
and Theorem~\ref{thm:r15-odd-norm-spherical-descent} finish the proof.
\end{proof}
 \subsection{Exclusion in degree six}\label{sec:upper-six}

\begin{theorem}\label{thm:r15-no-sextic}
The global Frobenius--Perron dimension of a complex fusion category
of rank seven cannot have degree six.
\end{theorem}

Suppose $K=\Q(D)$ has degree six. The two dimension characters of
the sphericalization have field $K$, since both fields contain $K$
as in Section~\ref{sec:common} and have degree at most seven. The two
rational algebras are $K\times\Q$. All simples are self-dual,
including both lifts since their nonzero dimensions have opposite
signs. The field is totally real cyclic. Write $F,L$ for its quadratic
and cubic subfields, $a,b$ for their conductors and $c=[a,b]$ for
the least common multiple. Thus $a$ is a positive fundamental
discriminant, $b$ is a product of distinct primes $1\bmod3$ with
an optional factor nine, and $\Delta=\disc K=ab^2c^2$.
Use $(H,h)=(D,f)$ for the ordinary dimension codegree and
complementary codegree, $(E,g)$ for their signed counterparts.
Proposition~\ref{prop:codimoneboth} gives $h\ge5$.

Every nonunit simple generates. Indeed a rational simple dimension $d$ satisfies
$d^2(1-1/f)\le1$ by orthogonality, forcing invertibility. A
nontrivial invertible would act by a permutation with a single
negative eigenvalue, on the rational line, and six eigenvalues one.
The rational row would then be supported on the unique transposition
and have codegree two. This rules out nontrivial integral
subcategories. Every proper nonintegral subcategory on the list
of Lemma~\ref{lem:small-modules} contains a nonidentity invertible.

Transport the category to maximize $E$. Number the embeddings cyclically
from zero and set
\[
 p_i=1/i(D),\qquad q_i=1/i(E),\qquad
 s=\sum p_i=1-1/f,\qquad t=\sum q_i=1-1/g,\qquad
 \alpha=E/D .
\]
Here $\alpha$ is totally positive integral, $p_0\le q_0$ are the
respective minima, and $\alpha_0$ is minimal by Lemma~\ref{lem:common-fields}. We call $E=D$ the positive case, using its
positive spherical structure, and $E<D$ the descent case.
In descent the minimum of $\alpha$ is strict. Indeed a nonidentity
automorphism fixing $\alpha$ would give a proper subcategory
supporting the induction class of Perron dimension $D/i(D)>1$
by Lemma~\ref{lem:common-fields}.

\subsubsection*{The local restrictions}

The rational row spans the kernel of the dimension character
integrally, since its unit entry is one. Lemma~\ref{lem:projectedorder}
gives, for the image order $A$,
\[
 N(H)=h\Delta[\mathcal O_K:A]^2 .
\]
Thus $-h$ is a norm from $F$, using $N_F(\sqrt a)=-a$.
The squarefree part of $h$ divides $a$, since outside $a$
the common valuations of $H$ over any prime give even exponent in
its norm. In $K\times\Q$ the rational row is $(0,h)$.
Reading the last coordinate gives a map $A\to\Z/h$.
The Casimir $(H,h)$ minus the sum of the simultaneous units
$(H/i(H),1)$ equals $(\beta,h-6)$ for $\beta=H/h$.
Division by these units shows that all conjugates of $\beta$
map to $-6$, and all conjugates of the units map to one.
In particular
\begin{equation}\label{eq:upper-six-glue}
  \prod_i(X-i(\beta))\equiv (X+6)^6\pmod h .
\end{equation}
The analogous polynomial for each unit is $(X-1)^6\bmod h$.
Consequently the ratios of any two conjugates of $H$ have residue
one at every prime over $h$.

In the signed order, the ordinary Perron induction object has
coordinates $(\alpha,r)$ with $r=g/f$ a positive integer by its
unit coefficient. All $(i(\alpha),r)$ belong to this order by
Lemma~\ref{lem:common-induction}, so
\begin{equation}\label{eq:upper-six-trace}
     T=\Tr\alpha\equiv6r\pmod g,\qquad T>6\quad\text{in descent}
\end{equation}
by strict AM--GM there. If $g$ is odd, Theorem~\ref{li:transfer}
gives $g=f$ since $D$ is irrational. The parities agree in all
cases. Indeed the Casimir polynomials agree modulo two, and the
multiplicity of zero is $0$ or $6$ from the field part, plus one
for an even rational codegree.

\begin{lemma}\label{lem:upper-six-odd}
For each quotient a positive integer $C\equiv-3\bmod h$
is represented over $\Q$ by $\langle1,h\rangle$.
At $p\ge5$ dividing $h$, $ah$ is a square in $\Q_p$,
and odd $v_p(h)$ implies $p\equiv1\bmod3$. In particular $h\ge6$.
If $3\mid h$, then either $a\equiv2\bmod3$ and $ah$ is a square
at three, or $3\mid a$ and $v_3(h)$ is odd.
Moreover $3\mid a$, $3\nmid b$ forces $v_2(h)$ odd.
\end{lemma}
\begin{proof}
Put $P=N_{K/F}\beta$, $A_0=\Tr_{K/F}\beta$ with $\beta=H/h$.
At odd places of $F$, $\Tr_{K/F}(x^2/H)\simeq3\langle h^3P\rangle$
by the local argument of Lemma~\ref{lem:oddGaloistransfer}.
Transferring to $\Q_p$ gives $7\langle1\rangle\simeq
3q\perp\langle h\rangle$ for $q=\Tr_F(h^3P x^2)$.
Since $4q\simeq8\langle1\rangle$ by the four-square identity,
$q\simeq\langle1,h\rangle$ there. The determinants agree globally
up to squares by the formula for $N(H)$, and both forms are positive,
so reciprocity gives the same identity at two.
Hence the forms are rationally isometric by Hasse--Minkowski.
As $h$ is a norm from $\Q(\sqrt{-h})$, so is
$C=\Tr_F(A_0^2/P)$ since $q(A_0/P)=h^3 C$.

For a cubic generator $\sigma$ use $U_i=(H/i(H),1)$.
Since $\Tr_K(1/\beta)=h-1$,
\[
 h\,\tau(U_\sigma U_{\sigma^2})
   =1+\Tr_K(\beta^2/P)=1+C-2(h-1).
\]
This proves integrality and the congruence. At $p\ge5$ dividing
$h$, $N(\beta)\equiv6^6\bmod p$ by \eqref{eq:upper-six-glue},
so its square class $ah$ is locally trivial. At odd valuation
the norm $C$ has square residue by ramification, giving
$\left(\frac{-3}{p}\right)=1$.

For $3\mid h$, $3\nmid a$, the quadratic algebra over $L$ is
unramified or split at three. Dividing $\beta$ by a power of a
uniformizer of $L$ gives a unit whose two residues agree by the
ratio condition. Its relative norm is a square by Hensel lifting,
so $ah$ is a square at three. This forces $9\mid h$, whence
$C\equiv-3\bmod9$. If $a\equiv1\bmod3$ this contradicts even
valuation of norms from the unramified quadratic $\Q_3(\sqrt{-h})$.
For $3\mid a,h$ the relative extension is tamely ramified.
The ratio under its involution $\iota$ has residue
$(-1)^{v_{\mathfrak p}(\beta)}$, so $v_3(ah)$ is even.

Finally suppose $3\mid a$, $3\nmid b$ and $v_2(h)$ even.
Then $h=3^j h'$ with $h'\equiv1\bmod3$ by the prime test above.
Since $-h$ is a norm from the ramified quadratic $F$ at three,
$j$ is odd. For $j\ge3$ the norm $C$ from $\Q_3(\sqrt{-3})$
would give a unit norm $C/3\equiv-1\bmod3$, impossible.
If $j=1$, choose a prime $\mathfrak p$ over the kernel of
$A\to\F_3$ and let $d,w$ be the field and rational rows.
The entries of $(d+\iota d)/2-w$ lie in $\mathfrak p^2$
since they are in the unramified cubic algebra and reduce to zero.
Their squared sum $h+(H+\iota H)/4$ has valuation two,
since $\beta$ reduces to zero. This is again impossible.
\end{proof}

\begin{lemma}\label{lem:upper-six-two}
If $8\mid h$ then $v_2(h)$ is even, $v_2(a)\ne3$, and
if two is inert in $K$, $H/(2h)$ is a dyadic unit of residue one.
If $v_2(a)=3$ and two is inert in $L$, also $v_2(h)\ne1$.
\end{lemma}
\begin{proof}
Suppose $8\mid h$. Then $C\equiv5\bmod8$ in the preceding lemma.
For $h=2^t h'$ with $t$ odd and $h'$ odd, the unit norms from
$\Q_2(\sqrt{-2h'})$ are $1$ or $1+2h'\bmod8$ by the integral
basis, excluding this case. Also $\Tr_K\beta\equiv-36\bmod8$
and $\Tr_K(\beta^{-1})=h-1$ is odd. At inert two, $\beta$
has positive valuation by \eqref{eq:upper-six-glue}.
After removing that power of two the unit has residue one by
the ratio condition, hence even trace. The first trace forces
valuation one.

Now let $v_2(a)=3$, with $m=v_{\mathfrak p}(\beta)$ at each
dyadic prime and $v_{\mathfrak p}(2)=2$.
The determinant identity gives $3m\equiv3+v_2(h)\bmod2$.
For $8\mid h$ the two traces above force $m=2$ by
$\Tr(\mathfrak p^i)\subseteq2^{\lfloor(i+3)/2\rfloor}\Z_2$
locally. This contradicts the parity.
For $v_2(h)=1$, $m$ is even. If two is inert in $L$, the
unit $2^{m/2}/\beta$ has residue one by the ratio condition,
so trace six modulo four by the same trace estimate. Thus
$m=2$ by $\Tr_K(\beta^{-1})=h-1$. It follows that
$v_2[\mathcal O_K:A]=(12-1-9)/2=1$, whereas lying over
$A\to\F_2$ forces residue image $\F_2$ in $\F_8$.
\end{proof}

\begin{lemma}\label{lem:upper-six-inert}
If two is inert in $K$ and $h$ is a square divisible by eight,
then $2h/H\equiv-1\bmod4$ and $v_2(h)=4$.
\end{lemma}
\begin{proof}
Write $w=2h/H=1+2z$ locally by Lemma~\ref{lem:upper-six-two}.
Use $\sigma$ of order three, $\iota$ of order two and
$U_i=(H/i(H),1)$. For all
$i,j$, integrality of the unit coefficient of $(U_i-1)(U_j-1)$
gives, since $16\mid h$,
\[
       \Tr_K\big((iz-z)(jz-z)/w\big)\equiv0\bmod8.
\]
On $\F_8$ the function $\kappa(v)=\operatorname{Tr}_{8/2}(v(\sigma v-v))$
vanishes precisely on $\F_2$, by the two irreducible cubics
$X^3+X+1,X^3+X^2+1$.
With $i=\iota,j=\sigma$ reduction modulo two gives
$\kappa(\operatorname{Tr}_{64/8}\bar z)=0$.
As $\Tr_K z=h-4$ is even, this relative trace is zero.
Write $z=u+2v$ with $u$ in the cubic subfield locally.

In the same congruence replace $w$ by $1+2u$ modulo four,
since $\iota z-z$ is even. The term containing $\sigma u-u$
has zero relative trace. Dividing by four now gives
$\kappa(\operatorname{Tr}_{64/8}\bar v)=0$, so this trace is scalar.
Finally take $i=\sigma,j=\sigma^2$ modulo four.
The cross terms with $v$ vanish after relative trace, giving
$\operatorname{Tr}_{8/2}((\sigma\bar u-\bar u)
(\sigma^2\bar u-\bar u))=\kappa(\bar u)=0$ after division by two.
Hence $w\equiv\pm1\bmod4$. At residue one,
$\Tr_K((w-1)/4)=h/2-2$ is even, so $N(w)\equiv1\bmod8$,
contrary to square class $a\equiv5\bmod8$.

Put $v'=(w+1)/4$, of odd trace $h/2+1$.
Then $d'=\iota v'-v'$ has square in $L$ with odd trace there,
since $d'\equiv\Tr_{K/L}v'\bmod2$. Hence
$\Tr_K((d')^2/w)\equiv-2\Tr_L((d')^2)\equiv2\bmod4$.
Multiplying this trace by $8/h$ gives the integral unit
coefficient of $(U_\iota-1)^2$, proving the valuation.
\end{proof}

\subsubsection*{The signed rational induction label}

Use the signs, $z$, $y_i=i(e(z)/E)$ and $Q=\sum_i y_i$ of
Lemma~\ref{lem:upper-moments}, writing $e$ for the signed dimension
character. Put $\tau=\rho(z)$ for the signed rational character
$\rho$. Then $Q=1-\tau/g$, $\tau\equiv g\bmod2$ by the squared
norm of the row, and
\begin{equation}\label{eq:upper-six-y}
 \sum_i(y_i-q_i)^2/q_i\le6,\qquad
 |Y_I-Q_I|\le\sqrt{6Q_I},\quad
 Q_I=\sum_{i\in I}q_i,\quad Y_I=\sum_{i\in I}y_i ,
\end{equation}
by orthogonality applied to $z-1$.

\begin{lemma}\label{lem:upper-six-tau}
One has $0\le\tau\le2$. An even $g$ has only primes two and
three. If $6\mid g$, then $9f^2\le g(12f-42)$.
\end{lemma}
\begin{proof}
The bounds on $\tau$ follow from $2t-1\le Q\le1$ in
Lemmas~\ref{lem:upper-moments} and~\ref{lem:r23-two-vacuum-moments}.
Let $B$ be the signed rational induction label. For an odd prime $p$
put $U_p=S\Theta^pS$. In the sphericalization $\mathcal S$,
\[
 u_p=2g(U_p)_{1,B}=\sum_{X\in\Irr\mathcal S}\rho(X)\nu_p(X)
   \equiv (2g)^{p-1}\pmod{1-\zeta_p}.
\]
This follows from Lemma~\ref{li:frobenius} at $Y=\mathbf1$,
since $u_p\in\Z[\zeta_p]$ and the residue field at
$1-\zeta_p$ is $\F_p$.

Give each ordinary twist its squared weight in $S B_+$.
These rational weights have sum one and first three moments
\[
             1-6/g,\qquad 1-6\tau/g,\qquad 1-6u_3/g .
\]
For the first use the modular relation with $\Theta^{-1}B_+=B_-$.
For the others $S\Theta^n S$ fixes the signed plus induction sum,
and the six entries from $B_+$ to the other plus labels are $\tau/g$
at two by Lemma~\ref{lem:upper-moments}, and $u_3/g$ at three.
Indeed $U_p$ preserves signed plus and takes signed minus to
ordinary minus, so its plus entries are twice the raw ones.
At three these raw entries coincide by \eqref{eq:insertion}
with insertion $B$, lifting automorphisms of $K$ to fix $\zeta_3$.
An odd prime $p$ occurs in the twist orders on $S B_+$ precisely
when $p\mid g$. One direction follows from Lemma~\ref{li:decomp}
applied to the raw label. If $p$ is missing, replace $p$ by a
full-level unit agreeing on this support. The plus entry and
hence the raw entry are unchanged, giving $u_p=1$ by
\eqref{eq:coprime}, so $p\nmid g$.

For even $g$, $\tau$ is zero or two. At zero the second moment
forces orders one and two. At two use the Galois means $m_j$
of the first three powers of a twist of order $n$. Then
\[
     1-m_2\le3(1-m_1),\qquad
     1-m_3\le(1-m_1)+(1-m_2).
\]
The first improves to $1-m_2\le2(1-m_1)$ if $3\nmid n$,
with equality only at $1,4$. Indeed $m_2=m_1$ at odd $n$,
$m_1=0$ at $4\mid n$, and otherwise $m_2=-m_1$ with
$m_1\le1/2$, or $m_1\le1/4$ away from three.
The second has equality only at $1,2,6$.
For $3\nmid n$ use $m_3=m_1$. At odd multiples of three
$m_1\le1/8$ and $m_3\ge-1/2$ by the formula
$\mu(n)/\varphi(n)$ for $m_1$. At even multiples of three,
$4\mid n$ gives $m_3=0$, and otherwise $m_1+m_2=0$.

If $3\nmid g$, equality in the improved bound proves the claim.
Otherwise $0\le\Re u_3\le3$ by averaging.
The weight on $9\mid n$ is at most $3/g$ by the first inequality,
whose slack is two there. Only these orders can contribute to the
imaginary part of the third moment after averaging with $\zeta_3$
fixed, since otherwise the order of the cube is prime to three.
Thus $|\Im u_3|\le1/2$, giving $u_3\in\Z$ since
$u_3\in\Z[\zeta_3]$. The congruence gives $u_3=0$ or three.
Zero would restrict the orders to $1,3$, giving $\tau=1$.
Three forces equality in the second inequality.
The weights at orders $2,6$ are then $1/g,8/g$ by the first
two moments. The twist-one mass $1-9/g$ includes the ordinary
induction entries $1/f$ six times and $1-6/f$, by $r=g/f$.
This proves the stated inequality.
\end{proof}

\subsubsection*{Joint Fourier estimates and the finite reduction}

Use unnormalized Fourier sums and pair conjugate modes. The frequencies
$k=3,2,1$ have conductors $d=a,b,c$, respectively. We use
$\xi=\exp(\pi i/3)$, with interpolation multiplier $\xi^{kj}$
at coordinate $j$. For odd $d$ let $\lambda_k$ be the phase of
$S\Theta^2S$ relative to $S$ off the dyadic factor.
For $\eta_k(j)=\xi^{-kj}$ this phase is $\lambda_k=\eta_k(2)$,
evaluated at the class of two. Choose the cyclic direction so
that
$\lambda_2=1$ or $\xi^2$, according as two splits in the cubic or
is inert. For odd $a$, $\lambda_3=(a/2)$ in Kronecker notation
and $\lambda_1=\lambda_3/\lambda_2$.
In particular at $(5,7),(5,9),(13,13),(77,7)$ we use
$\lambda_k=\xi^k$.

\begin{lemma}\label{lem:upper-six-support}
The bounds on $\sqrt d\,|\widehat p|,\sqrt d\,|\widehat q|$
are $\sqrt{(2,d)},(2,d)$. For complex $A,B,C$ the modulus of
$\sqrt d(A\widehat p+B\widehat q+C\widehat y)$ is bounded by
\[
 \mathcal H(x,l,z)=\max_{0\le H\le1}
       \big(x\sqrt H+lH+z(1-H)\big),
\]
where
\[
 (x,l,z)=
 \begin{cases}
 (|A|,|B+\lambda_k C|,\max(|B-\lambda_k C|,|C|)),&d\text{ odd},\\
 (\sqrt2|A|,0,2\max(|B|,|C|)),&d\text{ even}.
 \end{cases}
\]
In the positive case we can take $\sqrt d|\widehat p|\le1$.
For $\sqrt d\,|A\widehat p+B\widehat y|$ the bound is
\[
  \begin{cases}
  \max\{|A+\lambda_k B|,|-A/2+\lambda_k B|,|B|\},&d\text{ odd},\\
  \max\{|A|,2|B|\},&d\text{ even}.
  \end{cases}
\]
\end{lemma}
\begin{proof}
The separate estimates follow from Lemma~\ref{lem:common-projection}.
For the joint bound use Lemma~\ref{lem:r23-two-vacuum-layers}
with $H=h$ at odd $d$ and $H=d|\widehat p|^2/2$ at even $d$,
noting that $O_\eta\ge|\widehat p|^2$. The positive estimate is
the homogeneous form of Lemma~\ref{lem:quartic-cross-moments}.
\end{proof}

\begin{proposition}\label{prop:upper-six-sieve}
The remaining possibilities are contained in this table.
An entry in a descent column applies only to $E<D$.
\[
\begin{array}{cc|l|l}
 a&b&\text{positive } f &\text{descent }(f,g)\\ \hline
 5&7&16,\ f\ge121& f=g\ge16\\
 5&9&16& f=g\ge16\\
 8&7&-& (49,49)\\
 13&13&13,16&-\\
 28&7&7&(7,7)\\
 56&7&-&(7,7)\\
 77&7&-&(7,7)
\end{array}
\]
\end{proposition}
\begin{proof}
Here and below the short finite comparisons are given in
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/arithmetic_certificate/upper_sextic.py}{\texttt{upper\_sextic.py}}. The calculations use integers and
fractions, rounding radicals outwards in the sieve at scale $10^{12}$.
For $\mathcal H$ use $x+l$ if $x\ge2(z-l)$, and
$z+x^2/(4(z-l))$ otherwise. This function is nondecreasing
in all three arguments.

If a real vector with trace $w$ has Fourier bounds $x,y,z$ on
modes $3,2,1$, a sum over $j$ positions differs from $jw/6$
by at most $B_j/6$. Directly summing the sixth roots gives
\[
\begin{aligned}
 B_1=B_5&=x+2y+2z,\qquad B_6=0,\\
 B_2=B_4&=\max(2y+2\sqrt3z,\,2(x+y+z),\,4y),\\
 B_3&=\max(3x,\,x+4z,\,x+2\sqrt3y+2z).
\end{aligned}
\]
The three pair terms correspond to distances one, two and three.
Let $B_j(w_\bullet)$ denote the bound for a specified vector.
Start with $q_0\le h_0=1/g$, since
$N(E)$ is a multiple of $g^6$ by \eqref{eq:upper-six-glue}.
Use $k_0=1$ in general, $k_0=2$ in the positive case with $q=p$.
By \eqref{eq:upper-six-y}, on any $j$ positions the $q$-sum
is at least
\[
 m_j=\max\left(
 \frac{jt-B_j(q)}6,\
 \phi_{1+k_0}\left(\frac{j(k_0t+Q)-B_j(k_0q+y)}6\right)\right),
\]
where $\phi_l(v)$ is zero for $v\le0$ and otherwise solves
$l\phi+\sqrt{6\phi}=v$.
For the five positions outside zero take the running maxima of
\[
  0,\qquad \max\big(jm_{j+1}/(j+1),m_{j+1}-h_0\big)
                      \quad(1\le j\le5).
\]
These bound the increasing partial sums below since $q_0$ is
minimal. Sorting successive differences increasingly preserves
the lower bounds in the sense that the new partial sums still
lie below the true partial sums. Denote the resulting list by $L$.
For $N\le N(E)$ reduce $h_0$ to $\min(h_0,1/(N\prod L))$
by majorization, omitting the second term for a zero product.
Reject $h_0<m_1$. Also reject if
\begin{align*}
 A s+t+Q-B_1(Ap+q+y)&>6((A+2)h_0+\sqrt{6h_0}),
       & A&\in\{6/5,3/2,1,0\},
\end{align*}
by $p_0\le q_0$ and \eqref{eq:upper-six-y}.
For the positive case we may instead use
$A s+Q-B_1(Ap+y)>6((A+1)h_0+\sqrt{6h_0})$
at $A=1,2,3,4$.

If $b\ge300$, then $6p_i\ge5/6-1/2-2(1+\sqrt2)/\sqrt{300}>.054$.
Thus $\prod p_i\ge.009^5(5/6-.045)>1/(6\cdot5\cdot300^4)$,
contrary to $N(D)\ge f\Delta$. If $a\ge300$, the bounds
$(2/\sqrt{300},1/\sqrt7,2/\sqrt{300})$ on $q$ give the partial
sum increments $(.012,.080,.133,.180,.285)$ as lower bounds in
the preceding sense from the first terms alone.
Using $N=6\cdot300^3\cdot49$ gives $h_0<.00002$.
For $A=6/5$ the quadratic and primitive mode bounds on
$Ap+q+y$ are at most $3.2/\sqrt{300}$, the cubic one at most
$.841$ since $\lambda_2\ne1$ at $b=7,9,13,19$ and otherwise
$b\ge31$. Thus $A s+t+Q\ge2.5$ violates the displayed test.

The remaining calculation in \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/arithmetic_certificate/upper_sextic.py\#L185}{\texttt{sieve}} proceeds as follows.
\begin{enumerate}
\item Loop over the $3420$ conductor pairs below $300$. For a
single prime-power cubic conductor, two is inert at $b=9$ or
if $2^{(b-1)/3}\ne1\bmod b$ at a prime $b$. For composite
conductors test both cubic phases. One update and the general
test at $s=t=5/6$, $Q=2/3$, $N=6\Delta$ leave $35$ pairs.
\item At each, test $6\le f\le g$ with each parameter truncated
at $256$, meaning the whole tail from that endpoint.
For untruncated entries use the squarefree and local prime tests,
including the norm of $-h$ from $F$ by odd Hilbert symbols.
For even $h$ use only primes two and three by $f\mid g$,
the parity match and Lemma~\ref{lem:upper-six-tau}.
Require $f=g$ for odd $f$ and impose divisibility, parity and
the bound of that lemma when $g$ is untruncated.
For $a=5$, $b=7,9$ impose $f=g$ even on tails.
Indeed three cannot divide $h$ by its local square class.
Thus an even $h$ is a power of four, necessarily sixteen by
Lemma~\ref{lem:upper-six-inert}. Odd $h$ are squares with all
prime divisors at least eleven by the prime tests.
Use $Q\ge1-(2-(g\bmod2))/g$, with $2$ in the numerator for a tail.
Take $N=\operatorname{lcm}(g^6,g\Delta)$, using the maximum
of the two terms on a tail. At $(a,b,g)=(13,13,13)$ take
$N=26^6$, since $N(E)=(13m)^6$ by unramifiedness outside
thirteen and the local unit $E/13$, and
$m^6\equiv6^6\equiv-1\bmod13$.
Use up to six updates.
\item For descent take $s^+=s$ or one on a tail. Define
$M_0=0$, $M_j=\min(s^+,(js^++B_j(p))/6)$.
Sort the positive parts of the five increments in decreasing
order, retaining zeros, to obtain $b_j$. If $L_1>0$, then
\[
        T\le1+\sum_{j=1}^5 b_j/L_j .
\]
Indeed $p_0/q_0\le1$, and $M_j$ bounds the $p$-sum on the
$j$ smallest remaining $q$ positions. Use summation by parts
with these decreasing reciprocal weights. Replacing the ordered
$q$ by $L$ then increases this bound, since
$1/L_j-1/q_j\ge(q_j-L_j)/q_j^2$ in that order and
$b_j/q_j^2$ decrease. Compare with \eqref{eq:upper-six-trace},
giving $T\ge6+f$ at untruncated $f=g$, $T\ge6\lceil g/f\rceil$
at untruncated $f<g$ including a truncated $g$, and $T\ge12$
when both are truncated.
\end{enumerate}
These comparisons give the table.
\end{proof}

\subsubsection*{Excluding descent}

\begin{lemma}\label{lem:upper-six-descent5}
Descent is impossible at $a=5$, $b=7,9$.
\end{lemma}
\begin{proof}
Here $f=g$ and $|N(\alpha-1)|\ge4^6$.
Indeed if $f$ is odd, then the orbit polynomial of $\alpha$
reduces to $(X-1)^6$ at any prime $\ell\mid f$ by the glue.
Thus $\alpha-1\in\ell\mathcal O_K$ since $\ell\ge11$
is unramified. For $f=16$ use $\alpha\equiv1\bmod4$ by
Lemma~\ref{lem:upper-six-inert} in both orders.

For a contradictory upper bound consider
\[
       5q_i+4q_{i+2}+2y_i+3y_{i+2}.
\]
In Lemma~\ref{lem:upper-six-support} set $A=0$,
$B=5+4\lambda_k^2$, $C=2+3\lambda_k^2$.
The unscaled maxima are $14$ at $k=3$ and $2\sqrt7$ at $k=1,2$.
Thus the displayed expression is at least
\[
 (9\cdot15/16+5\cdot14/16-4-18/\sqrt5)/6>.127 .
\]
Every pair at distance two has such an ordering. By
\eqref{eq:upper-six-y} the two $q$'s cannot both be at most
$.0001$. Pairs at odd distance have sum $>.06$ by the ordinary
subset estimate on $q$. The third through sixth smallest entries
are $>.039,.073,.104,.156$ by that same estimate.
Since $N(E)\ge32^6\cdot5^3\cdot7^4$ by the dyadic valuation
in the even case and $g\ge121$ in the odd case, we have
$q_0<.000001$. Applying the displayed inequality again gives
$q_i>.0002$ for $i\ne0$. The five increasing partial sums
thus dominate those of $L=(.0002,.119,.173,.23,.41)$,
using the subset bounds on sets containing zero.

Let $I=\{i:\alpha_i>1\}$, $j=|I|$. For $j>0$,
$0\notin I$ and AM--GM on $p_i-q_i$ gives
\[
 |N(\alpha-1)|\le
 \frac{\big((\min(1,(j+B_j(p))/6)-\sum_{i=1}^jL_i)/j\big)^j}
      {\prod_{i=1}^jL_i}<3200
\]
at all five values of $j$, by the same product majorization.
This is impossible, as is $j=0$.
\end{proof}

\begin{lemma}\label{lem:upper-six-seventh}
All other descent entries and the positive entry $(28,7,7)$
are impossible.
\end{lemma}
\begin{proof}
In these entries $b=7$, $f=g$ is odd, $Q=s=t$.
We use the following coordinate bounds. The symbol $h_0$
denotes an upper bound for $q_0$, obtained by the preceding
updates, with $N=\operatorname{lcm}(f^6,f\Delta)$ for $a=8,77$
and $N=112^6$ for the indicated range at $a=28$.
\[
\begin{array}{cc|c|c}
 a& f & h_0 &\text{upper bounds for }(\alpha_1,\ldots,\alpha_5)\\\hline
8&49&10^{-7}& (5,5,5,20,5)\\
77&7&.00014&(2,2,2,2,2)\\
28,\ N(E)\ge112^6&7&.000002&(36,4,5.5,36,5)
\end{array}
\]
Here is a direct verification, implemented in \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/arithmetic_certificate/upper_sextic.py\#L213}{\texttt{ratios}}.
Apply the joint estimate to
\[
  A p_0+B q_0+C y_0-p_j+R q_j+Y y_j.
\]
For the three Fourier multipliers use
$A-\xi^{kj},B+R\xi^{kj},C+Y\xi^{kj}$.
Subtract $(A+B+C)h_0+C\sqrt{6h_0}$ from the resulting
lower bound to obtain a bound $Z$ for $-p_j+R q_j+Y y_j$.
The following choices give $Z>.004$ in every instance,
and $Z>.189$ when $Y=2$.
\[
\begin{array}{cc|rrrrr}
 a & j&A&B&C&R&Y\\\hline
8&j\ne4&25&25&25&5&0\\
8&4&160&160&160&20&0\\
77&1,\ldots,5&14&16&12&2&0\\
28&1,4&3&4&4&2&2\\
28&2&8&4&4&4&0\\
28&3&3&7&2&5.5&0\\
28&5&10&5&5&5&0
\end{array}
\]
Completing a square gives
\[
   \alpha_j<R+Y+\frac{Y^2}{4Z}\frac{(y_j-q_j)^2}{q_j}.
\]
Thus \eqref{eq:upper-six-y} proves the table, and also
$\alpha_1+\alpha_4<8+6/.189$ for $a=28$.
The first two rows contradict \eqref{eq:upper-six-trace},
which requires $T\ge55,13$ respectively.

It remains to treat $a=28,56$. Put $d=a/4$, $k=d/7$.
Since $H/7$ is a local unit at seven and $H$ has an invariant
ideal, the determinant and unramifiedness away from two and seven give
\[
               N(H)=k^3(14m)^6,\qquad 7\nmid m .
\]
Indeed the dyadic norm exponent is at least $v_2(\Delta)$,
a multiple of three, and has that parity.
Use $m$ for the signed parameter.
Put $b_i=\zeta_7^{2^i}+\zeta_7^{-2^i}$, $i\bmod3$ and
\[
  \beta_i=\sqrt d\left(1-\frac1{2-b_i}\right)
        =\sqrt d\,(1-3b_i-b_{i+1})/7.
\]
The elements $-b_i,\beta_i$ are integral since $2-b_i$ generates
the cubic prime over seven. Their trace Gram matrix has blocks
$14I-4J,2dI$ with $J$ all ones, by $b_i^2=2+b_{i+1}$,
$b_i b_{i+1}=b_i+b_{i+2}$. Its determinant is $\Delta$,
giving an integral basis. A generator cycles the $b_i$ and
cycles and negates the $\beta_i$.
For $X=\sum(-u_i b_i+v_i\beta_i)$ let
$U=\sum u_i\omega^i$, $V=\sum v_i\omega^i$ at a primitive
cube root. The trace is $2\sum u_i$ and the Fourier amplitudes
at frequencies $2,1,3$ are
\[
  2\sqrt7\,|U|,\quad 2\sqrt d\,|V|,\quad 2\sqrt d\,|\sum v_i|.
\]
These follow from the Gram matrix or by summing the translates.

If $m\le6$ take $X=14km/E$, a totally positive integer by the
same local valuations. Its norm is $k^3$, $\sum u_i=6km$ and
the $q$ bounds give $|U|\le km$, $|V|,|\sum v_i|\le m$.
Enumerating these short triples gives only
$k=m=1$, $u=(2,2,2)$, $v=(1,0,0)$ up to cyclic shifts and sign
on $v$. This saturates the even-conductor bounds on $\widehat q$
at both $1$ and $3$, forcing $\widehat p$ to vanish there
by Lemma~\ref{lem:r23-two-vacuum-layers}. This puts $D$ in $L$.

For $m\ge8$, repeating the previous update and test with
$N=k^3\cdot112^6$ eliminates the positive case and $a=56$.
At $a=28$ in descent, the last coordinate bounds give $T<56$.
Take $X=\alpha$ in the same basis. Its norm is an integral sixth
power with sixth root at most $T/6$ by AM--GM.
We have $\sum u_i=T/2$, and positivity gives
$|U|,|V|,|\sum v_i|\le T/(2\sqrt7)$.
As $T\equiv6\bmod14$ by even trace and
\eqref{eq:upper-six-trace}, test $20,34,48$.
Require $v\ne0$ by strict minimality at zero,
$0<\alpha_0<1$, and the five coordinate bounds in either cyclic
direction. This leaves six possibilities including conjugate
positions before the last test. All fail it. If $c',e'$ are the
two smallest values off zero, $q_i<.46$ by $B_1(q)$ implies
\[
         .46c'+(6/7-.460002)e'\le\sum p_i=6/7 .
\]

For reproduction see \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/arithmetic_certificate/upper_sextic.py\#L263}{\texttt{low\_periods}} and
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/arithmetic_certificate/upper_sextic.py\#L271}{\texttt{high\_periods}}. Use
$2|U|^2=\sum_{i<j}(u_i-u_j)^2$ and
$|3u_i-\sum u_j|\le2|U|$, likewise for $v$.
For norm tests on periods of a prime $p$ reduce $\zeta_p$ to ten
modulo $\Phi_p(10)$, using here the cubic conjugates of the
relative norm over $L$. For the real inequalities at $a=28$,
the polynomial $X^3+X^2-2X-1$ puts $10^4 b_i$ within one above
$12469,-4451,-18020$, respectively. Use outward bounds.
\end{proof}

\subsubsection*{The positive cases}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:r15-no-sextic}]
By the preceding lemmas it remains to exclude the positive entries
at $(5,7),(5,9),(13,13)$. Use the positive spherical center, with
$y_i=i(d(\nu_2)/D)$ and $\tau=\rho(\nu_2)$ for the ordinary
rational character. These agree with the signed quantities under
the positive section. All remaining $f$ are prime to three.
Put $W=\Re(S\Theta^3S)_{11}$ at the central tensor unit,
and $\mathcal E=\sum_{j=1}^5y_j^2/p_j$.

\emph{Norm and dimension bounds.}
At $(13,13,13)$ we showed $N(D)=(13m)^6$,
$m^6\equiv-1\bmod13$. In fact $m\ge11$.
In $K=\Q(\zeta_{13})^+$ the six periods
$e_j=\zeta_{13}^{2^j}+\zeta_{13}^{-2^j}$ have trace Gram
matrix $13I-2J$, hence form an integral basis. The totally
positive unit $X=13m/D$ has trace $12m$, so
$X=2m-\sum c_j e_j$ with $\sum c_j=0$.
Parseval and the positive $p$ bound give
$6\Tr(X^2)\le(12m)^2+5\cdot13m^2$,
hence $6\sum c_j^2\le5m^2$ and $|c_j|\le5m/6$.
At $m=2,5,6,7,8$ put the least coefficient first and use
the sum to determine the last. None of the $17293$ vectors
gives $N(X)\equiv1\bmod\Phi_{13}(10)$ (\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/arithmetic_certificate/upper_sextic.py\#L295}{\texttt{thirteen}}).

At $f=16$ the bound is $N(D)\ge32^6\Delta$ by
Lemma~\ref{lem:upper-six-two}, since two is inert, and at
$f\ge121$ in the remaining table it is $N(D)\ge f^6\Delta$
by coprimality. The positive partial-sum and product bounds of
Proposition~\ref{prop:upper-six-sieve} now give $D>5\cdot10^9$
at $a=5,f=16$, $D>4\cdot10^8$ at $a=13,f=13,16$
and $D>10^6 f^2$ at $f\ge121$. In the last case take
the floors at $121$ and retain $(f/121)^6$ in the norm.
The same lower bounds on partial sums hold for larger $f$.
In particular, with $C=2\sqrt f$ in the gap test below,
$C/(\gamma D)^{1/4}$ is bounded by its endpoint estimate.

\emph{A fixed ternary component.}
At $(5,7)$ the quadratic frequency $k=3$ of the induction
vectors is fixed by the ternary local modular factor.
Indeed three is inert in $K$. For $w=3^{v_3(D)}/D$ the norm
has nonsquare residue at three, since its squareclass is $5f$
with $f$ a square. Thus the residue of $w$ is a nonsquare in
$\F_{729}$. Its square is the residue of the simultaneous unit
$\operatorname{Frob}_3(w)/w$. The image of the dimension order
in $\F_{729}$ must contain $\F_9$. Otherwise it lies in
$\F_{27}$, giving $\bar w^{52}=1$ and making $\bar w$ a square
since $52\mid364$. Hence every residue block of the dimension
labels has constant quadratic sign. The rational row splits off
since $3\nmid f$. Applying Lemma~\ref{li:decomp} to these
blocks proves the claim.

\emph{Three operators.}
For vectors $A,B$ and number $J_0\ge0$, use
$A(\lambda)=\sum A_j\lambda^j$ and similarly for $B$.
As in \eqref{eq:upper-five-third} and its proof,
\begin{equation}\label{eq:upper-six-third}
 6(A\cdot p+B\cdot y+J_0 W)\ge
 s(A(1)+J_0)+Q B(1)
          -\frac{M_3}{\sqrt a}-\frac{2M_2}{\sqrt b}
          -\frac{2M_1}{\sqrt c}.
\end{equation}
The constant third mode is $s$ by Lemma~\ref{lem:upper-moments}.
With $\lambda=\xi^k$ the maxima are
\[
 M_k=\max |u r'A(\lambda)+v r'\lambda B(\lambda)+u t'\mu J_0|,
 \quad
 \begin{aligned}
 (u,v)&\in\{(1,1),(-1/2,1),(0,-1),(0,0)\},\\
 (r',t')&\in\{(1,1),(-1/3,1),(0,1)\}.
 \end{aligned}
\]
At $(5,7)$ use $\mu=\lambda^{-1}$ and only $(r',t')=(1,1)$
for $k=3$ by the fixed component. At $(13,13)$ use
$\mu=\lambda^4$. These are the phases at three, since
$3\cdot2=6$ acts trivially on the first field and
$3\equiv2^4\bmod13$ on the second.

At $(5,9)$ take $\mu=-1$ for $k=3$. On the other modes
replace $M_k$ by $\max(3J_0,\max|uA(\lambda)+v\lambda B(\lambda)|)$.
Indeed the ternary character is primitive at nine, so use
the second line of \eqref{eq:three-bound} with $a=J_0,b=0$.

Here are the substitutions in \eqref{eq:upper-six-third}, verified
in \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/arithmetic_certificate/upper_sextic.py\#L336}{\texttt{positive}}. For the $W$ bound take $A=A_0e_0$,
$B=B_0e_0$, $J_0=1$, with $e_i$ coordinate vectors.
Subtract $A_0/D+B_0\sqrt{7/D}$ after division by six.
\[
\begin{array}{cc|cc|cc}
 a&b&A_0&B_0&W>\ (f<121)& W>\ (f\ge121)\\\hline
5&7 &2.358&.626&.1401&.1675\\
5&9 &3.5&1.75&.1675&-\\
13&13&2&1.25&.128&-
\end{array}
\]
At $f=16$, $\tau=0$ gives $W>.152$ in every row.
Also $p_j>.06$ at $a=5$ and $p_j>.055$ at $a=13$ for
$j\ne0$. At odd indices this is the pair estimate.
For $j=2,4$ take $A=2e_0+e_j$, $B=.75e_0$, $J_0=0$.

\emph{The dimension gap.}
As in Lemma~\ref{lem:upper-five-gap} every simple dimension $d$
satisfies $d^3/D-Wd+C\ge0$ with $C=2\sqrt{\max(f,19)}$,
using only unitarity to bound the third-indicator error.
Set $h=\sqrt{\gamma D}$ with $\gamma=1/6$ at $f\ge121$ or $b=9$,
$\gamma=.15$ at the remaining $f=16$, $\tau=0$,
and otherwise $.1395,.126$ at $b=7,13$ respectively.
Substitution of the lower endpoints for $D$ gives
\[
       \sqrt{\gamma/D}+C/\sqrt h<W,\qquad
       \gamma+C/h<W .
\]
Thus the interval $[\sqrt h,h]$ is excluded by convexity.
The simples below it form a proper subcategory since $7h<D$.
By generation all six nonunits have $d_i>h$. This excludes
$\gamma=1/6$. Write $u=\min_{i\ne0} d_i^2/(D-1)$, so
$\gamma<u\le1/6$. In fact $u<.15$ at $f=16$.
Otherwise put $h'=\sqrt{.15(D-1)}$. The six rational entries $r_i$
have squared norm fifteen and odd sum, so
$|\sum r_i(d_i-h')|\ge h'-1$ by orthogonality. As $|r_i|\le3$,
\[
 D\ge1+6(h')^2+2h'(h'-1)/3+(h'-1)^2/15>D .
\]
Thus $\tau=2$ for the remaining $f=16$ and $\tau=1$ for $f=13$.

\emph{The final comparison.}
Write $\eta=D^{-1/2}$, $x_i=\eta d_i$ on the six nonunits and
$\epsilon_i=\nu_2(X_i)$. By orthogonality and Parseval,
\[
 \mathcal E
 =7-\tau^2/f-(\eta+\sum_i\epsilon_i x_i)^2
 \le\frac{Q^2+1/a+2/b+2/c}{6\min_{j\ne0}p_j}.
\]
Here $\sqrt d\,|\widehat y|\le1$ at each odd conductor $d$.
If both signs occur then
$|\eta+\sum\epsilon_i x_i|\le\eta+\sqrt6-2\sqrt\gamma$.
This makes the left side exceed $3.85,3.89,3.72$ at
$(b,f)=(7,16),(13,13),(13,16)$, respectively, while the right
side is less than $3.64,3.75,3.49$. Thus all six signs agree.

In \eqref{eq:upper-six-third} take $J_0=8$,
$A=A_0e_0-z^2$, $B=B_0e_0+2z$ with $z_0=0$, squaring coordinatewise.
Since $y_j^2/p_j\ge2z_j y_j-z_j^2p_j$, we obtain
\[
\begin{array}{cc|rr|c|c}
 b& f & A_0&B_0& (z_1,\ldots,z_5)&\mathcal E+8W>\\\hline
 7&16&18.25&7.25&(1.25,1,1,.4,1)&2.028\\
 13&13&16&11&(2,1,1,1,1)&2.37\\
 13&16&16&11&(2,1,1,1,1)&2.22
\end{array}
\]
At the smallest nonunit dimension the cubic comparison gives
$W\le u+\delta$, with $\delta=.0004$ at $b=7$ and $.0015$
at $b=13$. By concentrating the excess squares in one coordinate,
$\sum x_i\ge\sqrt{1-\eta^2}(5\sqrt u+\sqrt{1-5u})$.
With either common sign this implies
\[
 \mathcal E+8W
 \le 6-\tau^2/f-12u-10\sqrt{u(1-5u)}
          +6\eta^2+5\eta+8\delta .
\]
The right side is convex in $u$. Its endpoint values give
upper bounds $2.026,2.27,2.10$ respectively.
The contradictions finish the proof.
\end{proof}
 \section{The cubic dimension field}\label{sec:primefinite}
\subsection{The cubic dimension orders}
\begin{lemma}\label{lem:cubic-nonunit-minors}
Let $d$ be the degree of the Perron character of a fusion
ring of rank $r>d$. Write $K$ for its field, $A$ for its image order,
$D$ for its codegree and $s=\Tr_K(1/D)$. Then
\[
  (1-s)N_K(D)\ge (r-d)\operatorname{disc}(K)[\mathcal O_K:A]^2.
\]
\end{lemma}
\begin{proof}
In an integral basis of $A$, let the columns $v_i$ be the coordinates
of the simple dimensions and put $P=\sum_i v_i v_i^{\top}$.
Orthogonality of the distinct conjugate linear characters gives
$P^{-1}$ as the matrix of $\Tr_K(xy/D)$. This follows after multiplying the column matrix by the matrix of all
embeddings and using orthogonality of the resulting rows.
Thus $\det P=N_K(D)/\operatorname{disc}(A)$ and
$v_0^{\top} P^{-1}v_0=s$ for the unit column. The matrix determinant
lemma gives $\det(P-v_0v_0^{\top})=(1-s)\det P>0$ since the remaining
characters have positive reciprocal mass. Fix a basis minor of the
$r-1$ nonunit columns. Every other column is nonzero by Perron
positivity, so it replaces some column of that minor by a nonzero
minor. These are distinct. Cauchy--Binet gives at least
$1+(r-1-d)=r-d$ nonzero integer squares. Equality holds for a
pointed cyclic ring in degree $d=1$, so the universal factor $r-d$
is optimal.
\end{proof}

\begin{theorem}\label{thm:r10-cubic-positive}\label{thm:r9-nineteen-rational}
For a complex fusion category of rank seven with cubic Perron
field the two quotient orders are commutative. If the four
complementary signed codegrees are rational, the category has a
pseudo-unitary Galois conjugate.
At cubic conductors $c\ge19$ all four complementary codegrees in
each quotient are rational. A rank-seven category without a
pseudo-unitary Galois conjugate in cubic degree must have
$c=7,9,13$. Its signed character algebra is $K\times K\times\Q$,
with intrinsic codegree $E$, irrational complementary codegree $H$
and singleton $f\ge4$.
\end{theorem}
\begin{proof}
Here $D$ generates the Perron field. Otherwise $D$ would be
rational, so all $d_X^2$ would be integers by weak integrality
\cite[Proposition~8.27]{ENO}. Then $d_X$ in a cubic field would be
rational for every $X$. Put $p=1/D$, $q=1/E$, $s=\Tr p$, $t=\Tr q$
in the cyclic cubic field $K=\Q(D)$ of conductor $c$. The universal grading is trivial
by Theorem~\ref{thm:graded7}. Thus both dimension characters have
field $K$ and all codegrees lie in it by Lemma~\ref{lem:common-fields}.
Let $W_h$ be the induction labels of the three signed dimension
characters.
If the signed algebra had a matrix block, its module degrees would
be $1,1,1,2$. Let $B$ denote the induction label for the matrix block.
Its codegree $g$ is integral by uniqueness. On forgetting each of
the three $W_h$ its central character takes value $g/h(g)=1$, by Lemma~\ref{lem:common-induction}.
Thus $2gS_{B,W_h}=1$. The signed multiplicity-weighted row sum
$\sum_A 2S_{B,A}n_A=2$ is the signed unit coefficient of $FB$,
since $FB$ contains $1$ twice and no sign object. It gives
$2gS_{BB}=g-3/2$. The left side is the scalar by which $FB$ acts
on the matrix block and is an algebraic integer, a contradiction.

\emph{Rational signed complements.}
Put $\alpha=E/D$, a totally positive integral $d$-number.
If all complementary signed codegrees are rational,
Lemma~\ref{lem:quadraticrationaldescent} provides a pseudo-unitary conjugate.
Thus the signed dimension character has a translate of codegree $D$.

Choosing lifts on which this translate takes positive values
identifies the signed and ordinary orders, including their
distinguished character orbits, by Lemma~\ref{lem:common-fields}.
In particular the ordinary order is then commutative and the
ordinary complementary codegrees are rational too.

\emph{An irrational complementary signed codegree $H$.}
This profile uses three rows, each with character field $K$, leaving
a rational singleton of codegree $f$. All simples are self-dual
since the signed fields are real and duality on lifts projects to
duality on simple labels. Hence the ordinary order is commutative
by the duality anti-involution. Write $h=1/H$, $w=\Tr h$. We have
\begin{equation}\label{eq:r23-cubic-signed}
 t+w=1-1/f,\qquad P(q)+P(h)\le1/c,\qquad P(p)\le1/c,\qquad
 P(x)=\tfrac12(3\Tr(x^2)-(\Tr x)^2).
\end{equation}
These are the based trace and simultaneous Fourier bounds of
Lemma~\ref{lem:common-projection} since $c$ is odd. By induction
$D,H,f\mid E$. The discriminant identity gives $fN_K(E)N_K(H)$
square, and $c^2\mid N_K(E)$ by Lemma~\ref{lem:projectedorder}.
Here and in Theorem~\ref{thm:primefinite} take norms from $K$,
including $N_K(E)=E^3$ if $E$ is rational.

\emph{The singleton.} Let $A$ be its central induction label,
$\rho$ the rational character and $b_Y=2fS_{A,Y}=\rho(FY)$.
Here $F$ forgets the half-braiding. In each sector the seven
induction entries of this integer row sum to $f$ by the unit
coefficient of $FA$. Their squared sum is at most $f^2$ by
the half-norm from orthogonality of $A,JA$ and the disjoint
$J$-translates. The entries on the signed dimension orbit are
one by simultaneous induction. On each other orbit they are
constant by reciprocity and rationality. In particular on the
ordinary Perron orbit the common entry $u=f\FPdim(FA)/D$
is positive. If $k$ is the entry on the signed $H$-orbit,
$a=b_A$ and $M$ the ordinary induction squared sum, then
\begin{equation}\label{eq:r23-cubic-saturation}
 a=f-3-3k,\qquad 3+3k^2+a^2\le f^2,\qquad 2M\le f^2+fa .
\end{equation}
Indeed in $(STS)_{A,A}=S_{A,A}$ the signed terms cancel in
$J$-pairs with opposite twists, and the ordinary induction pairs
have twist one and mass $M/(2f^2)$ out of $1/2$.
For $f=2$ these inequalities require $k=0$, $a=-1$ and $M\le1$,
impossible. Now Theorem~\ref{thm:r15-cubic-three-exclusion}
excludes three since $K$ is cubic. Thus $f\ge4$.

\emph{A uniform cubic gap.} The following argument applies in
both quotients, including when the complementary codegrees
are rational.
For any irrational codegree $J_0$ let $L$ be its least positive
rational integer multiple and set $Z=L/J_0$. The positive integral
$d$-number $Z$ has cubefree norm since its ideal is invariant
and it has no rational prime factor. If $A,B,C$ are its three
symmetric functions then $C\mid A^3$, $C^2\mid B^3$, hence
$C\mid A^2,B$. With one exception we claim
\[
          P(Z)=A^2-3B\ \ge\ A^2/4.
\]
Indeed if $m=4B-A^2>0$, Schur's inequality
gives $Am\le9C$. As $C\mid m$, we have $4\le A\le9$.
For $27C<A^3$, $3B<A^2$ the two possibilities by substitution
are $(7,14,7)$ and $(9,21,3)$ of discriminants $49$ and $-108$.
Only the former works. It requires conductor seven and $7\mid L$,
so $\Tr(1/J_0)=1/n$ and $P(1/J_0)=1/(7n^2)$ with $n=L/7\ge2$.
In particular $s,w\le2/\sqrt c$ in every case.

If $E$ is irrational and $c\ne7$, \eqref{eq:r23-cubic-signed}
now gives $9/16\le(1-1/f)^2\le8/c$. If $E$ is rational, $c^2\mid E^3$
gives $c\mid E$ since a cyclic cubic conductor is a squarefree
product of primes $1\bmod3$ times $1$ or $9$. Thus
$3/4-3/c\le w\le2/\sqrt c$. Either bound gives $c<19$.
\end{proof}

\begin{proposition}\label{prop:r9-cubic-signed-commutative}\label{prop:cubicmatrixnonspherical}
Every complex rank-seven fusion category of cubic Perron field
has commutative ordinary and signed orders. For a noncommutative
rank-seven categorifiable fusion ring the Perron character field has degree
at most two.
\end{proposition}
\begin{proof}
The first assertion was proved above. A noncommutative ring of
rank seven has just three linear characters, hence the degree
is at most three. The first assertion excludes degree three
for categorifiable rings.
\end{proof}

\begin{theorem}\label{thm:primefinite}
For cubic Perron field $K$ the norms $N_K(D),N_K(E)$
are at least $5c^2$.
Any irrational complementary codegree, ordinary or signed, has
norm at least $4c^2$. Each of these norms is divisible by $c^2$.
With all four ordinary complementary codegrees rational one has $s\ge3/20$.
\end{theorem}
\begin{proof}
For the two dimension characters apply Lemmas~\ref{lem:projectedorder}
and~\ref{lem:kernelcount}. The distinct-minor argument works for both
since none of their entries is zero. For an irrational complementary
codegree the corresponding character field is again $K$. Apply the
minor argument to the primitive orthogonal complement of its kernel.
This lattice has rank three and no coordinate vector, being orthogonal
to the dimension row. Its Gram determinant equals that of the kernel
since the primitive maximal exterior products are Hodge dual up to
sign. This proves the claimed bounds.

In the rational case put $v=1-s$. Lemma~\ref{lem:ordinarymass}
gives $v\le t_0=\sum_j w_j\le6/7$ and
$\sum_j(w_j-t_0/4)^2\le t_0(6-7t_0)/12$.
If $v>17/20$, then $0\le w_j-1/f_j<1/140$ and
$|w_j-t_0/4|<3/50$ for each $j$. Thus $f_j=4,5,6$. The sum
of these four reciprocals has denominator dividing $60$, which
excludes $17/20<v\le6/7$.
\end{proof}
 \subsection{Common cubic parameters and integral traces}
\label{sec:r23-cubic-shapes}
We prepare the arithmetic for both signed and positive descent.
Throughout this subsection $c=7,9,13,19$.

\paragraph{A common parametrization.}
Let $m=-1,0,1,2$ for the four fields in order, $r$ the positive
root of $X^3-mX^2-(m+3)X-1$, and $\sigma r=-(1+r)/r$.
By the rational-root test the polynomial is irreducible. Its
discriminant is $c^2$, so it generates the required cyclic cubic
field and $1,r,r^2$ is an integral basis. Indeed the prime conductors
are minimal, and a cyclic cubic field ramified only
at three must have conductor nine. Write $p$ for the unique ramified prime, and put
$U=r^2$, $V=\sigma U$. These generate the totally positive units.
Indeed the units $r,\sigma r$ have independent logarithm vectors
and, with $-1$, give all signatures. To check generation of the
full unit group, reduce any unit into the centered parallelogram
of these two vectors. Its squared trace norm is at most
\[
          (r+1)+(r+1)^2/r+r(r+1)<32
\]
by the three root formulas and $1<r<4$.
In the basis $1,r,\sigma r$ we have
\[
 3\Tr((i+jr+k\sigma r)^2)
 =(3i+m(j+k))^2+2c(j^2-jk+k^2).
\]
This bounds $|j|,|k|\le2$, $|i|\le5$. Each unit in the resulting
box of squared trace norm at most $31$ is equal to
$\pm r^a(\sigma r)^b$ with $|a|,|b|\le6$, checked by substitution.

Put $\pi_0=1$. For $c\ne9$ take $\pi_1=r^2+r+1$ and
$\pi_2=\pi_1^2/U$; at nine take $\pi_1=2+r$ and
$\pi_2=\pi_1^2/V$. These are totally positive,
$N_K(\pi_j)=p^j$, and
\[
  \pi_j^3/p^j=U^{a_j}V^{b_j},\qquad
 (a_0,b_0)=(0,0),\quad (a_1,b_1)=(2,1),\quad (a_2,b_2)=(1,2)
\]
with the last two pairs interchanged at nine.

Take an irrational totally positive integral $d$-number $J_0$,
and write $L$ for its least positive integer multiple. As in
the gap proof $Z=L/J_0$ has cubefree norm. Only $p$ ramifies.
The invariant ideal of $Z$ therefore gives
\[
     J_0=L/Z,\qquad Z=\pi_j U^i V^k,\qquad C=N(Z)=p^j,\qquad
     \delta=p^{[j>0]}\mid L .
\]
The largest integer dividing $J_0$ is $L/\delta$.
Conversely every primitive irrational totally positive integral
$d$-number has the displayed form of $Z$. Here primitive means
having no rational prime divisor. Write
\[
 g=Z^3/C=U^xV^y,\qquad (x,y)=(3i+a_j,3k+b_j).
\]
Conjugation sends $(x,y)$ to $(-y,x-y)$. We take the unique
conjugate with $x>0$ and $y\ge0$, so $i,k\ge0$.

For any such primitive element $Z$ write $A_Z,B_Z,C_Z$ for its
three symmetric functions, abbreviating them by $A,B,C$. Enumeration subject to $A_Z<2^d$ is elementary.
In the four fields $U^4>2^\alpha$ and $V^4>2^\beta$ for the respective
pairs $(2,6),(7,4),(11,3),(14,2)$, by locating $100r$ in the
consecutive integer intervals starting at $124,187,265,350$.
Also $\pi_j\ge1$ in this embedding. Thus we need only the triangle
$\alpha i+\beta k<4d$ and the three choices of $j$.

\paragraph{Three integral traces.}
In either quotient, suppose the irrational codegrees form one
or two cubic orbits and all other codegrees are rational. For each
orbit write $J_0=L/Z$ as above. The sum of the vectors $G(Z)/L$
over the orbits belongs to $\Z^3$, where
\[
 G(Z)=\frac1C
 \left(B^2-3AC,\ A^2B-9AC,\ \Tr((Z')^3 Z'')-AC\right),
 \qquad Z'=\sigma Z,\quad Z''=\sigma^2 Z .
\]
Indeed take the two simultaneous induction units of
Lemma~\ref{lem:common-induction} for $\sigma,\sigma^2$ and subtract one
from each. Both differences vanish on all rational-codegree
rows. Take the based traces of their product, the square of
their sum and the first square. The contribution of the chosen
orbit to the first is
$\Tr((Z'-Z)(Z''-Z)/Z)/L$, and expansion gives the three
coordinates. Each $G(Z)$ is integral since $Z'/Z,Z''/Z$ are
algebraic units. The orbits may be cyclically ordered independently.

Write $g_Z$ for the gcd of its entries. With a single irrational
orbit $L\mid g_Z$. With two, write the codegrees as $L/Z,M/W$
and suppose $M\mid L$. Then for $b=L/M$,
\begin{equation}\label{eq:r23-cubic-three-traces}
   L\mid G(Z)+bG(W)\ \text{entrywise},\qquad b\mid g_Z .
\end{equation}

\paragraph{A bounded companion.}
For later use in both calculations consider a complementary
irrational cubic codegree $H=M/W$ in conductor $7,9,13$, assuming
all its conjugates are below $K_0=10100$.
Write $R,S,T_0$ for the symmetric functions of $W$. We have
$M<K_0T_0^{1/3}<2^{16}$ and $R<M$. Enumerate $W$ with $d=16$
and each such $M$ divisible by $p^{[T_0>1]}$. Require
\[
  N_H=M^3/T_0\ge4c^2,\qquad c^2\mid N_H,\qquad
                       c(R^2-3S)\le M^2,
\]
by Theorem~\ref{thm:primefinite} and Lemma~\ref{lem:common-projection}. Require all $H_i<K_0$ by positivity
of the three symmetric functions of the real numbers $K_0-H_i$.
Here $\Tr H=MS/T_0$, so $M<3K_0T_0/S$ can be imposed first.
For the positive case we record also the unramified primes $q\equiv1\bmod3$ dividing
$\gcd(M,R,S)$, needed below. Exact enumeration gives
\[
\begin{array}{c|rrl}
 c & (W,M)&\max M & q\\\hline
 7 &5282&18571&13\\
 9 &3237&7803&7\\
 13&1147&12168&\text{none}.
\end{array}
\]
 \subsection{Signed cubic descent}

Use the notation $D,E,H,f$ and $s,t,w$ of
Theorem~\ref{thm:r10-cubic-positive} for a failure of descent.
Transport the category to maximize $E$. Then $\alpha=E/D<1$
has its strict minimum at this embedding, by
Lemma~\ref{lem:common-fields} and prime degree.
All finite tests in this subsection are reproduced by
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/cubic_certificate/cubic_r23_descent.py}{\texttt{cubic\_r23\_descent.py}}, using the common parameters of
Section~\ref{sec:r23-cubic-shapes}.

\begin{lemma}\label{thm:r8-cubic-intrinsic}\label{thm:cubic-rational-E}
The intrinsic global dimension generates the cubic field.
\end{lemma}
\begin{proof}
A pseudo-unitary conjugate already implies this. Suppose $E$ is
rational. We bound it using Lemma~\ref{lem:upper-moments}
with $k=3,m=4$. There $M_0\le12/7$, so the signed second-indicator
trace satisfies $Q\ge1-4(1-t)+(7/2)(1-t)^2$. On the other hand
$Q\le t+\sqrt{6t(1-t)}$ by pairing the indicator vector with
the sum of the three signed dimension rows divided by $E$,
of squared length $t$ and unit entry $t$. Thus
\[
              \tfrac12-4t+\tfrac72t^2\le\sqrt{6t(1-t)}.
\]
This fails at $t=3/113$ by squaring, and hence at every smaller
positive $t$. Therefore $E\le112$.

Use multiples $E$ of $c$ up to $112$, $H=M/W$ with $M\mid E$,
$A_W<M$ and $M\mid g_W$ by the single-orbit trace test. Use
$d=7$ for the enumeration of $W$. Require $\delta_W\mid M$,
$N(H)=M^3/C_W\ge4c^2$ divisible by $c^2$, $cP(W)\le M^2$,
\[
            E/f=E-3-(E/M)A_W,\qquad f\mid E,\quad
            f\ge3,\quad fE^3N(H)\ \text{square}.
\]
The only possibilities $(c,E,W,M,f)$ are
$(7,35,r^2,7,5)$ and $(9,36,r^2,9,4)$.
In each case $N(H)$ is odd, so the three $H$-codegrees occur also
in the ordinary quotient by Theorem~\ref{li:transfer}.
They use the entire Fourier bound $P(1/H)=1/c$, so they are
precisely the Perron triple. But $(1-w)N(H)=98,243$, respectively,
both below $4c^2$, contradicting Lemma~\ref{lem:cubic-nonunit-minors}.
\end{proof}

\begin{lemma}\label{lem:r23-cubic-small-signed}
A failure of descent requires $c=7,9$ and $f\ge7$.
\end{lemma}
\begin{proof}
At $c=13$ we have $(1-1/f)^2\le8/13$, giving $f=4$.
At $7,9$ both two and five are inert, so $f=5,6$ are impossible.
Indeed a rational branch of valuation one needs a totally ramified
partner by Lemma~\ref{li:conductor}. Two is inert also at thirteen.

Use the row $b_Y=2fS_{A,Y}$ of \eqref{eq:r23-cubic-saturation}.
At $f=4$ we have $(k,a)=(1,-2)$ or $(0,1)$ and $M\le10$,
forcing three ones on the ordinary Perron orbit. In particular
$4\mid D$ since $\FPdim(FA)=D/4$.
\emph{The four-row with $a=-2$.}
Now $M\le4$. Besides the three Perron ones there is a single
one at a rational ordinary label of codegree $g$, by the sum
and Galois invariance. Equality in \eqref{eq:r23-cubic-saturation}
forces every other ordinary twist on the support outside these
four pairs to equal $-1$. On the ordinary labels the scalar
product of the columns of $A$ and the vacuum is zero by
orthogonality to the vacuum and $J$. Its first twisted moment
is $1/8$ by $STS$, since the signed terms cancel in $J$-pairs.
Thus $1/8=2(s+1/g)/8$. Hence the last three ordinary rows have
reciprocal sum $1/2$ and zero entries against $A$.

On the signed side $FA$ has coordinates $(E/4,H/4,-2)$.
Both cubic projections have scalar dyadic residue. Indeed the
rational branch must share its local factor with a cubic branch,
as its idempotent has unit coefficient $1/4$. A projection
with residue $\F_8$ would thus be alone and maximal by Nakayama,
requiring a dyadic-unit codegree by unramified trace duality.
Yet $4$ divides both $E,H$. For $(x,y,z)$ in the signed order
the unit coefficient after multiplication by $FA$ gives
$\Tr(x)+\Tr(y)\equiv 2z\bmod4$. The cubic traces reduce to
their scalar residues, so these coincide, and hence agree with
the rational residue. All residue characters arise from the
normalization and the ordinary order has the same reduction.

Every ordinary row therefore reduces to the support of the
signed four-row, which has four nonzero entries $\pm1$.
By self-duality each ordinary codegree is a sum of squares and
vanishes in residue. At unramified dyadic places it is divisible
by four, by writing the four entries as $1+2b$.
If the remaining three codegrees form an irrational cubic orbit
of representative $G$, its field is $K$, so $e=v_2(G)\ge2$.
All simultaneous units $G/\sigma G$ reduce to one, making
$2^e/G$ reduce to one by Frobenius invariance. Its trace is odd,
impossible since $\Tr(1/G)=1/2$.

The triples of even integers of reciprocal sum $1/2$ are
$(4,6,12),(4,8,8),(6,6,6)$. In either of the first two the
residual four-row is rational. Its integer row $8S_{B,Y}$ on
signed induction is constant on each cubic orbit and zero at
$A$, so its sum cannot be four. In the last case either one
six-row is rational or the three form a cubic orbit with
abelian character field by cyclotomicity. This field too is
unramified at two since dyadic inertia is a $2$-group.
The divisibility by four excludes both cases.

\emph{The four-row with $a=1$.}
Here $FA$ has signed coordinates $(E/4,0,1)$.
The rational branch must share a local factor at two, necessarily
with the $E$-branch by these coordinates. Thus $E/4$ reduces
to one, and $v_2(E)=v_2(D)=2$ since $4\mid D\mid E$.
The isolated $H$-branch has unit codegree. Indeed with full
residue use unramified trace duality as above. With scalar
residue the simultaneous units give
$v_2(\Tr(1/H))=-v_2(H)$ as for $G$, and this mass is locally
integral by isolation.

The three $H$-labels therefore occur also in the ordinary
quotient by Theorem~\ref{li:transfer}, giving
$s+w<1$, or $s-t<1/4$. Evaluating the ordinary Perron
induction column on the signed branches $E$ and $f$ that share
a residue gives $\alpha\equiv1\bmod2$ by inertness.

Let $q_m$ be the middle coordinate of $q$. If $q_m\le1/24$,
then $\sqrt{P(q)}\ge t-3q_m$ by projection onto the largest
coordinate, so
\[
 w-\sqrt{P(h)}\ge\tfrac34-\sqrt{2/7}-\tfrac18>9/100.
\]
Hence the middle $h_i$ exceeds $3/100$. At the three isolated
$H$-rows Lemma~\ref{li:indicators}
gives $\Tr((\sigma h)^2/h)<7$ with $\sigma$ inverse Frobenius.
It takes the smallest coordinate to at least the middle one,
so all $H_i<7(100/3)^2<10100$.

In the companion list of Section~\ref{sec:r23-cubic-shapes}
take odd $M$, $t=3/4-w>0$, $R^2=1/c-P(h)>0$ and the last
trace bound in either orientation. The $2329,1469,497$
entries at $c=7,9,13$ all have
\[
 t\ge1/4,\qquad 3q_m\ge t-R\ge
 \begin{cases}1/28&c=7,\\1/8&c=9,13.\end{cases}
\]
The resulting bounds on $q_m$ hold also when $q_m>1/24$.
Since $\alpha_0<1$ is at the minimum of $q$, we have
$\Tr\alpha<1+s/q_m\le1+2/(q_m\sqrt c)$. Thus
$\Tr\alpha\le64$ at seven and $\le16$ elsewhere.
List the irrational totally positive integral $d$-numbers
congruent to one modulo two in this range by taking multiples
of the primitive elements in Section~\ref{sec:r23-cubic-shapes}.
There are five at seven and none elsewhere. For each,
$\Tr\alpha\ge19$ and $N(2\alpha-3)<0$. Thus only
$\alpha_0$ is below $3/2$. In $s-3t/2=\sum_i(\alpha_i-3/2)q_i$
the sole negative coefficient multiplies the smallest $q_i$.
Replacing all three $q_i$ by the middle value $q_m$ therefore
gives a lower bound. Hence
\[
 s-t\ge t/2+(\Tr\alpha-9/2)q_m>1/4
\]
both for $q_m>1/24$ and for $t\ge1/4,\ q_m\ge1/84$.
This finishes the small singletons.
\end{proof}

\subsection{Pairing the two signed cubic rows}
\begin{theorem}\label{thm:r13-cubic-pairing}
Suppose the signed spectrum consists of two cubic orbits in the same
cyclic field $K$ and a singleton of codegree $f$. Write $E$ for the
intrinsic codegree, $H$ for a codegree on the other orbit,
and $D$ for the ordinary Perron codegree. Suppose
$\alpha=E/D$ is nonrational, with minimal polynomial $P_\alpha$.
Put $m=N_{K/\Q}(E/H)$ and $r_\alpha=\sqrt{\operatorname{disc}(P_\alpha)}$.
Then $m,r_\alpha$ are positive integers and
\[
       f\mid r_\alpha^2,\qquad m\mid r_\alpha^3,\qquad
                 E\mid r_\alpha^2(m+1)\quad\text{in }\mathcal O_K.
\]
More precisely, fix a rational prime $p$ and embed $K$ in its
completion at a prime over $p$. Write $v$ for the integral valuation,
$d=\min_{i\ne j}v(\alpha_i-\alpha_j)$ for the three conjugates,
and $e=v(E)$, $h=v(H)$. Then
\begin{equation}\label{eq:r13-cubic-pairing}
 v(f)\le6d,\qquad e-h\le3d,\qquad e\le 6d+v(m+1).
\end{equation}
\end{theorem}
\begin{proof}
All conjugates of $E$ have the same valuation, as do those of $H$,
by the $d$-number property. The known divisibilities $f,H\mid E$
give $e\ge v(f),h$ and $m\in\Z$. The cyclic Galois group
fixes the Vandermonde product, giving $r_\alpha\in\Z$. Extend the signed order to the valuation ring $V$
of the completion. Index its seven evaluations by
$X_1,X_2,X_3,Y_1,Y_2,Y_3,Z$, with respective trace weights
$1/E_i,1/H_i,1/f$. Its based trace takes values in $V$.
By Lemma~\ref{lem:common-induction}, the integral normalized columns
$U_{\sigma^j}^{-1}V_{\sigma^j}$ have on the three $X$'s the cyclic
translates of $(\alpha_1,\alpha_2,\alpha_3)$ and all have the same
value on $Z$. Call two evaluations close if they agree modulo
$\pi^{d+1}$ on the extended order, where $\pi$ is a uniformizer.
The four points $X_1,X_2,X_3,Z$ are pairwise nonclose. Indeed, the
three translates realize every edge of the triangle on two chosen
$X$'s. If all three conjugates agreed with the singleton value modulo
$\pi^{d+1}$, they would all agree with each other.

For nonclose points $A,B$ there is an element vanishing at $B$ whose
value at $A$ has valuation at most $d$: subtract its value at $B$
from an element separating them. At least one of the four points
$X_1,X_2,X_3,Z$ has no close $Y$, since closeness is an equivalence
relation. Isolate that point by the product of six such elements.
The valuation there is at most $6d$ and the integral trace forces
$v(f)\le6d$. To compare $e,h$, isolate one $X_i$ from the other two
$X$'s and $Z$ by three factors. All $Y$-contributions to its trace
have valuation at least $-h$, so $e-h\le3d$.

Assume now $e>6d$. Each $X_i$ must have a close $Y$, since
otherwise the same six-factor argument gives $e\le6d$. These
three pairs use all the $Y$'s. For a pair $(X_i,Y_j)$ choose five
factors $g_k$ vanishing at the other five points, with
$c_k=v(g_k(X_i))\le d$. Let $g=\prod g_k$, $x=g(X_i)$, $y=g(Y_j)$,
$c=\sum c_k\le5d$. For any integral element $a$, the trace of
$g(a-a(Y_j))$ gives $v(a(X_i)-a(Y_j))\ge e-c$.
In particular $g_k(Y_j)/g_k(X_i)\equiv1\bmod\pi^{e-c-d}$
for every $k$. Multiplication gives the same congruence for $y/x$.
The trace of $g$ gives $1+(E_i/H_j)y/x\equiv0\bmod\pi^{e-c}$.
Thus $E_i/H_j\equiv-1\bmod\pi^{e-6d}$. Multiplying over the
three pairs gives $m\equiv-1\bmod\pi^{e-6d}$. This proves
\eqref{eq:r13-cubic-pairing}. Finally $v(r_\alpha)\ge3d$ by the
Vandermonde formula, and $v(m)=3(e-h)$. The asserted global
divisibilities follow prime by prime.
\end{proof}

\begin{lilemma}[A cubic trace comparison, {\cite[proof of Proposition~5.19]{LI}}]
\label{li:minima}
In a totally real cyclic cubic field let $\alpha,Z$ be
irrational elements having their least values at the same
embedding. Then $\Tr(\alpha Z)>\Tr(\alpha\,\sigma Z)$
for at least one nonidentity automorphism $\sigma$. More
precisely, order the embeddings so that $Z_0<Z_1<Z_2$ and
take $(\sigma Z)_i=Z_{i-1}$, with indices modulo three. Then
\[
 \Tr(\alpha Z)-\Tr(\alpha\,\sigma Z)
       =\sum_{i=1}^2(Z_i-Z_{i-1})(\alpha_i-\alpha_0)>0 .
\]
\end{lilemma}

\begin{theorem}\label{thm:r14-spherical-cubic-positive}
Every rank-seven complex fusion category with cubic Perron
field has a pseudo-unitary Galois conjugate.
\end{theorem}
\begin{proof}
Assume otherwise. By Lemma~\ref{lem:r23-cubic-small-signed}
we have $c=7,9$ and $f\ge7$. Put $q_m$ for the middle $q_i$.
If $P(h)\ge w^2/4$ then
\[
 \tfrac67-3q_m\le w+\max q_i-q_m
        \le 2\sqrt{P(h)}+\sqrt{P(q)}\le\sqrt{5/c}.
\]
In the exceptional case $c=7$, $w\le1/2$ and
$w+\sqrt{P(q)}\le w+\sqrt{(1-w^2)/7}\le1/2+\sqrt{3/28}$.
Thus in both cases $q_m$ has a positive lower bound. As
$\Tr\alpha<1+s/q_m$ and $s\le2/\sqrt c$, this gives
\[
      \Tr\alpha\le190\quad(c=7),\qquad
      \Tr\alpha\le19\quad(c=9).
\]

Write $E=L/Z$, $H=M/W$ as in Section~\ref{sec:r23-cubic-shapes}.
List all $\alpha$ of these trace bounds up to conjugacy by
taking positive integer multiples of the primitive elements.
For each compute $r_\alpha$ as above. Then
\[
 b=L/M\in\Z,\quad m=b^3C_W/C_Z\mid r_\alpha^3,\quad
 b\mid r_\alpha,\quad L\mid r_\alpha^2(m+1).
\]
Indeed $H\mid E$ and $C_Z$ is cubefree. Thus both $L,M$ are
below $2^d$ if $2^d>r_{\max}^2(1+r_{\max}^3)$.
List all primitive $Z,W$ with trace below $2^d$, using the least
such $d$. The trace divisibilities
\eqref{eq:r23-cubic-three-traces} make this small search
independent of the size of the codegrees.

Explicitly, take each $b$ dividing $g_Z$ and at least one
$r_\alpha$. Set $X=A_Z+bA_W=(1-1/f)L$ and
$P_0=P(Z)+b^2P(W)$. Retain triples $(Z,W,b)$ satisfying
\[
 X<2^d,\qquad 36c P_0\le49X^2,\qquad
                  \gcd(G(Z)+bG(W))>X ,
\]
where the gcd is of the three entries. To shorten the pairing
loop, for $\kappa_Z=P(Z)/A_Z^2$ and similarly $\kappa_W$,
Cauchy--Schwarz gives
$36c/49\le1/\kappa_Z+1/\kappa_W$. If both are at least $1/4$,
each is therefore at most $49/(36c-196)$.

For the remaining triples use $m\in\Z$, take $f\ge7$ among
divisors of $r_\alpha^2$, and set $L=fX/(f-1)$, $M=L/b$.
Require $\delta_Z f\mid L$, $\delta_W\mid M$, all the
divisibilities above for the same $\alpha$,
\eqref{eq:r23-cubic-three-traces}, $cP_0\le L^2$ and the norm
and square tests of Theorem~\ref{thm:primefinite} and
\eqref{eq:r23-cubic-signed} with the discriminant identity above.
The counts are
\[
\begin{array}{c|rrrrrr}
 c&\#\alpha&r_{\max}&d&\# Z&\text{triples}&\text{spectra}\\\hline
 7&282&624169&97&9485&55&4\\
 9&14&477&45&1257&7&0 .
\end{array}
\]
The four spectra also occur in the positive calculation below.

For each spectrum test all three conjugates of each admissible
$\alpha$. Require $cP(\alpha Z)\le L^2$ and
$\Tr(\alpha Z)>\Tr(\alpha\,\sigma Z)$ for at least one
nonidentity $\sigma$ by Lemma~\ref{li:minima}. Indeed $E$
is irrational by Lemma~\ref{thm:cubic-rational-E} and
$Z=L/E$. Also
\[
             (X-\Tr(\alpha Z))^3\ge27b^3 C_W .
\]
Indeed the ordinary Perron induction column has signed coordinates
$(\alpha,\beta,u)$ with $\beta$ a totally positive integer in $K$
and $u\in\Z_{>0}$ by Lemma~\ref{lem:common-induction}. Its unit coefficient
gives $L=\Tr(\alpha Z)+b\Tr(\beta W)+uL/f$, so use AM--GM.
Only one entry remains in conductor seven.
\[
 Z=1+3r+2r^2,\qquad W=r+3r^2,\quad L=M=28,\quad f=7,\quad
 \alpha=r^2-r.
\]
But the three real roots lie in $(1.24,1.25)$, $(-.45,-.44)$,
$(-1.81,-1.80)$, respectively. The minimum of $Z$ occurs at
the second and that of $\alpha$ at the first. This contradiction
proves descent.
\end{proof}
 \subsection{Indicator moments in a positive realization}

In the normalized center of a positive spherical conjugate put
$V=ST^2S$, and let $\nu=\sum_X\nu_2(X)X$. For any twist-one
induction label $A$ and vacuum translate $P_h$ we have
\[
 V_{A,P_h}=h(V_{A,\mathbf1}),\qquad
 V_{A,\mathbf1}=\chi_A(\nu)/f_A.
\]
Indeed the generalized second rotation for $A$ is an involution.
Its trace is an integer, so translation acts only on the dimension
weights in the indicator formula, as in
Lemma~\ref{lem:upper-moments}. Also for a dyadic residue class $B$
of ordinary characters and inverse Frobenius $\sigma$ acting on
the cubic field,
\begin{equation}\label{eq:r23-cubic-block}
     \sum_{A\in B}\chi_A(\nu)/f_A=\sigma\bigg(\sum_{A\in B}1/f_A\bigg).
\end{equation}
This is \eqref{eq:rotation-block} at the vacuum.
In particular at a rational odd codegree $f_A$ one has
$\chi_A(\nu)=1$ by \eqref{eq:coprime}.

Suppose the four complementary codegrees $f_i$ are rational.
Write $p_h=1/h(D)$, $s=\sum_h p_h$, $v=1-s=\sum_i 1/f_i$.
Set $y_h=h(d(\nu)/D)$, $Q=\sum_h y_h$.
For $k=3$, $t=s$ in Lemma~\ref{lem:upper-moments} and
\[
       M=3(1-L)=6v-3v^2-9\sum_i1/f_i^2\le6v-21v^2/4.
\]
Consequently
\begin{equation}\label{eq:r8-cubic-M}
      0<3v\le2M,\qquad Q\ge 1-4v+6v^2/M.
\end{equation}

There is an additional integrality condition on $Q$. For a packet
of $m$ rows with the same rational codegree $f$, the sum $a$ of
their character evaluations on $\nu$ is an integer satisfying
$a\equiv mf\pmod2$. Indeed paired simple columns contribute an even
integer to the sum of the codegrees, after taking the full packet.
In a self-dual column the sum of the squares of the character
values equals the square of their integer sum modulo two, since
the elementary symmetric functions of a Galois-stable packet are
integral. Its indicator is $1$ or $-1$. Summing the entries of
the vacuum row of $ST^2S$ on the seven induction labels now gives
$1=Q+\sum a/f$, and hence
\begin{equation}\label{eq:r8-cubic-Q}
              Q\in -3+(2/\ell)\Z,\qquad \ell=\mathrm{lcm}(f_1,f_2,f_3,f_4).
\end{equation}

For either primitive cubic character $\eta$ of conductor $c$ put
\[
 H(r)=\frac{\max\{|r+\eta(2)|,|-r/2+\eta(2)|,1\}}{\sqrt c}.
\]
The two-operator compression for $rS+ST^2S$ in
Lemma~\ref{lem:quartic-cross-moments} applies to the unit Fourier vectors on
the three vacuum places, giving
$|r\widehat p_\eta+\widehat y_\eta|\le H(r)$ for $r\ge0$
(the dyadic pairs are $(1,1),(-1/2,1),(0,-1),(0,0)$).
The unit contributes $1/D$ to $y_1$, and the other six terms give
at most $\sqrt{6/D}$ by Cauchy--Schwarz. Thus
\begin{equation}\label{eq:r8-cubic-fourier}
 s\le 3/D+2/\sqrt c,\qquad
 rs+Q\le 2H(r)+3(r+1)/D+3\sqrt{6/D}.
\end{equation}
 \subsection{The unramified primes and the duality permutation in degree three}
\begin{theorem}\label{thm:r16-cubic-local}
Let $K=\Q(D)$ be cubic and suppose all four ordinary complementary
codegrees $f_i$ are rational. Put $s=\Tr_K(1/D)=1-\sum_i 1/f_i$.
At an unramified prime $p$ dividing $N_K(D)$ put $e=v_{\mathfrak p}(D)$,
normalized by $v_{\mathfrak p}(p)=1$. Then
\begin{enumerate}
\item If $p\equiv2\pmod3$, one has $v_p(s)=-e$. In particular the maximum
of the $v_2(f_i)$ equals $e$ at two, and is attained an odd number of times.
\item If $p=3$ and $e\ge3$, then $v_3(s)=1-e$.
\item If $p\equiv1\pmod3$ and $e>\max_i v_p(f_i)$, then $e$ is even
and the cubic dimension factor splits off as an order over $\Z_p$.
\end{enumerate}
\end{theorem}
\begin{proof}
Pass to the positive spherical conjugate provided by cubic descent.
The $f_i$ divide $D$ as algebraic integers. The $d$-number property
makes $e$ independent of the prime above $p$. Write $\gamma$ for a
generator of $\operatorname{Gal}(K/\Q)$ and
$b_i=p^e/\gamma^i(D)$, indices modulo three. Fix a prime of a
splitting field. On the three Perron characters the simultaneous
induction columns $U_j$ have values $b_{i+j}/b_i$, and on each
complementary character they have value one, since its codegree is
rational, by \eqref{eq:common-column}.

If any Perron residue character agrees with a complementary one,
all three $b_i$ have the same reduction. Otherwise every residue
class containing a Perron character consists entirely of Perron
characters. No such class can be a singleton: its idempotent has
nonintegral based trace $1/\gamma^i D$, whereas residue idempotents
lift over the completed splitting integers as in
Lemma~\ref{prop:quinticprimeclusters}. Thus the three Perron
characters have the same reduction. Evaluating $U_1$ makes
$\overline b_{i+1}/\overline b_i=\xi$ independent of $i$, with
$\xi^3=1$. This formula also includes the first case. Residue
Frobenius permutes the three $b_i$ by a cyclic shift, hence
$\xi^p=\xi$. For $p\equiv2\pmod3$ the ratio is one, so
$p^e s=\sum b_i$ reduces to $3\overline b_0\ne0$. At two,
the identity $2^es=2^e-\sum 2^e/f_i$ gives the parity assertion.

At the unramified prime three, $\xi=1$ and the common nonzero residue
is Frobenius-fixed. Choose a rational $3$-adic unit $B$ lifting it
and write $b_i=B+3x_i$ in the unramified splitting integers. The
complementary evaluations of $(U_1-1)^2$ vanish. By integrality
of its based trace,
\[
       \sum_i b_i(b_{i+1}/b_i-1)^2\in3^e\Z_3.
\]
For $e\ge3$, division by nine gives
$\sum_i(\bar x_{i+1}-\bar x_i)^2=0$.
In characteristic three this sum is $-(\sum_i\bar x_i)^2$.
Consequently $\sum b_i\equiv3B\pmod9$, as asserted.

Finally if $p\equiv1\pmod3$ and $e>\max v_p(f_i)$, then $p^e s$
reduces to zero, forcing $\xi\ne1$. The reduction of $U_1$
separates the Perron orbit from all complementary characters.
Its orbit idempotent gives a direct factor over $\Z_p$
(by residue idempotent lifting, or by Hensel factorization of the
characteristic polynomial). The based trace induces a perfect form
$\Tr_{K_p/\Q_p}(xy/D)$ on this factor, where
$K_p=K\otimes\Q_p$. The determinant of its ordinary trace form
thus has valuation $3e$. Since $K_p$ is unramified, this determinant
is a unit times the square of its index in the maximal order, proving
the parity of $e$.
\end{proof}

\begin{theorem}\label{thm:r16-cubic-prime-support}
Suppose the cubic conductor $c$ is $7,9,13$ or $19$, and $q\ne3$
is an unramified divisor of $N_K(D)$. Assume that the Perron
characters form a geometric
residue block by themselves at $q$ and that $D/\sigma D$ reduces
to a primitive cube root of unity there, with $\sigma$ generating
$\operatorname{Gal}(K/\Q)$. Then $(c,q)$ is one of
$(7,61),(9,7),(19,67)$.
\end{theorem}
\begin{proof}
In the positive center a twist of order divisible by $q$
occurs by Lemma~\ref{li:decomp} at the vacuum.
By Theorem~\ref{li:defects} choose $Y$ in the principal
geometric block of the center with that exact $q$-part
as its twist. For $q_Y=S_{\mathbf1,Y}=\dim(FY)/D$ we have
$\Tr_K(q_Y)=0$, since the sum of the three Perron labels
is a decomposition column fixed at $q$ by
Lemma~\ref{li:decomp}.

Evaluating the central vacuum translate for $\sigma$ at $Y$ gives
$u=\sigma(q_Y)/q_Y\equiv D/\sigma D$ in the residue field. In
particular $q\mid N_K(u^2+u+1)$. Since $u$ is an algebraic unit
($q_Y^{-2}$ is a modular formal codegree), and $\Tr(q_Y)=0$,
we have $\sigma(u)=-(1+u)/u$ and $\sigma^2(u)=-1/(1+u)$.
Thus $u$ generates $K$ and has minimal polynomial
$X^3-tX^2-(t+3)X-1$, where $t=\Tr u$. Inverting $u$ replaces
$t$ by $-t-3$ and does not change $N_K(u^2+u+1)$, so we may take
$t\ge-1$. The resultant with $X^2+X+1$ gives
$N_K(u^2+u+1)=t^2+3t+9$. By the coincidence theorem for simplest
cubic fields \cite[Theorem~5.2]{Hoshi12}, the four lists of $t$,
respectively, are
\[
 (-1,5,12,1259),\quad(0,3,54),\quad(1,66),\quad(2,2389),
\]
since $t=-1,0,1,2$ give the four fields. Factoring the eleven
resultants gives the claim.
\end{proof}
 \subsection{The small ordinary codegrees in degree three}

We work in a positive spherical conjugate. Write $N=N_K(D)$
throughout the rest of this section. There is no codegree
two by Lemma~\ref{lem:r23-ud-two}.

\begin{lemma}\label{lem:cubic-no-triple-four}
Three complementary codegrees four are impossible.
\end{lemma}
\begin{proof}
The fourth codegree $F$ is rational. In
Lemma~\ref{lem:upper-moments} we have $s=1/4-1/F$ and
$L=s^2+9/16+3/F^2$. Then
$L-(1+s)/2=(s-1/4)^2+3/F^2>0$, contradicting
\eqref{eq:common-moment}.
\end{proof}
 \subsection{Bounding the cubic conductor}
\begin{theorem}\label{thm:r16-cubic-31}\label{thm:r8-cubic-conductors}
The cubic conductor belongs to $\{7,9,13,19\}$.
\end{theorem}
\begin{proof}
Suppose $c\ge31$. The four complementary codegrees
$f_1\le f_2\le f_3\le F$ are rational by
Theorem~\ref{thm:r10-cubic-positive}. We have $3/20\le s\le2/\sqrt c$,
so $c\le177$. Write
\[
 \ell=\operatorname{lcm}(f_i),\qquad n=\operatorname{lcm}(c^2,\ell^3),
 \qquad L=s^2+3\sum_i1/f_i^2
\]
including $F$ throughout. Then $n\mid N$ by Theorem~\ref{thm:primefinite}
and $f_i\mid D$. Moreover
\begin{equation}\label{eq:cubic-high-D}
 D\ge\sqrt{ns/3},\qquad
 D\ge n(s^2-1/c)/9,\qquad s+Q\ge3L-1.
\end{equation}
Use the smallest conjugate of $D$, which is at most $3/s$,
then $\Tr D=N(s^2-P(1/D))/3$ and
Lemma~\ref{lem:r23-two-vacuum-moments}.

If two splits, every prime dividing $N$ divides $\ell$.
Otherwise categorical Cauchy gives a central simple $Y$ with
twist order divisible by a missing prime. The four complementary
rows vanish there by Lemma~\ref{li:decomp}. Unit induction
is fixed by $S$, so $\Tr_K(\dim Y/D)=0$. But $\dim Y/D$ has
equal dyadic valuations at all three places since its inverse
square is a modular formal codegree. Dividing out the common
power of two gives three residues one, a contradiction.
By Theorem~\ref{thm:r15-cubic-three-exclusion} all $f_i$
are at least four.

\paragraph{Two inert.}
Here $c=37$ or $c\ge61$, since two splits also at $43$. The
strength of the joint estimate is that it gives an absolute
dimension bound. Indeed
\[
 \frac23\le3L+s-1\le2s+Q
 \le 2\sqrt{3/c}+9/D+3\sqrt{6/D}
\]
by $L\ge s^2+3(1-s)^2/4$ and \eqref{eq:r8-cubic-fourier}
at two. Majorize the first term on the right by $.570$ at
$37$ and $.444$ thereafter. This gives $D<U$ with
$U=6000,1200$ respectively.

Here is the entire divisor test, reproduced together with
the split test in \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/cubic_certificate/cubic_r23_units.py}{\nolinkurl{cubic_r23_units.py}}. Take
$4\le\ell<910$, since $\ell^3\le n<20U^2$, and take the four
$f_i$ among its divisors. Require their lcm to be $\ell$,
$3/20\le s\le2/\sqrt c$, and odd multiplicity of a positive
maximum dyadic valuation by Theorem~\ref{thm:r16-cubic-local}.
Use the floors of both bounds on $D$ in
\eqref{eq:cubic-high-D} in the last display. For odd $\ell$
use $Q=s$ by \eqref{eq:r23-cubic-block}.
There are no solutions.

\paragraph{Two split.}
Here $\operatorname{rad}(c)\mid\ell$. Write $j=v_2(F)$.
Since $1-s\le1/2+2/f_3$, we have $f_3\le14$.
For each nondecreasing triple take the least $F\ge f_3$ divisible
by the missing conductor primes at each $j=0,1,2,3,4$.
The last choice covers all $j\ge4$ since $s$ increases with
$F$ and the parity test is unchanged. Retaining $s\le2/\sqrt c$
and the same dyadic parity gives at most
\[
 \begin{array}{c|l}
 c &(f_1,f_2,f_3)\\\hline
 31 &(4,4,g),\ 4\le g\le8,\qquad(4,5,5),(4,5,6)\\
 43 &(4,4,4),(4,4,5)\\
 61,63,67 &(4,4,4)\text{ or, at }63\text{ only, }(4,5,6).
 \end{array}
\]
We can include every cubic conductor $c\ge61$ up to $177$
in this check. They are products of distinct primes
$1\bmod3$ with an optional factor nine.

Three fours are impossible by Lemma~\ref{lem:cubic-no-triple-four}.
In the remaining triples a unique codegree of dyadic valuation one
is impossible. Its rational axis needs a partner of conductor
the maximal ideal by Lemma~\ref{li:conductor}. A split
Perron axis and any other rational even axis have valuation at
least two. The only possible nonrational even pair has codegree
four. Its quadratic discriminant $\Delta$ is supported at two,
and $|\Delta|\le4$ since the difference of the rows divided by
$\sqrt\Delta$ is an integer vector of squared length $8/|\Delta|$
with at least two nonzero entries by Perron orthogonality.
Thus $\Delta=-4$ and the conductor exponent is $4-2=2$.
This removes $(4,4,6)$ and $(4,5,6)$,
using parity in the former to see $4\mid F$ and the same triple test
in the latter to see that $F$ is odd.

For $(4,4,p)$ with $p=5,7$, this prime is inert. The rational
$p$-axis must pair with the $F$-axis as the Perron factor is
unramified cubic. Thus $1/p+1/F$, and hence $s$, is locally
integral. But by Lemma~\ref{li:column}
the central characters at the $p$-label and the vacuum agree
in residue. Evaluating on each vacuum translate gives
$1\equiv D/\sigma D$, so $v_p(s)=-v_p(D)<0$.

For $(4,4,8)$ we get $F=31$ from the mass bound, divisibility
by $31$ and exclusion of a single valuation one. For $(4,5,5)$
we have $31\mid F$. The single valuation-one exclusion and
odd multiplicity of the maximum force $F$ odd or $8\mid F$,
so even $F$ is at least $248$. In both cases
$\ell\ge248$, $s>.317$, and \eqref{eq:cubic-high-D} and
\eqref{eq:r8-cubic-fourier} at zero give $1/4<Q<2/5$.
But in the first case $Q\in30/31+\tfrac14\Z$ by packet parity
and the odd label. In the second $Q=3/5-a/4-b/F$ with $a$ even,
$b=1$ for odd $F$, and $|b|\le\sqrt{7F}$ in general.
If $a\le0$ then $Q>2/5$. Otherwise the three identical entries
in the second rotation column give
$3(a^2/16+2/25+b^2/F^2)\le1$ by projection onto the sum of
the vacuum translates, so $|b/F|<.06$ and $Q<1/4$.
\end{proof}
 \subsection{A norm congruence for a rational singleton}
\begin{theorem}\label{thm:r17-singleton-norm-congruence}
Suppose a positive spherical fusion category has commutative
Grothendieck ring. Let $D$ be its global dimension and suppose
there are $d=[\Q(D):\Q]$ distinct dimension characters in the
Perron orbit, one at each conjugate of $D$. Choose a rational
complementary codegree $F$. Let $a$ be any positive integer
divisible, in the ring of algebraic integers, by each of the
remaining complementary codegrees. Put $E=D/F$, $T=N_{\Q(D)/\Q}(E)$
and $m=F/\gcd(F,a)$. Then
\[
             T\equiv(-d)^d\pmod m,\qquad
             \Tr(E^j)\equiv-(-d)^{j+1}\pmod m\quad(j\ge0).
\]
\end{theorem}
\begin{proof}
If $F$ occurs again in the complement then $m=1$. Otherwise
its character $\lambda$
is rational. Write $b$ for its induction label and $B$ for the
image of $b$ under the forgetful functor. Then $\dim B=E$,
$c=\lambda(B)=F S_{bb}$, and unit-induction invariance gives
\[
 c=F-d-F\sum_\chi\chi(B)/f_\chi,
\]
with the sum over the other complementary characters, since each
vacuum translate has entry $1/F$ at $b$. At any $p^k\parallel m$,
each $F/f_\chi$ lies in $p^k$ times the local integers. Thus
$c\equiv-d\pmod{p^k}$. More generally the based trace of any
integral class, multiplied by $F$, has contributions divisible
by $p^k$ from all characters in this sum. Applying this to
$B^{j+1}$ gives $\Tr(E^j)+c^{j+1}\equiv0\pmod{p^k}$.

Now take the product of the forgotten nonidentity vacuum translates.
It has value one at $\lambda$ and $E_i^d/T$ at the Perron
character with $E$-value $E_i$, because the dimension ratios run
through all $E_i/E_j$. Its based trace multiplied by $FT$ gives
$\Tr(E^{d-1})+T\equiv0\pmod{p^k}$. Combining the congruences gives
the result, with no coprimality assumption on $T$.
\end{proof}

In cubic degree this gives $F\le a(T+27)$. In quadratic degree,
including five rational complementary codegrees in rank seven,
the conclusion $m\mid T-4$ permits $T=4$ and this equality requires
separate treatment before using the congruence as a bound.
 \subsection{Bounding the three complementary codegrees other than one integer}
We work throughout in the positive spherical realization. There
are two possible ordinary complementary spectra. In the rational
case take the four codegrees $f_1\le f_2\le f_3\le F$. In the other
case take the rational singleton $F$ and the orbit of the largest
companion codegree $H$ in the same field $K$ as $D$. We call this
the double case. Here the conductor is $7,9$ or $13$, by
Theorem~\ref{thm:r10-cubic-positive}. In both cases all
complementary rational codegrees are at least four by
Theorem~\ref{thm:r15-cubic-three-exclusion}. We use one
calculation for both spectra, without requiring fusion simplicity.

\begin{lemma}\label{lem:r23-cubic-short}
In the rational case $f_3<500$. In the double case $H<10100$.
\end{lemma}
\begin{proof}
In the rational case put
$b=f_3$, $v=\sum 1/f_i$ including $F$, $s=1-v$,
$z=1/f_3+1/F$ and $M=6v-3v^2-9\sum 1/f_i^2$. By
\eqref{eq:r8-cubic-M} and \eqref{eq:r8-cubic-fourier} at two,
using inertness of two in each field,
\[
 3-6v+6v^2/M\le 2s+Q
 \le 2\sqrt{3/c}+9/D+3\sqrt{6/D}.
\]
Suppose $b\ge500$. Since $N\ge b^3$ and $s\ge.496$,
$D\ge\sqrt{b^3s/3}>4500$. Fourier inversion at the greatest
reciprocal shows the middle one is at least
$2(s-1/\sqrt7)/3-1/D$. Thus $D>b^3(s/3)(2(s-1/\sqrt7)/3-1/4500)
>1{,}600{,}000$. The right side above is less than $1.316$.

If $1/f_1+1/f_2\le5/12$ then $v\le5/12+.004$ and
\[
 M\le 6v-3v^2-\tfrac92(v-z)^2
   \le6v(1.006-5v/4).
\]
The resulting lower bound $3-6v+v/(1.006-5v/4)$ decreases
up to this endpoint and exceeds $1.35$ there.
For $(f_1,f_2)=(4,4),(4,5)$ put $v_0=1/f_1+1/f_2$,
$q=1/f_1^2+1/f_2^2$ and $M_*=6v-3v^2-9q$.
On $[v_0,v_0+.004]$ the derivative of $3-6v+6v^2/M_*$
is $-6+36v(v-3q)/M_*^2<0$, using $M_*\ge M_*(v_0)$.
Both endpoint values exceed $1.316$.

In the double case write $b=\lambda(\nu)$ for the evaluation at the
singleton, and for $G=D,H$ put $z_G=(2+\chi_G(\nu))/G$ in $K$.
All seven characters have real values since their fields are
$K,K,\Q$. By the vacuum translation formula for $ST^2S$ the three
singleton entries toward the vacuum orbit equal $b/F$. Thus
$|b|\le F/\sqrt3$ and $(2+b)/F\le1$, using integrality at four.
For $P(z)=(3\Tr(z^2)-\Tr(z)^2)/2$, the simultaneous Fourier
compression gives
\begin{equation}\label{eq:r23-cubic-double}
                    P(z_D)+P(z_H)\le3/c .
\end{equation}
Indeed use a unit nontrivial mode on the vacuum orbit as source for
$2S+ST^2S$ in Lemma~\ref{lem:quartic-cross-moments}. Both orbit targets
are orthogonal unit modes of the inverse character type, with
squared coefficients $P(z_G)$ by the same translation formula.

We have $D\ge H$ by central induction. At the largest place of
each $G$, Cauchy--Schwarz on the six nonunit coordinates gives
$z_G\le3/G+\sqrt{6/G}$. Since unit induction is fixed by both
operators, $\Tr(z_D)+\Tr(z_H)=3-(2+b)/F\ge2$. Summing Fourier
inversion at these two places yields
\[
               2\le 2(9/H+3\sqrt{6/H})+2\sqrt{6/c},
\]
which fails at $H=10100$ even at $c=7$.
\end{proof}
 \subsection{The positive cubic spectra}
\label{sec:r23-cubic-units}

Let $a$ be the least positive integer divisible by the three
complementary codegrees other than the chosen $F$. In the rational
case $a=\operatorname{lcm}(f_1,f_2,f_3)<2^{27}$, and in the
double case $a$ is the least positive integer divisible by $H$.
We write
\[
 E=D/F,\qquad T=N_K(E),\qquad N=N_K(D)=F^3T.
\]
By Theorem~\ref{thm:r17-singleton-norm-congruence},
$F\le a(T+27)$.

Apply Section~\ref{sec:r23-cubic-shapes} to $D=L/Z$ with
$A,B,C,\delta$ as there, and put $h=\gcd(x,y)>0$. Writing $n$
for the largest ordinary integer dividing $E$, we have
\[
 L=nF\delta,\qquad T=(n\delta)^3/C,\qquad
 g=N/D^3=Z^3/C=U^xV^y .
\]
In the double case $H=M/W$ has $M=a\mid L$ by $H\mid D$.
Lemma~\ref{lem:r23-cubic-short} allows the table in
Section~\ref{sec:r23-cubic-shapes}.

\begin{lemma}\label{lem:r23-cubic-height}
In either spectrum $n<2^{59}h^2$ and $A<2^{360}$.
\end{lemma}
\begin{proof}
Use $u=D/\sigma D$. A forgotten vacuum translate has evaluations
$u,\sigma u,\sigma^2u$ on the Perron orbit and one at $F$. In
the based trace of an integral class with coefficients in
$\mathcal O_K$ the three remaining terms have denominators
dividing $a$. Thus applying $(X-1)(X-\sigma u)(X-\sigma^2u)$
to the forgotten translate gives
\begin{equation}\label{eq:r23-cubic-difference}
       D\mid a(u-1)(u-\sigma u)(u-\sigma^2u).
\end{equation}
At any unramified prime $q$ use $v_q(q)=1$ and set $e=v_q(D)$,
$e_0=\max(v_q(F),v_q(a))$. For $e\le e_0$ the contribution to
$n$ divides $a$. Suppose $e>e_0$. The three Perron characters
must be in the same geometric residue block. Otherwise a block
with exactly one Perron character has a pole in its reciprocal
mass. Thus the conjugates of $u$ reduce to a common cube root
$\xi$, fixed by Frobenius. At three the proof of
Theorem~\ref{thm:r16-cubic-local} applies to $a(U_1-1)^2$, where
$U_1$ is the forgotten translate. If $e\ge e_0+3$, the same
calculation gives $v_3(s)=1-e$, impossible. Thus $e\le e_0+2$.

For $q\ne3$, the reduction of $q^es$ is zero, forcing $\xi\ne1$,
so $q\equiv1\bmod3$. If the Perron characters form an entire
residue block, Theorem~\ref{thm:r16-cubic-prime-support} gives
$(c,q)=(7,61),(9,7),(19,67)$. Otherwise a companion character
is present. Its pole requires $q\mid M$, since a character with
unit codegree has integral individual idempotent. The two forgotten
nontrivial vacuum translates take the same values on this character
as on the Perron characters in the chosen residue field. Their values are the ratios of the
three conjugates of $W$ to the corresponding one, so these conjugates
are proportional to $1,\xi,\xi^2$ in residue. Hence $q\mid R,S$,
giving only the additional pair $(7,13)$ by the table.

At each place the two least valuations of the three differences
of the conjugates of $u$ coincide. Applying
\eqref{eq:r23-cubic-difference} at their common vertex gives
$g\equiv1\bmod q^{\lceil(e-v_q(a))/2\rceil}$ since
$u/\sigma u=\sigma g$. We claim
$e-v_q(a)\le4+2v_q(h)$. For $W_0=U,V$ put
\[
 d_{W_0}=(W_0^{q^3-1}-1)/q,\qquad L_{W_0}=d_{W_0}-qd_{W_0}^2/2\bmod q^2.
\]
In the basis $1,r,r^2$ the two-row minors of the columns
$L_U,L_V$ have gcd with $q^2$ exactly $q$ in the first three
pairs and one at $(7,13)$. This uses only powering modulo $q^3$.
The truncated logarithm $1+qd\mapsto d-qd^2/2\bmod q^2$ is
additive on products. Thus $U^iV^k\equiv1\bmod q^3$ forces
$q\mid i,k$. Writing $g=w^{q^t}$ for $t=v_q(h)$ gives
$w\equiv1\bmod q$ by injectivity of Frobenius. At some place over $q$ the minors test and the choice of $t$
give $v(w-1)\le2$. There each $q$th power raises the valuation
by one by binomial expansion, proving the claim.

At $p$ put $b=v_{\mathfrak p}(D)$ with $v_{\mathfrak p}(p)=3$
and $b'=b-3v_p(a)$. Assume $b'>0$. First suppose $p\ne3$.
If $3\mid b$, the three local units $p^{b/3}/\sigma^i D$
have the same residue, so $v_p(s)=-b/3$ and $v_p(n)\le v_p(a)$.
Otherwise $u$ has primitive cube-root residue by tame ramification.
All three differences in the preceding argument have the same
valuation. Thus $g\equiv1\bmod p^{\lfloor b'/6\rfloor}$.
Modulo $p$ the integer ring is $\F_p[t]/(t^3)$ with $t=r-m/3$.
The truncated logarithms of $U^{p-1},V^{p-1}$ on $t,t^2$ are
independent. Indeed for $d=m/3$ the logarithm of $U^{p-1}$ is
$-2t/d+t^2/d^2$, and $\sigma t=t/d^2-t^2/d^3$. The determinant
is $-2(d^2+1)/d^7=2/d^6$ since $d^2+d+1=0$. This proves the first power
extraction. Iteration follows by binomial expansion at
$\mathfrak p$, where $v_{\mathfrak p}(w^p-1)=v_{\mathfrak p}(w-1)+3$
for $w\equiv1\bmod\mathfrak p$ and $p\ge7$. Thus
$p^{\lfloor b'/6\rfloor}\mid h$, giving
$v_p(n)\le v_p(a)+1+2v_p(h)$.

At $c=9$ let $t=1-r$, so $\sigma t=-2t+t^2$ and
$v_{\mathfrak p}(t)=1$. Every local unit is fixed modulo $t^2$.
For $w-1$ of valuation $j$ prime to three one has
$v_{\mathfrak p}(w-\sigma w)=j+1$, by expanding $w-1=t^j b_0$
and using $\sigma t/t\equiv1+t\bmod t^2$.
If $3\nmid b$ then $v_{\mathfrak p}(u-1)=1$ and
\eqref{eq:r23-cubic-difference} gives $b'\le5$.
Otherwise write $D=3^{b/3}w$ with $w$ a local unit.
The traces of $1,t,t^2$ are $3,3,9$. If $9\mid\Tr(1/w)$ then
the linear coefficient of $1/w$ in this basis is a unit.
Consequently $v_{\mathfrak p}(u-1)=2$ and $b'\le2+3+3=8$.
In the remaining case $v_3(s)=1-b/3$. In all cases
$v_3(n)\le2+v_3(a)$.

Combining the local bounds gives $n\le9\cdot19\cdot67^4\,a h^2$
in the rational case. In the double case
$n\le9\cdot7\cdot61^4\cdot13^4\,a h^2$ at seven, and
$9\cdot13\cdot7^4\,a h^2$ suffices for the other fields.
The companion table gives $n<2^{59}h^2$ in this case as well.
The nontrivial totally positive unit $g^{1/h}$ has some conjugate
exceeding three, since three positive numbers at most three have
squared Vandermonde determinant at most $3^6/16<49$.
As every conjugate of $D$ exceeds one, $3^h<N$.
From $a<2^{27}$ we obtain
\[
 T<2^{186}h^6,\qquad F<2^{214}h^6,\qquad N<2^{828}h^{24}.
\]
At $h=1024$ the last upper bound is smaller than $3^h$, and
its growth factor is less than three thereafter. Thus $h<1024$,
and $A=Ls<L=nF\delta<2^{360}$.
\end{proof}

\begin{proposition}\label{prop:r23-cubic-spectra}
There are at most $17$ rational complementary spectra, generated
in the proof. With a second cubic orbit we must have $c=7$,
$F=7$ and one of the following four rows. Coordinates of $Z,W$
in the chosen conjugates are in $1,r,r^2$.
\[
\begin{array}{cr|cr}
 Z&L&W&M\\\hline
 (0,0,1)&14&(1,1,1)&14\\
 (1,3,2)&28&(0,1,3)&28\\
 (-3,3,22)&196&(1,3,2)&28\\
 (-9,63,187)&2366&(1,1,1)&14.
\end{array}
\]
\end{proposition}
\begin{proof}
Apply the three trace divisibilities of
Section~\ref{sec:r23-cubic-shapes}. In the rational case we
have $L\mid g_Z$ and $g_Z>A$, and in the double case
\eqref{eq:r23-cubic-three-traces} gives $Mg_Z>A$.

Enumerate $Z$ with $d=360$ as above. In the rational case take
divisors $L>A$ of $g_Z$ with $\delta\mid L,A$ and
\[
 N=L^3/C\ge5c^2,\qquad c^2\mid N,\qquad
 20A\ge3L,\qquad c(A^2-3B)\le L^2
\]
by Theorem~\ref{thm:primefinite}. Decompose $(L-A)/\delta$ into
four positive divisors of $L/\delta$, each at most $L/(4\delta)$,
in decreasing order allowing equality. These divisors are
$L/(\delta f_i)$.
The counts of triples $(i,k,j)$ with $g_Z>A$, choices including
$L$, and spectra are
\[
\begin{array}{c|rrr}
 c&\text{triples}&\text{scales}&\text{spectra}\\\hline
 7&33&35&13\\
 9&20&14&10\\
 13&17&7&3\\
 19&14&5&0.
\end{array}
\]

In the double case require $(\max M)g_Z>A$. For each divisor $b$
of $g_Z$ and companion $(W,M)$ take $L=bM$. The reciprocal
mass identity gives $L/F=b(M-R)-A$, which must be a positive
multiple of $\delta$ dividing $L$, with $F\ge4$. Require
\[
 N\ge5c^2,\qquad N_H\mid N,\qquad
 FNN_H\text{ a square},\qquad
 c\big(A^2-3B+b^2(R^2-3S)\big)\le L^2 .
\]
These follow from central induction, the discriminant of
$K\times K\times\Q$ and the simultaneous Fourier bound.
Finally impose the three entrywise divisibilities. The counts
of $Z$, preliminary spectra and final spectra are
\[
\begin{array}{c|rrr}
 c & Z &\text{preliminary}&\text{final}\\\hline
 7&377&24&4\\
 9&220&2&0\\
 13&157&0&0 .
\end{array}
\]
This gives the asserted double table. All the integer calculations
are in \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/cubic_certificate/cubic_r23_units.py}{\texttt{cubic\_r23\_units.py}}.

The rational enumeration in \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/cubic_certificate/cubic_r23_units.py}{the code} includes four further
spectra at nine with a three-row. Discard them by
Theorem~\ref{thm:r15-cubic-three-exclusion}. We reduce the
remaining $26$ rational spectra as follows.
At seven the three spectra at $L=364$ have a single factor of
$13$ in the content, absent from all four codegrees. This contradicts
Theorem~\ref{thm:r16-cubic-local}. The two at $L=567$ have odd norm.
Each character then forms its own dyadic block, so
\eqref{eq:r23-cubic-block} determines all second-indicator
evaluations. Taking the squared norm of $\nu-1$, one of
$\Tr((Z'-Z)^2/Z)/L,\Tr((Z''-Z)^2/Z)/L$ must be the number of self-dual
simples minus one. But $Z=(16,72,81)$ gives $3276026,1359215$.
Discard the three spectra with three fours by
Lemma~\ref{lem:cubic-no-triple-four}. At seven discard also
$(4,4,7,56)$, with $L=56$, $C=1$.
Here $N\prod_i f_i$ has odd valuation at seven.
The normalization has even discriminant valuation there since
besides $K$ only a field of the two fours could contribute,
and this field is unramified at seven by
Lemma~\ref{li:conductor}. This contradicts the discriminant
identity. We are left with $6,8,3$ spectra at $7,9,13$.
\end{proof}
\subsection{Recovering both cubic spectra by one trace form}
\begin{theorem}\label{thm:r17-nine-gauss}\label{thm:r17-seven-double}
None of the $17$ rational complementary spectra of
Proposition~\ref{prop:r23-cubic-spectra} occurs. With a second
cubic orbit the unique ring is
$K_0(\operatorname{Ad}(\mathrm{SU}(2)_{12}))$.
\end{theorem}
\begin{proof}
We give the calculation in \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/7ab30b82726fc46669bf592c4d589b83044e5cc2/manuscripts/revised/verification/rank7-v4/checks/cubic.py}{\nolinkurl{checks/cubic.py}}.
Write $D=L/Z$ and let $B_Z$ be the Gram matrix of
$\Tr(Zxy)$ on $1,r,r^2$. If $X$ has the seven dimension
columns in these coordinates, orthogonality gives
\[
        X^{\mathsf t}B_Z X=L\Pi,\qquad
        XX^{\mathsf t}=L B_Z^{-1},
\]
where $\Pi$ projects off the four complementary rows.
Indeed summation over embeddings gives the first formula,
and $\Pi$ is a projector of rank three.

First generate the complementary rows up to signed permutations
fixing the unit. For rational codegrees use the frame construction
of Section~\ref{sec:q-five-arithmetic}. Multiplicities are at
most three. A cubic orbit would require its conductor squared
to divide the cube of the repeated codegree, impossible for
the triples $5,6,8$. For a quadratic pair of discriminant
$\delta$ the row difference divided by $\sqrt\delta$ is integral,
orthogonal to the Perron row and of squared length $2f/|\delta|$.
It has at least two nonzero entries. If imaginary it is
antisymmetric under duality, so $|\delta|\mid f$. For a sole
imaginary pair the negative eigenspace of duality has dimension
one, hence duality interchanges just two columns. The difference
is then supported there and $f/|\delta|$ is a square.
Require $N(D)\prod f_i\prod|\delta|$ square by the discriminant
identity, counting each quadratic discriminant once.

For a second orbit $M/W$, take its three integral coordinate
rows together with the singleton row of codegree $F$. Their
Gram matrix is $\operatorname{diag}(M B_W^{-1},F)$ by the
same formulas. Subtract the outer square of the first column
$(1,0,0,1)$. Generate the resulting four rows of length six in
order of increasing squared norm, checking inner products and
identifying signed column permutations at every step. One may
first subtract integral multiples of rows from others to reduce
squared norms, undoing the basis changes on output.

Discard zero diagonal entries of $\Pi$. For each column $i$
seek $x\in\mathcal O_K$ with
$\Tr(Zx)=L\Pi_{0i}$ and $\Tr(Zx^2)=L\Pi_{ii}$.
For speed write $Z=\pi_j b^2$ as in
Section~\ref{sec:r23-cubic-shapes}, with $b$ a unit, and
search $y=bx$. The squared coordinate bounds are
$L\Pi_{ii}(B_{\pi_j}^{-1})_{kk}$ by Cauchy--Schwarz.
Use the first equation to solve for one coordinate. Require
all inner products, $x_0=1$, then $x_i\mid D$ by Frobenius
divisibility in the positive conjugate. For instance, at
$L=2366$, $c=7$, both Gram solutions contain, up to sign,
$10896-2691r-4849r^2$. Its norm is $1763=41\cdot43$, whereas
$N(D)=2366^3\equiv732\bmod1763$.

Test integrality of all symmetric triples
$\sum_\chi\chi_i\chi_j\chi_k/f_\chi$ and try the $2^6$
column signs for nonnegativity. The counts before identifying
isomorphic outputs are
\[
\begin{array}{c|rrrrr}
 &\text{frames}&\text{Gram}&x_i\mid D&\text{integral}&
                                      \text{nonnegative}\\\hline
 \text{rational}&507&1118&430&32&18\\
 \text{second cubic}&74&79&16&1&1
\end{array}
\]
In the first line read duality from the triples with the unit.
Try the $30$ choices of indicator signs across these tables
after Lemma~\ref{lem:symmetricend}, setting $Y=Z\,d(\nu)$.

Take a primitive cubic character $\eta$ and direct Frobenius
$\varphi$ at two. The normalized $\eta$-mode on the Perron orbit
has diagonal character $\eta$, since $\operatorname{diag}(l,l^{-1})$
permutes the labels by the inverse of the $l$-power automorphism
as in \eqref{eq:diagonal-induction}. The two entries into the conjugate
mode in \eqref{eq:unramified-disk} are
$\widehat Z/L,\overline{\eta(2)}\widehat Y/L
=\widehat{\varphi Y}/L$. Using $P(x)=|\widehat x|^2$ we have
\[
  \sqrt{cP(2Z+\varphi Y)}+2\sqrt{cP(Z-\varphi Y)}\le3L .
\]
Three choices remain. All fail $\chi(\nu)=1$ at an odd
rational codegree by \eqref{eq:r23-cubic-block}.

The other line gives the first double spectrum, and the
tensor agrees in every entry with row $12$ under the permutation
$(0,6,2,4,1,5,3)$ from the calculation to the catalogue.
Conversely the even labels of $\mathrm{SU}(2)_{12}$ realize it.
Indeed for $\theta=\pi/14$ the restricted characters have values
$\sin((2a+1)j\theta)/\sin(j\theta)$ for $0\le a\le6$ and
$1\le j\le7$. Summing squares gives $7/(2\sin^2(j\theta))$
for $1\le j\le6$ and $7$ at $j=7$, giving the two cubic orbits.
\end{proof}
\begin{corollary}\label{cor:r15-cubic-nonsimple}
In degree three the sole rank-seven based ring of a complex fusion
category is $K_0(\operatorname{Ad}(\mathrm{SU}(2)_{12}))$.
Every proper fusion subcategory is pointed of dimension at most
two, and this bound is attained.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:r17-seven-double}.
The simple at label twelve is invertible of order two. The square
of any even label from two to ten contains label two, which
generates the entire ring.
\end{proof}

\begin{theorem}\label{thm:cubicoddexp}\label{thm:cubic-odd-norm}
The Perron norm is even in cubic degree. Every spherical realization
has even Frobenius--Schur exponent.
\end{theorem}
\begin{proof}
The invertible gives $2\mid D$, hence $2\mid E$ by central induction.
Apply categorical Cauchy \cite[Theorem~3.9]{Cauchy}.
\end{proof}
 \section{The quartic dimension field}
\label{sec:compact-quartic}

\begin{theorem}\label{thm:q23-all-quartic}
For a complex fusion category $\cC$ of rank seven with
$[\Q(\FPdim\cC):\Q]=4$, the unique based ring is
$K_0(\mathrm{SU}(2)_{13}^{\mathrm{ad}})$.
Every such category has a pseudo-unitary Galois conjugate
and admits a spherical structure.
\end{theorem}

We first bound the conductors in the positive case and in the
absence of a pseudo-unitary conjugate. A common enumeration
settles the latter case and positive dimensions through $10^{60}$.
We finish at larger positive dimensions by comparing third
indicators with the least nonunit dimension.

Suppose $[\Q(D):\Q]=4$. By Theorem~\ref{thm:graded7}
the universal grading is trivial. Thus both dimension characters
have field $K=\Q(D)$ by Lemma~\ref{lem:common-fields}.
The remaining algebra dimension in each quotient is three,
too small for a matrix factor of degree two. Hence both quotients
and the sphericalization ring are commutative.
Write $G=\operatorname{Gal}(K/\Q)$ with identity $0$, and
\[
 p=1/D,\quad q=1/E,\quad y=e(z)/E,\qquad
 s=\Tr_K p,\quad t=\Tr_K q,\quad Q=\Tr_K y.
\]
Here $e$ and $z$ are as in Lemma~\ref{lem:upper-moments}.
Use subscripts for the four real places, with $p_0$ least by
Perron domination. The nontrivial conductors are $a\le b\le c$,
where $a$ is quadratic, and $\Delta=\disc K=abc$.
Unnormalized Fourier coefficients use a character subscript, or
its conductor if unambiguous. We use the notation $O_\eta,T_\eta$
of Section~\ref{sec:r23-quartic-moments}. If $\eta$ has conductor
$d$, then Lemma~\ref{lem:common-projection} gives
\begin{equation}\label{eq:r23-quartic-proj}
  dO_\eta\le(d,2),\qquad dT_\eta\le(d,4),\qquad
                   d(2O_\eta+T_\eta)\le4 .
\end{equation}

\subsection{Complementary rows and proper subcategories}

We first record two short ordinary calculations. On ordinary
induction labels write $M_{ij}=2S_{A_i,A_j}$ in the center of the
sphericalization. These entries are the compression to the
normalized $J$-pair sums, as in Lemma~\ref{lem:ordinarymass}.
The row sums are one. On real charge-invariant vectors this
compression has spectrum in $[-1/2,1]$. Indeed $STS=T^{-1}ST^{-1}$
on such twist-one vectors gives
$2\|Mx\|^2\le\|x\|^2+\langle Mx,x\rangle$ by taking real parts.
This holds for further compressions too.

Two is excluded in both quotients by Lemma~\ref{lem:r23-ud-two}.
Theorem~\ref{thm:r15-cubic-three-exclusion} excludes a
three-row in either order, so all rational codegrees are at
least four.

\begin{lemma}\label{lem:compact-four-mass}
We have $s\ge3/8$, $t\ge1/4$, and $s,t\ge2/5$ if $a\ge13$.
The ordinary complementary codegrees cannot be $(4,4,16)$.
\end{lemma}
\begin{proof}
For an ordinary complementary character $\chi_i$ of codegree $f_i$
use the weight $w_i=\frac14\Tr_K(\chi_i(V)/f_i)$, where $V$ is the
forgotten induction class of the Perron character. These weights
satisfy
\[
     r^2+4\sum_i w_i^2\le3r/2,\qquad r=\sum_i w_i .
\]
The proof of Lemma~\ref{lem:ordinarymass} gives this inequality
directly, using the compression on the sum of the four Perron labels.
Only the bound $w_i\ge1/f_i$ uses rationality of $f_i$.

For three rational complementary codegrees we claim $s\ge2/5$.
Otherwise they are $4,4,h$ with $4\le h\le9$ or $4,5,h$ with
$h=5,6$. In the inequality above $r^2+4\sum w_i^2-3r/2$
is increasing in each weight on $w_i\ge1/f_i$ in these cases.
At the lower endpoints only $(4,5,6)$ passes. This would have
three rational characters. In the regular discriminant identity
of Lemma~\ref{li:conductor}, the three-valuation of $N_K(D)$ is even
since ramification at three has index at most two and $D$ is a
$d$-number. Also $v_3(\Delta)$ is even since any inertia at
three in our abelian group has order two. This excludes $(4,5,6)$.
For rational signed codegrees off the dimension orbit,
$t\ge s$ by Lemma~\ref{lem:common-induction}.

For $(4,4,16)$ the weight bound forces the three evaluations
$\chi_i(V)$ to equal one. In fact a four-pair of nonrational
characters is imaginary, since any real quadratic field of
character values has discriminant dividing eight and at most four.
The latter bound follows by taking the squared length of the
row difference, perpendicular to the positive Perron row.
Thus all evaluations belong to $\Q$ since they belong to $K$.
Raising any of the three evaluations from one to two violates
the weight inequality. On the normalized sums over the Perron
orbit, the four-pair and the singleton, respectively, the compression
is therefore
\[
 \begin{pmatrix}
  7/16&1/\sqrt2&1/8\\
  1/\sqrt2&-u&\sqrt2 u\\
  1/8&\sqrt2 u&3/4-2u
 \end{pmatrix},
 \qquad 8u\in\Z ,
\]
by the row sums and integrality of the sum of the two four-row
evaluations on the last label. Adding $I/2$ gives determinant
$-3(18u+1)/64\ge0$, so $u\le-1/8$ and the last column has norm
greater than one.

It remains to consider a mixed complement $g,F,F'$ in either
quotient. Here $g$ is rational and $F,F'$ are distinct conjugates
in a quadratic field $H$ of discriminant $d$. Put
\[
     u=1/F+1/F',\quad v=1/F-1/F',\quad B=F/F'+F'/F .
\]
The regular discriminant compares $N_K(W)gN_H(F)$ with $\Delta d$
modulo squares, using $W=D$ or $E$. At a prime outside $d$, the
ramification index in $K$ is at most two. Both norms have even
valuation there and $\Delta$ has squareclass $1$ or $d$.
Thus the squarefree part of $g$ divides $d$. In a biquadratic field
$dg$ is a norm from $H$. Indeed $N_K(W)$ and $N_H(F)$ are
norms from $H$, as are $\Delta$ and rational squares in this case.

The two character rows differ by integer multiples of $\sqrt d$,
in at least two places by orthogonality to the nowhere-zero
dimension row. Their squared distance is $F+F'\in d\Z_{\ge2}$.
At this character the pair contributes $2v^2$ to $O_d$ or $T_d$,
respectively. Hence, with $\epsilon=2$ or $4$ respectively,
\begin{equation}\label{eq:compact-mixed}
 d u^2\le(d,\epsilon)/2+2u,\qquad
       v^2=u^2\frac{B-2}{B+2}\le\frac{(d,\epsilon)}{2d}.
\end{equation}
These imply $u\le1/2$ in both quotients. Only five and eight
need checking. At five $u>1/2$ requires $B=3$ and then
$u=5/(F+F')\le1/2$. At eight $F/F'$ is a power of
$3+2\sqrt2$, so $B\equiv2\bmod4$. If $u>1/2$ then
$F+F'<2(B+2)$ implies $F+F'\le2(B-2)$ by divisibility by
eight. Yet $(F+F')^2\ge4(B^2-4)$ by the bound on $v$.
Thus $t\ge1/4$, and if $a\ge13$ the first inequality gives
$u\le1/3$ and $t\ge5/12$ in the signed mixed case.

For the ordinary pair $u\le1/3$ at $d\ge13$. At twelve use
$B\ge14$ in the second inequality, or $B=4$ and $F+F'\ge24$.
At five the first three traces $3,7,18$ give pairs
\[
    m(5\pm\sqrt5)/2,\qquad m(3\pm\sqrt5)/2,\qquad
    m(5\pm2\sqrt5)
\]
respectively with positive integral $m$. Their masses are
$1/m,3/m,2/m$. The bounds on $v$ and $F+F'$ give $u\le1/3$
except at the first trace with $m=2$. Starting at $B=47$ the
bound on $v$ suffices. At eight $B\ge34$ gives $u\le3/8$.
At $B=6$ the pair is $m(2\pm\sqrt2)$ with $m$ even, $m\ge4$,
so $u=2/m$. These lists use the least positive norm-one units
$(3+\sqrt5)/2$ and $3+2\sqrt2$ respectively, and the displayed
primitive generators have squarefree norm.

Both exceptions $u=1/2$ require $g\ge10$.
Indeed the pair's common weight is at least $1/4$. If the
positive integral evaluation $\chi_F(V)$ is a unit, its ratio to
its conjugate is an even power of the least totally positive unit,
whereas $F/F'$ uses the first power. Thus
$\Tr_H(\chi_F(V)/F)\ge u$ by minimizing the sum at fixed product.
If its norm is at least two, use the arithmetic--geometric mean
and $N_H(F)=20,32$ respectively. Substituting the lower weights
$1/4,1/4,1/g$ in the increasing range for $g<10$ violates the
weight inequality. The assertions on $s$ follow.
\end{proof}

\begin{lemma}\label{lem:compact-primitive}
Every $D/h(D)$ for $h\ne0$ generates $K$. In a biquadratic field
no $D h(D)$ with $h\ne0$ is rational.
If $E<D$, then $A=E/D$ generates $K$.
\end{lemma}
\begin{proof}
Suppose two fusion subcategories have distinct quadratic fields of
simple Perron dimensions. They generate the whole category since
no proper subcategory can have a quartic field
by Lemma~\ref{lem:common-fields}. Their intersection is integral.
Its regular idempotent has coefficient $1/n$ on the unit, where
$n$ is its Perron dimension. All four Perron characters evaluate
to one on it, so $1/n\ge s\ge3/8$. Thus the intersection is
trivial or pointed of order two.

By commutativity every simple occurs in some $XY$ with $X,Y$
from the two subcategories. If the intersection is trivial,
\[
              (XY,X'Y')=(X^*X',YY'^*)
\]
shows the products are simple and distinct, contradicting primality
of seven. Otherwise let $g$ be the common involution. Let $i,j$
count its orbits in each subcategory outside the intersection.
Products from these orbit pairs are exterior to both subcategories,
and distinct orbit pairs have disjoint supports by the same formula.
Thus $7\ge2+i+j+ij$. Equality with $i+j=3$ would force all five
simples outside the intersection to be fixed, giving the forbidden
codegree-two character supported on $1,g$ with values $1,-1$.
So $i=j=1$. If both orbits are fixed points, $XY$ has squared
length two and cannot cover the three exterior vertices.
If just one is fixed, $XY$ is a fixed simple and cannot cover
two. If both are free then $XY$ and $gXY$ are distinct simples
by the displayed formula, whereas there is only one exterior vertex.

In a biquadratic field at least two nonconstant Fourier coefficients
of $(\log h(D))_h$ are nonzero, since $D$ generates $K$.
If just two were nonzero, choose an involution changing the sign
of one character and preserving the other, in each order.
The corresponding ratios $D/h(D)$ would generate distinct quadratic
fields. They are dimensions of positive ordinary induction classes
by Lemma~\ref{lem:common-induction}. Each such class generates a subcategory
with that field, since an automorphism fixing its dimension fixes
every constituent dimension by Perron domination, also on tensor
powers. This is impossible. All three coefficients are therefore
nonzero, proving the product assertion and primitivity of each ratio.
In the cyclic case it suffices to check that $D/h(D)$ is moved
by the unique involution $j$. If fixed, then $D/j(D)$ is fixed
by $h$ and hence also by $j$, so is one, a contradiction.
Finally if $h\ne0$ fixes $E/D$ with $E<D$, the induction class
for $h$ is supported on a proper subcategory by
Lemma~\ref{lem:common-fields}. Its dimension $D/h(D)$ cannot
be quartic by the field-corank bound.
\end{proof}
 \subsection{The positive spherical case and its moment bounds}
\label{sec:q23-modes}

When a pseudo-unitary conjugate exists we work with its positive
spherical structure. Here $E=D$, $q=p$, and we use the center
of the category itself. Put $V=ST^2S$ and denote the ordinary
second indicator vector by $\nu_2$, so $y=\FPdim(\nu_2)/D$.
Write $P_i$ for the four induction labels on the Perron orbit,
$P_0$ the vacuum, and set
\[
  x=\tfrac12\sum_i e_{P_i},\quad
  U_z=(zST^3S+\bar z ST^{-3}S)/2,\quad
  R_z=\langle x,U_zx\rangle,\quad W_z=(U_z)_{00}.
\]
Use the insertion convention and formula in \eqref{eq:insertion}.
The rotation has $n$th power $\theta_Z^{-1}I$ by
\cite[Lemmas~2.5 and~2.7]{NgCong}. In particular,
$\theta_Z^{1/2}\nu_2^Z(X)$ is an integer congruent to
$[X^2:FZ]$ modulo two, where the bracket here denotes the Hom
pairing. The congruence extends to virtual classes by additivity
of the indicator and commutativity of the ring modulo two.

Take $z\in\{1,1\pm\sqrt{-3}\}$, using $z=1$ unless specified.
On the four labels the entries of
$S,V,U_z$ at $(i,j)$ depend on $ij\in G$ and their constant
modes are $s,Q,R_z$. Indeed the entries in each column are
conjugates by character inversion on the forgotten class and
on the second and third indicator classes. At three use lifts
fixing $\zeta_3$, possible since $K$ is real. Symmetry gives
the assertion. We record the needed compression estimates,
including some used only later at large height.

For each nonconstant mode $\eta$ of conductor $d$ use
the bound $H_\eta(l,m)$ of Lemma~\ref{lem:quartic-cross-moments}
on $lS+mV$. Write $J_\eta(l,m,z)$ for
\eqref{eq:three-bound} at $a=z/2,b=\bar z/2$, bounding
$lS+mV+U_z$. Here $9\nmid d$ and we use $z=1$ whenever
$3\mid d$. Both bounds apply because the Fourier vector on
the $P_i$ has diagonal type $\eta$ and its conjugate has
the inverse type.
For real $l,m$, Fourier inversion at the vacuum gives
\begin{align}
 ls+mQ&\le\sum_{\eta\ne1} H_\eta(l,m)+\mathcal E(l,m),\label{eq:q23-H}\\
 4W_z&\ge ls+mQ+R_z-\sum_{\eta\ne1}J_\eta(l,m,z)-\mathcal E(l,m),
 \label{eq:q23-J}\\
 \mathcal E(l,m)&=4(|l|+|m|)/D+4|m|\sqrt{6/D}.\notag
\end{align}
We used $|y_0|\le1/D+\sqrt{6/D}$.

\paragraph{Two short complementary rows.}
For a mixed pair of discriminant $d$ as in
Lemma~\ref{lem:compact-four-mass}, projection onto the normalized
difference of the two rows now gives $2v^2\le1/d$.
Consequently $u\le1/3$, apart from the possible $5\pm\sqrt5$
at $d=5$. The latter, and every rational profile $(4,4,k)$,
are excluded as follows. Let $w$ sum the two corresponding
labels and let $C$ be the singleton. Write $r=\langle w,Se_C\rangle$.
The reciprocal pair mass is $1/2$, so
$\langle w,Sw\rangle=-r$. The induction projection of $Sw$
has squared norm at least $1+3r^2/2$ by summing on the three
orbits. The first moment gives $2-r\ge2+3r^2$. Equality at
$r=0$ is impossible. Indeed it forces the two static entries
in the pair to vanish and equality in the compression
$I+S\succeq2G_0$, where $G_0$ is the Gram matrix of projections
of $S$-images onto induction. The cross entry with $C$ would
then give $0=2\langle w,G_0e_C\rangle=4/k$.
Thus $-1/3\le r<0$. At $5\pm\sqrt5$ the two entries against
$C$ coincide and lie in $\frac12\Z$, by symmetry and integrality
in both character fields. At two fours $r\in\frac14\Z$,
so $r=-1/4$ and $4\mid k$. Now
$S_{CC}=1-4/k-r<1$ forces $k<16$, and $s\ge2/5$ leaves
$k=12$, excluded by three-adic discriminant parity.
In particular $s\ge2/5$ in the positive case throughout.

\paragraph{The scalar lower bounds.}
Put $v_0=1-s$ and let $L$ be the squared mass of $Sx$ on induction.
Explicitly $L=s^2+4\sum u_i^2$ with $u_i$ the orbit average of
$1/f_i$ on each complementary label. We have
\begin{equation}\label{eq:q23-Q}
 Q\ge\max\left(2s-1,\ 9/7-2s,\ 3L-1-s,\
                1-4v_0+2v_0^2/(1-L)\right).
\end{equation}
These four bounds are Lemmas~\ref{lem:upper-moments}
and~\ref{lem:r23-two-vacuum-moments} for $k=4$. Since
$L\ge s^2+4v_0^2/3$, the last term is at least
$4s-3+6v_0/(7s-1)$, whose tangent at $3/7$ is $18/7-5s$.
Consequently
\begin{equation}\label{eq:q23-linear}
 ls+Q\ge(1,5,9,12,15,18)_l/7\qquad(0\le l\le5),
\end{equation}
where indices start at zero.

\begin{lemma}\label{lem:q23-positive-field-bound}
For $j\ne0$, $p_0+p_j>.009$. In particular each nonphysical
$D_j<223$, and the middle conductor $b$ is less than $625$.
\end{lemma}
\begin{proof}
Put $r=p_0+p_j$ and use the character with kernel $\{0,j\}$
at an involution, or a faithful character at a cyclic generator.
Let $m=1,\sqrt2$ respectively. The two-row projection of
the unit has norm $\sqrt r$ and unit coordinate $r$, so
$y_0+y_j\le r+\sqrt{6r}$. Pair inversion gives
\[
 15/7\le4s+Q\le m H_\eta(4,1)+10r+2\sqrt{6r}.
\]
The first term is at most $\sqrt{5/2}$. At quadratic conductors
it is at most $\sqrt2$ (at five use $\eta(2)=-1$), and only
faithful conductors $15,16,17$ need attention below twenty.
There $\eta(2)=\pm i,0,-1$ respectively. This proves the pair
bound and $p_j>.0045$.

By Lemmas~\ref{lem:projectedorder} and~\ref{lem:kernelcount},
$N_K(D)\ge4abc$. If $b\ge625$, then $p_0^3\le4/(sN_K(D))$
gives $p_0<.0111$. Each of the two $p_i$ corresponding to
$b,c$ exceeds $(.4-\sqrt{2/b})/2-p_0>.16$. Thus
$D>4abc\cdot.16^2\cdot.0045\ge900$. The third nonphysical
reciprocal now exceeds $.0078$, giving $D>1560$.
But \eqref{eq:q23-H} bounds $4s+Q$ by
$\sqrt2+10/\sqrt b+20/D+4\sqrt{6/D}<15/7$.
\end{proof}
 \subsection{A uniform signed pair bound}

Suppose for this subsection and Lemma~\ref{lem:compact-height}
that there is no pseudo-unitary conjugate.
Transport to maximize $E$, so $q_0\le q_i$ and $p_0\le q_0$.
Write $A=E/D$, a totally positive algebraic integer with
unique minimum $A_0<1$ by Lemmas~\ref{lem:common-fields} and~\ref{lem:compact-primitive}. The norms of $D,E$ are even.
Indeed if $N_K(D)$ were odd then all four Perron codegrees would
transfer by Theorem~\ref{li:transfer}, forcing the
signed dimension orbit to have the same codegrees and $E=D$.

Use the following elementary second-indicator observations in the
signed quotient. Write $b_i=\chi_i(z)/f_i$ on a complementary row.
These entries and the four $y_i$ sum to one, by the unit coefficient.
For an integer-valued row of codegree $g$ with entry $b_*$ one has
\[
      4b_*^2+(1-4b_*)^2/3\le1,\qquad gb_*\equiv g\bmod2 .
\]
Indeed the signed minus induction row of $ST^2S$ has four entries
$b_*$ against the dimension labels and induction row sum one.
The parity follows by squaring the character entries and cancelling
dual pairs. Thus $b_*=0$ at four and $b_*\le1/4$ at eight.
At a rational odd codegree one has $b_i=1/f_i$ by
Lemma~\ref{li:indicators}. For a mixed pair
of discriminant eight one also has
\begin{equation}\label{eq:compact-signed-eight}
       |v+b_F-b_{F'}|\le1/2 .
\end{equation}
Apply the compression of $2S+ST^2S$ in
Lemma~\ref{lem:quartic-cross-moments} to its twist-one source at
conductor eight, using the normalized difference of the two raw
pair labels as target. The coefficient is
$\sqrt2(v+b_F-b_{F'})$ up to sign by induction and the indicator
identity, since the four entries from the vacuum labels to a pair
label are the conjugates of $1/F+b_F$. The norm bound is $2/\sqrt8$.

\begin{lemma}\label{lem:compact-pair}
For $j\ne0$ put $x=q_0+q_j$. Use the character with kernel
$\{0,j\}$ at an involution, or a faithful character at a cyclic
generator. Then $x>10^{-6}$ except at conductor five, where
$x>10^{-8}$.
\end{lemma}
\begin{proof}
Put $m=1$ at an involution and $m=\sqrt2$ at a generator.
Write $d$ for the conductor and $Z=|\widehat q+\widehat y|$.
Orthogonally project the unit column onto the two normalized signed
dimension rows. The projection has squared length and unit
coordinate both $x$. Pairing with the indicator column gives
$y_0+y_j\le x+\sqrt{6x(1-x)}$. Pair inversion and
Lemma~\ref{lem:r23-two-vacuum-moments} now give
\begin{equation}\label{eq:compact-pair-inversion}
 t\le m|\widehat q|+2x,\qquad
 \max(5/7,3L-1,9/7-t,3t-1)\le t+Q\le mZ+4x+2\sqrt{6x}.
\end{equation}
Here $L=s^2+4\sum u_i^2$ uses the ordinary reciprocal averages.
By Lemma~\ref{lem:r23-two-vacuum-layers}, $Z\le2/\sqrt d$.

If $x\le10^{-6}$ the error is below $.00491$.
An even quadratic conductor is at least eight and an even faithful
one at least sixteen, so $mZ\le1/\sqrt2$, impossible.
For odd $d$, $|\widehat q|\le1/\sqrt d$, so
$3m/\sqrt d+.00492\ge9/7$. This leaves only $d=5$, since
the least odd conductor of an even quartic character is fifteen.

It remains to take $d=5$ and $x\le10^{-8}$. The error is below
$.0005$ and $\eta(2)=-1$. By Lemma~\ref{lem:r23-two-vacuum-layers},
\begin{align*}
  .3907<t<.44722,\qquad &t+Q<.895,\qquad L<.632,\\
 O_5\le 1/5-(9/7-t-.0005)/\sqrt{20}&<.113^2 .
\end{align*}

\emph{Rational signed complement.}
Here $s\le t$. If the ordinary complement is mixed then
$u>.30278$, excluding discriminant five by $O_5\ge2u^2/5$.
The bounds in Lemma~\ref{lem:compact-four-mass} give $u\le3/8$
since $u=1/2$ violates $L<.632$.
At discriminant eight the singleton is four or at least eight,
and the latter would require $u>.42778$. At any other remaining
discriminant $u\le1/3$ so the singleton must again be four.
But $s^2+1/4+2(.75-s)^2>.632$.

For three ordinary rational codegrees the inequalities
$s<.44722$, $L<.632$ leave $(5,5,6)$.
For clarity, in a sorted triple $g,h,k$ one has $g=4,5$,
$2/h>.55278-1/g$ and $1/k>.55278-1/g-1/h$, so this is
direct substitution. The two fives transfer and the interval for
$t$ forces the third signed codegree to be six. Thus $t=13/30$
and $Q\in.6+\frac13\Z$, contrary to
$9/7-2t\le Q<.895-t$.

\emph{Mixed signed complement.}
Use $g,u,v,B$ for this complement now. Since $u>.30278$,
\eqref{eq:compact-mixed} leaves discriminants $5,8,12,24,28$.
At five $B\ge7$ would require
$(t-2x)^2+(10/9)(.75-t)^2\le1/5$.
At $B=3$ one has $u=1/m'$ with $m'\ge2$ and
$(t-2x)^2+2u^2/5\le1/5$. For $m'=2,3$ this fails, using
$t\ge5/12$ at three, and $m'\ge4$ forces $t\ge1/2$.

In the other cases $K$ is biquadratic. At $24,28$ the least
possible traces $B$ are $10,16$ respectively. Thus $u^2\le1/8$
and $g$ must be four by the squarefree restriction.
But $dg$ being a norm requires $-1$ to be a norm from $H$,
impossible at three or seven respectively.
At twelve the same argument excludes squares $g$, and $g=6$
would require two to be a norm from $\Q(\sqrt3)$.
Hence $g=8$ or $g\ge12$. For $B=4$ one has $u\le1/4$.
For $B=14$ write $F,F'=m'(2\pm\sqrt3)$, with $3\mid m'$.
The projection gives $m'\ge9$ and $u=4/m'$. Here $g=8$
is impossible by the regular discriminant at three, since
$N_H(F)$ is square. At all higher traces $B\ge52$ one has
$u^2\le54/300$. These bounds contradict the interval for $t$.

Finally let $H=\Q(\sqrt2)$ and $F<F'$. Then
$K=\Q(\sqrt2,\sqrt5)$ has all ramification indices at most two,
so $N_K(E)$ is square and $gN_H(F)$ has squareclass two.
Write $F'/F=(3+2\sqrt2)^n$. The norm $N_H(F)$ is square at
even $n$ and twice a square at odd $n$, by dividing by a unit
to get a rational multiple of $1$ or $2+\sqrt2$ respectively.
Since $u\le1/2$, $g\le18$. Thus $g=4,9,16$ at odd $n$,
and $g=8,18$ at even $n$.

At $n=1$ write $F,F'=m'(2\pm\sqrt2)$, $m'$ even, $u=2/m'$.
The interval for $t$ gives $(g,m')=(4,6),(16,4)$.
Since $b_F+b_{F'}\in (2/m')\Z$ by taking the trace in
$\Z[\sqrt2]$, we get $Q\in\frac13\Z,\frac18\Z$ respectively.
Neither meets $[9/7-2t,.895-t)$.

At $n=2$ the pair is $m'(3\pm2\sqrt2)$ with $4\mid m'$
by $8\mid6m'$. Then $.42778<u=6/m'\le1/2$ gives $m'=12$
and $g=18$, with $t=4/9$ and $v^2=2/9$.
For $n\ge3$ we have $B\ge198$ and $v^2\ge.98u^2$,
so $g=16,18$ would imply $v^2>.235$.
In both situations the simultaneous estimate gives $O_8\le1/4-v^2$,
and consequently
\[
         s\le 4p_0+\sqrt{O_5}+\sqrt{1/4-v^2}+1/\sqrt{20}<1/2.
\]
At $t=4/9$ use $\sqrt{O_5}<.10954$ in this calculation.
An ordinary pair now has mass above $1/4$, impossible at five
or eight by the bounds on $O_5,O_8$, and at forty by
\eqref{eq:compact-mixed}. At even $n$, $F=m'(3+2\sqrt2)^{-n/2}$
with $m'$ integral. The rational part of the unit is odd, so
$8\mid F+F'$ forces $4\mid m'$. All signed codegrees have even norm
in the cases at hand, so all three ordinary codegrees must be
even. In a sorted triple the first is then four (otherwise
$s\ge1/2$), the next four or six. The first choice gives
$L=s^2+1/2+4(1/2-s)^2\ge.7$. With four and six,
$L\ge1/4+1/9+(4/5)(7/12)^2>.632$.

For $n\ge3$, $g=4,8,9$, use \eqref{eq:compact-signed-eight}
and $|b_{F'}|\le\sqrt{7/F'}$ to obtain
\[
  2-1/g-b_g-(t+Q)=u+b_F+b_{F'}
           \le1/2+2/F'+2\sqrt{7/F'} .
\]
For $g=4,9$ the left side exceeds $.85$ and $F'>B/u\ge396$.
For $g=8$ the left side exceeds $.73$ using $b_g\le1/4$,
and $n\ge4$ gives $F'>1154/u\ge2308$.
Both inequalities are impossible.
\end{proof}
 \subsection{The size of the ordinary dimension}

\begin{lemma}\label{lem:compact-height}
Write $H_*=10^{93}$. Then
\[
  \Delta\mid N_K(D),\qquad
  4\Delta\le N_K(D)\le N_K(E)<H_* .
\]
Moreover $b<625$.
\end{lemma}
\begin{proof}
The lower bounds follow from Lemmas~\ref{lem:projectedorder}
and~\ref{lem:kernelcount}. The comparison follows by integrality of
$A$. For $l\ne0$ we have $q_l>1/200000000$ by
Lemma~\ref{lem:compact-pair}. At most one of the three
nonprincipal $q_l$ is at most $.0001$. Indeed if two were
this small, then so would be $q_0$. The three small places
contain a pair of difference corresponding to the largest
conductor $c$, and $t\le|\widehat q_c|+.0006$ by the reverse
triangle inequality. Pair inversion
\eqref{eq:compact-pair-inversion} holds for any translate,
so $9/7-t\le mZ_c+.071$, writing $Z_c=|\widehat q_c+\widehat y_c|$.
At even $c\ge16$ this is impossible since
$|\widehat q_c|\le1/2$ and $mZ_c\le1/\sqrt2$.
At odd $c$ use
$|\widehat q_c|+mZ_c\le(1+2m)/\sqrt c$, sufficient since
$c\ge13$ at a quadratic character and $c\ge15$ at a faithful one.

In the signed quotient let $V$ be the forgotten Perron induction
class. On the dimension character it evaluates to $A$. The three
complementary values belong to $K$ by reciprocity and form a
Galois-stable multiset. Some involution $j$ therefore fixes them
all. By Lemma~\ref{lem:common-induction}, subtracting $U_j^{-1}V_j$ from
$V$ gives an integral class supported on the dimension factor with
value $\delta=A-j(A)\ne0$. Multiply by $V^m$ and take the unit
coefficient to obtain
$\Tr_K(\delta A^m/E)\in\Z$ for $0\le m\le3$.
For the minimal polynomial $P$ of $A$ the polynomial
\[
       \sum_{h\in G} h(\delta/E)\frac{P(X)}{X-h(A)}
\]
has integral coefficients by synthetic division. At $A$ this gives
$\delta P'(A)/E\in\mathcal O_K$. In decreasing order the
four conjugates of $A$ are less than $2\cdot10^8,10^4,16,1$
respectively, since $A_l=p_l/q_l$, $A_0<1$, and
$\max q_l\ge t/4\ge1/16$. The norm of $P'(A)$ in absolute
value is the product of all six squared differences. That of
$\delta$ consists of two squared differences on disjoint pairs.
Thus $N_K(E)<(2\cdot10^8)^8(10^4)^6\,16^2<10^{93}$.

Let $j$ be the involution in the kernel at $a$, and denote the
other two nonidentity elements by $i,k$. Put $P_a=|\widehat p_a|$
and $Z_a=|\widehat q_a+\widehat y_a|$.
The relative discriminant over the field at $a$, using
$\mathcal O_{\Q(\sqrt a)}[A]$, gives
\begin{equation}\label{eq:compact-relative}
 \sqrt{bc/a}\le |(A_0-A_j)(A_i-A_k)|
 \le\frac{p_j-p_0}{q_j}\,
       \frac{\max(p_i,p_k)-p_0}{\min(q_i,q_k)}.
\end{equation}
Indeed $0<A_l-A_0\le(p_l-p_0)/q_l$ for $l\ne0$.

If $b\ge625$ then $p_0^3\le4/(sN_K(D))$ gives $p_0<.0111$,
and similarly $q_0<.013$. By inversion and
\eqref{eq:r23-quartic-proj},
\[
 p_j-p_0\le\sqrt{2/b}<.057,\quad
 p_i-p_0\le(P_a+2/\sqrt b)/2\le.29,\quad
 q_i\ge t/2-q_0-\sqrt{2/b}>.055 ,
\]
also with $k$ in place of $i$. Here in the cyclic case
the faithful coefficients are conjugate and their multipliers
in $p_i-p_0$ and $q_i+q_0$ have modulus $\sqrt2/4$.
In particular $P_a\ge s-4p_0-2\sqrt{2/b}>s-.158$.

We claim $x=q_0+q_j>.003$. Otherwise
$t+Q<Z_a+.281$ by \eqref{eq:compact-pair-inversion}.
At five and at even $a$ respectively, Lemma~\ref{lem:r23-two-vacuum-layers}
gives $Z_a\le.895-4.47P_a^2$ and $Z_a\le.708-2.82P_a^2$.
In both cases completing the square gives
$7s^2-8s+3-Z_a>.285$, contrary to $t+Q\ge3L-1\ge7s^2-8s+3$.
At odd $a\ge13$ use $t\le1/\sqrt a+.006$ and
$Z_a\le2/\sqrt a$, contradicting
$t+Q\ge9/7-t$. Thus $q_j>.0015$.
For $a=5,8$ the upper bound in \eqref{eq:compact-relative}
is below $201$, impossible. For $a=12$ use
$p_i-p_0,p_k-p_0\le.245$, giving an upper bound below $170$.
For $a\ge13$ one has $\sqrt{2/a}\ge P_a>.242$, so $a<35$,
and $t\ge.4$ gives $q_i,q_k>.13$. The upper bound is below
$85$, again impossible.
\end{proof}

\paragraph{The finite list of fields.}
Take the union of the two lists with $b<625$.
For $a>12$ the following inexpensive tests keep the lists short.
In the absence of a pseudo-unitary conjugate,
write $P(d)=\sqrt{(d,2)/d}$. For each of $d=a,b,c$ take
\[
  l(d)=\max\{0,\ (.4-m\sqrt{(d,4)/d})/4\}
\]
with $m$ as in Lemma~\ref{lem:compact-pair}. At $24$ take
$l(24)=.0015$ since $2/\sqrt{24}+.281<5/7$.
Then the sum of the $q$'s in any pair is at least $2l(d)$
for the character corresponding to their difference, by inversion.
Put $u=\min l(d)$ and $v=\max l(d)$. Since $q_0$ is least,
each other $q$ is at least $u$ and any two of them sum to at least
$2v$ (use the three pair differences with $0$).
Thus $q_j\min(q_i,q_k)\ge u(2v-u)$. To apply
\eqref{eq:compact-relative} bound $2(p_j-p_0)$ and
$2(\max(p_i,p_k)-p_0)$ by
\[
   P(b)+P(c),\qquad P(a)+m_b\max(P(b),P(c))
\]
respectively, with $m_b=\sqrt2$ for cyclic fields and one otherwise.
In \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/arithmetic_certificate/quartic_r23_fields.py\#L34}{the certificate} round those square roots including their multipliers
up to the next multiple of $10^{-5}$, and round each lower bound
$l(d)$ down to this precision.

For the positive branch use $N_0=4abc$ and start with
$D_0=\lfloor N_0^{1/4}\rfloor$. Put in increasing order $u,v,w$
the three bounds
\[
 \max\left(\frac{.4-m/\sqrt d}{4},
           \frac{.4-m/\sqrt d}{2}-\frac1{D_0}\right)
 \qquad (d=a,b,c)
\]
on the three nonprincipal reciprocals, with $m=\sqrt2$ at a
cyclic generator and one otherwise. Increase $D_0$ to at least
the floors of $\sqrt{N_0vw}$ and
$N_0uv\max(w,.4-1/D_0-u-v)$, repeating nine times. These lower
bounds follow from $D=N_K(D)p_1p_2p_3$ and $p_i\ge1/D$.
For a fixed sum above $u+v+w$ the least product places all
excess on the largest entry. Test
\[
 .4\le 4/D_0+\sum_{d=a,b,c} d^{-1/2},\qquad
 2.13\le 20/D_0+4\sqrt{6/D_0}+\sum H_\eta(4,1).
\]
Use the upper bounds $4/\sqrt d$ at even conductors,
$\sqrt{17/d}$ at odd faithful characters with $a\equiv5\bmod8$,
$3/\sqrt d$ at quadratic characters with $d\equiv5\bmod8$,
and $5/\sqrt d$ otherwise. Round bounds outwards to multiples
of $10^{-6}$.

For biquadratic fields enumerate squarefree $k,n>1$ giving
$a<b<625$ at $\sqrt k,\sqrt n$, and require the fundamental
discriminant $c$ at $\sqrt{kn}$ to exceed $b$.
For cyclic fields write $\Q(\sqrt k)$ for the quadratic field
of discriminant $a$. Every odd prime of $k$ must be $1\bmod4$,
since the local faithful character has order four there.
The remaining odd primes in the conductor carry quadratic
characters. If $k$ is even, the dyadic quartic factor has conductor
sixteen, so $b=c=2an$ with $n$ squarefree prime to $k$.
If $k$ is odd, use squarefree $n$ prime to $k$ and
$b=c=an$ for odd $n$ with $(k\equiv1\bmod8)$ equivalent to
$(n\equiv1\bmod4)$, and $b=c=4an$ otherwise.
Indeed the product of the quartic factors at odd primes has
even parity exactly at $k\equiv1\bmod8$. The dyadic character,
if present, is quadratic of conductor four or eight, the latter
encoded by even $n$.

These loops give $504$ biquadratic fields and $56$ cyclic
conductor triples. The latter have $a=5,8$ except for
\[
    (a,c)=(13,39),(13,52),(13,104),(17,17),(17,85),(41,41),(40,80).
\]
The last pair fails the positive test. To exclude it also in the
absence of a pseudo-unitary conjugate put
$X=P_a$, $Y=\sqrt2|\widehat p_b|$
and $r=|\widehat q_a|$, $w=\sqrt2|\widehat q_b|$.
By \eqref{eq:common-projection},
$\sqrt{40}\,r+40X^2\le2$ and $\sqrt{40}\,w+40Y^2\le2$.
Thus we may take $l(a)=.02+1.5X^2$ and
$l(b)=l(c)=.02+1.5Y^2$ above. But \eqref{eq:compact-relative}
would give
\[
 .03(X+Y)^2\le l(a)l(b)=uv\le u(2v-u)
      \le Y(X+Y)/(2\sqrt{320}),
\]
impossible since $l(a)l(b)>0$. The first inequality is
Cauchy--Schwarz.

\paragraph{Dimension bounds for the search.}
In the positive branch through $D=10^{60}$,
Lemma~\ref{lem:q23-positive-field-bound} gives $N_K(D)<223^3D<H_*$
and $D_l<223$ for $l\ne0$. For the other branch all four
$D_l$ lie in $(1,H_*)$ by the reciprocal mass and norm bounds.
For $l\ne0$ we have
\[
        4p_l\ge 2(p_l+p_0)\ge s-m|\widehat p|.
\]
Outside quadratic conductors $5,8,12$ and faithful conductors
$16,20$ one has $m|\widehat p|\le.366$ by
\eqref{eq:r23-quartic-proj} and the list, hence $D_l<500$.
At most one exception is possible. Otherwise three $p$'s are
at most $.002$ and $|\widehat p_c|\ge s-.008\ge.367$
by inversion at $c$, exceeding $P(c)$.

We sharpen the remaining bound to $D_l<10^6$. Suppose
$p_l\le10^{-6}$, and write $i,j$ for the other two nonidentity
elements. Use the character of Lemma~\ref{lem:compact-pair}
for the pair $\{0,l\}$ and put $P=m|\widehat p|$,
$Z=|\widehat q+\widehat y|$. Then $P\ge s-.000004$.
At conductor five or at an even conductor, respectively,
Lemma~\ref{lem:r23-two-vacuum-layers} gives
\[
 mZ\le .895-4.47P^2,\qquad
 mZ\le .708-2.828P^2 ,
\]
using $d/m^2\ge8$ at even conductor. All other conductors
were already excluded. In either case
$7s^2-8s+3-mZ>.66$ by completing the square.
Apply \eqref{eq:compact-pair-inversion} both to $\{0,l\}$ and
its complementary pair. Since $4(.015)+2\sqrt{6(.015)}=.66$,
both $x=q_0+q_l$ and $t-x=q_i+q_j$ exceed $.015$.
Put $\epsilon=5\cdot10^{-9}$. Now $q_i q_j\ge
\epsilon(t-x-\epsilon)$ and $s\le P+.000004\le.500004$.
Since $A_0<A_l$ and $N_K(A)\ge1$,
\[
 p_l\ge q_l\sqrt{q_iq_j/(p_ip_j)}
 \ge\frac{x\sqrt{\epsilon(t-x-\epsilon)}}{.500004}>10^{-6}.
\]
The minimum for fixed $t\ge1/4$ is at an endpoint
$x=.015,t-.015$, giving the contradiction.
 \subsection{Exact enumeration of quartic rays}
\label{sec:r23-quartic-rays}

We describe the common calculation in
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/arithmetic_certificate/quartic_r23_fields.py}{\nolinkurl{arithmetic_certificate/quartic_r23_fields.py}}.
Enumerate a totally positive integral $d$-number $W$ up to rational
scaling, assuming its conjugates $W_0,W_1,W_2,W_3$ satisfy
\[
 1<W_i\le W_0\le P,\quad W_i\le T\ (i\ne0),\quad
       \text{at least two nonprincipal }W_i\le S,\quad S\le T\le P.
\]
For $D$ take $P=H_*$, $S=500$ and $T=10^6$ if $a\le12$,
$T=500$ otherwise. For $E$ after fixing $D$ take $P=S=T=\Tr_K D$.
The enumeration allows repeated conjugates.

\paragraph{Coordinates.}
In a biquadratic field use $1,\sqrt a,\sqrt b,\sqrt c$,
numbering the involutions by the radical they fix.
In a cyclic field put $d=a$, and write $n$ for the conductor
parameter above. Take
\[
\begin{array}{c|rrrrr}
 d&5&8&13&17&41\\ \hline
 h&1&2&3&4&4\\
 l&2&2&2&1&5\\
 r/n&10&8&26&17&41
\end{array}
\qquad
 Y^2=r+(rh/d)\sqrt d,\quad Z^2=r-(rh/d)\sqrt d,
 \qquad YZ=(rl/d)\sqrt d .
\]
Use the basis $1,\sqrt d,Y,Z$ with positive radicals.
Here $h^2+l^2=d$, so $\sqrt d\,Y=hY+lZ$,
$\sqrt d\,Z=lY-hZ$ and a generator $\sigma$ sends
$(Y,Z)$ to $(Z,-Y)$. Use the indices $0,1,2,3$ for the identity,
$\sigma^2,\sigma,\sigma^3$.

To check the fields, all remaining cyclic conductor pairs have
just one quartic local factor. The odd quadratic factors and even
parity therefore specify the character up to inversion (at conductor
sixteen the two choices of parity are distinct up to inversion).
At $n=1$, the basis determinant gives no ramification outside
$2d$. For $d=8$ this is the real field of conductor sixteen
by the cosine formula. At $d=5,13$ the radicand $Y^2/4$ has odd
norm $d$, so its relative discriminant divides $4(Y^2/4)$.
The dyadic conductor exponent is at most two, and even parity
requires exactly two. At $d=17,41$ the radicand is $1\bmod4$
in the quadratic order, giving odd conductor. For general $n$
adjoining $\sqrt n$ shows that the faithful character is twisted
by its quadratic character. This gives exactly the conductors above.

All integral elements have coordinates in $\frac1{16}\Z^4$.
In the biquadratic case use the three relative traces.
In the cyclic case the basis index is $16r/c$ by the trace
determinant. Where this exceeds sixteen ($d=5,13$ with odd $c$),
$Y/2,Z/2$ are integral and the enlarged span has index eight.
To find the primitive integral point on a positive rational ray
clear denominators, remove the gcd and test the divisors of sixteen
as denominators in decreasing order, using the characteristic polynomial.
To compare elements in the real embedding, split off the part fixed
by the first involution. The other part times the positive third
basis element is quadratic. For opposite signs compare the squares
of the two parts in the quadratic field.

\paragraph{Quadratic units.}
For a totally positive unit $r=(x+y\sqrt d)/2$ in a real quadratic
field of fundamental discriminant $d$, we use
\[
 x^2-dy^2=4,\qquad x+2=m k_0^2,\qquad
 B=\frac{m k_0+(y/k_0)\sqrt d}{2},\qquad
 B^2=mr,\qquad N(B)=m
\]
with $m$ squarefree. Include $r=1$. For each trace encountered the
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/arithmetic_certificate/quartic_r23_fields.py}{code} checks that such $m\mid d$ exists and $k_0\mid y$.
Thus $B$ is integral and primitive by its squarefree norm.
Any positive integral element with quotient by its conjugate equal
to $r$ is a positive integer multiple of $B$.
The trace cutoff for $1/L\le r\le U$ is $U+1$ for $y>0$
and $L+1$ for $y<0$. For $d=5,8,12,13$ the least solutions with
$y>0$ have $(x,y)=(3,1),(6,2),(4,1),(11,3)$ respectively,
giving the list by powers. For $d\ge17$, $x/y$ at $y>0$ differs
from $\sqrt d$ by $4/(y(x+y\sqrt d))<1/(2y^2)$.
Its reduced fraction is a continued fraction convergent by
Legendre's criterion. The common divisor is one or two, so test
convergents of norm four and doubles of convergents of norm one.

\paragraph{Biquadratic reconstruction.}
For $\{i,j,k\}=\{1,2,3\}$ take the quadratic units
\[
             r_i=\frac{W_0W_i}{W_jW_k}\in[1/T,PT].
\]
These are units by the $d$-number property. In the description above
the three $m$'s agree, since $W_0W_i=h B_i$ with $m h^2=N(W)$.
Require $r_i/r_j=(W_i/W_j)^2\le T^2$ for all $i,j$ and that the
second smallest $r_i$ is at most $S^2$ times the least. It suffices
to test these comparisons with outward bounds, using
$x/2\le r\le x$ if $y\ge0$, $1/x\le r\le2/x$ if $y<0$.
Set
\[
     Y_0=B_1 B_2 B_3/m,\qquad Z_0=Y_0+B_1+B_2+B_3 .
\]
Then $W_0^2=hY_0$ and $W_0\Tr_K W=hZ_0$.
Test $Z_0^2=Y_0\Tr_K Z_0$ and use the ray of $Z_0$.

\paragraph{The cyclic relative units.}
Write $j=\sigma^2$ and consider the totally positive units $R$
with $Rj(R)=1$. Map them to $(\log R,\log\sigma R)$ in the plane.
The image is discrete, since bounding both coordinates bounds
all conjugates of an algebraic integer. It is invariant under a
quarter turn. Every nonidentity $R$ generates $K$ since $j$ inverts
it. As in Lemma~\ref{lem:compact-height},
\[
        |(R-1/R)(\sigma R-1/\sigma R)|\ge c/\sqrt d .
\]
Consequently every nonzero logarithm vector has length greater than
$\log(c/\sqrt d)/\sqrt2$.

For each field \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/arithmetic_certificate/quartic_r23_fields.py}{the file} gives a witness $U$ in the indicated basis,
tabulating $4U$. It verifies integrality, positivity, $Uj(U)=1$,
$U>1$, and
\[
       U+U^{-1}=(x+y\sqrt d)/2,\qquad y>0,\qquad xd^2<c^4 .
\]
Thus $|\log\sigma U|\le\log U<4\log(c/\sqrt d)$.
A shortest nonzero vector and its quarter turn generate the full
lattice, by rounding both coordinates in this orthogonal basis.
The square lattice generated by $U,\sigma U$ therefore has index
less than $64$ by the squared length comparison.

To certify index one, if a prime $p<64$ divides the index, some
$U^i(\sigma U)^l$ with $(i,l)\ne(0,0)$ modulo $p$ must be a $p$th
power in the relative group. For odd $p$ test the $p+1$ lines over
$\F_p$. At each auxiliary prime $\ell\le6000$ prime to $2\Delta$
with $p\mid\ell^4-1$, any such power raised to $(\ell^4-1)/p$
must reduce to one modulo $\ell$, since the residue degrees divide
four. The calculation eliminates every line. At two the kernel is
stable under interchange of the coordinates, so must contain
$(1,1)$ if nontrivial. If $U\sigma U=V^2$ in the relative group,
\[
       B=2+U\sigma U+(U\sigma U)^{-1}=(V+1/V)^2 .
\]
In the quadratic subfield both $N(B)$ and
$\Tr(B)+2\sqrt{N(B)}$ must be squares of integers, by total
positivity of $V+1/V$. This test fails in every field.

\paragraph{Cyclic reconstruction.}
Put $R=W_0/W_1$, $R'=\sigma R=W_2/W_3$ and $R_*=\max(R',1/R')$.
For $R=U^i(\sigma U)^l$, inversion in the orthogonal logarithm
basis gives
\[
       \max(|i|,|l|)\le\log(PT)/\log U
\]
since $1\le R\le P$, $1\le R_*\le T$. Use integer powers of the
lower bound $\lfloor U+1/U\rfloor-1\ge2$ in this test.
Enumerate the quadratic unit $r=W_0W_1/(W_2W_3)\in[1/T,PT]$
and require
\[
         1/S^2\le rR_*/R=(W_1/\min(W_2,W_3))^2\le T^2 .
\]
As before these tests may be weakened by outward rounding.
For $X=R,R_*$ \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/arithmetic_certificate/quartic_r23_fields.py}{the code} bounds $X$ by $\lfloor X+1/X\rfloor\pm1$.
For the lower comparison $1/S^2\le rR_*/R$, at least one of
$W_2,W_3$ is at most $S$. For the upper comparison take the
disjunction $rR_*/R\le S^2$ or $R_*\le S$. The latter option
covers $W_1>S$.

Two inexpensive preliminary checks use outward rounding.
For a positive power product $X=U^i$ or $(\sigma U)^i$, the integer
$\lfloor\log_2(X+1/X)\rfloor$, with sign reversed if $X<1$,
approximates $\log_2 X$ within one. The bit length of the quadratic
floor gives this integer exactly. Thus the sum of two such estimates
has error at most two when testing $R\in[1,P]$ and $R_*\le T$.
For the $D$ search also use $W_2/W_3,W_3/W_2\le20$ in biquadratic
fields with $b\ge13$, and $R_*\le200$ in cyclic fields except
$c=16,20$. These follow from $p_l\le s$ and
$4p_l\ge s-m|\widehat p|$ for $l=2,3$, using
$m|\widehat p|\le.289,.366$ respectively.

Write $B$ for the quadratic element associated to $r$.
Then $C=B(R+1/R+2)$ is a positive rational multiple of
$(W_0+W_1)^2$. Its quadratic norm must be square.
With $C'$ its quadratic conjugate, the ray of $W$ is that of
\[
               B(1+R)\bigl(C'+\sqrt{N(C)}\bigr).
\]
Indeed the last factor is proportional to
$(W_2+W_3)\Tr_K W$, whereas $B(1+R)$ is proportional to
$W_0(W_0+W_1)$, with positive rational constants. The factor
$(W_0+W_1)(W_2+W_3)$ is the positive rational norm of
the relative trace.
 \subsection{Reconstruction and descent in quartic degree}
\label{sec:r23-quartic-descent}

\begin{theorem}\label{thm:r23-quartic-complete}
Every complex fusion category $\mathcal C$ of rank seven with
$[\Q(\FPdim\mathcal C):\Q]=4$ has a pseudo-unitary Galois conjugate.
If $\FPdim\mathcal C\le10^{60}$, its ring is
$K_0(\mathrm{SU}(2)_{13}^{\mathrm{ad}})$.
\end{theorem}

\begin{proof}
It suffices to treat the absence of a pseudo-unitary conjugate at
all dimensions and the positive case through the indicated bound.
We use the preceding enumeration. Run
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/arithmetic_certificate/quartic_r23_descent.py}{\nolinkurl{arithmetic_certificate/quartic_r23_descent.py}}, which uses
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/arithmetic_certificate/quartic_r23_dimensions.py}{\nolinkurl{quartic_r23_dimensions.py}} and \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/arithmetic_certificate/quartic_r23_fields.py}{\nolinkurl{quartic_r23_fields.py}}
in the same directory. All calculations use integers and fractions.

\paragraph{Fixing the ordinary scale.}
Write $D=hW$ for $W$ primitive on one of the enumerated rays and
$h\in\Z_{>0}$. Set $n=N(W)$, $s_0=\Tr_K(1/W)$. Require
\[
  n\le H_*,\quad s_0<h\le 8s_0/3,\quad
  4\Delta\le nh^4\le H_*,\quad \Delta\mid nh^4 .
\]
The first place of $W$ is the strict maximum, since $D$ generates
$K$. In a biquadratic field no $W_0W_i$ for $i\ne0$ is rational by
Lemma~\ref{lem:compact-primitive}.

For $g\in G$ put $u_g=W/g(W)$. These are the Perron evaluations
of the common integral induction units $U_g$ of Lemma~\ref{lem:common-induction}.
In the mixed case let $j$ be the involution fixing the complementary
quadratic pair. If all complementary codegrees are rational use
each involution in turn. For $g$ representing either coset modulo
$\langle j\rangle$, the class $U_{gj}-U_g$ is supported on the
Perron factor. By multiplying it by monomials in the $U_i$ and
taking the unit coefficient, $h$ must divide every number
\begin{equation}\label{eq:r23-quartic-gcd}
   \Tr_K\left[
        \bigl(gj(1/W)-g(1/W)\bigr)
            \prod_{i\ne0}u_i^{e_i}\right],
                   \qquad 0\le e_i\le3 .
\end{equation}
Reject if a number is nonintegral, and otherwise take the gcd.
It is nonzero since the combination for $(U_j-1)^2$ is positive.
If the gcd is $c_0$, enumerate divisors $h$ in the indicated range
by testing $h$ or $c_0/h$, whichever has the smaller upper bound.

Use $s=s_0/h$ and the ordinary Fourier inequalities
\eqref{eq:r23-quartic-proj}. The nonconstant coefficients are
computed directly in the radical basis. In biquadratic coordinates
a coefficient of $1/D$ at $d$ is four times its $\sqrt d$ term.
In cyclic coordinates $1/D=A+B\sqrt d+CY+JZ$ the squared
modulus at either faithful character is
$4(C^2+J^2)(Y^2+Z^2)$. These formulas also permit a
preliminary test on a ray, by scaling to the minimum admissible
$s$ of $3/8$. For rational complementary codegrees require
$s\ge2/5$ and the divisibilities \eqref{eq:r23-quartic-gcd}
for every involution.

\paragraph{Enumerating the complement.}
Use the support of $N(D)$ for all ordinary and signed codegrees by
Lemma~\ref{li:primes}. All codegrees and their
conjugates are at most $D$, by Perron domination of character
entries. Use the integer cap $C_0=\Tr_K D$.
For three rational ordinary codegrees $g\le f\le k$ take
$4\le g\le3/(1-s)$. With $a_0/b_0=1-s-1/g>0$ in lowest terms,
enumerate
\[
            (a_0 f-b_0)(a_0 k-b_0)=b_0^2 .
\]

The following mixed search applies to either quotient. Write $s_1$
for $s$ or $t$, and $N_1$ for $N(D)$ or $N(E)$, respectively.
Use a quadratic subfield of discriminant $d$ and take the ratio
$F/F'>1$ of the two codegrees, a totally positive unit of size
at most $C_0$. The quadratic list above gives
\[
     F=k(u+v\sqrt d)/2,\qquad F+F'=ku,\qquad
     FF'=k^2m,\qquad x=F/F'+F'/F
\]
with $k$ a positive integer. Here $u$ denotes the trace of the
primitive quadratic element. Put $a_0/b_0=1-s_1$ in lowest terms.
The singleton $g$ satisfies $4\le g\le C_0$ and
\[
         1-s_1=1/g+u/(km),\qquad km(a_0g-b_0)=ub_0g .
\]
Thus $a_0g-b_0$ divides $ub_0^2$, by multiplying the last equation
by $a_0$ and reducing modulo $a_0g-b_0$. Outside the support of $N_1$
its valuations equal those of $ub_0^2$, since $b_0,g,k,m$ have
that support containment. In both divisor searches require
the divisor to be $-b_0\bmod a_0$. To shorten the lists,
split the allowed prime powers into two groups and match a
product $x$ in the first with products of residue
$-b_0 x^{-1}\bmod a_0$ in the second. Nonunits modulo $a_0$
are impossible. Omit ordinary spectra
$(4,4,16)$ or $u/(km)=1/2$ with $g<10$ by
Lemma~\ref{lem:compact-four-mass}.

Require $2d\le ku\le2C_0$, $d\mid ku$ by the row-difference
calculation, and $N_1 gk^2m/(\Delta d)$ an integer square by
the regular determinant. In the appropriate projection bound
\eqref{eq:r23-quartic-proj} the pair contributes
\[
           2(1/F-1/F')^2
             =2\left(\frac{u}{km}\right)^2\frac{x-2}{x+2}
\]
at its own conductor, zero elsewhere.
Finally test integrality and positivity of the unit coefficients of
$\prod_{i\ne0} U_i^{e_i}$, $0\le e_i\le3$. Each induction object
contains the unit and all evaluations are totally positive.
In the mixed pair the contribution with $l$ factors moving that pair
is
\[
        W_l=\frac{(F/F')^l}{F}+\frac{(F'/F)^l}{F'},\qquad
        W_0=W_1=1/F+1/F',\quad W_{l+2}=xW_{l+1}-W_l .
\]
A rational codegree contributes just its reciprocal.

\paragraph{Character fields of rational codegrees.}
The complementary algebra for a mixed pair is already determined.
For a rational triple $a_1,a_2,a_3$ the absolute discriminant of
the maximal complementary order times a square must equal
\[
                   J=\frac{N(D)a_1 a_2 a_3}{\Delta}.
\]
Indeed the trace of the regular representation on each character
factor is the based trace weighted by the corresponding codegree,
and the based trace pairing is unimodular. Thus require $J$ an
integer, testing the split algebra when it is square.
A cubic factor needs three equal codegrees, here $f=5,6,8$.
It is cyclic by cyclotomicity, and its discriminant divides
$f^3$ by Lemma~\ref{li:conductor}. This is impossible since its
conductor squared would have to divide $f^3$, while the conductor
contains nine or a prime one modulo three.

At a repeated $f$ test a quadratic factor of fundamental
discriminant $d$, with $|d|\mid2f$ by the squared length of the
difference of the two rows. Also $|d|\le f$ since a nonzero
difference must involve at least two coordinates by Perron
orthogonality. Require $J/|d|$ an integer square.
For $d<0$ there would be one dual pair of simples, since duality
then has a one-dimensional negative eigenspace. The two rows differ
only there, forcing $f=|d|z^2$ for an integer $z$.

\paragraph{An integral lattice containing every possible basis.}
In a surviving product of fields let $\mathcal O$ be its maximal
order. Equip the real span with
\[
                 (v,w)=\tau(vw^*)=\sum_\chi v_\chi\overline{w_\chi}/f_\chi .
\]
For the quadratic factor use $1,(\epsilon+\sqrt d)/2$ with
$\epsilon=d\bmod2$. For $K$ use the integral residue classes modulo
the span of the four radical basis elements, testing integrality by
the characteristic polynomial on the denominator-sixteen grid.
The number of classes is checked by the trace determinant.
All $U_i$ are explicit in these coordinates, with value
$f_\chi/i(f_\chi)$ on each row.

Generate $\mathcal U=\Z[U_i:i\in G]$ by closing the span under
multiplication by the generators using row Hermite form.
Check integrality of its pairings. Any sought order $B$ satisfies
\[
             \mathcal U\subset B\subset
             L=\{v\in\mathcal O:(v,\mathcal U)\subset\Z\},
\]
since character entries are algebraic integers. To impose the
congruence $(v,a)\in\Z$ on a current basis $v_i$ of the lattice,
clear its denominators by $m$, adjoin the coordinate
$m(v_i,a)\bmod m$ in front of each row, and add $(m,0,\ldots,0)$.
A row Hermite basis with leading coordinate zero gives the required
kernel after that coordinate is removed. Similarly impose
$\tau(v)=0$ exactly to obtain the rank-six lattice $L\cap1^\perp$.

Enumerate all vectors of squared length one in the latter lattice.
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/arithmetic_certificate/quartic_r23_descent.py}{The script} reduces a basis by integer transvections and exchanges,
rechecks its Gram matrix, and uses exact Gram--Schmidt coefficients
$\mu_{ji}$ and squared lengths $h_i$. Assign coordinates $n_i$ from
last to first, retaining
\[
       h_i\left(n_i+\sum_{j>i}\mu_{ji}n_j\right)^2
                 \le\text{remaining squared length}.
\]
Integer square roots with one unit of outward rounding suffice
before the exact test. In the ordinary search take only vectors
with first Perron value at least one.

Choose all unordered sets of six mutually orthogonal retained vectors
closed under conjugation. Together with the unit they give an
orthonormal basis. Test
$\tau(v_i v_j v_k)\in\Z_{\ge0}$ on all nonunit triples,
giving all remaining structure coefficients up to duality.
The counts by stage are
\[
\begin{array}{lrr}
\toprule
 &\text{biquadratic}&\text{cyclic}\\
\midrule
 \text{fields}&504&55\\
 \text{projective rays returned}&164947&73204\\
 \text{ordinary dimensions}&1041&103\\
 \text{rational complementary spectra}&130&40\\
 \text{mixed complementary spectra}&33&20\\
 \text{products of fields}&91&50\\
 \text{orthonormal frames}&157&229\\
 \text{nonnegative integral tables}&1&3\\
\bottomrule
\end{array}
\]
Writing the tuple for $16D$ in the radical basis, the only three
spectra supporting these tables are
\[
\begin{array}{c|r|c|r}
 (a,b,c)&16D&\text{complement}& N(D)\\
\hline
 (5,15,15)&(480,120,60,60)&
       5,\ (15\pm3\sqrt5)/2&50625\\
 (8,12,24)&(526848,186240,152064,107520)&
       4,\ 12(2\pm\sqrt2)&21233664\\
 (5,40,40)&(423680,189440,113920,70400)&
       5,\ 8,\ 8&40960000 .
\end{array}
\]
Swapping the two labels of codegree eight exchanges the
two frames at conductor forty.

In the positive case require $dO_\eta\le1$ by the first moment.
This excludes conductor forty since $40O_\eta=2$ on the
faithful character. In the biquadratic table $12O_{12}=1$,
with all of this cost at the Perron orbit. Orthogonality of the
two local layers, or the bounds for $2S\pm V$, forces
$\widehat y_{12}=0$. In the unique basis all simples are self-dual. The coefficients
of $\sqrt{12}$ in the seven numbers $48d_i/D$, in some order, are
$-1,-1,-1,2,0,0,0$. Indeed $1/D=(28-5\sqrt8-4\sqrt{12})/192$.
Any signed sum of these coefficients is odd, contradicting
$\widehat y_{12}=0$.

The table at fifteen is identified as follows. Index the simples
by $i=0,\ldots,6$ using the distinct numbers of constituents in
their squares, $1+\min(2i,13-2i)$. The products give exactly
$N_{ij}^k=1$ for $|i-j|\le k\le\min(i+j,13-i-j)$ and zero
otherwise, the even labels at level thirteen.

\paragraph{The signed comparison.}
The odd norm at fifteen forces a pseudo-unitary conjugate by
dyadic transfer. For the two other spectra suppose that there
is no such conjugate. Recall that the signed dimension character
has four conjugates, even if its codegree $E$ has fewer.
For conductor forty, $p=(11-4\sqrt5-Y+Z)/80$ in the radical
basis gives $5O_5=1$ and $40O_\eta=2$ at each faithful
character. Thus $\widehat q_\eta=\widehat y_\eta=0$ on
the faithful modes, and $\widehat q_5+\widehat y_5=0$
since $\eta_5(2)=-1$, by Lemma~\ref{lem:r23-two-vacuum-layers}.
Consequently $E\in F=\Q(\sqrt5)$ and $q+y$ is rational.
Transport to maximize $E$. Since $D\mid E$ and
$N_K(D)=6400^2$, we have $N_F(E)\ge6400$. Thus Lemma~\ref{lem:compact-four-mass} gives
$1/4\le t=2\Tr_F(1/E)\le4E/6400$, so $E\ge400$.
But Lemma~\ref{lem:r23-two-vacuum-moments} and
$|e(z)|\le\sqrt{7E}$ give
\[
 5/7\le t+Q=4(q+y)\le 4/E+4\sqrt{7/E}<5/7 .
\]

It remains to consider the biquadratic spectrum.
If the signed complement has an irrational codegree, it consists
of a singleton of codegree $g\ge4$ and a pair with codegrees
$H,H'$ in a quadratic subfield $F$ of conductor $d$. Put
$M=N_F(H)$ and $u=1/H+1/H'=1-t-1/g$.
The signed unit coefficient of $L$ in Lemma~\ref{lem:common-induction}
is one and its dimension orbit contributes $s$. The remaining
evaluations $b,x,x'$ are totally positive algebraic integers,
with $b$ rational and $x,x'$ conjugate over $\Q$. Thus
\[
 1-s=b/g+\Tr_F(x/H)\ge 1/g+2/\sqrt M .
\]
At the character of conductor $d$ this gives
\[
 T_d=|\widehat q_d|^2+2u^2-8/M
 \ \ge\ |\widehat q_d|^2+2(s-t)(2-s-t-2/g).
\]

Take the rays
for $E$ with cap $C_0=\Tr_K D$. For a primitive representative $W$ use every integer
multiple $E=hW$ satisfying
\[
    1/4\le t=\Tr_K(1/W)/h<1,\qquad h\Tr_K W\le4C_0 .
\]
Take $E_0=\max E_i<D$, require $A=E/D$ integral with unique minimum
at zero, and require $N(D)\mid N(E)$ with the same prime support
by Lemma~\ref{li:primes}. This gives $172$ choices for $E$.

First apply the projection bounds of \eqref{eq:r23-quartic-proj}
with $|\widehat q|^2$ in place of $T_\eta$.
Let $n_i^+$ and $n_i^-$ be the squared lengths of $U_i$ in the
ordinary and signed quotients. In either quotient, with dimension
$W$ and mass $s_1=\Tr_K(1/W)$, the squared length is
\[
     \Tr_K\!\left(\frac{(W/i(W))^2}{W}\right)+1-s_1
      +\begin{cases}
        (x-2)(1/F+1/F')&\text{if }i\text{ interchanges the pair},\\
        0&\text{otherwise}.
      \end{cases}
\]
This is the formula for $W_2$ above. Before the signed pair is
known, omitting the last term gives a lower bound $l_i$ for $n_i^-$.
Require $n_i^+\ge l_i$ for all $i$. For each $i$ fixing the signed
complementary codegrees, also require
\[
     n_i^+-l_i\in4\Z,\qquad
                 \Tr_K(i(A)/E)-s\in\Z .
\]
The first test follows by taking the sum and difference of the two
lift multiplicities of each simple, the second from
Lemma~\ref{lem:common-induction}. No case with all three signed complementary
codegrees rational survives these tests and $t\ge s$.
For mixed codegrees, applying the last tests to their fixing
involution $j$ leaves eleven choices of $(E,j)$. Grouped by
$d=\disc K^{\langle j\rangle}$, they give the following values.
The last column gives a common lower bound in each line.
\[
\begin{array}{c|c|c|c}
 d & t & \text{counts in order} & |\widehat q_d|^2\ \text{at least}\\ \hline
 8&7/24,\ 29/96,\ 29/108&3,1,1&0\\
 8&17/48,\ 29/72,\ 5/12&1,1,2&25/288\\
 12&1/4&1&0\\
 24&11/36&1&0
\end{array}
\]
Here $s=7/12$ and \eqref{eq:r23-quartic-proj} gives
$T_d\le C_d$ with $(C_8,C_{12},C_{24})=(13/48,1/6,1/6)$.
Since $t<s$ and $g\ge4$, we need
\[
 |\widehat q_d|^2+2(7/12-t)(11/12-t)\le C_d.
\]
Only $d=8$, $t=5/12$ is possible. If $g\ge5$, the second
term in the original lower bound is at least $1/5$, larger
than $13/48-25/288$. Hence $g=4$ and $u=1/3$.
The inequalities $2/\sqrt M\le1-s-1/g$ and
$25/288+2u^2-8/M\le13/48$ give
\[
                     144\le M\le2304/11 .
\]
By Lemma~\ref{li:conductor}, $8\mid M$. Also $H/H'$
is a unit of trace $Mu^2-2=M/9-2$, so $72\mid M$. Hence
$M=144$ and $H+H'=Mu=48$, giving $H=24\pm12\sqrt3$,
impossible in $\Q(\sqrt2)$. This proves pseudo-unitarity up to
Galois conjugacy. Transporting a spherical structure back gives
sphericality.
\end{proof}
 \subsection{Positive spherical dimension above the finite search}
\label{sec:q23-high}

It remains to treat $D>10^{60}$ in
Section~\ref{sec:q23-modes}. We give the arithmetic details of
the sieve in \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/arithmetic_certificate/quartic_high.py}{\nolinkurl{quartic_high.py}}. In
\eqref{eq:q23-H} and \eqref{eq:q23-J} the error is below
$10^{-12}$ for all the coefficients used below. Use $s\ge2/5$
with $(l,m)=(1,0)$ and
\eqref{eq:q23-linear} with $(l,1)$ for $0\le l\le5$.
This leaves $36$ conductor triples, on which
$\sum H_\eta(4,1)<3.471$. At a faithful cyclic mode use
the local quartic character of conductor $5,16$ or $17$
for quadratic discriminant $5,8$ or $17$ respectively,
with the quadratic twist determined
by parity and conductor. Thus the phases at two and three
are fixed up to simultaneous conjugation. For example,
at $(5,40,40)$ the quartic character modulo five is odd.
The faithful character is even, so the local factor of conductor
eight must be the odd one, $\bigl(\frac{-8}{\cdot}\bigr)$.
Its value at three is $+1$.

First, every complementary codegree is at most
$B=230D^{1/4}$. Indeed a rational codegree divides $D$ and
$N_K(D)<223^3D$. In the mixed case write the singleton as $g$
and the pair as
\[
 F_\pm=(T_0\pm B_0\sqrt h)/2,\qquad
 n=F_+F_-,\quad b_\pm=1/F_\pm,\quad
 z_\pm=\chi_\pm(\nu_2)b_\pm ,
\]
where $h$ is the quadratic discriminant and $B_0>0$.
At mode $h$ the bound on the absolute Fourier coefficient
of $lp+my$ sharpens to
\begin{equation}\label{eq:q23-target}
 \sqrt{H_h(l,m)^2-2(w_+-w_-)^2},\qquad w_\pm=l b_\pm+m z_\pm ,
\end{equation}
by projecting onto the normalized difference of the pair labels.
For $(l,m)=(4,1)$ use
$w_++w_-=2w_+-(w_+-w_-)$ and
$|z_+|\le\sqrt{7/F_+}$. With $t_g=\chi_g(\nu_2)$,
\[
 4\le5-(4+t_g)/g
 \le \sum_{\eta\ne1,h} H_\eta+\sqrt{3/2}\, H_h
          +8/F_++2\sqrt{7/F_+}+10^{-12}.
\]
Here $4+t_g\le g$ by the singleton bound below. The sum with
the enlarged coefficient and the error is below $3.774$ on the
$36$ triples, proving $F_+<1000$. The same $B$ bounds the three
nonphysical conjugates of $D$.

\paragraph{Generation and the third moment.}
The pointed part has order at most two since the regular
idempotent of an integral subcategory of dimension $n$ gives
$1/n\ge s$. Suppose an involution acts on the simples by
$k$ transpositions. Its negative eigenspace has dimension $k$
and reciprocal mass $1/2$ by the idempotent $(1-g)/2$.
At $k=1$ this gives a codegree two. At $k=2$ use
Lemma~\ref{lem:q-negative-fours} since the Perron orbit
has four labels.
At $k=3$ the positive eigenspace is exactly the Perron orbit.
Thus $s=1/2$ and $Q=1$ by the idempotent $(1+g)/2$.
Indeed the fixed simple gives $\nu_2(g)=1$ by
Lemma~\ref{lem:invertible-induction}.
The projected trace form on the four orbit representatives
has diagonal $1/2,1/2,1/2,1$ since projection averages each pair.
Hence $N_K(D)=8\Delta i^2$ for the Perron order index $i$.
This forces total ramification at two. Otherwise
$v_2(N_K(D))$ is even, as is $v_2(\Delta)$ since in the cyclic
case the quadratic subfield is then unramified there.
All conductors are now even, so \eqref{eq:q23-H} gives
$2s+Q\le2(1/\sqrt8+2/\sqrt{16})+10^{-12}<2$.
Here distinct even positive quadratic discriminants start at
$8,12,24$, and a faithful cyclic conductor has dyadic part
sixteen. This excludes all nontrivial invertibles.
Lemma~\ref{lem:small-modules} now excludes
proper nonintegral subcategories since every ring on its list
has a nontrivial invertible. Every nonunit simple generates.

For any simple $X$ of Perron dimension $d_X$,
\begin{equation}\label{eq:q23-cubic}
 d_X(W_z-d_X^2/D)\le (1+|z|)\sqrt B.
\end{equation}
Indeed $\Re(z\xi)\le1$ on the cube roots of unity, so
$\Re(z\nu_3(X))\le[X^3:1]$. In character inversion the two
principal terms give the left side. The remaining indicator
terms have absolute sum at most $|z|\sqrt B$ by column
orthogonality and $\sum |\chi_i(X)|^2/f_i=1$, and the remaining
cubic terms are bounded by $\sqrt B$ in the same way.
Put $\epsilon=10^{-5}$. If $W_z>.02$, every simple has
dimension at most $3\sqrt B/\epsilon$ or at least
$\sqrt{(W_z-\epsilon)D}$. The first set is closed under tensor
products since $9B/\epsilon^2<.1\sqrt D$, and cannot include
every simple. Thus the second bound holds at every nonunit.

\paragraph{The least nonunit dimension.}
Project the unit onto the span of the four Perron rows and
divide by $s$. This gives the least-norm vector with first
coordinate one perpendicular to the complementary characters.
Its tail has squared length $1/s-1\le3/2$. Subtract this vector
from the Perron row. If $W_z>.02$, the resulting tail is
strictly positive and has norm at most $\sqrt D$.
Divide it by its smallest coordinate and write $g_0$ for the
squared norm after division. Thus $g_0\ge6$, and
\eqref{eq:q23-cubic} gives
\begin{equation}\label{eq:q23-orthant}
 W_z\le 1/g_0+2\epsilon,
\end{equation}
since the least dimension off the unit is at most
$\sqrt{D/g_0}+\sqrt{3/2}$.

Consider any integral row of unit entry one and squared length
$f$ in the span of the complementary characters. Its six tail
entries give a relation on these positive coordinates, so $f=2$
is impossible. When $n=f-1$ is odd, starting all variables at one
leaves a deficit at least one on one side. The increments have
sum at least $1/\lfloor\sqrt n\rfloor$ and squared sum at least
$1/n$. Thus $g_0\ge6+2/\lfloor\sqrt n\rfloor+1/n$.
For $n=3,5,7,9$ use the stronger bounds $9,17/2,29/4,29/4$
respectively. At three one variable must reach two. At five
the relation has absolute values $(2,1)$ or five ones, so one
variable reaches two or two average at least $3/2$.
At seven and nine the smaller side has total coefficient at
most three and largest coefficient at most two. Even with
coefficients two and one, making up a deficit of one costs
at least $(3/2)^2-1=5/4$, by increasing the variable of
coefficient two first.

\paragraph{Complementary orbit sums.}
Let $w_i$ sum the labels in one complementary Galois orbit
of size $m_i$ and put
\[
 u_i=\sum 1/f,\quad v_i=\sum\chi(\nu_2)/f,\quad
 s=1-\sum u_i,\quad Q=1-\sum v_i,\quad
 L=s^2+4\sum u_i^2/m_i .
\]
Let $r_i$ be the common rational content of the codegrees,
so $r_i=f$ at a rational codegree. This integer clears the
denominators of the sum of the corresponding primitive idempotents.
Indeed for a mixed pair $F_+/r_i$ has squarefree norm supported
at ramified primes, so its inverse belongs to the codifferent
of the quadratic field.
At a prime not dividing $r_i$, the integral idempotent of
this orbit cuts out a union of residue blocks. Hence $w_i$ is
a sum of decomposition columns and is fixed by the local factor
by Lemma~\ref{li:decomp}. Thus on $Sw_i$ only primes dividing
$r_i$ occur in the twist orders. At twist one the entries of
$Vw_i$ if $2\nmid r_i$, and $U_1w_i$ if $3\nmid r_i$, equal
those of $Sw_i$ by Lemma~\ref{li:frobenius} and rationality of
this column.

On an orbit with rational codegree $f$ put $t=fv_i$. Then
\begin{equation}\label{eq:q23-tvals}
 t=m_i\ (f\text{ odd}),\quad t\in2\Z\ (f\text{ even}),\qquad
 12t^2+(m_i f-4t)^2\le3m_i f^2 .
\end{equation}
For even $f$ the integral sum of the formal rows has square
$f$ times itself and unit entry $m_i$, so the indicator is
$m_i f$ modulo two by rotation parity. The squared norm bound
uses that $Vw_i$ has value $v_i$ at each Perron label and
sum $m_i-4v_i$ on the other three.

Take a nonempty subset $J$ of orbits with
$\prod_{i\in J}r_i$ coprime to the product on its complement.
The cross entries of $S,V$ vanish. Indeed between distinct
complementary orbits at least one is a singleton, so individual entries
are rational and equal by inversion and symmetry.
Their denominator divides both contents. Modulus one is
impossible by the norm bound, since $S$ has positive vacuum
entries, and for $V$ either an orbit has size greater than one
or an odd singleton gives the $S$ entry.
Write $w=\sum_J w_i$ and $n,u,v$ for the sums of $m_i,u_i,v_i$
on $J$. Then the $S,V$ moments on $w$ are $n-4u,n-4v$.
We have
\begin{equation}\label{eq:q23-subset}
 0\le v\le2u,\quad
 2v_i^2\le v\bigl(m_i-4u_i^2-(m_i-4u_i)^2/n\bigr)\quad (i\in J).
\end{equation}
Indeed $I+V\succeq2S$ on these vectors by the local spectra
below. Also $\langle w,(I-V)w_i\rangle=4v_i$, so apply
Cauchy--Schwarz for $I-V$ and
$\langle w_i,(I+V)w_i\rangle\ge2\|Sw_i\|^2_{\rm ind}$
by averaging $1+\Re T^2$. The induction contribution includes
the four Perron entries and the sum over $J$.

\paragraph{The third moment on these sums.}
On $x$ and the orbit sums put $U=U_1$, and let $G_0$ be the
Gram form of the induction projection of their $S$-images.
We use
\[
 U\succeq4G_0-S-V-I,\quad12G_0-5S-3V-3I,\quad
 5S-2V-2I,\quad S+(V-I)/2 .
\]
For the first two inequalities rationally average the twist
powers. Explicitly substitute $(S,V,U)=(ace,bce,ade)$ with $-1/4\le e\le1$ and
\[
 (a,b)=(1,1),(-1,1),(0,-1),(0,0),\quad
 (c,d)=(1,1),(-1/2,1),(0,-1/2),(0,0).
\]
These are normalized traces of the powers at two, three and
the other primes. Use $G_0=1$ only on the all-trivial line.
For the last two inequalities use
Lemma~\ref{lem:joint-rotations}. It also gives $I+V\succeq2S$
by the five vertices.
On $x$ substitute $(I,S,V,G_0)=(1,s,Q,L)$.

Call an orbit active if $3\mid r_i$. If none is active then
$R_1=s$. Otherwise whenever $J$ contains all active orbits the
invariant induction vector gives
\[
 R_1=s+\langle w,(U-S)w\rangle/4
       \ge s+\max(2v-4u,-v/2).
\]
Let $r$ be the lcm of the active contents and $H$ the sum
of the active primitive idempotents multiplied by $r$.
By inversion and Galois symmetry
\begin{equation}\label{eq:q23-step}
 R_1=s+\sum_{\rm active}u_i-\Re\tau(\nu_3 H)/r
       \in s+\sum_{\rm active}u_i+\frac{3}{2r}\Z ,
\end{equation}
where $\tau$ denotes the based trace. Indeed the $U$ entry
from an orbit sum to a Perron label is constant on the four
labels by conjugation, and at the vacuum is the real part of
$\sum\chi(\nu_3)/f$ on that orbit. Third rotation congruence
gives $\tau(\nu_3 H)\equiv\tau(H^3)=r^2\tau(H)$ modulo
$1-\exp(2\pi i/3)$, proving the assertion.
 \subsection{The large-height enumeration}
\label{sec:q23-large-sieve}

Here are detailed parameters for the finite comparisons.
For \eqref{eq:q23-H} use $(1,0),(1,-1),(2,-1)$ and
$(l,1)$ with $l=0$, $l=j/2$ for $2\le j\le10$, or
$l=6,8,9,10,15,100$. Use \eqref{eq:q23-J} with $z=1$ and
\[
 (20l,20m)=(29,19),(36,18),(44,17),(48,17),
             (52,16),(60,15),(60,20),(76,14).
\]
Round upper square roots upwards to the next multiple of
$10^{-10}$ and use exact fractions elsewhere.
Use \eqref{eq:q23-Q} and $1/7\le Q\le1$ throughout.

For a quadratic pair of characters $(A\pm J\sqrt h)/2$
of discriminant $h$ use the integral rows $U_0=(A-eJ)/2,J$,
where $e=h\bmod2$. Their unit entries are one and zero.
Here $A^2=T_0$, $J^2=T_0/|h|$, $A\cdot J=B_0$ for Euclidean
lengths, with $T_0=2f,B_0=0$ at common rational codegree $f$.
In the imaginary case $J$ is supported on the unique dual pair.
Use the least dimension bounds on the singletons and $U_0$.
If symmetric integral rows agree modulo two, also test their
average. Its squared length is integral and congruent modulo
two to its second indicator by rotation parity.

\paragraph{Rational codegrees.}
Sort as $f\le g\le k$. Two fours were excluded above.
For two fives use their sum $w$ against the remaining label
$C$ of codegree $l$. Set $\delta_i=5S_{iC}$ on the two fives
and $r=\delta_1+\delta_2$.
By rational averaging on five-power support,
\[
 2+4\langle w,Sw\rangle\ge5\|Sw\|^2_{\rm ind},
 \qquad 2r+r^2+\delta_1^2+\delta_2^2\le0.
\]
The integral solutions $(0,0),(-1,0)$ up to interchange are
equality cases. Thus $Sw$ vanishes at one outside induction
and above order five. Taking the corresponding cross entry
against $C$ gives $4r/5=5\langle Sw,Se_C\rangle_{\rm ind}$,
or $(8-4r)/l+4r/5=0$. This forces $l=15$, excluded by
discriminant parity at three. This covers a quadratic orbit
as well. A cubic orbit at five fails $2s+Q\ge9/7$.

By \eqref{eq:q23-Q}, $f\le13$. Indeed $f\ge14$ gives
$v_0\le3/14$ and $4s+Q\ge5-8v_0+6v_0/(6-7v_0)>3.472$.
A cubic orbit of common codegree $f$ is cyclic and its field
discriminant divides $f^3$ by projection, leaving $f=7,9,13$
since its conductor contains nine or a prime one modulo three.
Seven fails discriminant parity at seven, and thirteen fails
$4s+Q<3.472$ since $Q=s$. For a quadratic orbit of common
codegree $g$ take $|h|\mid2g$, $|h|\le g$, and for $h<0$
require $g/|h|$ square by the shape of $J$.

We use the following local tests. Require even valuation of
$\Delta fgk$ times the complementary field discriminant where
the ramification index in $K$ is below four.
A singleton of codegree $l$ with $p\Vert l$ needs a single
totally ramified partner by Lemma~\ref{li:conductor}.
A complementary partner of degree $a$ and codegree $w$
requires $1/l+a/w\in\Z_p$, and a Perron partner requires
$4/l+a s\in\Z_p$ by Lemma~\ref{lem:r21-translate-local-mass}.
Count distinct Perron places for the forced partners.
At an odd prime dividing just two split codegrees, those
singletons cannot partner each other. Otherwise $l/w\equiv-1$
and the common residue evaluated on the forgotten $l$-label
gives cancellation of the two entries in the $l$-row after
multiplication by $l$. The third entry vanishes modulo $p$
by symmetry, so the row sum would give $4\equiv0$.

We have $g<100$. Otherwise $v_0\le1/f+.02$ gives
$5-8v_0>3.471$ for $f\ge6$. At $f=4,5$ use
$2v_0^2/(1-L)\ge4v_0-2(1-L)$ and $L\ge s^2+4/f^2$ in
\eqref{eq:q23-Q}, giving
$4s+Q\ge5-8v_0+2v_0^2+8/f^2>3.471$.
For $k\ge k_0=100$ take $a=1-1/f-1/g$ and use
\[
 a-1/k_0\le s\le a,\qquad L\ge (a-1/k_0)^2+4/f^2+4/g^2.
\]
Bound $Q$ using \eqref{eq:q23-tvals} on the short entries and
$|t_k|/k\le\sqrt{7/k_0}$. Intersect with the scalar moment
inequalities using interval endpoints. For each of the four
vacuum lower bounds on $R_1$ substitute into \eqref{eq:q23-J}
and minimize on the resulting $s,Q$ rectangle. Apply
\eqref{eq:q23-orthant} with the singleton bounds.
For split rows also exclude odd $p\Vert g$ of residue degree
greater than one in $K$ if $p\nmid f$ or $f=g$. Indeed in the
latter case the two equal poles cannot partner each other,
and at most one can use $k$.
Only $(5,8),(5,9)$ split and a quadratic pair at seven remain,
all in conductor fifteen. All fail with $k_0=2000$.

For $k<100$ and these finite extensions use the local tests,
indicator sums, subset bounds and third moments.
At a unique dyadic place of $K$, if no nonempty subset of
the even labels has integral dyadic mass, all even singleton
rows agree modulo two. Indeed each meets a Perron row, and
the local Galois group is transitive on the Perron rows.
If all three are even with one quadratic pair and $8\mid h$,
also identify its residue $A/2$ with the singleton.
All survivors are split. A single number denotes a cyclic conductor.
\[
\begin{array}{c|c|l}
 (f,g,k)&(t_i)&K\\\hline
 (4,8,8)&(0,2,2)&15,16,20,35,\ (5,8,40),\ (8,12,24)\\
 (4,8,9)&(0,2,1)&16\\
 (5,8,8)&(1,2,2)&15,20\\
 (5,9,9)&(1,1,1)&15,20
\end{array}
\]

\paragraph{Mixed pairs.}
Here $h$ runs over the quadratic subfields. Since $u=T_0/n\le1/3$
and $F_+<1000$, take the quadratic rays at ratio bound $334$
and their positive integer multiples in this range. Require
$T_0\in h\Z_{\ge2}$, $2h^2 B_0^2<n^2$ and $2\mid n$ if
$2\mid h$ (ramified characters reduce together).
For $a=A\cdot\nu_2$, $b=J\cdot\nu_2$, use
$a^2\le7T_0$, $hb^2\le7T_0$ and require that the pairings
with the two integral rows equal their squared lengths modulo
two. Put $z_\pm=(a\pm b\sqrt h)b_\pm/2$ and
$E_0=\sum z_\pm^2/b_\pm\le7$. For odd $n$,
$z_\pm=b_\pm$ or $b_\mp$ according as two splits or is inert
in the quadratic field, by the dyadic unit substitution.
Also impose \eqref{eq:q23-target} for the second moment alone
and on the indicated list of $(l,m)$, and use the norm bound
of \eqref{eq:q23-tvals} for the pair sum $z_++z_-$ in place
of $t/f$.

For $g\ge100$ use
$.99-u\le s\le1-u$, $L\ge s^2+2u^2$ and
$|t_g/g|\le\sqrt{(7-E_0)/100}$. Only $h=5,T_0=15$ remains,
at conductor fifteen and $(5,8,40)$. Treat this trace separately
for all $g$.
For $g<100$ use the squarefree restriction on $g$ and
the same subset and indicator bounds. The extra tests follow.

A prime-power singleton always meets a Perron row. Indeed
the entries of $S$ from this singleton sum to one on its own
$p$-block and zero on others, since its column overlaps the
image of each block sum only at twist one. The two entries
to the pair are equal. If negative they cannot complete the
diagonal to one. Otherwise a separate block containing Perron
labels would have positive sum. Thus at $g=5$ require a totally
ramified Perron partner. At total ramification in $K$ we have
$s+1/5\in\Z_5$ and the simultaneous units give $Ds\equiv4$,
so $v_5(D)=1$. Then $5\Vert n$ by divisibility and
discriminant parity.

At a unique dyadic place of $K$, $h=5$ and $2\mid n$, an odd
coordinate of $J$ gives distinct nonscalar residues.
This is impossible with $g=4,8$ by the singleton observation.
For odd $g$ in conductor fifteen each pair label meets two
Perron rows by transitivity, so $v_2(n)/2$ is even by the
block discriminant since $K$ is unramified at two.
Whenever these tests force $J$ even, $J/2$ has squared length
at least two and indicator $b/2$ of the same parity.
For $h=8$ and $g=4,8$ at a unique dyadic place,
if $u$ is nonintegral there, the pair must meet the same
block, so $A/2$ and the singleton agree modulo two.
This leaves
\[
\begin{array}{c|c|c|c}
 (h,T_0,B_0)&K& (g,t_g)&(a,b)\\\hline
 (5,20,4)&15,20&(5,1)&(4,0),(6,2)\\
 (5,70,28)&15,20,\ (5,8,40)&(4,0)&(18,8)\\
 (5,70,28)&15,20&(5,1)&(18,8)\\
 (5,80,32)&15&(4,0),(5,1)&(20,8)\\
 (5,90,36)&15&(5,1)&(18,8)
\end{array}
\]
 \subsection{The short list at large height}
\label{sec:q23-last}

\paragraph{The inert primes.}
At pair traces $15,70,90$ use $p=3,7,3$ respectively.
The ratios $F/F'$ reduce to reciprocal nonscalar values
$\rho,\rho^{-1}$ in $\F_{p^2}$, so the two pair residues
are distinct by the simultaneous induction units. Their residues cannot meet the rational singleton.
Each meets a Perron row, since an isolated pole is impossible.
Let $j$ fix the quadratic field nontrivially on $K$ and
$\sigma$ exchange the pair. On one matching row $i$ the
units for $\sigma,\sigma j$ both have value $\rho$ and the
unit for $j$ has value one. Thus
$D_i/D_{ij}$ and $D_{i\sigma}/D_{i\sigma j}$ reduce to one.
The values $\rho,\rho^{-1}$ consequently occur twice each
on the Perron rows. In particular no row has scalar residue,
so $p\nmid g$. Also each pair member meets two Perron rows,
since otherwise one Perron pole would be isolated.

At traces seventy and ninety the pair valuations are $1,2$
respectively. The Perron valuation is the same by integrality
of each block mass, since the two matching reciprocals have
ratio one modulo this odd prime. After unramified extension the
three poles thus contribute three copies of that valuation to
the block discriminant. The field contribution is zero at
seven and one at three in conductor fifteen. This violates
discriminant parity in both cases.

\paragraph{The pair of trace fifteen.}
Here $h=5,T_0=15,B_0=3,n=45$ and $u=1/3$. The three
nonzero entries of $J$ are signs, so $g_0\ge9$.
Write $w$ for the sum of the pair labels and $C$ for the
singleton. Their contents $3,g$ are coprime. Thus
$s=2/3-1/g$, $Q=2/3-t_g/g$ and $t_g\le2$ by
\eqref{eq:q23-subset}. The first moment and squared induction
mass of $Sw$ are both $2/3$. Its twist-one mass must exceed
$2/3$. Otherwise $Sw$ vanishes at one outside induction,
so $\langle Sw,Se_C\rangle=4/(3g)$ since the twist supports
overlap only at one. By rational averaging on three-power
support $\langle w,U_1 w\rangle>0$. Hence
$R_1>s-1/6$, and \eqref{eq:q23-step} gives $R_1\ge1-1/g$.
For $(g,t_g)=(4,0),(5,1),(9,2)$, \eqref{eq:q23-J}
gives $W_1>.114$ on every remaining field containing $\sqrt5$,
contradicting \eqref{eq:q23-orthant}. These comparisons suffice
by the squarefree condition and \eqref{eq:q23-tvals}. Positivity
of the coefficients makes $(9,2)$ an upper bound for the error
terms at all $g\ge9$.

\paragraph{The pair of trace twenty.}
Here $g=5$, $s=11/20$. The row $J$ has squared length four
and cannot have one nonzero coordinate, so the two pair residues
at two are distinct and nonrational. Each meets two Perron rows
by transitivity at the unique dyadic place. The two classes are
$\{P_0,P_2,A_+\}$, $\{P_1,P_3,A_-\}$ in cyclic order, since
the residue action factors through the quadratic subfield.
Choose the order of $b_+,b_-$ accordingly. Put $w=p_0+p_2$,
$\gamma=S_{++}-S_{+-}$ and $\delta=V_{++}-V_{+-}$.
Applying $V$ to the first block sum at the vacuum and at
the pair labels gives
\[
 y_0+y_2=s-w+b_--z_+,\qquad
 \delta=-\gamma+2(b_--b_++z_--z_+).
\]
Indeed the block sum is fixed at two. In $ST^2S$ replace two
by a unit agreeing with it away from two and one at two.
The diagonal in the unit Bruhat identity exchanges the two
blocks. Thus $V_{++}+2z_+=S_{+-}+2b_-$ and
$V_{+-}+2z_-=S_{++}+2b_+$, using conjugation of the entries.

On the normalized quadratic mode of the Perron orbit and
the normalized pair difference, write $M,N$ for the compressions
of $\sqrt5 S,-\sqrt5 V$. Both are contractions and
\[
 M_{11}=\sqrt5(2w-s),\quad M_{12}=\sqrt{10}(b_+-b_-),\quad
 M-N=-\sqrt5(b_+-b_-+z_+-z_-)
     \begin{pmatrix}1&-\sqrt2\\-\sqrt2&2\end{pmatrix}.
\]
Here $b_\pm=(1\pm1/\sqrt5)/8$ up to order.
The case $z_\pm=2b_\pm$ gives norm $9/4$ for the difference,
so $z_\pm=2b_\mp$. Pair inversion at the faithful mode gives
\[
 s+(l-1)w-b_-\le H_{\rm faithful}(l,1)+10^{-12}.
\]
At conductor fifteen take $l=1$, since
$s-(1+1/\sqrt5)/8>\sqrt{2/15}+.003$.
At conductor twenty $l=1$ again suffices if $b_-<b_+$.
Otherwise $M_{22}\le1/2$ since $N_{22}\le1$.
By Lemma~\ref{lem:unramified-prime},
$I+M+(M-N)/3\succeq0$. Its cross entry is $-1/(3\sqrt2)$
and lower diagonal entry at most $4/3$, forcing
$1+M_{11}-1/12\ge1/24$. Thus $M_{11}\ge-7/8$ and
$s+w-b_->2/\sqrt{20}+.001$, contradicting $l=2$.

\paragraph{Local trace forms.}
At conductors fifteen and twenty with $v_5(D)=1$ we shall use
\begin{equation}\label{eq:q23-square}
 D=n/\alpha,\qquad \alpha=(2-t)^j z^2,\quad j=0,1,\qquad
 t=2\cos(2\pi/m),\quad m=15,20 ,
\end{equation}
where $n$ is a positive integer and $z$ a global unit.
Indeed the ideal of $D$ is Galois invariant. After removing
rational factors only the prime over three or two, respectively,
to the first power could remain. Its norm nine or four is
impossible, since a totally positive generator must have norm
one modulo five by total ramification there. All units have
norm one by the same reduction. The cyclic sign patterns of
the conjugates of $t$ or $1+t$, respectively, are the shifts
of $++--$, spanning the even-weight subgroup. Dirichlet's
theorem leaves two positive unit squareclasses. At fifteen
$2-t$ is three times the square of
$(\zeta_{30}-\zeta_{30}^{-1})/\sqrt{-3}\in K$, and at twenty
its square root $2\sin(\pi/20)$ generates
$\Q(\zeta_{40})^+=K(\sqrt2)$. Thus in both cases it is a
nonsquare unit representing the second class.

For the pair of trace eighty in conductor fifteen $J$ is even
by the dyadic test above, so $(A-2J)/2,J/2$ are integral
orthogonal rows of squared length four each.
At $g=4$ write $C$ for the singleton and $w$ for the sum of
the pair labels. Put $x=S_{C,+}=S_{C,-}\in\frac14\Z$.
Since $S_{CC}=-2x$ and $V_{CC}\le1$ gives
$\langle w,Vw\rangle\le0$, the first moment
at $C$ and second at $w$ give
\[
 1-2x\ge2(1/4+6x^2),\qquad
 2\ge 2\|Sw\|^2_{\rm ind}\ge1/2+(1-2x)^2 .
\]
Thus $x=0$. The complementary form is three squares and the
Perron form anisotropic at two, with $s=1/2$.
In fact $8\Tr_K(p\mathcal O_{K,2})\subseteq\Z_2$.
Otherwise scale $8\Tr_K(p\,\cdot)$ by a positive power of two
to a primitive integral functional $H$. Then $8\mid H(1)$.
Choose $z$ with $H(z)$ odd. Hensel's lemma gives a root of
$H((1+uz)^2)$ in $4\Z_2$ since its derivative at zero has
valuation one. This contradicts anisotropy.
Since two is unramified, $v_2(D)\le3$.
Both pair members have valuation three and divide $D$,
so the forgotten class of either has Perron value a dyadic
unit. Its singleton evaluation vanishes, impossible since
the four meets every Perron row at two.

At $g=5$ consider this pair together with the split
$(5,8,8)$ profile in conductor fifteen. In both cases
$s=11/20$ and the complementary form is
$\langle5,1,1\rangle$. The forgotten five-label gives
$D/5\equiv1$ at five, so \eqref{eq:q23-square} applies.
At two the pair has scalar residue and must meet the Perron
place by its nonintegral mass. The simultaneous units thus
give $D/2^a\equiv1\pmod2$, where $a=v_2(D)$.
By \eqref{eq:q23-square}, $D=2^a r u^2$ locally with $r$
a rational unit and $u^{-1}=1+2b$ integral. Hence
$\Tr_K(u^{-2})=4+4\Tr_K(b+b^2)\equiv4\pmod8$,
giving $a=4$ by $s$. The trace form on $K$ is
$\langle1,5,15,15\rangle$ by tracing in
$\Q(\sqrt5,\sqrt{3(3-\phi)})$, $\phi=(1+\sqrt5)/2$.
Its Hasse symbol at two is $(15,-1)_2=-1$.
Scaling by $2^{-a}/r$ does not change this since
$(2^a r,5)_2=(-1)^a=1$. But splitting the complementary
form from seven squares requires $\langle1,5,1,1\rangle$
of symbol $+1$.

At $(5,9,9)$ in conductor fifteen use three instead.
The nines meet the unique Perron place by the block masses.
The simultaneous units give $Ds\equiv4$ there, so $v_3(D)=2$
and $D/9$ has scalar residue. It is a square in the completion
since the residue field is $\F_9$. Thus the same unweighted trace
form has symbol $(15,-1)_3=-1$, again impossible.

\paragraph{The remaining nines.}
At $(4,8,9)$ in conductor sixteen and $(5,9,9)$ in conductor
twenty let $w$ sum the $m=1,2$ nine-labels, respectively, and
write $h_i=\chi_i(\nu_3)$ on them. The first moment of $Sw$
is $5m/9$, so its twist-one mass is at least $5m/9$ by rational
averaging on three-power support. Consequently
\[
 m/3\le\Re\langle w,ST^3Sw\rangle
        =m-4\Re\sum_i h_i/9 .
\]
Each $h_i$ belongs to $(1-\omega)\Z[\omega]$ by rotation
congruence on the formal row, whose cube has unit coefficient
$81$.

For two nines these numbers agree. The rows meet the same
place at three, so their difference divided by three is integral
of squared length two and perpendicular to the Perron row.
It equals $X-Y$ for two simples of equal dimension.
Interchanging them exchanges the two rows by their equal
lengths, fixes all other characters by orthogonality, and thus
preserves the based ring. In particular
$\tau(X^3)=\tau(Y^3)$, so $h_1-h_2\in3(1-\omega)\Z[\omega]$.
But $2|h_1-h_2|/9\le\sqrt{6/7}$ by applying $ST^3S$ to the
label difference and pairing with $x$ after removing its
invariant component of squared length $4/7$. This forces equality
of the two indicators.

Thus $\Re h_i\le3/2$ and if positive it is $3/2$, with
$|\Im h_i|\ge\sqrt3/2$. Choose $z=1$ or $1\pm\sqrt{-3}$
so $\Re(zh_i)\le0$. This gives $R_z\ge5/8,4/5$ respectively
by the invariant vector and the coprime columns.
With $(l,m)=(17/5,6/5),(5/2,4/3)$ respectively,
\eqref{eq:q23-J} gives $W_z>.129,.219$, contradicting
\eqref{eq:q23-orthant} with $g_0\ge9,6$.
 \subsection{Two eights at the dyadic place}
\label{sec:q23-dyad}

Suppose the complementary characters $A,B,C$ are integer-valued
of codegrees $(f,8,8)$, with $f=4$ or $5$. We treat $f=4$
in all the remaining fields, and $f=5$ at conductor twenty.
The dyadic place of $K$ is unique in each case. Both eights
meet this place, since a nonempty subset of the even rows
alone has nonintegral dyadic mass. Hence $B\equiv C\pmod2$.
Some simple has $B-C\equiv2\pmod4$. Otherwise the difference,
of squared length sixteen, would have just one nonzero entry,
contrary to orthogonality to the Perron row. Thus the projection
onto these two characters over $\Z_2$ consists of all pairs
congruent modulo two.

\begin{lemma}\label{lem:q23-488}
The profile $(4,8,8)$ does not occur.
\end{lemma}
\begin{proof}
All three characters agree modulo two. Put
$F(x)=8\Tr_K(px)$ on $K_2$ and write $\mathcal O$ for the
maximal order there. For the Perron value $x$ of the simple
chosen above and any $\sigma\in G$,
\[
 F(1)=4,\qquad F(x)\equiv2\pmod4,\qquad
 F(x^2)\equiv4\pmod8,\qquad
 F(\sigma x)\equiv F(x)\pmod8.
\]
Indeed $F(x)\equiv-2A-B-C\pmod8$ on the simple, and similarly
on its square. The last assertion follows by multiplying the
simple by the simultaneous induction unit with coordinates
$D/\sigma^{-1}D,1,1,1$.

The quadratic form $F(x^2)$ is anisotropic. Up to scaling it
is the complement in seven squares of
$\langle4,8,8\rangle\simeq\langle1,1,1\rangle$, and four
squares are anisotropic over $\Q_2$ by reduction modulo eight.
Write $F(\mathcal O)=2^c\Z_2$ and $H=2^{-c}F$.
There cannot be a $y\in\mathcal O$ with
$H(y^2)\equiv0\pmod8$ and $H(yz)$ odd for some $z\in\mathcal O$.
Indeed $H((y+uz)^2)$ then has a root in $4\Z_2$ by Hensel,
giving a nonzero isotropic vector. Using $y=1$ and the value
at $x$ gives $0\le c\le1$.

The following test uses just residues modulo eight.
Use the power bases in the first four rows of the table and
$1,\phi,\sqrt2,\phi\sqrt2$ in the last, with $\phi^2=1+\phi$.
The two unramified fields at conductors fifteen and thirty-five
have the same completion. In the biquadratic row with generator
$w=\sqrt{2+\sqrt3}$ the polynomial at $w-1$ is Eisenstein.
The other bases are the real cyclotomic integer bases or the
tensor product with the unramified quadratic extension.
\[
\begin{array}{c|c|c|rr}
 (a,b,c_{\rm cond})&\text{generator }w&
 \text{automorphism images of }w& H& (H,x)\\\hline
 (5,15,15),(5,35,35)&2\cos(2\pi/15)&w^2-2&64&0\\
 (8,16,16)&2\cos(2\pi/16)&w^3-3w&32&0\\
 (5,20,20)&2\cos(2\pi/20)&w^3-3w&64&0\\
 (8,12,24)&\sqrt{2+\sqrt3}&-w,w^3-4w&160&0\\
 (5,8,40)&\phi,\sqrt2&\text{independent conjugations}&112&0
\end{array}
\]
For $c=0,1$ take $H(1)=4/2^c$ and the three other coordinates
modulo eight, with at least one odd. The first count uses
the Hensel test on $y$ modulo four. For each survivor test
the displayed conditions on $x$ modulo eight. Its constant
coordinate can be set to zero by subtracting an integer,
which preserves all these congruences. This calculation uses
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/7ab30b82726fc46669bf592c4d589b83044e5cc2/manuscripts/revised/verification/rank7-v4/baseline/arithmetic_certificate/quartic_high_dyad.py}{\nolinkurl{quartic_high_dyad.py}}.
\end{proof}

\subsection{A product bound from Frobenius divisibility}
\label{sec:quartic-product}

\begin{lemma}\label{lem:q23-588-spin}
The profile $(5,8,8)$ in $\Q(\zeta_{20})^+$ is impossible.
\end{lemma}
\begin{proof}
It suffices to consider $D>10^{600}$. Indeed in the range
$10^{60}<D\le10^{600}$ repeat the cyclic ray enumeration with
upper bounds $10^{600},223,223,223$ on the four dimensions.
For each primitive ray generator $w$ the multiple is forced
by $s=11/20$. Of $22869$ rays, $2284$ give an integer multiple
with norm divisible by $40^4$ and $2060$ survive the lower
cutoff, maximality and the unit tests. These counts allow
outward rounding in the ray bounds. Only $1094$ of the $2060$
meet all four exact bounds. All $2060$ already fail
$1-s+\Tr_K((D/j(D))^2/D)\in\Z$, the unit coefficient test
for $U_j^2$ of Lemma~\ref{lem:common-induction}, with
$j$ the involution.
All calculations of this proof
are in \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/7ab30b82726fc46669bf592c4d589b83044e5cc2/manuscripts/revised/verification/rank7-v4/checks/quartic.py}{\nolinkurl{checks/quartic.py}} and its interval routine
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/7ab30b82726fc46669bf592c4d589b83044e5cc2/manuscripts/revised/verification/rank7-v4/checks/orthogonal.py}{\nolinkurl{checks/orthogonal.py}}.

\emph{The four-dimensional space.}
Let $T$ have rows $A,B,C$ of lengths squared $5,8,8$ and put
$P=I-T^t\operatorname{diag}(1/5,1/8,1/8)T$.
An orthonormal basis for its image is given by
$r_j=(d_i^{(j)}/\sqrt{D_j})_i$, the four normalized dimension
rows. Use $p_j=r_{j0}^2$, $y_j=r_{j0}(r_j\cdot\nu_2)$.
Order the nonidentity indices so the faithful character taking
value $i=\sqrt{-1}$ at index one takes value $i$ at three
as a Dirichlet character. Put
\[
 x=p_2,\quad z=p_1-p_3,\quad u=y_2,\quad v=y_1-y_3,\qquad
 s=11/20,\quad Q=3/10 .
\]
Since three divides no static codegree, $R_1=s$. Let $\lambda,\mu$
be the quadratic and faithful Fourier coefficients of $U_1$ on the
dimension orbit. Thus $4W_1=s+\lambda+2\Re\mu$.
By \eqref{eq:q23-J} with $(l,m)=(1.5664,.92918)$ we have
$W_1>.07924$. By \eqref{eq:q23-cubic} all six nonunit
coordinates of $r_0$ have square at least $W_1-10^{-5}$.

For the real estimates only, rotate the basis to put
$r_0=(0,a)$, using the normalized projection perpendicular
to $Pe_0$. Since $\|Pe_0\|=\sqrt{s}$, the rotation differs
from the identity in norm by less than $4/\sqrt D$.
Recompute $p_j,y_j$ on these rows. Each changes by less
than $30/\sqrt D$. Thus $a_i>.2814$ and, writing
$g=1/\min a_i^2$, we have $W_1\le1/g+.00002$.

Up to signed permutations of the nonunit columns the
sphere enumeration of integral orthogonal rows starting
at one gives eleven frames, seven if $B,C$ may be exchanged.
Use $B\equiv C\bmod2$, allow all column signs off the unit,
require both signs in each tail and
$T\nu_2=(1,2,2)^t$ for some signs with unit value one.
All characters are real, so all simples are self-dual.
Up to permutations and exchange of $B,C$ this gives $42$
frames. For any indicator vector $b$ of a subset of the six
positions put $P_*=P-Pe_0e_0^tP/s$. Require
\[
               .2814^2(\textstyle\sum b_i)^2\le b^tP_* b
\]
by pairing with $(0,a)$. Subsets of size at most three leave
four frames. The same inequality with $1/g$ in place of $.2814^2$
and weights $(9,9,5)$ or $(9,12,2)$ on suitable triples
gives $g\ge23/2$ on all four. Hence $W_1<.08701$.

\emph{Fourier bounds.}
For the finite coefficient choices used below,
Lemma~\ref{lem:three-rotations} gives the following inequalities
with rotation error at most $10^{-10}$ on each right side.
\begin{align*}
 -2l x-2m u-\lambda&\le H-ls-mQ,\\
 2l x+2j z+2m u+2n v+\lambda&\le
                      4W_1-s+2J/\sqrt{20}.
\end{align*}
For the first use $(l,m,H\sqrt5)$ equal to
$(11/3,2/3,2),(1,1,1),(1,-2,2),(-1/3,-1/3,1)$.
For the second use the faithful mode at $l+ij,m+in$ with
\[
      J=\max(2|m+in|,\,|l+i(j+1)|,\,|{-l}/3+i(1-j/3)|,\,1).
\]
Indeed, before rotation the faithful bound is
$|(l+ij)(-x+iz)+(m+in)(-u+iv)+\mu|\le J/\sqrt{20}$
with the original $x,z,u,v$. Take the real part and
substitute $2\Re\mu=4W_1-s-\lambda$. The rational linear
combinations in the verifier give
\[
  167\le1000x\le198,\quad 49\le1000z\le149,\qquad
   -8\le1000u\le72,\quad |1000v|\le37.
\]
In particular $(r_0\cdot\nu_2)^2=5.8-\sum_{j=1}^3y_j^2/p_j>5$.
Mixed signs off the unit give absolute value at most
$\sqrt6-2(.2814)$. All negative signs would give
$X_i^2\equiv1\bmod2$ for every simple by
Lemma~\ref{lem:symmetricend}, impossible on the five-row.
Only two frames remain:
\[
 A=(1,-1,-1,0,0,1,1),\quad B=(1,-1,1,0,2,-1,0),
 \quad C=(1,1,\mp1,\pm2,0,\mp1,0).
\]

\emph{Four columns bounded away from zero.}
We claim that in the original basis four nonunit columns have
all four entries of absolute value at least $\delta=10^{-11}$.
Here are details of a small interval verification. Otherwise
in the rotated basis three different columns each have an entry
of modulus at most $2\delta$ among the last three rows.
Write $h=\sqrt g\,r_0$. Solving $Th=0$ gives the two tails
\[
 (b+c/2,a+c/2,a,b,a+b,c),\qquad
 (b+c/2,a,a+b,b,a+b-c/2,c).
\]
Here $a,b,c$ are scalars, all at least one.
Expanding $g\le12.63$ about $(1,1,1)$ gives $a,b\le5/4$,
$c\le3/2$ and $\min(a,b,c)=1$. For the second tail use also
the term $(c-1)^2$ in the squared norm of the increment.
Bisect the longest free interval on each of these three faces.
Put $G=P-hh^t/g$ and let $*$ stand for the all-ones vector.

If a row is small at $i,k$, project it onto the line in
$\operatorname{im}G$ vanishing at these two positions. A
direction $b'$ of the line is obtained by contracting
$*(A\wedge B\wedge C)/2$ by $e_i,e_k,h$, where the star on
a form denotes Hodge duality. Its squared norm is
$80g\det G_{\{i,k\}}$. Subdivide if this norm is below $.01$.
Otherwise the sine of the angle is at most
$4\delta\sqrt{80g/.01}<2\cdot10^{-8}$ by the two-coordinate
Gram matrix. Subtract the line projector from $G$ to give $L$.
Test also whether this same row can be small at the third
position $l$. If another row is small there, the last row
has $p,y$ given by
$L_{0l}^2/L_{ll},L_{0l}L_{*l}/L_{ll}$, allowing $10^{-7}$
on each matrix entry before division. This covers the
projector error times $\sqrt7$ and the omitted small entry.
Subdivide when the denominator can vanish.

For three different rows, project the one small at $i$ into
the plane with projector $H=G-G_iG_i^t/G_{ii}$, with $G_i$
column $i$. Use $G_{ii}\ge.01$ or omit the test. On its
normalized projection $w$, $w_kw_l=G_{kl}$ up to $10^{-9}$,
since each other row is small at $k$ or $l$. Set
\[
 K=H_{kk}H_{ll},\quad t=2w_kw_l-H_{kl},\quad
 b=H_{0k}H_{al}+H_{0l}H_{ak}-H_{0a}H_{kl}.
\]
For $a=0,*$ the two possibilities are
\[
 2w_0 w_a=H_{0a}+
     (bt\pm\sqrt{(H_{00}H_{aa}K-b^2)(K-t^2)})/K .
\]
Indeed $2w_iw_j-H_{ij}$ is a linear form on
$(\cos2\theta,\sin2\theta)$ in plane coordinates, with
squared norm $H_{ii}H_{jj}$, and the two forms have inner
product $b$. Use $10^{-8}$ error on $t,p,y$ and omit the
test for a possibly zero $K$. These errors follow from
$2\delta/\sqrt{G_{ii}}$ for the sine of the angle.

Test the boxes above, the two sums $s,Q$ and the same
Fourier inequalities with $W_1\le1/g+.00002$ in all row
orders. Intervals round outwards at $10^{-16}$.
The two frames require $60927,155601$ cells respectively,
including internal nodes. No assignment remains.

\emph{The product contradiction.}
Return to the unrotated dimension rows. Put
$\beta=*(A\wedge B\wedge C)/2$, integral of squared norm $80$.
For a pair or triple $J$ of nonunit indices let $\beta_J$
denote contraction by its coordinate vectors and
$C_J=\|\beta_J\|^2$. For distinct pairs $J,K$ set
\[
 F_{JK}=(C_J C_K+\langle\beta_J,\beta_K\rangle^2
      -\|\beta_J\wedge\beta_K\|^2)^2
                  -4 C_J C_K\langle\beta_J,\beta_K\rangle^2 .
\]
All $C_J,F_{JK}$ are nonzero, by substitution.
Let $M$ be the lcm of $40$, the triple $C_J$ and
the numerators of $P_{ii}$, and $L$ the lcm of the
$|F_{JK}|$. Here $M=18480$, $L<10^{29}$.

Fix a valuation above a rational prime, normalized there, and
put $m=v(M)$, $b=\max(m,v(L))$, $e=v(D)$.
All entries of the four unnormalized rows have valuations in
$[0,e]$ by the $d$-number property and
\cite[Theorem~1.1]{BPS}. If a row $r$ vanishes on $J$ modulo
a given valuation threshold $\le e$, then $r\wedge\beta_J$
vanishes there by contraction since $r\wedge\beta=0$.
Hence $\beta_J=r\wedge w$ there, by $r_0=1$. For triples
this gives $C_J=0$ there since $r^2=0$. For two different
rows vanishing on distinct pairs it gives $F_{JK}=0$ there.
Indeed for $r\wedge w,t\wedge z$ put
$X=(r\cdot w)(t\cdot z)$ and $Y=(r\cdot z)(t\cdot w)$.
Using $r^2=t^2=r\cdot t=0$, the three terms inside the
parentheses in $F_{JK}$ are $X^2,Y^2,-(X-Y)^2$.

Consider any four nonunit columns. Each row's third largest
valuation is at most $m$ by the triple contractions. We claim
that the sum over the sixteen entries is at most $6e+14m+2v(L)$.
If $e\le3m$, use $8e+8m$. If at most two rows have two entries
above $b$, use $6e+2b+8m$. Otherwise $e>3m$ and three rows
have the same pair above $b$ by the resultants.
In each such column $\sum_\sigma d_i^\sigma/D^\sigma=P_{0i}$
with $v(P_{0i})\ge-m$. Hence the fourth entry also exceeds
$m$ in valuation, since $e-m>m$. The least valuation $a$
satisfies $2a\le e+m$ by
$\sum_\sigma(d_i^\sigma)^2/D^\sigma=P_{ii}$ and $v(P_{ii})\le m$.
It is repeated by the linear sum since $a-e<-m$. Each of the
two columns therefore costs at most $3e+m$. All four rows now
have two entries above $m$, so the rest cost at most $8m$.

For the four columns just found, with $\mathcal N=N_K(D)$,
we conclude
\[
  \delta^{16}\mathcal N^2\ \le\ \prod_i |N_K(d_i)|
        \ \le\ M^{14}L^2\mathcal N^{3/2}.
\]
This contradicts $\mathcal N>D>10^{600}$.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:q23-all-quartic}]
Theorem~\ref{thm:r23-quartic-complete} gives the assertion
through dimension $10^{60}$ and the reduction to a positive
spherical conjugate in all dimensions. Sections~\ref{sec:q23-high}
and~\ref{sec:q23-large-sieve} reduce larger dimensions to the
profiles excluded in Section~\ref{sec:q23-last} and
Lemmas~\ref{lem:q23-488}--\ref{lem:q23-588-spin}.
The even subcategory of $\mathrm{SU}(2)_{13}$ realizes the table
and has dimension $15/(2-2\cos(2\pi/15))$ of degree four.
Transporting a spherical structure back gives sphericality.
\end{proof}
 \section{The noncommutative case}\label{sec:nc-sector}

\begin{theorem}\label{thm:perfectone}
Suppose that the Grothendieck ring is noncommutative of rank
seven and that $D$ is irrational. Then the category has a
positive conjugate. Up to based isomorphism the only possible
ring is row $33$. With $\phi=(1+\sqrt5)/2$ its dimensions,
in the order of the \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/catalogues/rank7.json}{catalogue}, are
\[
 (1,8+12\phi,1+3\phi,1+3\phi,3+6\phi,2+3\phi,2+3\phi).
\]
In particular $D=540+240\sqrt5$.
\end{theorem}

\begin{proof}
Apply \cite[Theorem~1.1 and Appendix~A]{R7NC}. The integral
rows there have dimensions $24,60$. The third row has
noncommutative multiplication, trivial invertibles, the stated
dimension and maximum multiplicity $19$. The same theorem gives
a positive conjugate for \emph{every} realization. In the
labelling of that appendix as recorded in
\cite[equation~(1)]{MoritaDraft}, use the order
$(0,6,1,2,5,3,4)$ for the displayed dimension vector.
\end{proof}
 \section{Spherical descent in quadratic degree by two moment determinants}
\label{sec:r23-uniform-quadratic}

\begin{theorem}\label{thm:r23-uniform-quadratic}
Suppose $K_0(\mathcal C)$ is commutative of rank seven, the universal
grading is trivial and $K=\Q(D)$ is quadratic. Then $\mathcal C$
admits a spherical structure.
\end{theorem}

We prove the theorem without classifying any spherical rings. The
main point is to bound the two dimensions even when their eigenvalue
ratios are large powers of a fundamental unit. One moment estimate
bounds the \emph{difference} of the exponents. We then use an
integral difference of two induction classes to bound the exponents
themselves. The two pairs of rows on which it is essential have
weights $1/E,1/E'$ and $1/J,1/J'$. Equality of two small moment
determinants modulo the scale of $E$ forces that scale to divide
a bounded multiple of $N(E/J)-1$.

\subsection{The Perron character on a proper subcategory}
\label{sec:q-generators}

Assume henceforth that the ring is commutative of rank seven, the
universal grading is trivial and $K=\Q(D)$ is quadratic. In
particular all simple Perron dimensions belong to $K$
by Lemma~\ref{lem:common-fields}. Write primes for conjugation
in $K$.

\begin{lemma}\label{lem:q-index}
Suppose a proper fusion subcategory $\mathcal B$ has a simple of
irrational Perron dimension. There is a unique character
besides the Perron character extending the Perron character
of $\mathcal B$. Its formal codegree $F$ satisfies
\[
       \frac1{D_{\mathcal B}}=\frac1D+\frac1F ,
       \qquad D_{\mathcal B}=\FPdim(\mathcal B).
\]
If $N_{K/\Q}(D/F)$ is a rational square then $\mathcal B$
has near-group rules $R(C_2^2,4)$ and $D/F$ is irrational.
\end{lemma}
\begin{proof}
The normalized Perron idempotent of $\mathcal B$ has rank two
on the based ring. It has rank one on the subring and rank one
on its complement, since the exterior is indecomposable by
Lemma~\ref{lem:small-modules}. Indeed on each component its
matrix is strictly positive by rigidity. Apply the unit
coefficient to the sum of the two primitive idempotents.

Let $p$ be the smallest exterior Perron dimension. By the same
module list the exterior dimensions for the level-six even
ring are $p,p,\sqrt2p$. For the level-eight even ring they are
$p,\phi p$, $\phi=(1+\sqrt5)/2$. For the near-group ring they
are $p,(1+\sqrt2)p$. Thus
\[
   \frac D F=\frac{D-D_{\mathcal B}}{D_{\mathcal B}}
      =\frac{p^2}{A},\qquad
   A=2+\sqrt2,\quad 4+2\phi,\quad 4,
\]
respectively. The cyclic near-group is excluded by
Proposition~\ref{prop:cyclic-twist-exclusion}.
Since the first two norms are $2,20$, only the Klein four
group remains.

Write $X$ for the near-group generator, $P,Q$ for the two
exterior simples of increasing dimension. They are self-dual
and $XP=2Q$. By reciprocity
\[
 P^2=\sum_{g\in C_2^2}g+aP+bQ,\qquad
 p^2=4+(a+b(1+\sqrt2))p,\quad a,b\in\Z_{\ge0}.
\]
If $p^2$ were rational, $p$ would be an integer or a positive
rational multiple of $\sqrt2$. In the latter case $a+b=0$
and $p=2$, impossible. In the former $b=0$ and $p$ divides four.
At $p=4$ one obtains $R(C_2^2,3)$, impossible since the
line group must be cyclic when its order exceeds the
multiplicity by one \cite[Theorem~1.2]{SiehlerNear}. At $p=2$ all exterior products
belong to the subring, by $2Q=XP$ and the formula for $P^2$.
This gives a nontrivial grading.
\end{proof}

\begin{corollary}\label{cor:q-generates}
Let $W$ on the ordinary ring be the restriction of the
translated vacuum from the sphericalization. It tensor-generates
$\mathcal C$, so its Perron eigenvalue $D/D'$ is simple.
If no spherical structure exists, the corresponding object
upstairs generates the sphericalization as well.
\end{corollary}
\begin{proof}
At every character of codegree $F$, $W$ has value $F/F'$
by \eqref{eq:common-column}, so its class is self-dual.
If it generated a proper subcategory, its irrational Perron
dimension $D/D'$ would require an irrational simple dimension.
The other extension in Lemma~\ref{lem:q-index} would have
$F/F'=D/D'$, making $D/F$ rational, a contradiction.
The fusion graph of a self-dual tensor generator is connected,
so simplicity follows by Perron--Frobenius.
Upstairs the generated subcategory contains a lift of every
simple. If both lifts of any simple occur, their mixed product
with one dual contains the central sign, giving both lifts
of every simple. Otherwise the forgetful functor on this
subcategory is a tensor equivalence onto $\mathcal C$, transporting
a spherical structure.
\end{proof}

\subsection{Two commutative orders}

Assume there is no spherical structure and take the embedding
maximizing the intrinsic global dimension $E$. Write $R$ and $T$
for the ordinary and signed orders, respectively. Use primes for
conjugation of $K$, $c$ for its discriminant, and $N$ for its
norm. We specialize Lemmas~\ref{lem:common-induction}
and~\ref{lem:common-fields} to this setting.
\begin{enumerate}
\item Both dimension characters have value field $K$ and all
codegrees in either order belong to $K$. In particular the signed
dimension orbit has size two even when $E$ is rational. A matrix
block of $T$ would have size two and leave just one further scalar
character. The two complementary codegrees would be rational,
giving a pseudo-unitary conjugate by
Lemma~\ref{lem:quadraticrationaldescent}. Thus both orders are
commutative. All codegrees $F$ divide $E$ by the dimension formula
for induction labels in the sphericalization.
\item In either order there are integral classes $W,V,V^\sigma$.
At a character $\chi$ of codegree $F$ their values are
\[
              F/F',\qquad \beta_\chi,\qquad\beta_\chi',
       \qquad \beta_\chi=F\FPdim(F_{\!Z} A_\chi)/D ,
\]
where $F_{\!Z}$ denotes forgetting the half-braiding and
$A_\chi$ the induction label. Thus $\beta_\chi$ is a totally
positive algebraic integer of $K$. Here $V$ is the restriction
of the ordinary Perron label and $W$ that of the conjugate of the
signed dimension label. For $V^\sigma$ one divides the translated
Perron column by $W$, a unit, as in
Lemma~\ref{lem:common-induction}. At the signed dimension character the
value of $V$ is $\alpha=E/D$.
\item The unit coefficient $\tau$ is $\sum_\chi\chi/F_\chi$.
In particular $\tau(V)=1$ in both orders. The signed dimension
pair contributes $s=\Tr(1/D)$ to this sum. Put $t=\Tr(1/E)$.
We have $0<\alpha<1$ and $\alpha'>1$, so
$\alpha'>\sqrt c$. Consequently
\begin{equation}\label{eq:r23-ud-basic}
 \frac{t}{s}=\frac{1+E'/E}{\alpha'(1+D'/D)}<\frac2{\sqrt c}<1.
\end{equation}
The norm of $D$ is even by
Theorem~\ref{thm:r15-odd-norm-spherical-descent}, with the same
prime divisors as $N(E)$ by Lemma~\ref{li:primes}.
\end{enumerate}
Every pair of conjugate irrational codegrees is called a pair
below, with the two distinguished dimension orbits always counted
as pairs. A repeated pair is counted with multiplicity. The
remaining individual codegrees are called static.

Let $u>1$ generate the totally positive units. Define integers by
\[
 T_h=u^h+u^{-h},\quad T_h+2=B_h C_h^2,\quad
 B_h\text{ squarefree},\quad C_h>0,\qquad P_h=(1+u^h)/C_h.
\]
Thus $P_h^2=B_h u^h$, $N(P_h)=B_h$, $P_0=1$, $C_0=2$.
At even $h$, $B_h=1$, and at odd $h$, $B_h=B_1$, by the geometric
sum identity or by comparing squares. We have $B_h\mid c$.
Indeed any prime dividing $B_h$ has a prime above it occurring
to exponent one in $(P_h)$ and its square in $(B_h)$, hence is
ramified. Since $F$ is a $d$-number, ordering its two values as
$F\ge F'$ gives
\begin{gather*}
  F/F'=u^h,\qquad F=k_F P_h,\qquad
  w_F:=\Tr(1/F)=C_h/k_F,\\
  (1/F-1/F')^2=\rho_h w_F^2,\qquad \rho_h=\frac{T_h-2}{T_h+2}.
\end{gather*}
The multiplier $k_F$ is a positive integer since $P_h$ has
squarefree norm and is primitive. Use $n,e$ for the indices of
$D,E$ and $k=k_E$. Then $k_F\mid k$ and
$(k/k_F)B_e/B_h\in\Z$ since $F\mid E$. In particular put
$q=k/k_D$. Every static codegree divides $k$.

By Corollary~\ref{cor:q-generates}, $W$ generates the
sphericalization. Its values on all characters are real, so it
is self-dual there and its largest eigenvalue $u^n$ is simple.
Hence $e<n$ and $h<n$ on all supplementary pairs in either
order.

For either order $A=R,T$ put
\[
    H_A=\sum_{\text{pairs of }A}\rho_h w_F^2,\qquad
    L_A=\sum_{\text{pairs of }A}w_F^2+
                       2\sum_{\text{static }f\text{ of }A} f^{-2}.
\]
By Lemma~\ref{lem:common-projection} we have
\begin{equation}\label{eq:r23-ud-energy}
 c H_R\le(c,2),\qquad c H_T\le(c,4),\qquad c(2H_R+H_T)\le4 .
\end{equation}
At each signed static orbit the contribution to $\tau(V)$ is
at least its reciprocal mass by AM--GM. A supplementary signed
pair $F$ contributes at least $2/\sqrt{N(F)}$. Thus
\begin{equation}\label{eq:r23-ud-deficit}
        s+\sum_F 2/\sqrt{N(F)}\ \le\ t+\sum_F w_F ,
\end{equation}
summing only over the supplementary signed pairs. At repeated
pairs one groups the evaluations in conjugate pairs, since they
belong to $K$ and the evaluations over the conjugate codegree
are their conjugates. At $c=5,8,12$ an index-one pair costs at
least its entire mass. To see this, for a unit evaluation the
minimum of $\Tr(u^l/F)\sqrt{N(F)}$ is
$\sqrt{T_1+2}$, and for a nonunit the cost is at least
$2\sqrt2\ge\sqrt{T_1+2}$. Hence there are one or two supplementary
signed pairs, the larger index being at least two at these three
discriminants.

\subsection{An absolute lower bound for the reciprocal trace}

Let $Z$ denote the signed sum of the positive-second-indicator
lifts of the self-dual simples. Write $Q=\Tr(\chi_E(Z)/E)$, where
$\chi_E$ is the signed dimension character. Then
\begin{equation}\label{eq:r23-ud-trace}
 t+\sqrt{6t(1-t)}\ \ge\ Q\ \ge\
 \max\left\{\frac17-2t,\ 3L_R-1-t,\
 1-4(1-t)+\frac{2(1-t)^2}{1-L_R}\right\}.
\end{equation}
Indeed the trace of the two dimension rows divided by their
codegrees has squared length $t$ and unit coordinate $t$.
Cauchy--Schwarz against $Z$ gives the upper bound.
The lower bounds follow from Lemmas~\ref{lem:upper-moments}
and~\ref{lem:r23-two-vacuum-moments} with $k=2$, $L=L_R$.
In particular $3t+\sqrt{6t}>1/7$ gives
\begin{equation}\label{eq:r23-ud-cut}
 t>1/340,\quad \alpha'<680,\quad
 d:=(\alpha-\alpha')^2<680^2,\quad c\le2150.
\end{equation}
For the last bound use $s^2\le10/c$ by
\eqref{eq:r23-ud-energy} and $\rho_n\ge1/5$, then
\eqref{eq:r23-ud-basic}. With $a=N(\alpha)$ we have
\[
       a=q^2 B_e/B_n<680,\qquad d=a(T_{n-e}-2).
\]
These inequalities bound $u$ and $n-e$. When $T_e\le5000$
they already bound $k$ by $340 C_e$ and give a short direct search.
We treat $T_e>5000$ next.

\subsection{At most one supplementary pair of large index}

Write $J,J'$ for the supplementary signed pair of largest index $j$,
and set $v=w_J$. When the other three labels have rational
evaluations on $V$ and static codegrees, call this the first case.
Otherwise they consist of a pair $I,I'$ with index $0\le i\le j$,
mass $z=w_I$, and one rational character of codegree $G$.
Here $i=0$ means a character pair over $K$ with a common static
codegree. Indeed $\beta_\chi$ belongs to both $K$ and the character
field, so in a static triple an irrational evaluation requires a
quadratic orbit over $K$. If there is a repeated moving pair,
group the values of $V$ as above, ordering the two scales
nonincreasingly at equal index.

\begin{lemma}\label{lem:r23-ud-short}
In the second case with $T_e>5000$ one has
\[
 G\ge3,\quad G\ge4\ \text{if }c=5,8,\quad
 z,v>1/50,\qquad C_i\le34,\qquad k_I<1700 .
\]
At $c=5,8,12$ one can take $i\le3,4,4$ respectively.
At $c\ge13$ we have $T_i<16$.
\end{lemma}

\begin{proof}
Throughout, $\rho_n,\rho_e>.999$ and
\[
 s<1.001\sqrt{(c,2)/c},\qquad
 t/s<1.00021/\alpha',\qquad
 (\alpha')^2=a u^{n-e}.
\]
In particular $t/s<.383,.294,.269$ at $c=5,8,12$
respectively. At these fields $T_1=3,6,4$ and $B_1=5,2,6$.
For an even gap use $\alpha'\ge u$, and for an odd gap use
$a\ge B_1$ and $a<u^{n-e}$.

A two-row would give $s=1/2$ by
Lemma~\ref{lem:r23-ud-two}. Only $c=8$ could do so.
But then \eqref{eq:common-projection} gives
\[
 2\ge 8H_R+\sqrt{8\rho_e}\,t
      \ge 2\rho_n+\sqrt{8\rho_e}\,t>2
\]
by \eqref{eq:r23-ud-cut}.
For the assertion at three use the determinant.
With three quadratic factors, $G B_e B_i B_j c$ is square.
A quartic field over $K$ at a repeated pair has discriminant
of square class one or $c$. Indeed its Galois group is Klein
or cyclic of order four, and the sign of its action on the
embeddings is trivial or cuts out $K$, respectively. Hence
also allowing $G B_e B_i B_j$ square suffices. In particular
at five the possible square classes of $G$ are $1,5$ and at
eight they are $1,2$.

For any selection of positive-index supplementary pairs put
$X=\sum_F1/\rho_h$. With $\gamma$ the preceding upper bound
on $t/s$, Cauchy--Schwarz and \eqref{eq:r23-ud-energy} give
\[
 \left(t+\sum_F w_F\right)^2\le\Phi(X):=
 \min\left\{\frac{(c,4)}c\left(\frac1{.999}+X\right),
 \frac4c\left(\frac1{.999+1.998/\gamma^2}+X\right)\right\}.
\]
For $c\ge13$ use $\gamma=1.00021/\sqrt c$. At odd $c$ we
have $T_1\ge5$, and at even $c\ge24$ we have $T_1\ge8$.
Thus $\Phi(1/\rho_h)<.54^2$ by the first bound at odd $c$
and the second at even $c$. The same choices give
$\Phi(18/7)<4/9$, excluding $T_i\ge16$ since then
$\rho_i,\rho_j\ge7/9$ and $t+z+v\ge2/3$.

At $c=5,8,12$ a pair of index one or two has mass at most $1/2$.
At one it is the reciprocal of an integer ($2/k_F$ with
$2\mid k_F$ at eight, $1/k_F$ otherwise), strictly less
than one. At two it is $T_1/k_F$. The different gives
$k_F$ a multiple of $5,4,6$, respectively, by
Lemma~\ref{li:conductor}.
The next larger masses $3/5,3/4,2/3$ exhaust the signed energy. As $t<.172,.15,.111$, respectively, this gives
$t+w_F<.68,.65,.62$ at these indices. At $h\ge3$ we have $\rho_h\ge4/5,.98,25/27$ and
$\Phi(1/\rho_h)<.68^2,.73^2,.62^2$ respectively.

Finally an index-zero pair has codegree at least $c$, since
the difference of its character rows has at least two entries
divisible by $\sqrt c$ and nonzero, by orthogonality to the
nonvanishing signed dimension row. Thus $z\le2/c$ in that
case. In all cases $t$ plus either mass is less than
$1-1/G-1/50$, proving $z,v>1/50$.

At five, if $G=4$ then
$\alpha\equiv\lambda(V)$ at two for its integer character
$\lambda$, by Lemma~\ref{li:column}
in the sphericalization. This rules out $\alpha=1/u$,
whose residue is nonscalar. Thus $t/s<.192$ here, by the
even and odd gap estimates, giving $t<.087$.
For $G\ge5$ use $t<.172$. If $i\ge4$ the lower cost
\[
             .999t^2+(45/98)(1-1/G-t)^2
\]
exceeds $1/5$ in both ranges.

It remains to shorten the index at eight and twelve.
For any even $c$ and $F=E,I,J$ put $p_F=1/F$ at the larger codegree and
$y_F=\chi_F(Z)/F$, averaging the latter over a repeated
fiber and counting each pair with multiplicity. With $\lambda$ the
singleton character of codegree $G$, put
\[
  P=\sum p_F,\quad b=\lambda(Z),\quad
  x_F=p_{F'}-p_F,\quad w_F^*=y_{F'}-y_F .
\]
Apply \eqref{eq:all-modes} with $a=\pm2$ and $O_\eta=H_R$.
When a supplementary codegree repeats one can average in
each conjugate fiber by convexity, keeping the two dimension
characters separate. Since $\|x\|^2=H_T$, averaging the two
bounds with weights $(1\pm\theta)/2$ gives for $0\le\theta\le1$
\begin{equation}\label{eq:r23-ud-cross}
 \|w^*+\theta x\|^2\le A_\theta:=
   4/c-2H_R-(1-\theta^2)H_T .
\end{equation}
Both $\mathbf1$ and $Z$ have unit coefficient one. In the order $E,I,J$, take the
scalar product with $(1-\delta,1,1)$ for $0\le\delta\le1$
to obtain
\begin{equation}\label{eq:r23-ud-tail}
\begin{aligned}
 1-b/G+\theta(1-1/G)\ \le\ &
 \theta(2P+\delta t)+\sqrt{(7-b^2/G)(4P+\delta^2t)}\\
 &+\sqrt{(2+(1-\delta)^2)A_\theta}.
\end{aligned}
\end{equation}
Indeed the error on $\mathbf1$ uses $x_E\le t$. That on $Z$
has weights $2-\delta,\delta$ at $E,E'$ and two at the two
larger supplementary codegrees. Apply column orthogonality,
subtracting the singleton contribution $b^2/G$ from
$\|Z\|^2\le7$.

Suppose $i\ge5$. Then $P<.00015,.0014$ at eight and twelve,
since $p_F=w_F/(1+u^h)$, $e\ge5$ and $T_5=6726,724$.
Use $(\theta,\delta)=(1,1/5)$ and $2H_R>23t^2$ in
\eqref{eq:r23-ud-tail}. Applying $\sqrt{ab}\le(ax+b/x)/2$
with $x=1/50,2/5$ to the respective radicals gives
\[
 2\le \frac{1+b-b^2/100}{G}+.598+\frac5c+102P
          +\frac65 t-\frac{115}4t^2.
\]
The last two terms sum to less than $.013$. The two translated
vacuum entries give $2b^2\le G^2$, and pairing dual simples
in the character norm gives $b\equiv G\bmod2$. Thus the first
term is at most $.74,.81$ at eight and twelve, respectively.
At eight check $G=4,8,9$ and use $1/16+\sqrt{7/16}$ for
$G\ge16$ since $b^2\le7G$. At twelve check $3\le G<10$ and
use $1/10+1/\sqrt2$ thereafter. The right side is therefore
less than two. This proves the index bounds, giving
$C_i\le34$ and $k_I=C_i/z<1700$.
\end{proof}

\subsection{Two pairs modulo the dimension}

Set $L=1$ in the first case, and $L=k_I$ in the second.
Let $r=k/k_J$ and $m=N(E/J)=r^2B_e/B_j$.
\begin{lemma}\label{lem:r23-ud-determinant}
Put $f_b=C_b(T_b-2)$ and
\[
      g_*=\gcd\big(d/B_e,\sqrt{d(T_e-2)/B_e},f_e\big).
\]
Then
\[
 r\mid Lg_*,\qquad k\mid Lg_*(T_e-T_j),\qquad
 k B_e\mid 4Ld^2(m-1).
\]
\end{lemma}

\begin{proof}
In $T$ take $A=V-V^\sigma$. Its values on the two pairs under
consideration are $\delta,-\delta$ and $\gamma,-\gamma$,
respectively, where $\delta=\alpha-\alpha'$ and
$\gamma=\beta_J-\beta_J'$. Thus $\delta^2=d$ and $\gamma^2=h$
are integers. For an integral class $X$ all the terms in
$L\tau(AX)$ away from these two pairs are integral over $\Z$.
Indeed $A$ vanishes at any rational evaluation of $V$.
On $I,I'$ the value of $A$ belongs to $\sqrt c\,\Z$ and
is divisible by $P_i$, since $(\sqrt c/P_i)^2=(c/B_i)u^{-i}$
is integral.
This also works when the two supplementary pairs repeat.

Put $U=E/E'$, $b=E/J$, $b_*=E/J'$, so $bb_*=mU$.
Multiplication by $E$ gives the following equality modulo $E$ in
the integers of a splitting field, also allowing scalar extension
of the classes by algebraic integers,
\[
       L\big\{\delta(X_E-U X_{E'})+
                  \gamma(b X_J-b_*X_{J'})\big\}\equiv0.
\]
First divide the congruence by $P_e$, so the modulus becomes
$k$. The last two terms are divisible by $r$ since
$P_j\mid\gamma$. At $X=V-\alpha',1$ the first two terms
together give respectively $Ld/P_e$ and
$L\delta(1-U)/P_e=\pm L\sqrt{d(T_e-2)/B_e}$.
The square root is integral since $d/c$ and
$B_e(T_e-2)/c$ are squares and $B_e\mid c$.
For rational $a$, $a/P_e$ is integral exactly when
$a/B_e$ is integral, by the squarefree norm and ramification.
This gives $r$ dividing $L$ times the first two entries of
the gcd. The third follows by taking $Lk\tau(W+W^{-1}-2)$,
since a pair of index $b$ contributes $f_b/k_F$ before scaling.
Multiplying the three test classes by $W+W^{-1}-T_j$ kills the
$J$-terms, proving the second divisibility.

Taking $X=1,A$ and squaring the congruences between the two
pairs, retaining a single factor $L$ by the difference of
squares, gives
\[
   Ldh(1-U)^2\equiv Lh^2(b-b_*)^2,\qquad
   Ld^2(1+U)^2\equiv Lh^2(b+b_*)^2 .
\]
Taking $X=(V-\alpha')(A^2-h)$ and
$X=(V-\beta_J')(A^2-d)$ gives
$Ld(d-h)\equiv Lbh(h-d)\equiv0$.
Thus $Ldh$ on the left can be replaced by $Ld^2$, and
$Lh^2bb_*$ by $Ld^2bb_*$. Subtracting gives
$4Ld^2U(1-m)\equiv0$ modulo $E$. Cancel the unit $U$ and use
$E=kP_e$ to finish.
\end{proof}

\begin{lemma}\label{lem:r23-ud-equal}
For $T_e>5000$ one always has $m>1$.
\end{lemma}

\begin{proof}
Suppose $m=1$. Then $k_J=k$, $B_e=B_j$ and $e,j$ have
the same parity, since $B_1=1$ would give a totally positive
square root of $u$. Write $y=t+v$. We have
\[
 \frac ys=\frac{\sqrt{T_e+2}+\sqrt{T_j+2}}{\sqrt{a(T_n+2)}}
 \le 1.00021\max\left\{\frac2u,\frac2{\sqrt{B_1u}}\right\}.
\]
Indeed $e,j<n$ by Corollary~\ref{cor:q-generates}. At even
gap both are at most $n-2$, and at odd gap $a\ge B_1$.
Use $\sqrt{T_h+2}=u^{h/2}(1+u^{-h})$ at the upper index
and $T_e>5000$. The bound is below $.765$ at five, $.586$
in every other field. Indeed $T_1\ge6$ unless $T_1=3,4,5$,
with $B_1=5,6,7$ respectively.

Thus $y<s$, excluding the first case and $i=0$ by
\eqref{eq:r23-ud-deficit}, and $i=1$ at five, eight and
twelve by the index-one cost. At odd $c\ge13$ this gives
$z>2/3-.586s>\sqrt{7/(3c)}$, violating the signed energy.

At five we have $z>3/4-.765\cdot .448>2/5$.
Lemma~\ref{lem:r23-ud-short} gives $i=2,3$. For $i=2$,
$z\le3/10$. For $i=3$, $z=2/k_I$ and $z=1/2$ exhausts
the signed energy, so $z\le2/5$.

At even $c$ put $r_0=(24/25)\rho_i$.
Then $2H_R>5.8y^2$ and $\rho_e,\rho_j\ge\rho_i$ by the
index bounds. Hence
\[
 0\le A_{1/5}\le
 \frac4c-5.8y^2-r_0\left(y^2/2+(1-1/G-y)^2\right)
 \le \frac4c-r_0\frac{5.8+r_0/2}{5.8+3r_0/2}(1-1/G)^2 .
\]
This is negative for $c\ge24$ using $\rho_i\ge3/5$.
At twelve it is negative for $i\ge3$, since $r_0\ge8/9$.
At $i=2$ we have $z\le1/3$ by $6\mid k_I$ and the exclusion
of $z=2/3$, whereas $y<.586s<1/3$.

At eight the same display is negative for $G\ge8$, using
$\rho_i\ge8/9$. Thus $G=4$. Repetition would give
$3/4=t+2v<2y<1.172s$, impossible. The square class of $G B_e B_i B_j c$ forces
$i$ odd, hence $i\ge3$. Now $r_0\ge.9408$, so
$A_{1/5}<1/25$ and $P<(3/4)/198=1/264$.
Take $(\theta,\delta)=(1/5,0)$ in \eqref{eq:r23-ud-tail}.
This gives
\[
  1-b/4 < \frac{1/132-3/4}5+\sqrt{(7-b^2/4)/66}+\frac{\sqrt3}5,
\]
impossible for $b=0,\pm2$. At $b=2$ the right side is below
$.4995$.
\end{proof}

\subsection{The finite calculation}

We give the ranges, tests and last reconstructions so that the
calculation can be repeated independently. The certificate is
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/arithmetic_certificate/uniform_quadratic.py}{\nolinkurl{arithmetic_certificate/uniform_quadratic.py}}. All comparisons
are of integers or rational numbers.

\paragraph{Dimension data.}
For $T_e>5000$, Lemmas~\ref{lem:r23-ud-short}--\ref{lem:r23-ud-equal} give
\[
       k\le 4L^3d^2 g_*^2/B_j\le4L^3d^4<10^{33}.
\]
The same final bound holds at small $T_e$.
Thus $C_e<10^{33}$,
$T_e\le2150\cdot10^{66}$ and $T_n\le T_e T_{n-e}<10^{75}$.
For each positive fundamental $c\le2150$ use the least solution
$T_1>2$ of $T_1^2-cv^2=4$, stopping at $\min(680^2+2,1+5\cdot680^2(c,2)/c)$.
Indeed $T_1-1<u\le(\alpha')^2<(680s)^2$ by
\eqref{eq:r23-ud-basic} and \eqref{eq:r23-ud-cut}, and
$\rho_n\ge1/5$.
The recurrence $T_{h+2}=T_1T_{h+1}-T_h$ gives the possible
gaps and exponents. Loop over positive $q$ with $q B_e/B_n$
integral, $a<680$, $a^2+1<a T_{n-e}$ and
$a(T_{n-e}-2)<680^2$. The strict inequality in the middle
is $\alpha<1$.

For each moving pair $F=k_F P_h$ and for an index-zero pair
with character field $K$, use $c\mid k_F^2B_h$ by
Lemma~\ref{li:conductor} and transitivity of differents.
This applies to the signed dimension pair even for rational $E$. If the character field is $K$, write the
difference of the rows as $\sqrt c$ times an integral vector.
Orthogonality gives $c\mid\Tr(F)=k_F B_h C_h$, and
$\Tr(F)\ge2c$ for a pair outside the dimension orbit,
since the difference is orthogonal to a nowhere-zero row.
Use these tests on the two dimension orbits, $D+D'\ge8$,
the norm conditions and \eqref{eq:r23-ud-energy} on these
two pairs. For $T_e\le5000$ simply take $q C_n<k<340 C_e$.

For larger $T_e$ the lower bound improves to $1.99q C_n$
by the ordinary energy. To list $k$ in this interval efficiently,
the additional divisibilities come from taking the unit
coefficient of integral polynomials in $W+W^{-1}$. The term
$W+W^{-1}-2$ contributes $f_h/k_F$ from a pair of index
$h$ and zero from a static label. Multiplication by
$W+W^{-1}-T_b$ multiplies this contribution by $T_h-T_b$.
\begin{itemize}
\item In the first case loop over $1\le j<n$ and
$r\mid g_*$. By \eqref{eq:r23-ud-deficit}
one needs $r C_j>q C_n-C_e$. With $m>1$ take $k$ among
the divisors of
\[
  \gcd\big(4d^2(m-1)/B_e,\ g_*(T_e-T_j),\ f_e+r f_j\big).
\]
\item In the second case use the indices of
Lemma~\ref{lem:r23-ud-short} and put $l=k/k_I$.
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/arithmetic_certificate/uniform_quadratic.py}{The code} first checks that $z+v+t=1-1/G$ fits the separate
signed and mixed estimates by Cauchy--Schwarz, using
$s/t=q C_n/C_e$ and the lower bound on $j$.
At $i=0$ omit that test and require $c<100$, since then
$c\le k_I<100$. For every $i$ use the relaxed cap $k_I\le50C_i$
in generating the bases.
Applying Lemma~\ref{lem:r23-ud-determinant} also with the roles
of $I,J$ interchanged gives
\[
 r\mid g_*(T_e-T_i),\quad
 h:=r/\gcd(r,g_*)\mid k_I\le50 C_i,\qquad
  k/50<r C_j<k .
\]
Thus take products of divisors of $g_*$ with divisors of
$|T_e-T_i|$ at most $50 C_i$. When $e=i$ use all positive
integers up to that limit for the second list.
We use $\lfloor1.99qC_n\rfloor\le50rC_j$ and
$rC_j\le340C_e$ as preliminary bounds and test
$c\mid k_I^2B_i$, $c\mid k_J^2B_j$ and $B_j\mid rB_e$.
As $m>1$, $l$ divides the same displayed gcd as in the
first case. Now $r\mid f_e+l f_i$,
$hl\mid k$ and $k\mid f_e+r f_j+l f_i$. Finally
$M=C_e+r C_j+l C_i$ satisfies $M<k\le3M/2$ with
$k/(k-M)=G$ integral.
\end{itemize}
We keep the union of the dimension data $(n,e,q,k)$ in
each field, forgetting any auxiliary choices made at this stage.

\paragraph{Both spectra.}
In the signed order complete each base by one or two
supplementary pairs with indices $1\le h<n$ and scales $k_F\mid k$.
Apply \eqref{eq:r23-ud-energy}, $t+\sum_F w_F>s$,
the different and trace conditions, and $F\mid E$.
The largest index is at least two for $c=5,8,12$. Complete
the reciprocal sum to one with three or one static codegrees,
each a divisor of $k$ at least two. A two requires $s=1/2$.
Use the singleton determinant test above when there are
two supplementary pairs.

For the ordinary spectrum use zero to two supplementary pairs
with the same index and scale ranges and static codegrees
at least three. All codegrees of odd norm agree as multisets
between the two orders by Theorem~\ref{li:transfer}
in both directions. At odd $T_1$, the numbers of indices
prime to three agree by reducing the characteristic polynomial
of multiplication by $W$ modulo two. Indeed each such index
contributes $X^2+X+1$, relatively prime to $X+1$.
For either spectrum let
\[
         M_b=\sum_{\text{pairs}} f_h T_h^b/k_F
                          \qquad(b=0,1).
\]
Both are integral, with corresponding residues equal modulo two.
In fact $M_0=\tau(W^2)-1$ by direct substitution in each pair.
Thus $M_0(R)-M_0(T)\in4\Z_{\ge0}$ by comparison of the two lifts
in Section~\ref{sec:common}. In the signed order also multiply
$W+W^{-1}-2$ by the product of $W+W^{-1}-T_h$ over all
supplementary indices and require integral trace.

When no static multiplicity exceeds three, use the regular
discriminant. The product of the seven codegrees has the
absolute discriminant square class of the rational algebra.
A cyclic cubic factor contributes a square, a repeated moving
pair allows the two choices given above, and at a static
doublet of codegree $g$ allow a quadratic discriminant
$\Delta$ only with $|\Delta|\le g$, $|\Delta|\mid 2g$.
Indeed the difference of the two rows has squared length
$2g$ and at least two nonzero entries divisible by
$\sqrt\Delta$. The character fields are abelian by
cyclotomicity, also for signed characters viewed as characters
of the sphericalization.
Lastly apply \eqref{eq:r23-ud-trace}
and \eqref{eq:r23-ud-deficit}, rounding
$2/\sqrt{B_h}$ up to the next integer in the latter since
$\Tr(\beta_\chi/P_h)$ is integral by the different.
The successive counts are
\[
\begin{array}{c|r|r|r|r}
 T_e&\text{bases}&\text{signed spectra}&
       \text{both spectra}&\text{last tests}\\\hline
 \le5000&136778&5219&164&27\\
 >5000 &6623&729&4&0
\end{array}
\]
Here and below the field is part of the data. The signed count
includes the singleton determinant test, integrality of $M_0$
and the trace isolating the dimension pair. We apply the size
bound $\Tr(F)\ge2c$ for unrepeated supplementary pairs, the
general determinant and integrality of $M_1$ when forming the
paired count.

\paragraph{The induction column.}
On each of these $27$ paired spectra assign the signed evaluations
of $V$. They are $\alpha,\alpha'$ on $E,E'$. Use positive
rational integers on the static rows, also allowing a pair
of conjugate evaluations of $K$ on two rows of a common
codegree $g$ if $c\mid 2g$ and $c\le g$. For each supplementary
pair of index $h$ and scale $b$ choose the positive integer
$x=b\Tr(\beta/F)$ within the remaining budget of $\tau(V)=1$.
This includes $h=0$ for the possible static pair. Enumerate
\[
 \frac{\beta}{P_h}=\frac{x+y\sqrt c/B_h}{2},\qquad
 y\in\Z,\qquad c y^2<B_h^2 x^2 .
\]
Indeed $B_h\beta/P_h$ is integral. Keep the integral $\beta$
and require
\[
      \tau(V^a(V^\sigma)^b W^l)\in\Z\qquad(0\le a,b,l\le3).
\]
The six remaining choices of spectra are as follows. An entry
$[h,r]$ denotes the pair $k P_h/r,k P_h'/r$. The first two
pairs $D,D'$ and $E,E'$ are implicit and $q=1$ throughout.
The last four columns give the assignment and compatibility
counts explained below.
\[
\setlength{\arraycolsep}{4pt}
\begin{array}{c|rrr|l|l|rrrr}
 c&n&e&k&\text{ordinary supplement}&\text{signed supplement}&T&R&a_2&a_3\\\hline
5&6&0&120 &[2,12],[2,12],4 &[1,60],[4,4],4 &-&-&-&-\\
8&4&0&112 &[1,4],4,4,8 &[3,4],4,4,8 &2&18&2&0\\
8&4&0&112 &[1,4],4,4,8 &[2,7],[3,4],4 &6&18&6&4\\
12&6&2&240 &4,4,10,10,12 &[4,4],4,4,4 &1&4&0&0\\
12&6&2&240 &4,6,6,10,10 &[4,4],4,4,4 &1&4&0&0\\
12&6&2&240 &[2,20],4,10,10 &[4,4],4,4,4 &1&20&2&0
\end{array}
\]

\paragraph{The last three fields.}
At five apply the squared norm congruence modulo four
to the two images of $W^2$. A pair $[h,r]$ contributes
$r C_{7h}/k$ to $\tau(W^4)$, giving $4992457$ in the ordinary
order and $23695$ in the signed one, a contradiction.

At eight and twelve use the same test on the ordinary order,
now assigning the two Perron evaluations of $V$ by the same
rule as for the other pairs. All static evaluations are rational
by the doublet condition $c\mid 2g$, $c\le g$. In each order
$V$ and $V_\sigma=WV^\sigma$ are images of actual objects
upstairs, both self-dual on classes. Thus for $X=V,V_\sigma$
and $j=2,3$,
\[
   \tau_R(X^j)\ \ge\ |\tau_T(X^j)|,\qquad
   \tau_R(X^j)\equiv\tau_T(X^j)\pmod{2^{4-j}}.
\]
Use the two lift multiplicities, and for $j=2$ the difference
of squared norms. Columns $T,R$ count the
assignments on the two sides. The numbers of compatible pairs
after testing squares, then also cubes, are $a_2,a_3$.

Only the signed supplement $[2,7],[3,4],4$ survives.
Each signed pair occurs once, with
field $K$, and the remaining character is rational. Thus
all basis elements are self-dual. The two ordinary
four-rows are rational since no real quadratic discriminant
is at most four. They agree modulo two. Indeed the two pairs
of moving rows stay together within each pair at the ramified
dyadic place, with reciprocal masses $17/56$ and $1/14$.
These masses, $1/8$ and a single $1/4$ cannot form a
dyadically integral sum containing the latter, even allowing
either pair or the eight-row to be omitted. Thus the fours
are in the same block.

Both four-rows have four entries $\pm1$ on their common
support. Their half-sum is integral of squared length two,
with unit coordinate one. Orthogonality to the Perron row
gives a second simple of dimension one. It is self-dual,
so its positive lift is an involution. Its signed evaluations
are $\pm1$, constant on each Galois orbit. The negative
orbits must have reciprocal mass $1/2$ since the unit
coefficient vanishes. But the four available orbit masses are
$1,21,20,14$ divided by $56$, and no subset sums to $28/56$.
This proves
Theorem~\ref{thm:r23-uniform-quadratic}.
\hfill$\square$
 \section{Two irrational pairs in the spherical problem}
\label{sec:r23-two-descent}

\begin{theorem}\label{thm:r23-two-descent}
Suppose a spherical fusion category has commutative Grothendieck
ring of rank seven, trivial universal grading, $\Q(D)$ quadratic
and exactly three rational formal codegrees. There is a pseudo-unitary
Galois conjugate.
\end{theorem}

\begin{proof}
Work in the spherical center and maximize $E$ by transport.
Write $d,e$ for the Perron and dimension characters and use primes
for conjugation in $K=\Q(D)$, their common field by
Lemma~\ref{lem:common-fields}. Assume the two orbits are disjoint, so $E<D$ by Perron
domination and trivial grading.
By Lemma~\ref{lem:r23-ud-two} on the split sphericalization
and Theorem~\ref{thm:r15-cubic-three-exclusion} there is no
codegree two or three.
\paragraph{The two Perron columns.}
Let $X=FA_d$, $Y=FA_{d'}$, $\alpha=E/D$, $a=N(\alpha)$,
$s=\Tr(1/D)$ and $t=\Tr(1/E)$.
By \eqref{eq:induct} and symmetry,
$\chi(X)/f_\chi=\FPdim(FA_\chi)/D$ for every character.
Thus the evaluations of $X$ are totally positive algebraic integers.
In $\tau(X)=1$ the pair $e,e'$ contributes $s$. The pair
$d,d'$ contributes the left side below, since
$d'(X)/D'=d(Y)/D$ by symmetry. Also $e'(X)=E'/D'$
and $e(Y)=E/D'$ by the vacuum row. Hence
\[
 \frac{\FPdim X+\FPdim Y}{D}
 \ \ge\ \frac{e'(X)+e(Y)}{D}
 =\frac{E'+E}{D'D}=a t .
\]
On any other orbit of rational codegree the contribution is at
least the reciprocal mass by AM--GM. If this holds on every
remaining orbit then $1\ge s+at+1-s-t$, forcing $a=1$ and
$\FPdim X=e'(X)=\alpha'$.
Here $\alpha'$ is irrational since $\alpha$ is an algebraic
integer strictly between zero and one. Perron domination on the
summands of all products of $X,X^*$ makes $e'$ agree with $d$
on the irrational subcategory they generate. This subcategory
is proper since $e'\ne d$. Lemma~\ref{lem:q-index} applies with
$F=E'$ and $N(D/E')=1$, leaving only the Klein four near-group
subcategory. Some nonidentity group element fixes both exterior
simples. It transposes exactly two pairs, contrary to
Lemma~\ref{lem:q-negative-fours} since the dimension orbits are
disjoint.

\paragraph{The remaining pair.}
With three rational codegrees we therefore have
\[
 D,D',H,H',k,k,f,\qquad E=k\in\Z,\qquad f\ge4 .
\]
Use the notation $T_j,B_j,C_j,P_j,\rho_j$ of
Section~\ref{sec:r23-uniform-quadratic}. Since $D,H$ divide
$k$, write
\[
 D=kP_n/q,\qquad H=kP_i/l,\qquad n>i\ge1,\quad
 B_n\mid q\mid k,\qquad B_i\mid l\mid k.
\]
Here $n>i$ follows from Corollary~\ref{cor:q-generates}.
The $H$-pair has character field $K$ since $H$ occurs once.
Row differences give $c\mid2k$ and $k\ge c$, since the
difference of the two dimension rows is orthogonal to $d$.
Put $z=l C_i/k$, $s=q C_n/k$, $r=s+z$. Then
\[
 r=1-1/f-2/k\ge 3/4-2/k,\qquad
 c(\rho_n s^2+\rho_i z^2)\le1 .
\]
The latter is the twist-one projection bound in the spherical
center. At $c=5,8,12$ an index-one pair contributes at least
its full mass by the argument after \eqref{eq:r23-ud-deficit}, so $i\ge2$ there.
For $c\ge13$, $T_1\ge5$ gives
$r^2\le(7/3+25/21)/13$ by Cauchy--Schwarz, impossible.
At eight and twelve, $k\ge12$ (at eight $k>q C_n\ge
\sqrt{T_3+2}=\sqrt{200}$), whereas $r^2\le 1/3$.

It remains to consider $c=5$, so $5\mid k$.
If $i\ge3$ then $r^2\le(5/4+49/45)/5$, so $r<.685$.
Also $kr\ge B_n C_n+B_i C_i\ge17$, since
$B_3C_3=10$, $B_4 C_4=7$, and $\sqrt{T_5+2}>10$.
Thus $17<k\le30$. If $f\ge5$ then $r\ge4/5-2/k$ forces
$k<18$. If $f=4$ then $4\mid k$, so $k=20$ and $kr=13$.

Finally $i=2$. Write $b=k/l$. Row differences give $5\mid3b$
and energy gives $z=3/b<3/5$, hence $z\le3/10$. The $H$-pair
contributes at least $2/b$ by AM--GM, so the two Perron columns
give $2(a-1)/k\le1/b$. If $n=3$ then $5\mid q$ and
$\alpha^2=q^2/(5u^3)<1$, so $q=5$, $a=5$, $k\ge80$.
But then $s+z\le10/80+3/10<3/4-2/80$.
For $n\ge4$,
\[
 r\le z+\sqrt{(1/5-5z^2/9)\,49/45}<.705 ,
\]
using monotonicity up to $z=3/10$. Hence $k\le44$, forcing
$a=q^2/B_n=1$ since any larger value is at least four.
Thus $q=1$ and $n$ is even. The character algebra is
$K^3\times\Q$, so $5B_nB_i f=5f$ is a square by
Lemma~\ref{li:conductor}. Now $f\ge5$ gives $k\le21$
and $7/k\le s<7/15$ gives $k>15$. At $k=20$ this requires
$n=4$, but $s+z\le7/20+3/10<7/10$.
\end{proof}

\begin{lemma}\label{lem:q-static-short}
In the setting of Theorem~\ref{thm:r23-two-descent}, if the
three static codegrees are $4\le f\le g\le h$ then
\[
           c=5,8,12,13,17,21,24,28,29,33 .
\]
For any number of static rows in this quadratic setting, two
rational four-rows of equal support or a Gaussian four-pair give
an involution acting by two transpositions.
\end{lemma}
\begin{proof}
Write $s,z$ for the two moving masses, with indices $n>m$
by Corollary~\ref{cor:q-generates}. The projection bound gives
$c/16\le c(s+z)^2\le1/\rho_1+1/\rho_2$. For $c\ge44$ we
have $T_1\ge8$ since $T_1=7$ gives the field of discriminant
five. This already violates the bound. At $37,40,41$ one has
$T_1\ge16$ by testing $v=1,2$ in $T_1^2=cv^2+4$, again
impossible.

Lemma~\ref{li:conductor} requires
$B_nB_m fgh$ times the absolute discriminant of the static
character algebra to be a square. A cubic field is cyclic
by cyclotomicity and contributes a square. For a quadratic
field of discriminant $\Delta$ at $b,b$, row differences give
$|\Delta|\le b$, $|\Delta|\mid2b$. For $\Delta<0$ duality
has one transposition on characters, hence also on simples.
The row difference is supported on that pair with opposite
entries, so $b/|\Delta|$ is a square.

In any of the quadratic cases a nonrational four-row is
Gaussian by the same row difference bound. A cubic field at
four would have to ramify only
at two, impossible for a cyclic cubic. At a Gaussian pair the
real part has squared length two. At two rational four-rows
of equal support orthogonality gives the same conclusion for
their half-sum. In either case Perron orthogonality makes the
half-sum $\mathbf1-g$ with $g$ invertible. The two rows take
value $-1$ there and every other row takes value one by
orthogonality. Thus $g$ is an involution acting by two
transpositions.
\end{proof}
 \section{Quadratic characters in a positive center}
\label{sec:q-methods}

We continue in rank seven with commutative ring, trivial universal
grading and quadratic $K=\Q(D)$ of discriminant $c$. By
Theorem~\ref{thm:r23-uniform-quadratic} we have a spherical structure.
Write $r_0$ for the number of rational formal codegrees, counted
with multiplicity. There are $r_0=1,3$ or $5$. We first explain
when we may use a positive spherical conjugate.

\begin{lemma}\label{lem:r23-rational-spherical}
There is a pseudo-unitary Galois conjugate if $r_0\ge3$ or
a formal codegree is three.
\end{lemma}
\begin{proof}
Use Theorem~\ref{thm:r15-cubic-three-exclusion} for a three-row
and Theorem~\ref{thm:r23-two-descent} for $r_0=3$.
For $r_0=5$ its proof with the two Perron columns applies directly,
since every orbit outside the two dimension orbits has
rational codegree.
\end{proof}

\subsection{Projections and rotation traces}
\label{sec:q-projections}
In a positive conjugate we write $P,P'$ for the vacuum and
its conjugate and use $D,D'$ also as their indices. We identify
a character with its row on the simple basis and call an orbit
with rational codegree \emph{static}. Put $V=ST^2S$ and let
$\nu$ be the vector of second indicators. For an induction
label $A_\chi$ the entries of $S,V$ on another such label $J$
are
\[
     S_{\chi J}=\chi(FJ)/f_\chi,\qquad
     V_{\chi J}=\chi(\nu_2^J)/f_\chi
\]
by induction and \eqref{eq:insertion}. The insertion has
twist one, so the rotation on $\Hom(FJ,X^2)$ is an involution.
In particular the vector $\nu_2^J$ is integral, and its entries
are congruent to the corresponding multiplicities modulo two.
These formulas and symmetry give Galois transport on either
index separately. For a rational character of even codegree $f$,
$fV_{\chi J}$ is even. Indeed $R_\chi=\sum_X\chi(X)X$
satisfies $R_\chi^2=f R_\chi$ and modulo two this square equals
$\sum_X\chi(X) X^2$.

For a moving pair $F,F'$ of codegrees of characters over $K$ write
\[
 s_F=\Tr(1/F),\quad y_F=\chi_F(\nu)/F,\quad Q_F=y_F+y_F',
 \quad\delta_F=1/F-1/F',\quad \epsilon_F=y_F-y_F'.
\]
Let $\eta$ be the primitive quadratic character of $K$. On the
span of the normalized differences of these pairs we use the
following bounds on the norms of the compressions:
\begin{equation}\label{eq:q-operators}
 \|S\|\le1/\sqrt c,\qquad
 \|aS+\sigma V\|\le C/\sqrt c,
\end{equation}
where
\[
 (a,\sigma,C)=
 \begin{cases}
 (0,1,1),(2,-\eta(2),2),(4,-\eta(2),3)&c\ \text{odd},\\
 (2,\pm1,2)&c\ \text{even}.
 \end{cases}
\]
These vectors are twist-fixed of diagonal character $\eta$.
Lemma~\ref{lem:quartic-cross-moments} bounds the compression
by $H_\eta(a,\sigma)$ and gives the first inequality by
taking the coefficient of $V$ zero.
The compressed columns on the normalized vacuum difference
have coordinates $\delta_F$ and $a\delta_F+\sigma\epsilon_F$.
For the $S$ estimate on this vector we can project onto
\emph{all} twist-one labels, since $S$ inverts the diagonal
character and the twist-one projection commutes with diagonals.
This counts repeated moving codegrees with multiplicity,
without restricting their character fields.

For a static orbit of degree $j_i$ and codegree $f_i$ put
$b_i=\sum\chi(\nu)$ over that orbit. It is an integer, equal
to $j_i$ if $f_i$ is odd. Indeed dyadic isolation gives
$\chi(\nu)=1$ on each such row since inverse Frobenius fixes
$1/f_i$. For even $f_i$ the sum is even as well.
Indeed, modulo each dyadic prime,
\[
 \chi(\nu)^2\equiv\sum_{X=X^*}\chi(X)^2
       \equiv\sum_X\chi(X)\chi(X^*)=f_i
\]
since each omitted dual pair contributes twice the same product.
Projecting $V(e_P+e_{P'})/\sqrt2$ onto the orbit sums gives
\begin{equation}\label{eq:q-bessel}
            \sum_F Q_F^2+2\sum_i b_i^2/(j_i f_i^2)\le1.
\end{equation}
Here and below sums over $F$ are over the moving pairs, including
the Perron pair, in the case of two-element moving orbits.
In particular, for two moving pairs put $p=1/D+1/H$,
$r=s_D+s_H$ and $Q=Q_D+Q_H=1-\sum b_i/f_i$. Then
\begin{equation}\label{eq:q-sum}
  ar+\sigma Q\le C\sqrt{2/c}+2ap+2\sqrt{7p}.
\end{equation}
Indeed Parseval gives
$\sum_\chi|\chi(\nu)|^2/f_\chi=\|\nu\|^2\le7$, so
$|y_D|+|y_H|\le\sqrt{7p}$. Use the sum of the two coordinates
in \eqref{eq:q-operators}.
 \subsection{The three-row}
\label{sec:q-three}
\begin{litheorem}[Ramification at three, {\cite[Theorem~6.18]{LI}}]
\label{li:ramification}
Suppose a complex fusion category of rank $r\ge5$ admits a
spherical structure, $D$ is irrational and three ramifies
in $\Q(D)$. If its ordinary ring has a one-dimensional
character of formal codegree three, then $r\in\{5,6,9\}$.
\end{litheorem}
\begin{lilemma}[The column at a split prime over three, {\cite[Corollary~6.14, its proof and Remark~6.16]{LI}}]
\label{li:split}
Under the hypotheses of Theorem~\ref{thm:r15-cubic-three-exclusion},
suppose three splits in $K$ and work in a positive conjugate.
Use the center of the category itself. Let $P,P'$ denote the
two Perron labels and $A$ the induction label of the unique
scalar character of codegree three. The column $\beta=3Se_A$
has precisely four nonzero entries at twist one,
\[
       (\beta_P,\beta_{P'},\beta_A,\beta_B)=(1,1,2,-1).
\]
Here $B$ is the induction label of a rational scalar character
of codegree $h$, with
$\Tr_K(1/D)=1/h$, $h\equiv3\bmod9$ and $h\ge12$.
The codegrees off $P,P',A,B$ are units at three. The two remaining
nonzero entries of $\beta$ have primitive cubic twists.
\end{lilemma}

\begin{theorem}\label{thm:r20-three-positive-closed}
Under the hypotheses of Section~\ref{sec:q-methods} there is
no formal codegree three.
\end{theorem}
\begin{proof}
Suppose there is a three-row. By
Theorem~\ref{thm:r15-cubic-three-exclusion} it is unique and
rational, and we may work in a positive conjugate. Ramification
at three would force rank five, six or nine by
Theorem~\ref{li:ramification}. Thus three splits in $K$.

Use $A,B,h,\beta$ of Lemma~\ref{li:split}. Write $\mu$ for
the character at $B$ and recall $s=1/D+1/D'=1/h$. The three
remaining codegrees are units at three. By the twist support
in the lemma,
\[
  z=e_A+\beta_{\rm ind}=e_P+e_{P'}+3e_A-e_B
\]
is $S$-fixed. Indeed $\beta_{\rm ind}=(I+T+T^{-1})Se_A$,
so use $STS=T^{-1}ST^{-1}$ and the inverse relation.
Evaluating $Sz=z$ at any of the three remaining induction
labels $j$ and using the rationality of $\mu$ gives
\[
        S_{Bj}=1/f_j+1/f_j',\qquad h S_{Bj}\in\Z.
\]
Here and below primes on codegrees mean conjugation in $K$.

Write $\beta_{\rm out}=\beta-\beta_{\rm ind}$ and put
\[
      w=e_P+e_{P'}-e_B=z-3e_A,\qquad
      v=(e_P+e_{P'}+2e_B)/\sqrt6 .
\]
Since $Sz=z$, we have $Sw=e_A-\beta_{\rm out}$.
In particular $S_{BB}=2/h$. The first twist moment on $Sv$
is $\langle v,Sv\rangle=3/h$ and its mass at twist one is
at most $(1+3/h)/2$. On $P,P',B$ the entries of $Sv$
are $3/(h\sqrt6),3/(h\sqrt6),6/(h\sqrt6)$, and on the
three complementary labels $j$ they are
$\sqrt6\,\Tr(1/f_j)/2$. Thus
\[
 \frac{1+3/h}{2}\ \ge\
 \frac9{h^2}+6\sum_j(\Tr(1/f_j)/2)^2
       \ \ge\ \frac9{h^2}+2(2/3-2/h)^2 .
\]
This excludes $h\ge21$, leaving $h=12$. Indeed already at
$21$ the left side is $4/7$ and the last square alone is
$32/49$.

For three static labels the codegrees divide $24$, are prime
to three and have reciprocal sum $1/2$, so are $4,8,8$.
Otherwise we have a pair $H,H'$ and a singleton $f$.
Since $12\Tr(1/H)=6-12/f$ is integral, $f\mid12$.
Thus $f=4$ and $\Tr(1/H)=1/4$. In both cases the first
inequality above is an equality. All other support has twist
minus one, giving $Vv=v$. Also $Vw=TSTw$, since $Sw$ is
supported at cubic twists and $w$ is self-dual. Thus on induction
\[
       V(e_P+e_{P'})=(\sqrt6 v+2e_A)/3 .
\]
In particular $Q_D=1/3$, the indicator evaluations at three
and twelve are $1,4$, and the three complementary entries
of $V(e_P+e_{P'})$ vanish.

For $4,8,8$ their individual indicator evaluations vanish as
well. Indeed $V_{P,j}$ is in $K$ by symmetry and in a character
field ramified at most at two by Lemma~\ref{li:conductor},
disjoint from $K$ since three splits. By Parseval this gives
\[
 \frac{(d(\nu)-d'(\nu))^2}{N(D)}
 =s\left(\|\nu\|^2-\tfrac13-\tfrac{16}{12}\right)-Q_D^2
 =(\|\nu\|^2-3)/12 .
\]
Here $d$ is the Perron character and $\|\nu\|^2=7$ or $5$
by the trace of duality. This is impossible at a prime above
three, since $v_3(N(D))=2$, so the left side has even valuation.

For the moving pair the bound $\rho_1/16\le1/c$ and splitting
at three force $c=13$. Indeed the next possible discriminant
is $28$, with $T_1=16$, and for $c>32$ use $T_1\ge6$.
Write $D=12(1+u^n)$, $H=4(1+u^m)$ with $n>m$.
The unit $u=(11+3\sqrt{13})/2$ has order three modulo two.
At the four-label $L$ compare the vacuum and $L$ on $L$
by Lemma~\ref{li:column}. This gives
$D/4\equiv4 S_{LL}$ at two with integral right side, hence
$3\mid n$. If $3\nmid m$ the
two $H$-poles have distinct nonscalar residues on $W$ and
no partners. Thus $m\ge3$ and $p=1/D+1/H\le1/(3T_3)$
with $T_3=1298$. Since $\eta(2)=-1$, \eqref{eq:q-sum}
at $a=4$ gives $4r+Q<1.27$, contrary to $4r+Q=5/3$.
\end{proof}
\subsection{Local identities for rotations}\label{sec:q-third}
In a spherical conjugate let $O$ denote the actual vacuum
and $O'$ a translate by
the nontrivial embedding of $K$. Put $U=[FO']$, with $F$
the forgetful functor. Then $\chi(U)=f_\chi/f_\chi'$ by
Galois symmetry. At conductor five and $p=2,3$, for every
union $B$ of ordinary residue classes of characters at $p$,
\begin{equation}\label{eq:qone-local}
 \sum_{\chi\in B}\chi(\nu_p)/f_\chi=\sum_{\chi\in B}1/f_\chi'.
\end{equation}
Apply \eqref{eq:rotation-block} at the vacuum, since inverse
Frobenius conjugates $K$ in both cases.
The sum $\sum_B 1/f_\chi$ is integral at $p$ by applying the
based trace to the corresponding local idempotent. A character of
$p$-unit codegree is isolated by Lemma~\ref{li:trace}.

In a positive conjugate use $O=P$ and write
$U_3=ST^3S$, $\kappa=\sum_X\nu_3(X)X$,
$u_\chi=(U_3)_{P,\chi}=\chi(\kappa)/f_\chi$ on induction.
At conductor five set $\omega=\exp(2\pi i/3)$ and let a prime
on $K(\omega)$ fix $\omega$. For a character over
$K(\omega)$ the $P'$ entry is $u_\chi'$ by the rotation
formula on twist-one insertions, since the rotation traces
lie in $\Z[\omega]$. Also the twist-one projection of
$U_3 z$, $z=(e_P-e_{P'})/\sqrt2$, has squared norm at most
$1/5$ by Lemma~\ref{lem:common-projection} at five, since
the lower left entry of $U_3$ is a five-unit. Indeed the
local Bruhat decomposition then uses $S$ between two upper
triangular factors, with the other local groups commuting.

\subsection{Frobenius divisibility on the dimension plane}
\label{sec:fd-plane}

For related uses of Frobenius divisibility see
\cite[\S\S60.15--60.16, 72 and 201]{PW8}.
Here we give the full arguments, independently of the
rank-eight classification. The next observation works in arbitrary rank once the simple
Perron dimensions generate a real quadratic field with $D\ne D'$.
For the divisibility conclusions we need a positive conjugate. Here and below a prime means quadratic
conjugation. Let $d$ be the dimension row, $D=d\cdot d>D'$,
$s=\Tr(1/D)$ and $T=D/D'+D'/D$. Choose the primitive integer
direction $v$ of $d-d'$, with $v\ge0$ by Perron domination.
Write
\[
 d=a+\alpha v,\qquad a\perp v,\qquad B=v\cdot v,\quad
 \Delta=B/s,\qquad t=\Tr\alpha,\quad j=st .
\]
The orthogonal projection $\Pi$ onto the span of $d,d'$ satisfies
\begin{equation}\label{eq:fd-geometry}
 a_0=1,\quad v_0=0,\quad a^2=1/s,\quad
 \Pi=saa^{\mathsf t}+vv^{\mathsf t}/B,\quad
 \alpha\alpha'=-1/(sB),\qquad T-2=\Delta j^2.
\end{equation}
Indeed $a$ is rational, and $d\perp d'$ gives
$\alpha\alpha'=-a^2/B$. Comparing the unit entry of the
projection with $1/D+1/D'$ gives $a^2=1/s$.
Now $D=B\alpha(\alpha-\alpha')$, so $t>0$.
By B\'ezout choose $w\in\Z^r$ with $w\cdot v=1$.
Then $b=d-(w\cdot d)v$ is both integral and rational.
The vectors $b,v$ form a primitive lattice basis since
$b_0=1$ and $v$ is primitive. In particular its Gram determinant
$\Delta$ and every $Ba_i$ are integers.

\begin{lemma}\label{lem:fd-plane}
Assume a positive conjugate is available. For every $i$,
\[
 G_i:=Ba_i^2+v_i^2/s=\sum_l(v_i b_l-v_l b_i)^2
          \in\Z_{>0},\qquad G_i\le\Delta,\qquad d_i\mid G_i .
\]
If $a_iv_i\ne0$, the signed norm $m_i=N(d_i)$ is a divisor
of $G_i^2$ and determines $j$ by
\begin{equation}\label{eq:fd-norm}
 m_i=a_i^2+a_i v_i j/s-v_i^2/(sB).
\end{equation}
If there is any such coordinate then
\[
                  j\le\Delta^2,\qquad T\le 2+\Delta^5 .
\]
\end{lemma}
\begin{proof}
The sum is unchanged on replacing $b$ by $a$ or $d$. The
first substitution gives $G_i=\Delta\Pi_{ii}\le\Delta$.
The second gives $G_i\equiv v_i^2D\bmod d_i$ in the ring of
integers. Apply Frobenius divisibility \cite[Theorem~1.1]{BPS}
in the positive conjugate. Taking norms gives the divisor test.

For the uniform bound choose $i$ maximizing $\rho=|a_i|/v_i$
over $v_i>0$. By orthogonality $v_i^2\le B/2$, since
$\rho v_i^2\le\rho\sum_{l\ne i}v_l^2$. Some two positive
$v_l,v_k$ have $a_l v_k-a_k v_l\ne0$. Thus
$1\le 2\rho v_l v_k\le\rho B$ by integrality of this minor.
Also $s\rho\le\sqrt{s(1-s)}\le1/2$. Write $p=\Pi_{ii}$.
Cauchy--Schwarz on the coordinates off the unit gives
$s a_i^2\le(1-s)(1-v_i^2/B)$, hence $p\le1-s/2$.
As $p/|a_iv_i|=s\rho+1/(B\rho)\le3/2$, we get
\[
 j\le s\Delta^2 p^2/|a_iv_i|
            + |s\rho-1/(B\rho)|
     \le \tfrac32s(1-s/2)\Delta^2+1
     \le\Delta^2
\]
since $\Delta\ge B\ge2$.
\end{proof}

The same lemma applies to the signed row of intrinsic
dimensions $e_i=|X_i|$ with positive lifts, when they belong
to a real quadratic field and $E=\sum e_i^2\ne E'$. Use the
larger embedding, replacing the lifts as necessary. Orthogonality
holds in the signed order and $e_i\mid E$ directly by
\cite[Theorem~1.1]{BPS}. The direction can now have either
sign in each position. Taking $|v_i|$ in the maximum ratio
and in the estimate on the minor gives the same bound.
In this statement no positive conjugate of the category is needed.

Returning to the Perron row, if all $a_iv_i=0$, then $N=1/s$ is an integer. Indeed each
$a_i$ on $v_i=0$ is a positive integer and these are exactly
the rational dimensions. They form a fusion subcategory by
positivity of $d-d'$ and its dimension is $N$. Moreover
$\alpha$ is integral by primitivity on the other support, so
$B\mid N$. We handle this alternative without a height cutoff.

In the positive case put $P=N(D)=(T+2)/s^2$.
In addition to \eqref{eq:fd-norm} we shall require
\[
  2a_i+tv_i,\qquad m_i,\qquad P/m_i,\qquad
                 sa_iP/m_i\quad\text{integral},\qquad d_i\ge1 .
\]
These are the traces and norms of $d_i,D/d_i$.
For example, fixing only $(a,v)$ from each of the four mixed
planes in the catalogue, these tests with Perron domination,
$T\in\Z$ and $d_i\mid G_i$ at the norm level recover a unique
$j$ in each case, respectively $1,4/3,1,2$ on rows
$21,30,31,33$ (\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/7ab30b82726fc46669bf592c4d589b83044e5cc2/manuscripts/revised/verification/rank7-v4/checks/planes.py}{\nolinkurl{checks/planes.py}}). This check
is independent of the necessity proof. The contribution of
this pair to the symmetric coefficient $[X_iX_lX_k:\mathbf1]$ is
\begin{equation}\label{eq:fd-triple}
  s a_i a_l a_k+
  (a_i v_l v_k+v_i a_l v_k+v_i v_l a_k+t v_i v_l v_k)/B
\end{equation}
by character inversion. The same formula holds for any real
quadratic pair on using its own parameters, without the
divisibility requirement on the character entries.

The following lattice facts require no positivity assumption on
the spherical structure. Suppose the ring is commutative. If an
integer $L_*$ is divisible by all the complementary codegrees
$F$, and $\delta_*$ is the absolute discriminant of the product
of their character fields (one factor per orbit), then
\begin{equation}\label{eq:fd-discriminant}
 L_*\Pi\text{ is integral},\qquad \Delta\mid L_*^2,\qquad
            \prod F=\delta_*\,\Delta\,l^2\quad(l\in\Z).
\end{equation}
Indeed $L_*(I-\Pi)$ is integral by character inversion. Projection
of the ambient lattice onto a primitive sublattice spans its dual,
so the two elementary divisors of the Gram matrix divide $L_*$.
The perpendicular primitive lattice has the same determinant
$\Delta$ by unimodularity. Expanding one row per complementary
orbit on integral bases gives integral vectors spanning a
sublattice in it. Their Gram determinant is the product of
the codegrees divided by the absolute discriminants, by taking
the determinant of the embedding matrices. The index is $|l|$.

To reconstruct $d$ at a given $T$, loop over these $\Delta$ with
$B=s\Delta$ integral. Require
\[
 t=\sqrt{\Delta(T-2)}/B\in\Q,\qquad
                (T+2)/(scB)\text{ an integer square},
\]
where $c$ is the quadratic discriminant. Indeed $(d-d')/\sqrt c$
is an integral multiple of $v$ of squared length $\Tr(D)/c$.
At each position try integers $0\le v_i\le\sqrt B$ and traces
$2a_i+tv_i$ with $a_i^2\le(1/s-1)(1-v_i^2/B)$ by orthogonality
on the tail. Require $m_i\in\Z$, $d_i\ge1$ and in a positive
conjugate also the divisor and quotient tests above. Assemble
the six nonunit positions in sorted order by adding the Gram
matrices of two triples. Require \eqref{eq:fd-geometry},
primitive $v$, integral minors $a_i v_l-a_l v_i$ and integral
$L_*\Pi$. These steps are shared in \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/7ab30b82726fc46669bf592c4d589b83044e5cc2/manuscripts/revised/verification/rank7-v4/checks/two.py}{\nolinkurl{checks/two.py}}.
\subsection{One rational codegree}
\label{sec:q-one}

\begin{theorem}\label{thm:r16-quadratic-minimum-three}
Under the hypotheses of Section~\ref{sec:q-methods} we have
$r_0=3$ or $5$.
\end{theorem}
\begin{proof}
Suppose $r_0=1$. Denote the rational character and codegree by
$\lambda,f$. There are three quadratic codegree pairs $F,F'$,
with multiplicities, ordered within each pair by $F>F'$.
Both dimension characters generate $K$ by Lemma~\ref{lem:common-fields}.
Consequently the actual vacuum $O$ and its translate $O'$ form a
pair. The intrinsic dimension $E$ is irrational since $\lambda$
is the unique character of rational codegree. Every codegree divides
$E$ by central induction. If $E$ belongs to the Perron pair, we
can pass to a positive conjugate, since $D$ is simple by triviality
of the universal grading.

\paragraph{Spherical estimates.}
Use the first-column estimates of \eqref{eq:q-operators} and
\eqref{eq:q-bessel} with source $(e_O\pm e_{O'})/\sqrt2$.
They apply before positive descent. Indeed the induction columns
have totally positive vacuum entries $1/f_\chi$, so their Galois
signs are positive. The rotation traces for second indicators
are still integers. The proofs in Section~\ref{sec:q-projections}
use only these facts and the unitary congruence representation. Write $x_F=\chi_F(\nu)$ and $b=\lambda(\nu)$.
At a repeated value use the mean of $x_F$ over the fiber of equal
codegree, counting the pair twice. This amounts to projecting on
normalized fiber sums. In particular
\begin{equation}\label{eq:qone-mass}
 \sum s_F=1-1/f,\quad \sum Q_F=1-b/f,\quad
 \sum\delta_F^2\le1/c,\quad
 \sum(a\delta_F+\sigma\epsilon_F)^2\le C^2/c .
\end{equation}
The two sums of traces follow by inversion at the unit.
We also use the fact that an odd occurrence in $Y Y^*$ forces
a self-dual constituent to have second indicator $+1$.
Indeed $j_Y\otimes 1_{Y^*}$, for the pivotal map $j$, is a
symmetric self-duality, so a negative indicator requires a
nondegenerate alternating form on the multiplicity space.

\paragraph{The conductor and the determinant.}
We have $f\ge4$ by Theorem~\ref{thm:r20-three-positive-closed}
and the following exclusion of two. At $f=2$ the integral row
$\beta=2S_{\lambda,-}$ has squared norm four and sum two on
induction since $FI(1)$ is the Casimir. It is one on $O,O'$. The other four irrational entries
come in equal pairs, forcing $\beta_\lambda$ even and thus zero.
The pairs have sum zero and squared norm at most two, so vanish.
From $(STS)_{\lambda\lambda}=0$ the remaining squared weight two
is at twist $-1$. Orthogonality and
$(STS)_{\lambda O}=S_{\lambda O}$ now give
$1/E+1/E'=1/2$, leaving no reciprocal mass beyond $O,O',\lambda$.

Write $F/F'=u^j$ with $u>1$ the generator of the totally positive
units, and $t_j=\Tr(u^j)-2$. Then
\[
 \rho_j=\delta_F^2/s_F^2=t_j/(t_j+4),\quad
 N(F)=(t_j+4)/s_F^2,\quad t_j(t_j+4)\in c\Z_{>0}.
\]
Moreover $c\mid N(F)$ by Lemma~\ref{li:conductor} and the
discriminant tower, also if the character field is quartic.
Cauchy--Schwarz gives
\[
  9/16\le (1-1/f)^2\le 3/(c\rho_1)
                     \le 3/(\sqrt{c+4}-2)^2 .
\]
Thus $c\le14$. At $13$ we have $t_1=9$, impossible.
At $8,12$ the least traces are $6,4$ respectively, giving $f\le7$.

The rational algebra is $\Q\times K^3$ or $\Q\times K\times L$
for a quartic abelian field $L\supset K$ by cyclotomicity
\cite[Theorem~8.51]{ENO}. Up to rational squares, the absolute
regular discriminant is $c$, except for cyclic quartic $L$ when
it is one. Indeed the sign of the action on the four embeddings
cuts out $K$ in the cyclic case and is trivial otherwise.
The Casimir changes the unimodular based trace to the regular trace,
so the same absolute discriminant is $f\prod N(F)$.
Now $N(F)$ has squareclass one for even $j$ and $\Tr(u)+2$ for
odd $j$, by expanding $u^{j/2}+u^{-j/2}$.
At $12$ cyclic quartic $L$ is impossible since inertia at three
would have order four, whereas three-primary cyclotomic inertia
has no such quotient. This gives squareclasses two or three for
$f$, impossible in $[4,7]$. At eight we get $f=4$, and at five
$f$ is a square or five times a square.

\paragraph{Conductor eight.}
Here $u=(1+\sqrt2)^2$. An index-one pair has
$F=a(2+\sqrt2)$ with $a$ even by $8\mid N(F)$, and $s_F=2/a$.
If all indices are one, the three masses are unit fractions of
sum $3/4$ and squared sum at most $1/4$. Their ordered denominators
are $(3,3,12),(3,4,6),(4,4,4)$, by taking the first denominator
three or four. The last repeats $D$. Otherwise $D$ has strictly
largest norm, giving positive descent by $D\mid E$.
The middle case violates codegree divisibility.

Since $\rho_1=1/2,\rho_2=8/9$, two indices above one would give
$(3/4)^2\le(2+2\cdot9/8)/8$. With one such index write $2/a,2/b$
for the two other masses, $a\le b$. The other two masses besides
$2/b$ sum to at most $\sqrt{(2+9/8)/8}=5/8$, so $b\le16$.
The tests
\[
   s=3/4-2/a-2/b>0,\qquad
   8s^2/9+2/a^2+2/b^2\le1/8
\]
leave $(6,6),(6,8),(6,10),(6,12),(8,8)$.
Since $s\le1/4$, the remaining pair has strictly largest member
and norm, again giving a positive conjugate. Write $D=(1+u^n)/s$.
For distinct $a,b$ the determinant forces $n$ odd.
\paragraph{Conductor five and the involution.}
Now $\phi=(1+\sqrt5)/2$ and $u=\phi^2$. The possible larger
codegrees and their masses are
\[
 G_j(k)=
 \begin{cases} k\sqrt5\,\phi^j&j\ \text{odd},\\
                k\phi^j&j\ \text{even},\end{cases}
 \qquad s_{G_j(k)}=a_j/k,\quad
 a_j=\begin{cases}F_j&j\ \text{odd},\\ L_j&j\ \text{even},\end{cases}
\]
where $F_j,L_j$ are the Fibonacci and Lucas numbers.
Indeed $G_j(k)/\phi^j$ is integral and fixed or negated by
conjugation. We have $5\mid k$ at even $j$ and
$1+u^j<G_j(k)$ since $s_{G_j(k)}<1$. The test
$G_j(k)\mid G_n(d)$ is $k\mid d$, strengthened to $5k\mid d$
if $j$ is odd and $n$ even.

First exclude $G=G_1(2)=5+\sqrt5$. Its mass $1/2$ precludes
repetition. It is outside the Perron pair, since all the other
possible larger quadratic values exceed $G$ using
$\delta_F^2<1/5$. All characters are over $K$.
Write the row as $p+\phi q$. Then $p,q$ are perpendicular
integral vectors of squared length two, with unit entries $1,0$.
Their perpendicularity to the Perron row gives
$p=e_0-e_g$ with $g$ invertible, $q=e_X-e_Y$.
These character values allow no further invertibles.
The action of $g$ therefore exchanges $X,Y$. The two
$g$-negative characters exhaust the mass of $(1-g)/2$,
so $g$ fixes the remaining three simples $Z$.
Evaluating $X^2$ gives $[X^2:X]-[X^2:Y]=1$,
since $[X^2:g]=0$.

Use the actual spherical dimension character $d_0$,
orienting $E=G_n(d)>E'$ by conjugation. Here $d_0(g)=1$
because $d_0$ is nowhere zero. For each fixed $Z$,
$d_0(Z)^2/2$ is integral. Indeed compose
\[
 ZZ^*\longrightarrow ZgZ^*\longrightarrow ZZ^*
\]
using isomorphisms $Z\to Zg$ and $gZ^*\to Z^*$.
Its square is scalar since $g^2=1$, and its pivotal trace is zero
by closing the $Z$-strand to obtain a morphism $1\to g$.
Rescale to an involution and split the two idempotents.
Two is inert, so $d_0(Z)$ is even. Reduction of $X^2$ and $E$
now gives
\[
 d_0(X)^2\equiv1+d_0(X),\qquad E/2\equiv d_0(X)\pmod2 .
\]
Thus $d\equiv2\bmod4$, $3\nmid n$, and $d_0$ agrees modulo
two with the row at $J=G$ if $n\equiv1\bmod3$, $J=G'$
otherwise. Its residue class has at most three rows since
the $X$-value is nonscalar. In this class every codegree divided
by two has the same nonzero residue $d_0(X)$ by the sum of
squares. Integrality of the reciprocal sum forces exactly two rows.

Since $g$ occurs once in $ZZ^*$, $\nu_2(g)=1$.
The $V$ bound on the short pair gives
$|\nu_2(X)-\nu_2(Y)|/\sqrt5\le1/\sqrt5$, so $x_G=0$.
By \eqref{eq:qone-local}, $d_0(\nu)/E=1/E'+1/J'$.
Cauchy--Schwarz gives $E<7(J')^2$, hence $E<54$ for
$n\equiv1\bmod3$ and $E<370$ otherwise.
This leaves no spectrum. For an explicit check take
$n=1,2,4,5$, $d<150$, $f\mid d$. The other pair $G_i(h)$
has $a_i/h=1/2-1/f-a_n/d$, so $h\mid d$ forces $i\le10$.
Impose divisibility by $G,G_i(h)$ and that $f5^{n+i}$ is a
square by the regular discriminant. This and the subsequent
arithmetic checks are in \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/arithmetic_certificate/q_one.py}{\nolinkurl{arithmetic_certificate/q_one.py}}.

\paragraph{Bounding the other two pairs.}
Write $G=G_j(k)\le H=G_i(h)<D=G_n(d)$ and $s=s_D$.
Put $P=1/G+1/H+1/D$. The sum of the three coordinates for
$4S+V$, with a common sign, gives
\[
 5-4/f-b/f-8P-2\sqrt{7P}\le3\sqrt{3/5}.
\]
Here the last term bounds the three larger-row evaluations
using Parseval, also with repeated values. Since $b/f\le1/\sqrt2$
this rules out $P\le1/48$. Thus $G<144$.

At $f\ge16$, $H\ge512$ would give
$1\le1/16+\sqrt{3/5}+4/512+2/G$, so $G<13$ and only
$(j,k)=(1,3)$ remains. But $2/3-1/16-4/512\le4/\sqrt{45}$
from the two remaining differences is false. Moreover $f\ge512$
is impossible. Indeed for $G,H<512$ the test
\[
     (1-3/512-s_G-s_H)_+^2+\delta_G^2+\delta_H^2\le1/5
\]
using $D\ge f$ leaves only $G=H=G_1(3)$.
At these odd codegrees \eqref{eq:qone-local} gives $y_G=1/G'$.
Thus $Q_D=1/3-b/f$, $s=1/3-1/f$. The two short pairs spend
$2/5$ in the squared $4S+V$ bound, whereas the Perron
coordinate has modulus at least
$5/3-4/512-\sqrt{7/512}-8/512-2\sqrt{7/512}>\sqrt{7/5}$.

We describe the indicator tests once. At a pair over $K$ write
$\phi^{-\lfloor j/2\rfloor}\chi_G=p+\phi q$. Orthogonality gives
\[
 (\|p\|^2,\|q\|^2,p\cdot q)=
 \begin{cases}
 (k,k,0)&j\ \text{odd},\\
 (3k/5,2k/5,-k/5)&j\ \text{even}.
 \end{cases}
\]
The unit entry is $\phi^{-\lfloor j/2\rfloor}$. When all characters
are over $K$ all simples are self-dual, so $\nu$ is a sign vector.
List $p\cdot\nu$ of the parity of $\|p\|^2$ at distance at most
$\sqrt{6(\|p\|^2-p_0^2)}$ from $p_0$, and likewise for $q$.
This determines $x_G$. Take $2-f\le b\le f$, even for even $f$
and one for odd $f$. Indeed the entries of $\lambda$ are integers
and its unit entry contributes one. At odd $k$ require $x_G=u^j$
by \eqref{eq:qone-local}.

For $f=4,5,9$ suppose $H\ge B=22500$. Then all rows are over
$K$. For the two large pairs write
\[
 r=1-1/f-s_G,\quad z=1-b/f-Q_G,\quad
 R=7-b^2/f-\Tr(x_G^2/G).
\]
We must have $z^2\le rR$, $Q_G^2+z^2/2+2b^2/f^2\le1$,
$(r-4/B)_+^2\le2(1/5-\delta_G^2)$. In addition
\[
  |ar+z|-4a/B\le 2\sqrt{2R/B}
           +\sqrt{2(C^2/5-(a\delta_G+\epsilon_G)^2)}
               \qquad ((a,C)=(0,1),(4,3)).
\]
Indeed sum the two remaining coordinates of
\eqref{eq:qone-mass}, bounding $|y_D|+|y_H|$ by
$\sqrt{2R/B}$ after projecting off $\lambda$ and the short pair.
The preceding integer intervals at $G<144$ leave no solution.
Hence $H<22500$ in every case.

\paragraph{Reconstruction for both conductors.}
Assume first that some $a_l v_l\ne0$ in
Section~\ref{sec:fd-plane}. Use $G,H$ for the smaller pairs,
also at eight, and put
\[
 R_* = fN(G)N(H)/c^2,\quad
 L_*=\operatorname{lcm}(f,N(G)/k,N(H)/h),\quad
 U_*=\gcd(R_*,L_*^2)
\]
where $k,h$ at eight are $a,b$ above. Then $\Delta\mid U_*$
by \eqref{eq:fd-discriminant}. Indeed the complementary algebra
has discriminant $c^2$ times an integer by the tower formula.
Require $R_*/\Delta$ square, allowing also $c$ times a square
if $G=H$, by the discriminant squareclasses above.

At five put $L=\operatorname{lcm}(f,k,h)$ and $M=Ls$.
Then $d=La_n/M$. The test
\[
 (s-4/\Tr H)_+^2+\delta_G^2+\delta_H^2\le1/5
\]
from $D>H$ leaves $18384$ choices of $(f,j,k,i,h)$ with
$s>0$. Use the recurrence $T_n=\Tr(u^n)$ up to
\[
 T_n\le 2+U_*^5
\]
by Lemma~\ref{lem:fd-plane} for a positive conjugate.
If $E$ lies off the Perron pair, its integer factor is $L$,
since that factor divides $L$ and is a multiple of $f,k,h$.
Thus $d\mid L$, so $a_n\mid M$ and $T_n+2\le5M^2$. This
smaller range is included for every record. Require $D>H$,
$\rho_ns^2+\delta_G^2+\delta_H^2\le1/c$, divisibility of the
actual $E$ by all codegrees, and the discriminant squareclass
when $G\ne H$. At five use also
\[
 \tau(U^m)=1/f+\sum_F s_F B_m(\Tr(F/F'))\in\Z,\qquad 2\le m\le6,
\]
where $B_0=B_1=1$ and $B_{m+1}(x)=xB_m(x)-B_{m-1}(x)$.
This follows from the evaluations of $U$ in
Section~\ref{sec:q-third}. At eight use the same height bound,
energy and divisibilities on the five choices of $(a,b)$.

Reconstruct the Perron row, imposing $d_l\mid D$ and
$d_l\mid G_l$ of Lemma~\ref{lem:fd-plane} only in the positive
case. Adjoin the perpendicular integral $\lambda$ of squared
length $f$ with $\lambda_0=1$. Sum the $m$ characters at $G$
to a row $p+\theta y$, where $m=1$ or $2$ and
$\theta=\phi$ or $\sqrt2$ respectively for $c=5$ or $8$.
The sum is fixed by the stabilizer of $G$, so $p,y$ are integral.
It has squared norm $mG$ and is perpendicular to its conjugate.
Thus
\[
 (\|p\|^2,\|y\|^2,p\cdot y)
 =\frac{m}{c}\big(\Tr((\theta')^2G),\Tr G,-\Tr(\theta'G)\big).
\]
Take these vectors with $p_0=m$, $y_0=0$ perpendicular to
$a,v,\lambda$. When $m=1$ the remaining plane belongs to
$H,H'$. Use the same Gram entries $q,r,w$ for $H$. With $J$
the remaining projection, its second integral vector is on the
line in the plane with zero unit coordinate. Try both signs at
squared length $r$. Its first vector is $Je_0/J_{00}+(w/r)y_H$.
Check every nonunit triple by \eqref{eq:fd-triple}.
The counts in \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/7ab30b82726fc46669bf592c4d589b83044e5cc2/manuscripts/revised/verification/rank7-v4/checks/three.py}{\nolinkurl{checks/three.py}} are
\[
\begin{array}{c|rrrrrr}
 &\text{indices}&\max n& d\text{ rows}&+\lambda&
   m=1\text{ completed}&m=2\text{ sums}\\\hline
5,\ E\sim D &161&63&242&285&198&15\\
5,\ E\not\sim D &7&10&13258&2922&210&0\\
8&19&15&1&3&0&0
\end{array}
\]
Here $\sim$ denotes conjugacy. No completion at $m=1$ has
nonnegative integral coefficients.

For $m=2$ twelve sums have nonzero $y_l$ at an invertible.
There are at most four invertibles in each record, so sums
of their character values lying in $K$ are rational. In the
last three records the orthogonal projection onto
$\langle a,v,\lambda,p,y\rangle$ has diagonal one at positions
$5,6$ in the computed order. The two characters agree at each
of these positions, since their difference is perpendicular to
the span. On triples with two such positions we may therefore
substitute the mean row twice, also at the conjugate codegree.
For $(j,k,n)=(2,10,6)$ this gives $9/2$ at $(1,5,6)$.
For $(3,6,3)$ it gives $1/6$ and $3/2$ at $(1,5,5)$.

\paragraph{Disjoint supports.}
Let $\mathcal B$ be the integral subcategory from
Section~\ref{sec:fd-plane} of dimension $N=1/s$. A character
of its ring of codegree $F$ has
$\sum_{\chi\text{ above it}}1/f_\chi=1/F$ by the coefficient
of the unit in its idempotent. All its codegrees are rational
by integrality. The two dimension rows exhaust the fiber over
the Perron character. Thus the other five characters give at
most three further fibers, since only $\lambda$ can be alone.
In particular $\mathcal B$ has rank $b\le4$. On the exterior
simples its regular object acts by a matrix of rank one, since
the whole matrix divided by $N$ projects onto the two dimension
rows and has rank one on $\mathcal B$.

If pointed, $\mathcal B$ therefore acts transitively outside,
impossible since $7-b\nmid b$. By the rank-three and rank-four
lists \cite{R3,R4}, the remaining dimensions are $6$ for $b=3$
and $10,12$ for $b=4$. The sum $B$ of $7-b$ positive squares
divides $N$, excluding $6,10$. At $12$ the ring is
$\operatorname{Rep}(A_4)$ with invertibles $\langle g\rangle=C_3$
and a simple $Z$ of dimension three. The two nonreal characters
must each have two extensions and $\lambda$ lies over the
remaining character. Hence the four extensions form one orbit
over $K(\omega)$, since their fields contain $K$ and the
cube roots of unity. In particular the actual dimension character
is in the Perron pair.

Multiplication by $g$ has each nontrivial cube root twice as an
eigenvalue, so it cycles the three exterior simples. One, say
$X$, is self-dual since duality reverses this cycle. The rational
row takes values $1,-1,0$ on the lines, $Z$ and the exterior,
respectively, by restriction and orthogonality. In particular
$f=4$. Write $t=\phi$ or $1+\sqrt2$, and $x=d_X$. Then
$D=12+3x^2$, $xx'=-4$ and $D/D'=x^2/4$, so $x=2t^n$ with
$n$ odd. At five, $d\equiv d'\bmod2$ yields $3\mid n$ by
evaluation on $U$, since $u$ has order three there.

For $\chi(g)=\omega$ and codegree $G$ write $z=\chi(X)$.
This is real, hence in $K$, and $G=3(1+z^2)$. Orthogonality
to the other extension gives $zz'=-1$, so $z=\sigma t^j$ for
odd $j\ge1$ and $\sigma=\pm1$. At eight $j=1$ already.
At five, $X^2$ contains $Z$ once by its dimension and the
invertible multiplicities, so $\nu=1+Z+\epsilon X$,
$\epsilon=\pm1$. For $j\ge3$ the two short coordinates alone
in the $4S+V$ estimate cost at least
\[
 2(5|\delta_G|-2|z|/G)^2\ge 18/5>9/5
\]
since $x_G=1+\epsilon z$ and the left side increases with $|z|$.
Thus $j=1$ in either field. We have
\[
 X^2=1+Z+aX+b(gX+g^2X),\quad
 a+2b=x+x',\quad a-b=\sigma(t+t').
\]
Here only the unit occurs among invertibles by reciprocity,
the integral term of $x^2=4+(x+x')x$ gives $Z$ once,
and character evaluation gives the last equation.

\paragraph{A common third rotation.}
Use $U_3,\kappa$ and $z$ from Section~\ref{sec:q-third}.
The same Galois transport and twist-one projection bound
$\|\operatorname{pr}_{T=1} U_3z\|^2\le1/c$ hold at eight,
since three is prime to $c$ and $K\cap\Q(\omega)=\Q$.
For $\chi_+,\chi_-$ sending $g$ to $\omega$ and $X$ to
$\sigma t,\sigma t'$ respectively,
Lemma~\ref{lem:invertible-induction} gives $\kappa_{g^j}=1$, so
\[
 u_{\chi_+}=-u_{\chi_-}
      =\frac{\sigma}{3\sqrt c}
              \sum_{l=0}^2\omega^l\kappa_{g^lX}.
\]
The sum is divisible by $1-\omega$ in $\Z[\omega]$ since
$\kappa_{g^lX}\equiv[(g^lX)^3:1]=[X^3:1]$ modulo that prime.
The $P'$ entries exchange the values by conjugation, so a
nonzero sum costs at least $12/(9c)>1/c$ in squared norm
on $U_3z$. Thus these two coordinates vanish, and likewise
for $\omega^2$.

Let $h$ be the unit difference of the two short fiber sums.
On the twist-one space of quadratic diagonal type $\eta$
the compression of $3S+U_3$ has norm at most $2/\sqrt c$
by Lemma~\ref{lem:three-rotations}, since $\eta(3)=-1$.
But $|\langle h,(3S+U_3)z\rangle|=3\sqrt2|\delta_G|$.
At eight this is one, impossible.

At five let $E_2^0$ project onto the invariants of the full
dyadic factor. It fixes $h$ by the odd norm of $G$.
It commutes with the compressed operators, so
$3\sqrt2|\delta_G|=\sqrt{2/5}$ gives $\|E_2^0 z\|^2\ge1/2$.
The compression of $S+V$ kills these invariants since
$\eta(2)=-1$, and has norm at most $3/(2\sqrt5)$ by
Lemma~\ref{lem:quartic-cross-moments}. Thus
\[
 \frac{3}{4\sqrt5}\ge|\delta_D+\epsilon_D|
   =\left|-\frac5{12}+\frac{10+2\epsilon x}{12+3x^2}\right|,
 \qquad \nu=1+Z+\epsilon X .
\]
Here $\nu_2(Z)=1$ since $Z$ occurs once in $X^2$.
The inequality fails at $x\ge12$. Otherwise $3\mid n$ gives
$n=3$, so $a+2b=8$ forces $\sigma=-1$ and
$1+\epsilon\sigma\phi=G/G'=\phi^2$ by dyadic isolation.
Thus $\epsilon=-1$, again impossible.
\end{proof}
 \section{Two moving pairs in a positive center}
\label{sec:q-two}

\begin{theorem}\label{thm:r23-five-twenty-unique}
In the commutative quadratic case with trivial grading and three
rational formal codegrees, the only ring is the commutative
Hecke dual in the inventory. Its dimension is $540+240\sqrt5$
and its rational codegrees are $4,5,20$.
\end{theorem}

We prove uniqueness here. Existence will follow from the rank-ten module of the Hecke category.
Use Theorems~\ref{thm:r23-uniform-quadratic},
\ref{thm:r23-two-descent} and~\ref{thm:r20-three-positive-closed},
and Lemma~\ref{lem:q-static-short}.
Work positively and write
\[
 \begin{gathered}
 D=k_D P_n,\qquad H=kP_m,\qquad n>m\ge1,\qquad
       4\le f\le g\le h,\\
 s=C_n/k_D,\qquad z=C_m/k,\qquad r=s+z=1-1/f-1/g-1/h,\\
 \rho_n s^2+\rho_m z^2\le 1/c,\qquad
 c=5,8,12,13,17,21,24,28,29,33 .
 \end{gathered}
\]
The seven codegrees are $D,D',H,H',f,g,h$. We first give
the local and short-row restrictions used in the calculation.
The bounds, including the final reconstruction,
are in Sections~\ref{sec:q-two-range} and~\ref{sec:q-two-terminal}.

\subsection{Congruences and short rows}\label{sec:q-two-short}

We use three consequences of local duality.
\begin{enumerate}
\item At any prime, a character block has locally integral
reciprocal mass by the unit coefficient of its idempotent.
A rational row of valuation-one codegree has precisely one
further local factor in its block, a totally ramified field
with maximal projected order, by Lemma~\ref{li:conductor}.
Its codegree generates the product of the different and
the maximal ideal by trace duality.
At an inert prime this precludes either moving pair.
At a ramified prime a moving partner $F$ would require
$v_p(N(F))=v_p(c)+1$. More generally equality
$v_p(N(F))=v_p(c)$ forces isolation of a nonsplit pair,
as the maximal order is then self-dual and a smaller projected
order could not contain its own dual.
\item At two the block sum of $y_i=\chi_i(\nu)/f_i$
equals the conjugate of the reciprocal mass by inverse
odd-part Frobenius by \eqref{eq:rotation-block} at the vacuum.
In particular it equals the mass for a union stable under
conjugation. A pair of odd norm gives $y_H=1/H'$ if
$c\equiv5\bmod8$, and $1/H$ otherwise, by isolation.
If two rational rows of even codegrees $a,b$ are partners,
their evaluations $i,j$ satisfy $(i-1)/a+(j-1)/b=0$
when these are the whole block, so $b\le a(1+\sqrt{7b})$.
If the simples are self-dual, sharing a residue implies
\begin{equation}\label{eq:q-half}
                   a+b\equiv 2(i-j)\pmod8 .
\end{equation}
Indeed the half-difference is an integral vector of squared
norm $(a+b)/4$, congruent to its dot product with $\nu$
modulo two.
\item Let $p^l\parallel k$, $l\ge1$, and suppose $u^m\ne\pm1$ in
the residue field at $p$. Over an unramified splitting
extension the two $H$-poles have distinct residues on $W$.
Only $D,D'$ can accompany them since the static values
are one. Each resulting two-line block has matching
valuations $v_p(k_D)=l$ and $u^n\equiv u^{\pm m}$
modulo $p^l$. Indeed its reciprocal sum and the corresponding
sum with $W$ inserted are integral. Conversely distinct
nontrivial $W$-residues on the Perron poles also require
the two $H$-poles. In particular, if $c=5$ and $2\mid N(D)$,
then $3\mid n$ unless $k$ is even and $3\nmid m$. In that exception
the static part is separate and $Q_D+Q_H=r$.
This exception precludes $(4,5,h)$. Indeed $1/4+1/h$ would
be integral at two, so $h/4\equiv-1\bmod4$. But the
determinant puts $h$ in squareclass one or five when $h>5$,
and $h=5$ already fails integrality.
\end{enumerate}

We recall the small-column method. A rational prime-power row
of codegree $a=p^j$ gives the integral column $b=aSe_A$
of norm $a$, supported on $p$-power twists.
The entries on any Galois orbit in induction are equal.
They sum on the block of $A$ at $p$ to $a$, on every other
block to zero. At the vacuum pair they are one. The squared
mass on twist one is at most $(a^2+(p-1)ab_A)/p$ by
averaging the first twist moment. This argument works also
for a sum of conjugate columns, using its norm and first
moment. Distinct prime powers at different primes give zero
mixed entries of both $S$ and $V$. Indeed the supports meet
only on twist one, so the corresponding entries of
$S^2,STS,ST^2S$ coincide.

\paragraph{Two or three fours.}
When $f=g=4<h$, the determinant gives $h$ a square or
$B_1$ times a square, since the pair is rational or Gaussian.
In particular $16\nmid h+4$. Indeed the exceptional squareclasses
$3,7$ require $c=21,24,33$ and $h\ge12$, excluded by
$c r^2\le1/\rho_1+1/\rho_2$. The split dyadic cases $17,33$
are excluded likewise since $h\ge9$ then.

Two rational fours of distinct support need separate dyadic
blocks. Each needs a moving pair by the preceding divisibility.
They therefore have blocks $B,F,F'$ and $A,h,G,G'$, grouping
a separate odd $h$ with the latter. Put $a=4Se_A,b=4Se_B$.
Writing $j=a_F$, $l=b_F$, block sums give
\[
 a_B=b_A=-2j,\quad b_B=4-2l,\quad
 b_h=2j-2b_G.
\]
The squared induction norm of $b$ is at most $8+2b_B$, or
\[
          6(l-1)^2+8(j-b_G/2)^2+4b_G^2\le6 .
\]
Using $b_D=a_D=1$ gives $b_G=l=1$ and $j=0,1$,
with equality. All remaining support has twist minus one.
The vacuum pairing of $b$ on twist one must be $1/2$
by the zeroth and first twist moments. At $j=1$ it is
$r<1/2$. At $j=0$ it is $r+1/2-2/h$, giving $h=6$.
But a six has valuation one. It cannot form a two-factor
block with a four since $1/6+1/4$ is not integral at two.
Nor can it take a moving pair, since each nonsplit pair
is already needed by a four. Thus the two supports agree.

Equal support, or a Gaussian pair, gives the involution $t$
of Lemma~\ref{lem:q-static-short}, with negative rows
$A,B$. Use Lemmas~\ref{lem:invertible-induction}
and~\ref{lem:q-negative-fours} with $M=I(1),N=I(t)$.
Since $N$ has no copies
of $P,P'$, three copies on induction in total, at most one
among the fours and $5-N_A-N_B$ squares at twist one,
it has a single copy of each $H,H'$ and one further static
copy. Indeed the $H,H'$ entries agree by
Galois symmetry, and without this pair the remaining copies
would cost too many squares. Now $M-N$ is nonnegative
on induction and one on $P,P'$. Its block sums force both
Perron labels into the common dyadic four-block.
Whenever $T_1$ is odd, this implies $3\mid n$, since
$u$ reduces to a primitive cube root at two and $W$
has residue one on the fours.

The projected indicator vector on the positive space of $t$
has shape $(1,1,l,l,e_1,e_2,e_3)$ with $l=0,\pm1$ and
$e_j=\pm1$. Indeed the other transposition is a pair $X,tX$
while the fixed simples have real entries on all rows.
The negative evaluations sum to zero since $\nu_t=1$.
Consequently in computing the mean and squared norm left
for $D,H$ we may omit the two negative rows and start with
norm squared $5$ or $7$, only $5$ for a Gaussian pair.

Suppose $f=g=h=4$. Distinct supports give distinct dyadic
blocks, each needing a moving label by local integrality of
the reciprocal sum. If all three supports differ, one
block has a four and a single moving label. This requires
splitting, so $T_1\ge46$ and the larger member $F$ of its
pair exceeds $187$ since the pair has mass below $1/4$.
By the block identity and conjugation
$y_F=1/F+(1-b_4)/4$, contrary to even $b_4$ and
$|y_F|\le\sqrt{7/F}$.

If just two supports agree, use $t$ as above and write $C$
for the third four. As $C$ lies outside the negative
block, $(M-N)_C=0$ by the block sums of $2S(e_A+e_B)$,
so $S_{C,A}+S_{C,B}=0$.
Put $a=4Se_C$. On the negative block the entries of $a$
sum to zero, yet $a_P=a_{P'}=1$. Thus one auxiliary
label must lie there and the other with $C$, whence
$a_H=a_{H'}=-2$ and $a_C=6$, impossible.

With common support there are four invertibles fixing the
exterior. For three rational rows use the pair sums, and
for a Gaussian pair use its real and imaginary parts
$1-t,X-tX$ up to signs, and the third row to get
$\FPdim X=1$. A cyclic group is impossible by
Theorem~\ref{thm:r12-c3-fixed}. Thus the group is Klein,
all three four-evaluations on $\nu$ vanish, and its squared
norm is seven.

\paragraph{The five-labels.}
For a rational five-label $J$ put $b=5Se_J$.
Its entry $l=b_J$ is nonzero. Otherwise its sole companion
at five must have sum five, impossible by the norm and
equality on conjugates. A cubic companion is impossible by
tameness at five. As $|l|<5$ and
$D/5\equiv l$ by the principal central congruence, $v_5(D)=1$.
In particular $25\nmid k_D$, and for $c=5$ we have $n$ even
and $v_5(s)=-1$.
At an inert five the companion cannot be a rational twenty.
Indeed the row difference divided by five would have squared
norm one and be orthogonal to $d$. Thus in the inert case
$(4,5,h)$, $h>5$, one has $h\equiv20\bmod25$, $h\ge45$,
and $5\mid k$, since the other block with a nonzero sum of
entries on $P,P'$ needs the auxiliary pair to cancel it.

Two rational fives at $c=5$ have distinct five-residues
by their squared distance ten. If the third static label is
rational, one five must have the Perron pair as partner,
or that pair would be alone with column sum two. Take this
five as source, so $l=3$. The other five has entry
$3\bmod5$ by the principal central block. Its own block
cannot have only one other line since the resulting squares
on induction are at least $2+9+8>5+4l$. If its partner
is the auxiliary pair, the entries on this pair must be
$1,1$ and that on the second five is $-2$. They exhaust
the bound $5+4l$. The rest of the column has primitive
fifth twists. Its twist-one pairing with $Se_P+Se_{P'}$
must therefore be $8/5$ by averaging the first twist
pairing and using untwisted orthogonality. But the entries
give $2r+2/5=8/5-2/h_0$ for the remaining static codegree
$h_0$. This is impossible.

There is no cubic field at five and a nonrational pair of
fives has field of discriminant five by the row difference.
Its conductor exponent at five is $2-1=1$, so
Lemma~\ref{li:conductor} gives just one totally ramified
partner. With two fives $A,B$ put
$b=5S(e_A+e_B)$, of squared norm $50$. Write its induction
entries on the respective pairs $D,H,5$ and the remaining
singleton as $2,x,l,2t$ (one entry per pair). The last is
even by symmetry with a rational row. The first twist moment
$10l$ gives
\[
              4+x^2+(l-2)^2+2t^2\le9 .
\]
At $c=5$ the singleton cannot be the partner since the
determinant puts its codegree in class $1$ or $5$ while
reciprocal integrality requires five times a number congruent
to two modulo five. If $H,H'$ are the partner then $x+l=5$
and $t=-2$, impossible. Thus $D,D'$ are the partner and
again $v_5(D)=1$, $n$ even, now $5s\equiv-2\bmod5$.
Here three fives would require the rational five to be
separate from the conjugate pair, with companion $H,H'$.
For its column the common entry on the two conjugate fives
is then $-1$, whence $l_{\rm rat}\equiv-1\bmod5$.
But $l_{\rm rat}$ is odd and the first moment bound
excludes $-1$. At $c=8$ and $(5,5,10)$ the ten has to be
partner instead. Then $x=-2$, $2l+2t=10$, impossible in
the same bound. Three rational lines there would leave
one five without a partner.

\paragraph{A four with two fives.}
At $c=5$ with $(4,5,5)$ the four-evaluation on $\nu$ is
zero. To prove this, note first that $m$ is odd by the
determinant and $3\mid n$ since otherwise the four is alone
at two. Let $R$ be the four-label, $a=4Se_R$ and take
$b$ as in the preceding paragraph. In order $D,H,R,5$
their entries per label are
\[
            a=(1,x,2-2x,0),\qquad b=(2,0,0,3).
\]
For $b$ use the partner just found. Write $W,Z$ for their
squared masses on twist one. Then
\[
 \begin{gathered}
  2+2x^2+(2-2x)^2\le W\le8+2a_R,\qquad Z\le34,\\
 (W-2-2x^2-(2-2x)^2)(Z-26)\ge16 .
 \end{gathered}
\]
The second line is orthogonality on supports meeting only on
twist one. Thus $x=0,1$. On induction $4Ve_R$ has entries
$(L,y,4-2L-2y,0)$, all even. Its squared norm is $16$,
so $L=-2$ is impossible and $L=2$ would give $y=0$.

In this latter case the second twist moment of $a^2$ is zero.
Writing $W_i$ for mass on exact order $2^i$, we have
$W-W_1=4a_R$, $W+W_1-W_2=0$, $W+W_1+W_2\le16$.
At $x=1$ this gives $W\le4$, impossible. At $x=0$,
$W\le8$ forces equality throughout and $Z=34$. Thus off
induction at twist one $a=-b/2$, with all other support
on orders four and five respectively.
Pair both columns with $(Se_P+Se_{P'})/2$. Averaging the
first twisted pairings $1,2$ gives twist-one pairings
$1,8/5$, respectively, using the zero untwisted pairings.
Subtract induction to obtain
\[
       1-s-1/2=-\tfrac12(8/5-2s-6/5).
\]
This gives $s=7/20$, leaving no auxiliary mass.

\paragraph{The limiting energy at $(4,8,8)$ in discriminant eight.}
Here $s+z=1/2$. Write $w=1+\sqrt2$, $u=w^2$.
Every $C_i$ has valuation one at two, so $8\mid k_D$
forces $8\mid k$. By the energy estimate,
\[
   (k-4C_m)^2\le32(1/B_m+k^2/(B_n k_D^2))\le64.
\]
Equality would require $k=k_D$ and both indices even, giving
$C_n-C_m=4$, impossible since $C_2=6,C_4=34$ and the
successive gaps increase. Thus $s=z=1/4$.
Since $H\mid D$, division of $n$ by $m$ shows that $n$ is
an odd multiple of $m$. Indeed $1+u^m$ divides
$1+(-1)^q u^j$ for $n=qm+j$, $0\le j<m$, and the latter
has smaller absolute norm. Both eight-rows are rational
by the determinant and the sole imaginary-pair test.
The dyadic masses $1/4,1/4,1/4,1/8,1/8$ admit no proper
integral subsum. Hence all characters have common residue.

After column sign changes and permutations the three short
rows are
\[
 (1,1,1,1,0,0,0),\quad
 (1,1,-1,-1,2,0,0),\quad (1,-1,1,-1,0,2,0).
\]
Indeed equal exterior positions for the entries of modulus
two would force their difference to have singleton support.
The common perpendicular consists of
\[
 U(p,x,y,t)=(p,x,y,-p-x-y,-p-x,-p-y,t).
\]
Write $\chi_H=P_0+Q_0\sqrt2$. At even $m$ the norm squared
of $Q_0$ is twice the square of the odd rational coefficient
of $w^m$, by conjugate orthogonality. But
$\|U(0,x,y,t)\|^2=2(x+y)^2+(x-y)^2+t^2$ cannot be two
modulo eight.

At $m\ge3$ add the two squared mode bounds at $2S\pm V$
to get
\[
    \epsilon_D^2+\epsilon_H^2\le1/2-4(\delta_D^2+\delta_H^2).
\]
Since $T_m\ge198$, $n\ge9$, this gives
$|Q|\le\sqrt{2(\epsilon_D^2+\epsilon_H^2)}+2\sqrt{7p}<.3$
where $p=1/D+1/H$. But $Q$ is half-integral by
\eqref{eq:q-half}, so it is zero. By \eqref{eq:q-bessel}
and \eqref{eq:q-half} the three evaluations on $\nu$ are
$2,0,4$ up to exchanging the eights. They use the whole norm,
giving $V(e_P+e_{P'})=e_4+e_8$ for one eight-label.
Apply $S^{-1}$ and read the vacuum coordinate to get
$1/4=1/4+1/8$.

At $m=1$ the vector $P_0=U(1,x,y,t)$ has norm squared
eight and odd entries on the four-support. Thus $(x,y,t)=(-1,-1,\pm2),(1,-1,0)$
or $(-1,1,0)$. The last two differ from one eight-row in
just one position. Change the last column sign to take
$P_0=U(1,-1,-1,2)$. For $Q_0=U(0,x,y,t)$ the equations
$t-x-y=2$, $\|Q_0\|^2=4$ give $(0,0,2)$, $(-1,0,1)$ or
$(0,-1,1)$. The first has singleton support. In the other
two, orthogonality of the signed Perron row $U(1,X,Y,T)$
to $P_0,Q_0$ forces $X=-1$ or $Y=-1$, so its fifth or
sixth coordinate vanishes.

\subsection{Bounding the auxiliary pair and the static codegrees}
\label{sec:q-two-range}
Use the initial bounds in \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/7ab30b82726fc46669bf592c4d589b83044e5cc2/manuscripts/revised/verification/rank7-v4/baseline/arithmetic_certificate/q_two.py}{\nolinkurl{q_two.py}}, as called by
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/7ab30b82726fc46669bf592c4d589b83044e5cc2/manuscripts/revised/verification/rank7-v4/checks/two.py}{\nolinkurl{checks/two.py}}. First bound $H$, then $h$.
All radical comparisons can be made with upper and lower
multiples of $10^{-10}$.

\paragraph{The exceptional small $H$.}
In discriminant five put $\phi=(1+\sqrt5)/2$, $u=\phi^2$.
For use throughout the proof write
\begin{equation}\label{eq:q-five-frame}
 \chi_H=\phi^{\lfloor m/2\rfloor}(p_0+\phi q_0),\qquad
 \operatorname{Gram}(p_0,q_0)=
 \begin{cases}
   kI & m\text{ odd},\\
   (k/5)\left(\begin{smallmatrix}3&-1\\-1&2\end{smallmatrix}\right)
                                            & m\text{ even}.
 \end{cases}
\end{equation}
Here $p_0,q_0$ are integral rows, with Gram matrix from the
codegrees and conjugate orthogonality.

At $(m,k)=(1,2)$, $p_0$ has just two entries $1,-1$
in the positive basis, so the second position is an invertible
$t$, self-dual as its character value $-1$ occurs only once.
All other characters are positive on $t$ except this pair,
so $t$ exchanges two pairs of columns and $\nu_t=1$.
The two signs of $q_0$ are on the other transposition, so
$q_0\cdot\nu$ is even. Since $|\epsilon_H|\le1/\sqrt5$ and
$\epsilon_H=(q_0\cdot\nu)/\sqrt5$, both indicator evaluations
vanish. At two the nonscalar residues on $W$ give
$3\nmid n$, $v_2(k_D)=1$ and
$y_D=1/D'+1/G'$ with $G=H$ or $H'$.
Thus $1/H<\sqrt{7/D}$, giving $D<370$.
Take $T_n<370$, $k_D\equiv2\bmod4$, $H\mid D$,
$k_DT_n<370 C_n$, and $f,g,h\mid k_D$ with the prescribed
mass, energy and determinant. This gives
\[
 (n,k_D;f,g,h)=(2,30;5,10,10),(2,50;5,5,25),
                     (4,30;5,30,30).
\]
The middle violates the five-valuation. In the others
the rational five must have partner $D,D'$ since the
sum with one of the remaining rational lines is not
five-integral and $H$ has five-valuation $1/2$. Its diagonal
column entry must be three, whereas $D/5\equiv\pm1$.

\paragraph{Large $H$.}
For $H>10^5$, $r^2\le2/c+16/H$ by energy and $D>H$.
In fact $r<.54$, using at $c=5$ the bound
$\sum b_i/f_i\le\sqrt{3/2}$ from \eqref{eq:q-bessel}
in \eqref{eq:q-sum}. Thus $f\le6,g\le9$, and $h<300$.
Indeed otherwise $f=g=4$ and $\sum b_i/f_i\le\sqrt{7/h}$
contradicts \eqref{eq:q-sum} (only $5,8$ have enough energy).
Use the static field choices and determinant in the proof of
Lemma~\ref{lem:q-static-short}, allowing even a formal
cubic at triples other than four and five. At inert primes
check valuation-one rational partners among the static rows,
using their masses and the preceding dyadic bound if rational.
One may skip the dyadic test if a quadratic static pair occurs.
Apply the five restrictions and the preceding exclusions.
Use the absolute evaluations $|b_i|$, with the parity and
odd values in Section~\ref{sec:q-projections}, the two
bounds $\sum b_i^2/(j_i f_i)\le7$,
$2\sum b_i^2/(j_i f_i^2)\le1$, and for every listed mode
\[
   ar+\sigma-\sum |b_i|/f_i
          \le C\sqrt{2/c}+4a/10^5+2\sqrt{14/10^5}.
\]
For repeated fours their \emph{total} contribution to
the signed sum is zero. Put zeros in their slots, also
dropping their nonnegative square costs, and retain $|b_h|/h$
when $h>4$.

Here we may discard $(4,5,16)$ at $c=5$ with absolute
evaluations $(2,1,6)$. The four and sixteen have different
residues by \eqref{eq:q-half} and each needs a moving pair.
The two scales have valuations three and five respectively
by the block masses, since the indices are multiples of three
and $v_2(C_i)=1$ there. Thus the sixteen meets the Perron
pair by $16\mid k_D$. The entries of the four-column in
order $D,H,4,5,16$ are $1,x,4-2x,0,-2$. The first twist
bound forces $x=1$ and equality. Its twist-one pairing with
the vacuum row must then be $1/2$, whereas it is
$r+2/4-2/16$.

The entire remaining list is
\[
\begin{array}{c|c|c}
 c&(f,g,h)& (|b_f|,|b_g|,|b_h|)\\\hline
 5&(4,5,20)&(2,1,8)\\
 8&(4,6,12)&(2,0,6),(2,2,2),(2,2,4).
\end{array}
\]
In the first row $4r+Q\ge1.90$, so $H\le10^7$ by
\eqref{eq:q-sum}. In the second row $r=1/2$, whence
$|s-1/4|=|z-1/4|\le2/\sqrt H$ by energy. Adding the
squared bounds for $2S\pm V$ gives
$\epsilon_D^2+\epsilon_H^2\le32/H$, so both $|Q_F|<.035$.
But the six must pair at two with a moving pair $F,F'$,
giving $Q_F=s_F+(1-b_6)/6$, impossible.

\paragraph{Indicator coordinates.}
For the remaining two calculations set
\[
  P_i=(B_i C_i+L_i\sqrt c)/2,\qquad
  c L_i^2=B_i(T_i-2).
\]
For $B=B_m$, $L=L_m$ enumerate
\begin{align}
 y_H&=(A+d_0\sqrt c/B)/(2k),\qquad Q_H=A/k,
       \qquad A,d_0\in\Z,\label{eq:q-H}\\
 w_H&=\Tr(H y_H^2)
 =\frac{4B A^2+c(C_m d_0+L A)^2}{4k B C_m}\le7 .
 \notag
\end{align}
Indeed $kB y_H$ is integral and its trace is divisible by $B$
since $P_m'$ has trace divisible by $B$ and norm $B$.
Require $H y_H$ integral and zero modulo every prime over
two for even norm, as for static rows. For odd norm use
isolation, in particular $z(T_m-2)\le6$ for inert two
by Parseval after subtracting the unit coordinate.

After the static part let $Q,W_0$ be the remaining mean
and squared norm of the indicator vector. For a quadratic
static pair of positive discriminant $l$ use evaluations
$(b_i\pm j\sqrt l)/2$ with integral parity, and for a
nonreal pair use $b_i/2$ twice. Each real character adds
one to the total number of self-duals, since the character
table intertwines dualities. Put
\[
 Q_D=Q-Q_H,\qquad w_D=W_0-w_H,\qquad v=s w_D-Q_D^2.
\]
We require $v\ge0$ and $vB_n/c$ a rational square. Indeed
$v=(\chi_D(\nu)-\chi_{D'}(\nu))^2/N(D)$. The first column
of the compressed operator $aS+\sigma V$ has entries
\begin{equation}\label{eq:q-two-anti}
  -(as+\sigma Q_D)\sqrt{\rho_n}\ \pm\ 2\sigma\sqrt{v/(T_n+2)},
     \qquad
  (-aL+\sigma d_0)\sqrt c/(kB) .
\end{equation}
This follows by eliminating the two Perron evaluations using
their mean and variance. For $n\ge n_0$ one may use
$\rho_{n_0}\le\rho_n<1$, $T_n\ge T_{n_0}$.

There is another discrete test at essentially no cost. In
the same two directions the second diagonal entries of
$S,V$ are integral multiples of $\sqrt c/(kB)$, since they
are differences of two conjugate entries in $H^{-1}\mathcal O_K$.
Require the norm bounds \eqref{eq:q-operators} on
every combination, including $S$ itself. For a first diagonal
in $[l,u]$, off-diagonal $y$ and norm cap $t$, the second
diagonal must be in
\[
 \left[-t+\frac{y^2}{t+\min(u,t)},\
         t-\frac{y^2}{t-\max(l,-t)}\right]
\]
by the two semidefinite tests, with just $[-t,t]$ at $y=0$.
Require such a multiple in this interval for each operator separately.

\paragraph{Bounding the static denominators.}
Since $h\mid k_D$, we have
\begin{equation}\label{eq:q-two-tail}
       s^2+\rho_m z^2\le 1/c+4/h^2 .
\end{equation}
For $h\ge14$ this gives $r<.78$. Indeed at $c=5,m=1$
use $z\le1/3$ by the small-$H$ case. At $c=5,m=2$,
$5\mid k$ and $k=5$ exhausts the energy, hence $z\le.3$.
At $c=5,m\ge3$ use $\rho_m\ge.8$ and elsewhere use
$\rho_1$. Hence $f\le13$. If $g\ge200$ we have
$r\ge.74$, possible only for $c=5,m=1,k=3$ by the same
bounds. Here $f=4$ since $r<.78$ and $1/g+1/h\le.01$.
The four contributes at most $1/2$ by Bessel and parity.
Thus $Q_H=z$, $s\ge.74-1/3$ and
\[
 Q_D\ge1-1/2-\sqrt{14/200}-1/3,\qquad
 4s+Q_D\le3/\sqrt5+8/D+2\sqrt{7/D},
\]
a contradiction as $D\ge h^2(s-1/D)>16000$.
For the last bound use $D\ge h$.

Suppose $h\ge N=10000$. Set
\[
  r_0=1-1/f-1/g-1/N,\qquad s_0=r_0-z.
\]
By \eqref{eq:q-two-tail}, $z\ge r_0-\sqrt{1/c+4/N^2}>.05$.
Here $H\le10^5$ and $H'=(1+u^{-m})/z<40$. For $H\ge10^4$
we have $1/H'=z-1/H>.05-10^{-4}$, hence $H'<21$.
In either range $k^2\le HH'\le 21\cdot10^5$, so
$m\le15,k\le1600$ using $u^m\le H$.
In this range \eqref{eq:q-two-tail} with $s$ replaced by
$\max(0,s_0)$ and $s_0+1/N>0$ gives $s_0>.04$ upon
substitution. In particular
\[
          1/D\le p_0:=1/(s_0 N^2-2/s_0)
\]
by $N(D)\ge N^2$ and $1/D<s/2$.

Here are precise details of the interval test. Use $f,g,m,k$
in these bounds with $T_m<10^5$, $kB C_m\le2\cdot10^5$,
$c\mid k^2B,kB C_m$ by the norm and row difference.
Choose the two known static evaluations as above. After
subtracting them call the mean and squared norm $\mu,W$.
The unknown last evaluation divided by $h$ is bounded by
$E_0=\sqrt{W/N}$. Thus in \eqref{eq:q-bessel} and
$Q_D^2\le s w_D$ use $|Q_D|\ge(|\mu-Q_H|-E_0)_+$
and $w_D\le W-w_H$. Use \eqref{eq:q-sum} with
$p\le p_0+2/(kBC_m)$, $r\ge r_0$ and $|Q-\mu|\le E_0$.
In \eqref{eq:q-two-anti} use the first coordinate centered
at $-as_0-\sigma(\mu-Q_H)$ with error
\[
   a(1/N+2p_0)+|\sigma|(E_0+2\sqrt{(W-w_H)p_0}).
\]
At $c=5$, $k$ even, $3\nmid m$ use also $Q=r$ and
$y_D=1/D'+1/G'-y_G$, $G=H$ or $H'$, by dyadic pairing.
In particular
\[
 \left|\left|s_0+(z-Q_H)/2\right|
    -|L-d_0|\sqrt5/(2kB)\right|
              \le 1/N+p_0+\sqrt{W p_0}.
\]
The resulting $20$ records have $f=4$ and rational static
characters, with
\[
\begin{array}{c|c|l}
 c&(m,k)&g\\\hline
 5&(1,3)&5,6,7,8,9,10,12,14,16,18,20\\
 5&(3,6),(3,7)&5,6\\
 5&(3,8)&5\\
 8&(1,6)&6.
\end{array}
\]
The last row has odd $n$ by the $W$-poles at three,
since $u$ has order four there. Thus $v_2(N(D))$ is odd
and $v_2(N(H))=3$. Neither can partner six at two.
The partner $h$ violates $h\le6(1+\sqrt{7h})$.

At five, $g\equiv2\bmod4$ likewise needs the impossible
partner $h$ at two. For $(m,k)=(1,3),(3,6),(3,7)$ the
residues at three or seven force $n$ odd, since $u$ has
respective orders four and eight. This precludes $g=5$.
At nine the pole at three would require $v_3(k_D)=1$
despite $9\mid k_D$. At seven, $h=7a^2$ by the determinant
whereas the partner needs $h/7\equiv-1\bmod7$.
At $4\mid g$ the evaluations are $2,g/2-2$, contrary
to \eqref{eq:q-half} for a common residue. They cannot be
separate since the auxiliary pair is isolated at two and
one row would have just $h$ as partner.

For $(3,8)$ with $g=5$, the record has $b_4=2$, $A=4,d_0=0$.
Here $h$ is a square by the determinant. The auxiliary pair
must meet the four at two. Indeed its mass $1/4$ is
nonintegral, as is $1/4+1/h$, and accompanying the Perron
pair separately would leave the four without a partner.
Since $\chi_H=q_0+\phi(p_0+q_0)$ in \eqref{eq:q-five-frame},
both $p_0,q_0$ reduce to the four-row. Their indicator dots are
\begin{equation}\label{eq:q-38}
      (A+d_0)/2,\qquad (3A+d_0)/2 ,
\end{equation}
respectively. Both have to be multiples of four by the
half-difference argument against the four-row, a contradiction.

\paragraph{Bounding $n$ from below.}
Now use $h<10000$ and the proved cap on $H$. For $h>g$
the determinant prescribes one squareclass for each
parity of $n-m$. Take $T_m$ below the cap, $kB C_m$ at
most twice the cap, with the same divisibilities as above.
Put $s=r-C_m/k>0$ and for the chosen parity of $n$ set
\[
 M=\operatorname{lcm}\left(f,g,h,
    kB_m/\gcd(B_n,B_m),\
        \prod_{p\mid c}p^{\lceil(v_p(c)-v_p(B_n))/2\rceil}\right).
\]
Then $M\mid k_D$ by divisibility into $D$ and the discriminant
condition. Use energy at $n=m+1$ and
\eqref{eq:q-two-tail} with $M$ in place of $h$.
For efficiency, at $c\not\equiv1\bmod8$ one may bound the
largest $k$ first by \eqref{eq:q-sum} with
$p\le4/(kBC_m)$, using the smaller of $\sqrt{3/2}$ and
the sum of the individual evaluation bounds divided by
their codegrees. The energy cutoffs are monotone once
$s\ge z$ if using $k$ in place of $M$ to stop a loop.
These and the local tests leave $76214$ choices including
the static fields.

Let $A_0=sM$, $b=z(T_m-2)$, $l=\operatorname{den}(s)$.
At every height we have
\begin{gather*}
 A_0\in\Z,\quad A_0\mid C_n,\quad
 s(T_n-2)+b\in\Z,\quad b(T_n-T_m)\in\Z .
\end{gather*}
The last two follow from $\tau(W^2),\tau(W^3)$ by the
trace recurrence. Hence $\operatorname{den}(b)\mid l$,
$T_n$ is fixed modulo $l$, and must equal $T_m$ modulo
$\operatorname{den}(b)$.
\subsection{Reconstruction by Frobenius divisibility}\label{sec:q-two-terminal}

Use Section~\ref{sec:fd-plane} and the calculation in
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/7ab30b82726fc46669bf592c4d589b83044e5cc2/manuscripts/revised/verification/rank7-v4/checks/two.py}{\nolinkurl{checks/two.py}}. Here $j$ can be fractional.
Put $L=\operatorname{lcm}(f,g,h,kB_m)$ and
\[
 R_0=fgh\,N(H)/c,\qquad R=R_0/\delta,
\]
where $\delta$ is the absolute discriminant of the static
algebra, replacing a cyclic cubic discriminant by one. Then
\[
 L\Pi\text{ is integral},\qquad \Delta\mid L^2,\quad
 \Delta\mid R,\quad R/\Delta\text{ is a square}.
\]
These are \eqref{eq:fd-discriminant}, since $kB_m/H$ is
integral and a cyclic cubic discriminant is a square.

For overlapping supports put $U=\gcd(L^2,R_0)$. Require
$\operatorname{den}(s)\mid U$ and
$T_n\le 2+U^5$ by Lemma~\ref{lem:fd-plane}.
Use the actual $n>m$ in this interval of the prescribed parity,
the preceding divisibilities, energy, and the dyadic tests of
Section~\ref{sec:q-two-short}. There are $500$ instances, with
$n\le84$. For disjoint supports keep \emph{every} initial
record with $1/s$ an integral dimension through rank six,
whether or not an index survived. The union has $406$ records.

Reconstruct as in Section~\ref{sec:fd-plane} with $L_*=L$.
For disjoint supports use $B\mid 1/s$ and positive divisors
$a_i\mid1/s$ on $v_i=0$ by Frobenius divisibility in that
subcategory. Keep $t$ free. This gives $674$ rows
with overlap and $71$ without. No cubic reaches this point.

Complete the three static rows by integral orthogonal vectors
as in Section~\ref{sec:q-five-arithmetic}, preserving $a,v$.
The remaining plane belongs to $H,H'$. Obtain its rational
row from its projection of the unit divided by $z$ and its
primitive direction from the kernel of the first coordinate.
Try both signs of its trace parameter by \eqref{eq:fd-geometry},
requiring integral trace and norm of every entry. Duality must
fix real rows and negate imaginary parts. There are $297$
partial frames and $369$ completions before multiplying.

Use \eqref{eq:fd-triple} on both planes and the ordinary
static summands. Require nonnegative integral coefficients.
With $t$ free require this on fixed entries and integrality
for a common $t/B$ on the others. Its residue modulo one
is determined by contracting the constant tensor against
$w^{\otimes3}$ for $w\cdot v=1$, $w_0=0$. This leaves $54$
possibilities including families. Test second indicators
$0$ on dual pairs, $\pm1$ on self-duals, positive at involutions
and wherever a fixed $[X_lX_l^*:X_i]$ is odd. Require the
odd static evaluations, \eqref{eq:q-bessel} and the squared
column bounds \eqref{eq:q-operators}. Explicitly, the
dimension plane contributes
\[
 \rho_n\bigl(x s+y(Q_D-2(v\cdot\nu)/(tB))\bigr)^2,
              \qquad Q_D=s(a\cdot\nu),
\]
for $xS+yV$, and similarly for $H$. With free $t$ use the
lower bound
\[
 \left(\sqrt{\rho_{m+1}}\,|xs+yQ_D|-
       2|y|\sqrt{s(v\cdot\nu)^2/(B(T_{m+1}+2))}\right)_+^2 .
\]
The $294$ sign choices after parity reduce to $56$.
Of these, $41$ have a cyclic group of order four fixing
every exterior simple, excluded by
Theorem~\ref{thm:r12-c3-fixed}. Two violate the zero four-evaluation
at $(4,5,5)$ in Section~\ref{sec:q-two-short}.

Twelve have three fours supported on the Klein group. We give
the one additional inequality needed here. In the notation
$t_0,M,N,A,B$ for an involution, the two inductions and
the two negative labels of Section~\ref{sec:q-two-short},
we may choose $t_0$ so the third shared label is the remaining
four $C$.
Index its three four-labels
so the $i$-th is positive on the $i$-th involution and negative
on the other two. If $E_{ij}$ indicates the third shared label
$j$ for involution $i$, then
$4S_{ij}=1-\sum_l E_{lj}+2E_{ij}$ by $M-N$.
Symmetry makes the three column sums of $E$ have the same
parity. Thus each equals one, and $E$ is a symmetric
permutation matrix, so has a fixed index as required.

Write $g=e_A+e_B$, $p=e_P+e_{P'}$ and let $U,Z$ denote
the parts of $N$ off induction at twists $1,-1$ respectively.
Both are sums of two labels by the norm. Since $STN=TN$,
\[
    S(g+Z)=M-N-g+Z=p-U,\qquad V(p-U)=p-U.
\]
Take the diagonal-invariant unit vector $v=(p+U)/2$.
Then $Sv=Sp-(g+Z)/2$ has rational entries and its first two
twist moments are $2s,2Q_D-1$. Its squared mass at twist one
is at least $L=4s^2+2z^2+1/4$. Indeed the sums on $p,U$
are each $2s$, the two auxiliary entries are $z$ and that at
$C$ is $2/h$. By the proof of
Lemma~\ref{lem:r23-two-vacuum-moments},
\[
             2Q_D\ge\max\{4s,3L-2s\}.
\]
For these twelve records $(s,z,Q_D)$ is either
$(1/20,1/5,2/5)$ or $(1/8,1/8,1/4)$, both impossible.

The sole survivor has $c=5$, $(f,g,h)=(4,5,20)$,
$(m,k,n)=(2,15,6)$, $s=3/10$ and $j=4/3$.
In catalogue order, with $\phi=(1+\sqrt5)/2$,
\[
  d=(1,5+8\phi,3+4\phi,3+4\phi,2\phi,2+4\phi,6+10\phi).
\]
The permutation from the search to this order is
$(0,4,5,2,3,1,6)$. All $343$ coefficients agree with the
commutative Hecke dual. This proves uniqueness in
Theorem~\ref{thm:r23-five-twenty-unique}.
\hfill$\square$
 \section{One moving pair}
\label{sec:q-static}
It remains in quadratic degree to treat five static codegrees.
Use once more the positive conjugate from
Lemma~\ref{lem:r23-rational-spherical}, and exclude codegrees
below four as above. Write
\[
      L=\operatorname{lcm}(f_1,\ldots,f_5),\quad
      s=1-\sum_i1/f_i,\quad D=(1+u^n)/s,\quad T=T_n.
\]
In particular $f_i\mid D$, $Ls$ is integral and
\begin{equation}\label{eq:q-static-scale}
 L\mid T-2,\qquad (Ls)^2\mid T+2,\qquad
 s^2\le 1/c+4/L^2 .
\end{equation}

Here is a useful integral description. Write $v$ for the
primitive nonnegative integer direction of $d-d'$. By
B\'ezout $d=b+xv$ with $b$ integral and $x$ a quadratic
algebraic integer, using integer coordinates in an integral
basis of $K$. Put $B=v^t v$, $\lambda=v^t d$,
$\Delta=B b^t b-(v^t b)^2$. Then $d=a+\lambda v/B$,
$a\perp v$, $a_0=1$, and
\[
 \lambda\lambda'=-\Delta,\qquad
 D=(\lambda^2+\Delta)/B,\quad s=B/\Delta,\qquad
 W=\mathbf1+jv,\quad j=(\lambda+\lambda')/\Delta\in\Z_{>0}.
\]
Use conjugate orthogonality and evaluate the induction unit
$W$ on all characters. Since the forgotten object at each
$f_i$ has dimension $D/f_i$ in the lattice $\Z+\Z x$,
$f_i$ divides the coefficient $\lambda+\lambda'$ of $x$
in $D$. Hence $L\mid\Delta j$ and $T-2=\Delta j^2$.
The other assertions follow from $N(D)=(T+2)/s^2$ and
$|1/D-1/D'|\le1/\sqrt c$. In particular the odd part of
$L$ divides the denominator of $s$.

\subsection{Four-rows in different blocks}
\begin{lemma}\label{thm:r22-two-four-distinct-terminal}
Two rational four-rows in this partition cannot have
different supports.
\end{lemma}
\begin{proof}
Suppose otherwise. Let $A,B$ denote the two four-labels,
$a,b$ the columns $4Se_A,4Se_B$ restricted to induction.
The two supports are distinct dyadic residues. Put
$V=v_2(D)\ge2$ with $v_2(2)=1$. On a label $i$ one has
\[
 a_i\equiv b_i\equiv [v_2(f_i)=V]\pmod2,
 \qquad f_i a_i/4=\chi_i(FA).
\]
Indeed for the first congruence use the principal central
congruence on the label $i$, evaluating at $P,A,B$, and
for the second formula use symmetry. Thus on the block of
$A$ the latter integer, or local integer, has residue $a_A$,
and similarly for $B$ and for the second column.

There is no dyadic block consisting of a four and one
Perron label alone. Otherwise two splits and
$y_D=1/D+(1-b_4)/4$ even if it was the other label,
by conjugation. As in Section~\ref{sec:q-two-short} this
forces $D<120$. But $D\ge(u^n-1)\sqrt c$ by compression.
For $c\equiv1\bmod8$, writing $u=a+b\sqrt c$ in the Pell
equation gives $a,b$ integral, $b$ even and $u>4\sqrt c$.
This suffices at $c\ge33$ and at $17$ use $u=33+8\sqrt{17}$.

For transparency here is the whole two-column calculation
in \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/arithmetic_certificate/q_four_residues.py}{\nolinkurl{arithmetic_certificate/q_four_residues.py}}.
Place $P,P'$ and the three tails among the two four-blocks
and at most one further even block. Every even block needs
at least two labels. Odd tails are separate and their
entries zero. Bin the tail valuations as $0,1,2,>2$,
at most $V$, and $V$ as $2,>2$. A unique highest valuation
in a block is impossible by reciprocal integrality, and if
the highest bin is at most two its multiplicity is even.
For the last assertion, the normalized leading residues
are one for static codegrees, and for $V=2$ use the common
residue on $FA$ in a four-block, or the principal congruence
on $A$ itself. Take the three tail entries of each column
between $-3$ and $3$. The two Perron entries are one.
Obtain the entries at $A,B$ from the block sums as above.
Require the parity and integrality just proved, and for
$C=(a,b)$ with principal two-row submatrix $R$ require
\[
       R=R^t,\qquad 8I+2R-C^t C\succeq0.
\]
The inequality follows by weighting the full Gram sum
by $(1+\Re\theta)/2$. Here is the output up to swapping
the fours and permuting tails, listing rows of $C$ by pairs.
\[
\begin{array}{c|c|c}
 (a_A,a_B,b_B)&\text{tail rows}& P,P'\text{ in same block}\\\hline
 (2,-2,2)&(0,0),(1,1),(1,1)&\text{either}\\
 (3,-1,1)&(-1,1),(0,0),(1,1)&\text{yes}\\
 (3,-1,3)&(-1,-1),(0,0),(1,1)&\text{yes}\\
 (2,0,0)&(-1,1),(-1,1),(2,0)&\text{yes}\\
 (2,0,0)&(-1,1),(0,2),(1,-1)&\text{no}\\
 (2,0,2)&(-1,1),(0,0),(1,-1)&\text{no}
\end{array}
\]
In the first four lines $a$ attains the bound so its pairing
on induction with $Se_P$ is $1/2$ as before. The first line
misses by the reciprocal of the zero-entry tail. In the next
two lines this requires $2/g+1/k=1/2$, where $g$ is the
codegree with entry $-1$ and $k$ that with zero. But
$v_2(g)=2$, so $g=4$ or $g\ge12$, both impossible.
In the fourth line it gives $2/g+2/h-1/k=1/2$,
where $g,h$ have entries $-1$, hence are divisible by eight.

In the last two lines the blocks put each Perron label
with one four and its own tail of entry $(1,-1)$ or
$(-1,1)$. Denote these two tail codegrees by $g,h$.
The remaining $k$-label is separate if odd and joins
one block if even, say that of $h$. The three tail
characters are rational since the entries distinguish them.
Thus $V=v_2(g)=v_2(h)\ge3$ by parity,
$v_2(k)<V$, and $4\mid k$ if even. Indeed in that case the
$k$-row agrees with the four-row in its block modulo two,
so their difference has squared norm $k+4$ divisible by four.
If $k=4$, the two fours in its block give the involution $t$
as in Section~\ref{sec:q-two-short}. The other four-support
meets theirs just in $1,t$. Its two remaining columns are
fixed by $t$, hence their squared dimensions divided by two
are integral by the relative tensor product over $1+t$
\cite[Lemma~6.1]{EGO}. They cannot have odd residue in the
Perron label of that block.

Take $g\le h$ at odd $k$. From the three-label block
$y_D-1/D$ is, up to sign, an odd multiple of $1/g$ by
evenness of the two rational evaluations. Therefore
$D<7g^2+2g$. Now $s\ge1/20$ and
$s\ge1/4-1/g$ at even $k$, $s\ge.3-2/g$ at odd $k$.
Thus $g\le136$ or respectively $g\le40$ by
\eqref{eq:q-static-scale}, since two splits and $c\ge17$.
Also $L/g<18$ by $L^2\le N(D)<2D/s$.
For $8\mid g$ in these bounds take $L/g$ odd below $18$
and $h,k\mid L$ as specified. Put $x=Ls$ and take the odd
integer $m=N(D)/L^2$ with $mx^2<s(7g^2+2g)+2$.
Then $T=mx^2-2>2$ gives $c$ as the squarefree part of
$T^2-4$ since $c\equiv1\bmod8$. No choice has
$L\mid T-2$, $1<c\equiv1\bmod8$ and
$c s^2(T-2)\le T+2$.
\end{proof}
 \subsection{A projection and two moments}
\label{sec:q-static-tools}
We give the common arithmetic used in the rest of the proof.
Retain $v,B,\Delta,\lambda,j$ from Section~\ref{sec:q-static}
and write $d=H+\alpha v$, $H\perp v$. Thus
\begin{equation}\label{eq:sq-plane}
 \|H\|^2=1/s,\quad
 \alpha^2=\frac{u^n}{sB},\qquad
 \alpha+\alpha'=j/s,\quad
 \alpha\alpha'=-1/(sB),\quad B=s\Delta .
\end{equation}
Let $P_0$ be orthogonal projection onto the dimension plane.
Then $H=P_0e_0/s$ and
$P_0=sHH^t+vv^t/B$. Write $A=Ls$. One has
\begin{equation}\label{eq:sq-div}
       \Delta\mid L^2,\qquad \Delta\mid\prod f_i,\qquad
       B\mid LA,\qquad \Delta\sim cB_n ,
       \qquad B_n=\operatorname{sf}(T_n+2)
\end{equation}
where $\sim$ denotes equality of rational squareclasses and
$\operatorname{sf}$ is squarefree part.
Indeed $LP_0$ is integral by the static character formula.
The integral columns of a basis of the plane can be taken as
$b,v$ from the start of the section, since $b_0=1$ and $v$
is primitive. The Gram determinant of these columns is
$\Delta$. Projection of $\Z^7$ onto this plane is the full
dual lattice by primitivity. Hence the quotient of the dual by
the lattice has exponent dividing $L$ and order $\Delta$.
For the second divisibility take the ordinary trace of the
regular representation on $\Z^7$ modulo this primitive
sublattice. More explicitly, the determinant of the based
Euclidean form on the projected static lattice is $1/\Delta$,
by completing $b,v$ to a unimodular basis and taking the Schur
complement. The integral form summing the five static character
products $\chi(X)\overline{\chi(Y)}$ has determinant
$\prod f_i/\Delta$ on this lattice. Finally $T_n-2=\Delta j^2$
and $T_n^2-4$ is $c$ times a square.

\emph{Height progressions.}
The file \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/arithmetic_certificate/q_static.py}{\nolinkurl{arithmetic_certificate/q_static.py}} uses the
following elementary tests. One has $B_n=1$ for even $n$
and $B_n=B_1$ for odd $n$, by factoring $1+u^n$.
To compute $T_1$ use continued fractions for the Pell unit
in $\Z[\sqrt{\operatorname{sf}(c)}]$. At $c\equiv5\bmod8$
this unit can be the cube of the fundamental totally positive
unit, detected by $T_3=T_1^3-3T_1$. This suffices by reduction
modulo two. For $c\equiv1\bmod8$ the two residues of every
unit are both one.

For each parity of $n$, test $L\mid T_n-2$, $A^2\mid T_n+2$
by the Chinese remainder theorem. At odd $p$, the indices
with $T_n\equiv2\bmod p^a$ are multiples of one period,
since $u^n(T_n-2)=(u^n-1)^2$. Start with the residue order,
which divides $p-(\frac{T_1^2-4}p)$ in the distinct-root
case and is one or two otherwise. Multiply by $p$ until the
trace congruence holds, since successive kernels are $p$-groups.
For $-2$ take the half-period if it passes. At two the trace
is even, since $L$ is even or all five entries are odd and
$A$ is even. Start at index one or three with even trace.
Odd multiples preserve the valuations of both $T_n\pm2$.
After two doublings by $T_{2n}=T_n^2-2$ the plus valuation
is two and the minus valuation increases by two per doubling.
Thus each progression has fixed $v_2(N(D))$, required to be
at least $v_2(c)$ by Lemma~\ref{li:conductor}. Retain
\[
         cs^2(T_n-2)\le T_n+2
\]
at the least index, which may be lowered to $200$ for this
necessary test.

\emph{Second moments.}
Use $Q=Q_D=1-\sum b_i/f_i$ with the sum over orbits as in
Section~\ref{sec:q-projections}. Put $p=1/D$,
$R=\|\nu\|^2$ and $M=2-2s^2-4\sum f_i^{-2}$, now counting
each codegree with its multiplicity. We use
\begin{equation}\label{eq:sq-window}
\begin{aligned}
 Q&\ge\max\{ -3+4s+4(1-s)^2/M,\
       3(s^2+2\sum f_i^{-2})-1-s,\ 2s-1,\ 1/7-2s\},\\
 as+\sigma Q&\le C/\sqrt c+2ap+2\sqrt{Rp}
     \qquad ((a,\sigma,C)\text{ as in }\eqref{eq:q-operators}).
\end{aligned}
\end{equation}
At odd conductor apply also $-Q\le1/\sqrt c+2\sqrt{Rp}$.
The lower bounds are Lemmas~\ref{lem:upper-moments}
and~\ref{lem:r23-two-vacuum-moments} with $k=2$
in the positive center and $1-L=M/2$.
The upper bounds follow from \eqref{eq:q-operators} and
$|y_D|\le\sqrt{Rp}$. Use $R\le7$ and
$p\le\min(s/T_n,2/(L^2s))$, lowering $n$ to $80$ if
larger. All square roots on upper bounds may be rounded
up to multiples of $10^{-10}$.
 \subsection{Six invertibles}
Let $R(G,m)$ denote the near-group ring with $gX=Xg=X$ and
$X^2=\sum_{g\in G}g+mX$. These rules follow immediately from rigidity when
there is a unique noninvertible simple.
\begin{theorem}\label{thm:six-complete}
Exactly three rank-seven complex Grothendieck rings have six invertible
basis elements. They are $R(C_6,0)$, $R(C_6,5)$ and $R(C_6,6)$.
\end{theorem}
\begin{proof}
Write $d=\FPdim(X)$. If $d$ is integral, then $d(d-m)=6$
and $d\geq\sqrt6$. The choices are $(d,m)=(3,1),(6,5)$.
The first would give $\FPdim(\cC)/|G|=15/6$, violating
divisibility by the dimension of a fusion subcategory
\cite[Proposition~8.15]{ENO}. At level $|G|-1$, $G$ must be cyclic
\cite[Appendix A, Theorem A.14]{Ostrik}. The group of affine
transformations of $\mathbb F_7$ gives a realization through its
representation category. Its six nontrivial additive characters
form a free orbit of the multiplicative group.

Suppose $d$ is irrational. We give the short argument for this case
of \cite[Proposition~3.3 and Note~3.5]{Schopieray}, keeping track of
the Galois conjugate. First $D=6+d^2$ is integral for $m=0$.
For $m>0$ take positive lifts in the sphericalization and write
$e=e_X$. Every positive line lift fixes the lift of $X$, so by
rigidity $e^2=6+ae$ with $a\in\Z$, $|a|\le m$.
Since $E=6+e^2$ and $E/D$ both belong to $\Q(e)$ by
\eqref{eq:induct}, we have $\Q(e)=\Q(d)$. Taking norms from $K=\Q(d)$ gives
\[
  6(24+m^2)=N_K(D)\mid N_K(E)=6(24+a^2).
\]
Thus $|a|=m$ and $E$ is conjugate to $D$. In either case we may
use the positive spherical structure after transport.

A nontrivial irreducible representation of $G$ extends by zero on
$X$. If it has degree two, its codegree is three by the ordinary
group trace. Its induction label occurs twice in $I(1)$, so its
restriction contains two units and no other line, as each nonidentity
line occurs just once in $FI(1)$. This contradicts the dimension
$D/3=4+(m/3)d$ by irrationality. Hence $G=C_6$.
A nontrivial linear character likewise gives an induction label
of dimension $D/6=2+(m/6)d$, so $6\mid m$.
The levels zero and six occur by
Tambara--Yamagami \cite{TY} and Evans--Gannon \cite[Proposition~6]{EG}.
See also Lemma~\ref{lem:c6-unitary} for exact parameters.

Suppose now $m=6k$ with $k\ge2$. Let $d'$ denote the conjugate of $d$,
$p=1/D$, and $f$ the conductor of the quadratic field
$K=\Q(d)$. The self-dual invertibles are the unit and the involution.
The involution occurs once in $X X^*$, so its second indicator is
$+1$ by Lemma~\ref{lem:symmetricend}. The total second-indicator
coordinate is therefore $y=(2+\nu_2(X)d)/D$, with $\nu_2(X)=\pm1$.
Since $dd'=-6$, we have $d/D=1/(d-d')$, $p+p'=1/6$, and
$y+y'=1/3$. The nontrivial quadratic Fourier coefficient of $2p+y$
is $2(2p+y)-2/3$. The twist-one compression of $2S+ST^2S$ in
the center of the positive spherical category gives
\[
  \frac23\le \frac{2(4+d)}{6+d^2}+\frac{H}{\sqrt f},
  \qquad H=\begin{cases}
  3,&f\equiv1\pmod8,\\ 2,&\text{otherwise}.
  \end{cases}
\]
This is Lemma~\ref{lem:quartic-cross-moments} with $a=2$.

Write $9k^2+6=s h^2$ with $s$ squarefree. The valuation at three
is one, and $(s/3)h^2=3k^2+2$ gives $s\equiv6\pmod9$.
If $f=4s$ then $f\ge24$. Otherwise $f=s\equiv1\pmod4$ and
$f\equiv33\pmod{36}$. At $s=33$ the equation
$3k^2+2=11h^2$ is impossible modulo four, so $f\ge69$.
In both cases $H/\sqrt f\le1/\sqrt6$. The first summand in the
Fourier bound decreases for $d\ge12$, and $d>m\ge12$. Its
right side is at most $16/75+1/\sqrt6<2/3$. This excludes every
remaining multiplicity.
\end{proof}

\begin{lemma}\label{lem:c6-unitary}
Row $29$, the near-group ring $R(C_6,6)$, has a unitary model.
\end{lemma}
\begin{proof}
For reproducibility we give exact data for one of the solutions
of \cite[Proposition~6]{EG}. Use the conventions of Izumi
\cite[Lemma~7.4 and Theorem~9.1]{IzumiNear}. Write
$w=e^{\pi i/12}$ and take
\[
 \langle j,k\rangle=w^{-4jk},\qquad a(j)=w^{2j^2},\qquad
 c=w^{-1},\qquad \delta=3+\sqrt{15}.
\]
Put $s=\sqrt6$ and
\[
 t=\sqrt{(\sqrt3+\sqrt{15})/8},\quad x=\tfrac12-2t^2,\quad
 y=\frac{\sqrt2-s}{2}\,t,\quad z=\frac{\sqrt2(3+\sqrt3+\sqrt5-\sqrt{15})}{8}.
\]
In order $0,\ldots,5$ take $s b$ to be
\[
 \left(-s/\delta,\,w^{-1}(x+iy),\,w^{-4}(z+it),\,w^3,\,
            w^{-4}(z-it),\,w^{-1}(x-iy)\right).
\]
Then $a(j+k)\langle j,k\rangle=a(j)a(k)$, $c^3\sum a(j)=s$,
$\overline{b(j)}=a(j)b(-j)$ and $|b(j)|^2=1/6-[j=0]/\delta$.
The remaining two identities are
\begin{align*}
 \sum_j w^{4hj}b(j)&=s c\,\overline{b(h)},\\
 \sum_j b(j+h)b(j+k)\overline{b(j)}
     &= w^{4hk}b(h)b(k)-c/(\delta s).
\end{align*}
For a direct check substitute $\sqrt2=w^3+w^{-3}$,
$\sqrt3=w^2+w^{-2}$ and $\delta^{-1}=(\sqrt{15}-3)/6$.
Reduce first $t^2$, then $(\sqrt5)^2$ and finally
$w^8=w^4-1$. All six and all $36$ differences have zero
remainder, as recorded in \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/arithmetic_certificate/near_six.py}{\nolinkurl{near_six.py}}. These are the
conditions for a $C^*$ near-group category.
\end{proof}
 \subsection{Four equal static codegrees}
\label{sec:q-repeat}

\begin{theorem}\label{thm:q-repeated}
If a static codegree occurs at least four times, the ring is
$R(C_6,6)$ or the ring of row $31$ with $D=560+392\sqrt2$
and spectrum $4,7,7,7,7$ off the dimension pair.
\end{theorem}
\begin{proof}
Write the five entries as $g,g,g,g,f$. Then $g\ge5$.

\emph{Four fives.} Suppose $g=5$. Put $z$ equal to the
sum of the four five-labels, $b=5Sz$, and $a=fSe_J$ at
the remaining label $J$. Both columns are integral since
the character sums are rational. For the five-labels $i$,
$c_i=5S_{iJ}$ are rational algebraic integers by symmetry.
Put $C=\sum c_i$. On induction $b$ has entries
$4,4,3-c_i,C$ by the induction sum. Its squared norm is
$100$, with first twist moment $60-5C$. Since it has
five-primary support, averaging over Galois bounds the
twist-one mass by $68-4C$. Subtracting the known entries gives
\[
                  (C-1)^2+\sum c_i^2\le1.
\]
Thus there is equality with $C=0,1$, and all exterior support
has primitive fifth twist. The full pairing with $a$ is zero,
the first twisted pairing is $fC$, so the twist-one pairing
is $4fC/5$. Using the entries of $a$ gives
\[
  4fC/5=8+f(3C-\sum c_i^2)/5+C(f-2-fC/5),
\]
impossible for both values.

\emph{Four sixes.}
We give the short character argument since it makes the
last denominator bounded in this case too.
Only rational lines and imaginary quadratic pairs of
discriminant $-3$ can occur. Indeed an orbit of size $j$
has field discriminant dividing $6^j$ by
Lemma~\ref{li:conductor}. A quintic is impossible and a cubic
would require conductor nine. A cyclic quartic requires a
local character of conductor sixteen at two, contributing
at least $2^8$ with its inverse. The only biquadratic
possibility is $\Q(\zeta_{12})$, from the three quadratic
discriminants $-3,-4,12$. In a row
$a+b\sqrt3+i(c+e\sqrt3)$ of that field the four components
are orthogonal with equal squared norm $6/4$ by Galois
orthogonality, so $\sum b_i^2=1/2$.
The coefficients $b_i$ are half-integers by the integral
basis of $\Z[i,(1+\sqrt{-3})/2]$. The two nonzero entries
are opposite by Perron orthogonality. They are self-dual
since duality preserves $b_i$. A real entry belongs to
$\Z[\sqrt3]$, a contradiction.

For a quadratic orbit of discriminant $\delta$, the row
difference is $\sqrt\delta$ times an integral vector with
squared norm $12/|\delta|$. It has at least two nonzero
entries by Perron orthogonality, with opposite entries in
dual positions in the imaginary case. This gives just $-3$
and two dual column pairs. All six-rows cannot be rational,
since four such rows have distinct residues at three by
squared distance twelve, but would need four other labels.
Nonreal row pairs and dual column pairs are equinumerous by
the trace of duality. Thus we have two imaginary pairs at
six and a rational line at $f$, including when $f=6$.

Write the dual column pairs as $X,X^*$ and $Y,Y^*$ and
the remaining nonunit columns as $S,T$. On $X,Y$ a six-row
takes values $(p\pm\sqrt{-3})/2,(q\pm\sqrt{-3})/2$
with $p,q$ odd. The norm forces $p,q=\pm1$, with a single
sign $\epsilon$ on $S,T$. Both orbits use the same support,
say $S$. Otherwise they give four distinct dyadic residues,
since the values on $X$ reduce to primitive cube roots, and
again need four further labels. Orthogonality of the two real
parts gives $1+(pp'+qq')/2+\epsilon\epsilon'=0$.
Thus $\epsilon'=-\epsilon$. The sum of the four six-rows on $\nu$ is four, and
$\|\nu\|^2=3$.

\emph{Finite ranges.}
As $s\ge3/4-4/g$ and $s^2\le1/5+4/L^2$, we have $g\le13$
(use $L\ge28$ at $g=14,f=4$). If $f\ge500$ only $g=6,7$
remain, with $c=5,8$. But then $Q\ge1-4/g-\sqrt{7/f}$,
contradicting \eqref{eq:sq-window}. Since $s\ge1/12$ we have
$c\le216$ using $T_n\ge\sqrt{c+4}$.

For $6\le g\le13$, $4\le f<500$, fundamental $c\le216$
and each parity of $n$, apply \eqref{eq:q-static-scale},
the progressions, \eqref{eq:sq-window} and \eqref{eq:sq-div},
looping over $B\mid LA$. At $g=6$ use $R=3$. At $g=6$
or odd, when $f\ne g$, use $Q=1-4/g-b/f$ with $b=1$
for odd $f$ and $b$ even with $b^2\le7f$ otherwise.
The calculation in \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/7ab30b82726fc46669bf592c4d589b83044e5cc2/manuscripts/revised/verification/rank7-v4/checks/repeat.py}{\nolinkurl{checks/repeat.py}} gives $43$
records. Besides the sixes, the pairs $(g,f)$ are
$(7,4),(7,8),(8,4),(8,8),(10,4)$.

\emph{Higher static degrees.}
At ten or seven with singleton $w$, put $t$ equal to the
sum of the four repeated rows and $p=AH$. Then
\[
 p_i=L(\delta_{i0}-w_i/f-t_i/g),\qquad
 g\left(I-\frac{pp^t}{LA}-\frac{vv^t}B-\frac{ww^t}f\right)
 \quad\text{is integral}
\]
by summing row products. Sort the six nonunit columns of
$(v,w,t)$, imposing orthogonality and squared lengths
$B,f,4g$, $v_i\ge0$, $p$ proportional to $v$ modulo $A$,
and $H_i$ a positive integer at $v_i=0$. This gives no
projection at ten and twelve at seven. In the latter case
the height and quotient tests of Section~\ref{sec:fd-plane}
with $j$ integral leave one at $f=4$. A cubic orbit would
make all rows real, hence all six nonunit signs nonzero.
None of the $64$ choices satisfies
\[
 \nu-\mathbf1=\tfrac14(w\cdot(\nu-\mathbf1))(w-H)
                      +(v\cdot\nu)v/B ,
\]
the projection identity from evaluation one at the sevens.
A quartic orbit cannot ramify only at seven.

At eight the field is ramified only at two, so the sole
remaining higher degree is four. Since $7-B$ is a lower
bound on the number of integral dimensions and $7-B\le1/s$,
the surviving values of $B$ are at least four.
A cyclic quartic requires discriminant at least $2^{11}$
from the two faithful characters and their square.
This exceeds $g^4 f/\Delta$, the determinant of the integral
static trace form. In the biquadratic case $\Q(\zeta_8)$
the sum of the four rows is divisible by four by the integral
power basis. Its quarter has squared length two and is
orthogonal to $d$, so it is $1-Y$ for an invertible $Y$.
All four characters take value $-1$ on $Y$, impossible for
a permutation on seven letters.

\emph{Reconstruction.}
Now enumerate orthogonal integral rows and quadratic pairs
as in Section~\ref{sec:q-five-arithmetic}. The quadratic
discriminants are $-3$ at six, $-7$ at seven and
$8,-4,-8$ at eight by the difference norm and the support
on the ramified primes. For each $(g,f)$ take both
orientations of the primitive normal, require the ordinary
duality and a permitted $B$, then use the signed divisor
test of Lemma~\ref{lem:fd-plane}. We count search records,
without identifying all independent conjugations within
quadratic pairs. Of $727$ frame records, $516$ oriented
records reach this test. The four with disjoint supports
have six invertibles, settled by Theorem~\ref{thm:six-complete}.
Of the mixed trials, $398$ pass the quotient tests and $326$
also have $T=T_n$ on a permitted progression. Testing
\eqref{eq:fd-triple} with the static contributions leaves
two nonnegative integral tables, both at $(g,f,c,n,j)=(7,4,8,3,1)$
with two pairs over $\Q(\sqrt{-7})$. In each case the full
tensor agrees with row $31$ after relabelling. With $x=2+2\sqrt2$
the nonunit dimensions are $x,x,2x+1,2x+1,3x+4,4x+3$.
\end{proof}
 \subsection{Two or three static fours}\label{sec:q-multi}

\begin{theorem}\label{thm:r23-double-four-positive}
In the commutative quadratic case of rank seven with trivial
universal grading and five rational formal codegrees, if at least
two equal four then the ring is the extension of $K_0\Rep(D_{12})$ of
Theorem~\ref{thm:r10-dihedral-corank}.
\end{theorem}

Work in the positive conjugate as in Section~\ref{sec:q-static},
where all codegrees below four have been excluded.
By the short-row argument of Lemma~\ref{lem:q-static-short}
and Lemma~\ref{thm:r22-two-four-distinct-terminal}, we have a
rational or Gaussian pair $B,C$ with common support. Thus on
$1,g,X,gX,W_1,W_2,W_3$ the rows are
\[
      (1,-1,\pm t,\mp t,0,0,0),\qquad t=1\ \text{or}\ i .
\]
Indeed their sum gives twice $1-g$, where $g$ is an involution
fixing the three $W_i$. These are the two rows negative on
$g$. In particular $X^*=X$ or $gX$ according as $t=1$ or $i$.
Call the three other static rows auxiliary, with codegrees
$f,h,k$. Use $N$ for the squared
length called $B$ in \eqref{eq:sq-plane}.

\paragraph{Induction at the involution.}
Put $e=I(1),m=I(g),z=e_B+e_C$, writing $e_A$ for a coordinate
vector. By Lemmas~\ref{lem:invertible-induction}
and~\ref{lem:q-negative-fours}, $m=m_++m_-$ is supported
at twists $1,-1$, each of normalized dimension $1/2$,
with $m_P=m_{P'}=0$. Also
\[
 Se=e,\quad Sm=e-2z,\quad Sz=(e-m)/2,\quad
 w=m_B+m_C\le1,\quad\|m_+\|^2=5-w .
\]
At $w=1$ the pair is real by duality.
Counting the remaining $5-w$ squares gives the following
possibilities, naming the twist-one labels outside $e$ in
$m$ (all of multiplicity one). Here $H_A=D/\FPdim A$ on
extra labels, abbreviated $H$ for $Y$ and $H_i$ for $Y_i$,
and $s=1/2-1/f-1/h-1/k$.
\[
\begin{array}{c|c|c|c|c}
 & w &(m_f,m_h,m_k)&\text{extra}&\text{twist-one equation}\\\hline
 \mathrm A&0&(2,1,0)&-&2/f+1/h=1/2\\
 \mathrm M&1&(1,1,0)&Y&1/f+1/h+1/H=1/4\\
 \mathrm R,\mathrm K&0&(1,1,1)&Y_1,Y_2&1/H_1+1/H_2=s
\end{array}
\]

We record why these are scalar formal codegrees. In the same
center the unit induction for the bimodule dual at $1+g$ is
$\ell=e-z+m_+$. The center equivalence preserves the canonical
positive structures. Under Morita equivalence restriction
of $A$ to the dual is $FA\otimes(1+g)$ with left action moved
across by the half-braiding. Maps to the unit bimodule are
the invariants on $\Hom(FA,1)\oplus\Hom(FA,g)$ for wrapping
$g$ around a map and contracting by the pointed multiplication.
Since $g$ has dimension and indicator one, these two involutions
are the generalized rotations $(0,1),(1,1)$ for $g$.
Their traces are $(Sm)_A$ by modular covariance and
$\theta_A^{-1}m_A$ respectively
\cite[Definition~2.1 and Lemma~2.7]{NgCong},
\cite[Theorem~5.1]{DLNG}.
Thus $2\ell=e+Sm+m+Tm$. Each extra label occurs once in $\ell$,
as claimed. Its codegree lies in $K$ by restriction to $\cC$
and is even since $H_A S_{A,J}$ is integral for all $J$ and
$S_{A,B}+S_{A,C}=-1/2$.

The dual has rank $\|\ell\|^2=16-3w$. Each transposed pair
gives two simple bimodules since its left-right stabilizer is
$C_2$. Each $W_i$ gives four or one according to the projective
multiplier on $C_2^2$, by the action on its multiplicity space.
In the former case the four dimensions are $d_{W_i}/2$.
Thus all but at most one $d_{W_i}$ are even. The remaining one
vanishes at every dyadic place since $4\mid D$. Now $XX^*$
contains the unit, omits $g$ and has equal $X,gX$ coefficients
by evaluation at $B,C$. Hence $d_X$ reduces to one, so
$d_X^2\equiv1\bmod 2\mathcal O_K$ even at ramified two.
Using $D=2+2d_X^2+\sum d_{W_i}^2$ again gives
$2\mid d_{W_i}$ for all $i$.

In $\mathrm M$ the unique extra has rational codegree.
In the last line of the table the extras have rational
codegrees in $\mathrm R$ and conjugate codegrees $H_1>H_2$
in $\mathrm K$. Indeed the extra labels are permuted with positive signs by
Galois since $e,\ell$ are fixed. As $S(\ell-e)=\ell-e$,
\begin{equation}\label{eq:multi-extra}
 \begin{gathered}
 S(e_{Y_1}+e_{Y_2})=S(e_P+e_{P'})-z-m_-,\\
 F(Y_1+Y_2)=2g+jv .
 \end{gathered}
\end{equation}
For the second line evaluate on induction using
$FP'=1+jv$ and $2Sz=e-m$. If $X$ is invertible, the only invertible
in either restriction is $g$, so $S_{B,Y_i}=-1/4$ and
$4\mid H_i$. Moreover $L=\operatorname{lcm}(4,f,h,k)$ divides
$2\operatorname{lcm}(H_1,H_2)$ in $\mathrm R$, and
$2k_H B_b$ in $\mathrm K$, where $H_1=k_H P_b$ in the unit
notation of Theorem~\ref{thm:r23-uniform-quadratic}.
Indeed the first line gives $\pm2/F$ at each static codegree
$F$. Multiply by the common multiple of $H_1,H_2$, using
$P_bP_b'=B_b$.

\paragraph{Indicator bounds.}
Write $y_A=(ST^2S)_{P,A}$ and $Q=y_P+y_{P'}$ as before.
Then $y_B=y_C=0$. Otherwise $\nu_X,\nu_{gX}$ would be opposite
signs and $y_B,y_C$ opposite halves, exhausting the norm of
$ST^2S(e_P+e_{P'})/\sqrt2$ despite its nonzero pairing with $e$.
Hence $Q=1-y_f-y_h-y_k$. Pairing instead with $\ell-e$ gives
\[
  2y_f+y_h=0\quad(\mathrm A),\qquad
  y_Y=Q-1+y_k\quad(\mathrm M),\qquad
  y_{Y_1}+y_{Y_2}=Q-1\quad(\mathrm R,\mathrm K).
\]
Add twice the square of the extra sum divided by the number
of extras to the left of \eqref{eq:q-bessel}, by projection
onto the corresponding label sum. Indeed the sum is rational,
and insertion gives Galois transport on the vacuum index.

A further lower bound follows using squared entries of
$S(e_P+e_{P'})$. Outside induction the weights at $1,-1$
are at least $p_+,p_-$ where
\[
 p_+=0,\ 4/H^2,\ 2s^2\quad\text{in the three lines},\qquad
 p_-=\frac1{2+w}.
\]
Use the extras and $\langle S(e_P+e_{P'}),m_-\rangle=1$
by twist mass. Remove these weights and induction. The mass
left is $M=3/2-2s^2-4(f^{-2}+h^{-2}+k^{-2})-p_+-p_-$.
The moments of $x=1-\Re\theta$ and $4x-2x^2$ are
$2a=2(1-s-p_-)>0$ and $2(1-Q)$ by the modular relations.
Thus $M>0$ and $Q\ge1-4a+4a^2/M$.

In $\mathrm K$ we have $b\le n$ since
$D\ge H_1=(1+u^b)/s$. Use $(A,C)=(\sigma a,C)$ from
\eqref{eq:q-operators}, allowing $(0,2)$ also at even $c$
by averaging. Using the extra difference as a second target
gives
\begin{equation}\label{eq:multi-op}
 (A s\sqrt{\rho_n}+Q-2y_P)^2+
 (A s\sqrt{\rho_b}+Q-1-2y_{Y_1})^2\le C^2/c,\qquad
 cs^2(\rho_n+\rho_b)\le1.
\end{equation}
Indeed $Y_1,Y_2$ have the same quadratic permutation character
as $P,P'$ on their difference, and their $y$-values are conjugate
by scalar induction in the dual. Outside $\mathrm K$ omit both
extra terms. We have $|y_{Y_1}|\le\sqrt{16/H_1}$ by the dual
scalar character formula. At $b=n$ replace sixteen by seven,
since then $FY_1=g$ and the rotation traces in
\eqref{eq:insertion} for $Y_1$ have absolute value at most one.

\paragraph{A third four.}
It is rational by multiplicity. Both vacuum rows reduce to
the same row as $B,C$ at two, by the dimension congruences above.
If the third four $J$ lies outside this dyadic block, put
$x=4Se_J$. The vacuum entries are one
and $x_B+x_C=2(1-m_J)\ge0$ by twist mass. By
Lemma~\ref{li:column} that block has sum zero,
and the block of $J$ has sum four and needs another label
by reciprocal integrality.
Thus the last two entries are at most $-2$ and exactly
$4-x_J$ respectively. This contradicts the first moment bound
$2+4+x_J^2+(4-x_J)^2\le8+2x_J$.
Hence $J$ lies in this block. Its four nonzero entries are
signs, so its support agrees with that of $B,C$. Orthogonality
gives the row $(1,1,-1,-1,0,0,0)$ and $d_X=1$.
The group fixes all three $W_i$ by the three group rows,
so is Klein by Theorem~\ref{thm:r12-c3-fixed}.

We exhaust $\mathrm A$ first, without the next two tests.
Once it has been excluded, for each nonidentity group element
$t$ the vector $m_t=I(t)$ contains both non-four auxiliary
labels and one four, say of character $\beta_t$. Indeed at
most one four occurs by mass, and the table then forces this.
Symmetry of
\[
    m_t^{\mathsf t} Tm_u=(Sm_t)^{\mathsf t} m_u=2+\beta_u(t)
\]
by $STS$ gives a symmetric nondegenerate bicharacter
(setting $\beta_1=1$). For $t\ne u$ the ordinary pairing is
three. Thus the extra sets have intersection size
$[\,\beta_u(t)=1\,]$. Indeed the intersection on twist one
has two more labels, and subtracting the negative-twist overlap
gives the displayed pairing. In the alternating case they are three
disjoint pairs. Otherwise the two singletons coincide and are
disjoint from the remaining pair. Each extra set has $y$-sum
$Q-1$, since every four has zero evaluation on indicators.
Projection on the disjoint sums and on the two other static
labels now gives $Q^2+4(1-Q)^2\le1$, so $Q\ge3/5$.

In fact at least two $d_{W_i}$ are divisible by four.
Write $G=C_2^2$. For each $W_i$ compare the identifications
$tW_i u\to W_i$ in the two orders as in
Lemma~\ref{lem:small-bicharacter}. Their ratio
$b_i(t,u)$ is a bicharacter. We claim for $t,u\ne1$ that
\begin{equation}\label{eq:klein-sign}
           \sum_i b_i(t,u)=2+\beta_u(t).
\end{equation}
Count the simple $(1+t,1+u)$-bimodules in two ways.
Their number is $\langle\ell_t,\ell_u\rangle$, with
$\ell_t=e-z_t+(m_t)_+$ the dual induction vector above
and $z_t$ the sum of the two four-labels negative on $t$.
Indeed the bimodules implement the Morita equivalence
between the duals. Transporting unit induction across this
equivalence and forgetting gives the sum of the internal
endomorphisms of the bimodule simples by
\cite[Corollary~3.15]{ShimizuEnd}. Their unit multiplicities
are one, proving the formula by adjunction.

Put $a=[\beta_u(t)=1]$. For $t\ne u$ the term
$\langle e-z_t,e-z_u\rangle$ is four, and each of the other
three terms is $2+a$ by the shared labels and extras.
For $t=u$ the rank is $16-3w=13+3a$. Thus the count is
$10+3a+3[t=u]$. The invertibles contribute $1+3[t=u]$
by their orbits and stabilizers. Each $W_i$ contributes
four or one according as $b_i(t,u)=1$ or $-1$, by the
projective multiplier on the left and right involutions.
This proves \eqref{eq:klein-sign}.

For fixed $t\ne1$ the three characters $b_i(t,-)$ are
therefore $1,1,\beta_t$ by character independence, including
the value at the identity. Two nontrivial bicharacters
would both have nontrivial restrictions at some $t$ since
two proper subgroups cannot cover $G$. Thus two $W_i$
have trivial mixed bicharacter. For each such $W_i$, the left
and right identifications give commuting actions of two
possibly different twisted group algebras of $G$. Indeed
the pointed associator is trivializable since $G$ fixes
$W_i$, and the scalar discrepancies for each action give
the two cocycles by associativity. Tensoring this bimodule
with its dual over the right algebra gives a bimodule over
the left algebra of normalized dimension $(d_{W_i}/4)^2$ by
\cite[Lemma~6.1]{EGO}. Here normalization divides by the
dimension four of the left algebra, so is multiplicative
by the same formula. This is an algebraic integer, proving
the asserted divisibility.

\paragraph{Ranges for the calculation.}
In $\mathrm A$ we have $(f,h)=(5,10),(6,6),(8,4)$.
In $\mathrm M$ solve the displayed unit-fraction equation
for $f,h,H$. In both cases $k<1024$. Indeed otherwise
$|y_k|\le\sqrt{7/k}<.083$, and in $\mathrm A$
\eqref{eq:q-bessel} gives $Q\ge1-1/\sqrt{10}-.083>.60$,
with $s=1/f-1/k>.124$. In $\mathrm M$ the strengthened
inequality gives $Q^2+3(1-Q-y_k)^2\le1$, so $Q>.38$
and $s=1/4+1/H-1/k>.249$. Both violate
\eqref{eq:sq-window} with $p\le2/(k^2s)$, using the
coefficient four at $c=5$ in $\mathrm M$.
In $\mathrm R$ solve the five unit fractions summing to $1/2$.

Always $s\ge1/420$. Indeed if $s<1/40$, sorting the auxiliary
codegrees bounds them by $6,10,40$ respectively, giving this
minimum. By $u>\sqrt c$ and $cs^2\rho_n\le1$,
\[
         s\le\frac{\sqrt c+1}{\sqrt c(\sqrt c-1)},\qquad
         c\le(1/s+2)^2 .
\]
Also $c\le4096$ by inserting these bounds and $p<s/\sqrt c$
in \eqref{eq:sq-window} against $Q\ge1/7-2s$.
In $\mathrm K$, subtract the two expressions being squared
at $A=0$ in \eqref{eq:multi-op} and use $D\ge H_1>T_b/s$
to get
\[
  1\le\sqrt2 C/\sqrt c+14\sqrt{s/T_b}.
\]
The preceding bound on $s$ and $T_b>\sqrt c$ exclude
$c\ge400$. At $c\ne8$ the first term is below $5/6$,
so $T_b\le3528$. At eight average \eqref{eq:multi-op}
at $A=\pm2$ to replace that term by
$\sqrt{1-16s^2\rho_b}$, giving $64s^3\rho_b^2T_b\le196$.
Thus $b\le16$ in either case. For $s<1/40$ test the small
triples above. Otherwise take $k_H=C_b/s\le40C_b$ and
solve for $f,h,k$ among divisors of $2k_HB_b$.

\paragraph{Arithmetic certificate.}
The file \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank7/Rank7_Classification/arithmetic_certificate/q_multi.py}{\nolinkurl{arithmetic_certificate/q_multi.py}} gives the
following counts. Sort $f,h$ in $\mathrm M$ and the auxiliary
and extra codegrees separately in $\mathrm R,\mathrm K$,
recording $c,b,k_H$ for the quadratic extras. In the first
line require $s>0$, even rational extras, the indicated common
multiples in $\mathrm R,\mathrm K$, and in $\mathrm K$ the
bounds on $b$ just proved and $2cs^2\rho_b\le1$.
\[
 \begin{array}{c|rrrr}
       &\mathrm A&\mathrm M&\mathrm R&\mathrm K\\\hline
  \text{denominator tuples}&3050&57120&2282&2369\\
  \text{with }c\text{ and parity of }n&170&567&1954&115\\
  \text{rows, height classes and indicators}&0&491&1756&534\\
  \text{with exact index}&0&0&15&13
 \end{array}
\]
For the second line enlarge $L$ to $L_*$ by taking the least
common multiple with rational extra codegrees, or with
$k_H B_b/\gcd(B_b,B_n)$ in $\mathrm K$. Thus $L_*\mid k_D$
by the primitive rays. Use the progressions of
Section~\ref{sec:q-static-tools}, requiring also existence
of an index of the given parity with
$L\mid T_n-2$, $(L_*s)^2\mid T_n+2$. Test
\[
        c(s^2-4/L_*^2+J)\le1,\qquad
        J=s^2\rho_b\text{ in }\mathrm K,\quad J=0\text{ otherwise}
\]
by $N(D)\ge L_*^2$. Require an auxiliary field pattern, with
Galois orbits preserving the $m$-entries. Its absolute
discriminant has squareclass $cB_nfhk$ by the trace
determinant (the Gaussian discriminant is a square in absolute
value). A cyclic cubic has conductor supported at primes
$1\bmod3$ dividing its codegree $G$ and possibly a factor
nine, with conductor squared dividing $G^3$ by
Lemma~\ref{li:conductor}. The only cubic possibilities
in this line have $G=7,13$. Both violate
\eqref{eq:sq-window} at $Q=1-3/G$ using the least progression
index.

For a quadratic pair of signed discriminant $d$ and codegree
$G$ take rows $(a\pm b\sqrt d)/2$ with integral $a,b$,
$a\equiv db\bmod2$, orthogonal, of squared lengths $2G$ and
$2G/|d|$. The latter length is at least two by Perron
orthogonality. If $d<0$ then $b$ is antisymmetric on one
dual pair of $W_i$, so $G/|d|$ is a square. Enumerate these
spheres and rational rows of squared length their codegree,
enforcing row orthogonality, ones at $1,g$ and equality
at $X,gX$. Sort the $W_i$ columns lexicographically using
the rational rows in codegree order, or $b,a$ and then the
rational row for a pair.

On $X,W_1,W_2,W_3$ take weights $2,1,1,1$. Compute $v$
as primitive nonnegative normal to the auxiliary rows there,
discarding if impossible. The restrictions are independent
since a combination supported on $1,g$ is perpendicular to
the Perron row. Write $a$ for the restriction of the vector
$H$ in \eqref{eq:sq-plane} to these positions. Compute it by
$a_i=-\sum_{\rm aux}\chi_i/(sf_\chi)$ from the projection,
and impose \eqref{eq:sq-div}. When $v_i=0$ require a positive
integral dimension, even on the $W_i$. By \eqref{eq:common-inversion}
the unit coefficient of a triple on the four positions is
\[
 \sum_{\rm aux}\frac{\chi_i\chi_l\chi_r}{f_\chi}
  +sa_i a_l a_r+\frac{\sum_{\rm cyc} a_i v_l v_r}N
  +\frac{jv_i v_l v_r}{sN}.
\]
The negative-row terms cancel, also if any copies of $X$
are replaced by $gX$. Require nonnegativity of
constant expressions and integrality of all twenty by linear
congruences in $j$. These give one residue modulo
$\operatorname{num}(sN)$ by primitivity, if consistent.
Use both lifts modulo twice this number to determine parities.

Take indicators $\epsilon$ on the four positions, zero for
non-self-duals and signs elsewhere, allowing zero at $X$
for a Gaussian pair, impossible at $w=1$. For an invertible
$X$ the nonzero sign is positive since it fixes a simple.
Apply Lemma~\ref{lem:symmetricend} to the computed triples
and require evaluation one at each odd codegree by
\eqref{eq:coprime}. Compute
\[
       Q=s(2+a\cdot\epsilon),\qquad R=v\cdot\epsilon.
\]
Use the strengthened Bessel bound, the lower bound from the
remaining mass $M$, the equality in $\mathrm A$, the
third-four test on $Q$ where applicable and $4\mid H_{Y_i}$
for invertible $X$ in $\mathrm R$. When auxiliary codegrees
coincide, allow any compatible assignment of their multiplicities
in $m$ and count the row list once. This gives the third line.

For $n<32$ require the given parity, $L\mid T_n-2$,
$L_*\mid C_n/s$, $cs^2\rho_n\le1$ and $n\ge b$ if applicable.
Require $j=\sqrt{(T_n-2)/\Delta}$ integral in its class,
nonnegative triple coefficients, the residue of $d_X$ and
the indicated divisibilities of dimensions (requiring two
multiples of four in the third-four test). Use the traces and norms
\[
           2a_i+v_i j/s,\qquad a_i^2+a_i v_i j/s-v_i^2/(sN).
\]
For $X$ require even trace and odd norm. Divisibility by
$r=2,4$ requires $r$ dividing the trace and $r^2$ the norm.
In \eqref{eq:multi-op} use for the first square
$\rho_n(A s+Q-2R/(j\Delta))^2$ by \eqref{eq:sq-plane}.
For $n\ge32$ use instead the lower bound
$(|A s+Q|-10^{-5})_+^2$ since
$8p+2\sqrt{7p}<10^{-5}$ by $u>13/5$.
For either range in $\mathrm K$, let $E$ be $C^2/c$ minus
the tested first term. By the bound on $y_{Y_1}$ require
\[
          1-Q-|A|s\le\sqrt E+2\sqrt{rs/T_b},
           \qquad r=7\text{ at }n=b,\quad r=16\text{ otherwise}.
\]
No large index remains. At finite index the additional
divisibility by four removes four records with
$(f,h,k)=(4,16,16)$ and two with $(4,32,32)$ after sorting,
when applied last.

\paragraph{Output.}
Up to reordering, the last line consists of the following
data. Always $j=1$ and $X$ is invertible. In the first line
below the two six-rows come first. In the others the split
pair of eights comes last, with $t=\sqrt2$ or $\sqrt{-2}$.
\[
\begin{array}{c|c|c|l}
 (f,h,k)&(c,n)&v&\text{auxiliary rows on the four positions}\\\hline
 (6,6,12)&(12,2)&(0,0,0,1)&
 (1,-1,-1,0),\,(-1,-1,1,0),\,(-1,2,-2,0)\\
 (8,8,8)&(5,3)&(0,1,0,1)&
 (1,0,-2,0),\,(-1,\pm t,0,\mp t)\\
 (8,8,16)&(8,2)&(0,1,2,1)&
 (1,2,-2,2),\,(-1,\pm t,0,\mp t)
\end{array}
\]
At $(8,8,16)$ the extras have codegrees $8,16$ or $D,D'$.
All self-duals have positive indicator except possibly at
$(8,8,8)$ with cyclic group, where the simple of dimension
two still has positive indicator. At $(6,6,12)$ with $X$
self-dual we obtain precisely the stated ring by inversion.
Indeed on the integral part these are the nonidentity class
characters of $\Rep(D_{12})$, with the two dimension rows
restricting to its dimension character. The exterior simple $Z$
has dimension $x=6+4\sqrt3$. For an integral simple $b$,
$bZ=d_bZ$, and $Z^2$ is the integral regular object plus
twelve copies of $Z$. It remains to exclude
the other possibilities.

\paragraph{The case $(8,8,16)$.}
Write $U,T_0,V$ for the last three simples, of dimensions
$2u,2u^2,2u$, with $u=1+\sqrt2$. Here $X$ exchanges $U,V$
as is seen on the split pair.
The rational exterior codegrees $8,16$ are impossible since
each $FY_i$ has dimension one modulo two by
\eqref{eq:multi-extra}, whereas one would be twice the other.
Thus $H_1=D$ and $Y_1$ lifts $g$ with twist one. This generates
a Tannakian involution, since a central lift of the unit is
unique by trivial grading. We use central de-equivariantization
\cite{EGNO,DGNOaction}, writing $\cC=\mathcal E^{\langle\alpha\rangle}$.
The centralizer of the involution de-equivariantizes to
$Z(\mathcal E)$ by the equivalence of local modules with the
center of the module category \cite[Theorem~3.20]{R7DMNO}.
In particular this equivalence respects the forgetful functors.
For this and the next application recall that $\alpha$-fixed
simples have two lifts exchanged by $g$, while a free pair gives
a single lift fixed by $g$.

Thus $\mathcal E$ has invertibles $1,c_0$, simples $p,q=\alpha p$
over $U$, $c_0p,c_0q$ over $V$, and two simples of dimension
$u^2$ over $T_0$. The latter are interchanged by $c_0$, since
otherwise their products on the right with $p$ would be fixed,
impossible for $u^3=2+5u$. They are also dual to one another,
since $pq^*$ has no invertible summand, hence is one of them,
and $\alpha(pq^*)=qp^*$. Consequently $pc_0=c_0p$, since
$pc_0=c_0q$ makes $pc_0p^*$ a self-dual simple of dimension
$u^2$. Thus $c_0$ is ring-central.

Now $pp^*$ contains the unit and two summands of dimension $u$.
If $p^*$ were $q$ or $c_0q$, then $p^2$ would have no
invertible summand, hence would be simple of dimension $u^2$.
By reciprocity $pp^*$ would contain neither $p$ nor $c_0p$,
nor therefore their duals, a contradiction. Thus $p^*$ is
$p$ or $c_0p$, and $pq,qp$ are distinct simples exchanged by
$\alpha$, so $pq=c_0qp$. By reciprocity $pp^*$ omits $q,c_0q$.
Now $p^2q=qp^2$, and $pq\ne qp$ forces equal
multiplicities of $p,c_0p$ in $p^2$. Hence
$p^2=\text{an invertible}+p+c_0p$, and similarly for $q^2$.

Write $c=c_0$ and choose an isomorphism $pq\simeq qcp$.
Apply it to the middle pair and then to both disjoint pairs
in the following composite in a strictification,
\[
 p^2q^2\longrightarrow pqcpq\longrightarrow q[cpcqc]p
       \longrightarrow q^2p^2 .
\]
The bracketed object is simple, isomorphic to $qp$, so the
last step is unique up to scalar on that factor.
Factoring it through $cpc\simeq p$, then $pqc\simeq qp$,
exhibits two successive interchanges $p^2q\simeq qp^2$.
Each switches the $p,cp$ summands of $p^2$ since $pq\not\simeq qp$,
so their composite preserves each summand. Factoring instead
through $cqc\simeq q$, then $cpq\simeq qp$, gives two
interchanges $pq^2\simeq q^2p$, preserving each summand
of $q^2$ in the composite. On either side the two summand
projections commute. Their product selects $pq$ at the source
and $qp$ at the target, an impossibility.

\paragraph{Two twist calculations.}
We are left with $(6,6,12)$ and $(8,8,8)$. Their respective
parameters are
\[
  (x,D)=(6+4\sqrt3,24+12x),\qquad(4+2\sqrt5,16+16x).
\]
Write the dimension of a center label $A$ as $a_A+b_Ax$, with $a_A$ the
dimension of the integral part of $FA$ and $x$ the common
nonintegral simple dimension. The Galois permutation conjugating
$x$ acts on such pairs for $a_A>0$ by
\[
       (a,b)\longmapsto(a,\ell a-b),\qquad
        D/D'=1+\ell x,\qquad \ell=1,2
\]
respectively. Indeed conjugate the normalized dimension and
multiply by $D$. Its sign is forced by $a>0$. Moreover the
forgetful functor on integral center objects is fully faithful.
Products there have only integral constituents by nonnegativity
of $b$, and the only integral summand of $I(1)$ is the unit.
Thus for integral labels $A,B_0$,
$\dim\Hom(FA,FB_0)=\langle AB_0^*,I(1)\rangle=[AB_0^*:1]$,
by adjunction.

We will use rational Galois averaging of a twist measure
$\sum w_A[\theta_A]$ with integral weights. If its $n$th moment
belongs to $\sqrt d\,\Q(\zeta_n)$ for a quadratic field of
conductor $f$, the averaged measure has vanishing $n$th
moment when $f\nmid n$, by tracing first over $\Q(\zeta_n)$.
Thus if this holds for all $n$, the average is
$\mu_f$-invariant by Fourier inversion in a common finite
root group containing $\mu_f$. Averaging preserves
the total at each exact order.

At $(8,8,8)$ write
$U,V$ for the simples of dimension $x$ and $T_0$ for the
simple of dimension two. The split eight-rows have
values $\pm t,\mp t$ on $U,V$, where $t=\sqrt{\pm2}$.
Let $\delta_A=[FA:U]-[FA:V]$. The $S$-transform of their
label difference is $t\delta/4$, so
\[
     \sum\delta_A^2=16,\qquad
     \sum\delta_A^2\theta_A^n\in t\,\Q(\zeta_n)
\]
by \eqref{eq:insertion} applied to the same difference and
$U-V$. Hence the averaged measure is $\mu_8$-invariant,
with weight at most two at one. On unit induction $b$ is even
by dimensions, so $\delta$ vanishes there. Thus
$\sum\delta_A^2\theta_A=0$ by the same insertion at $n=1$,
when rotation is the identity.

\emph{A common lifting argument.}
In either case suppose $X$ has order four. Then $X^2=g$.
Since $X$ fixes a simple, Lemma~\ref{lem:invertible-induction}
gives dimension $D/4$ on $I(X)$ at each fourth root.
Each of the dual labels $B,C$ has even
$a$, contains the unit once and omits $g$, so contains
$X$ or $X^*$. Since $\langle I(1),I(X)\rangle=1$ by the
number of fixed simples, they contain one each and exhaust
twist one. Put $r=I(X)-I(X^*)$. Then
$Sr=\pm2i(e_B-e_C)$, so $\sum r_A^2=8$ and
$\sum r_A^2\theta_A=\pm4i$ by $STS$ on $Sr$.
Consequently four entries at a single primitive fourth root
are $\pm1$, in two dual pairs (two squares already occur at
one, so two more are needed at $-1$).

There $a$ is odd since $1,g$ are absent and $|r_A|=1$.
Galois preserves
$|r_A|$ by $4S_{B,A}=\pm i r_A$, and preserves the twist by
the square rule \cite[Lemma~4.2]{DLNG}. At $\ell=1$ the two pairs are exchanged since
$a$ is odd, so $2a\le6$ by the dimension of this part of $I(X)$.
At $\ell=2$ we have $a\le4$. For $a=3$, as $0\le b\le3\ell$,
the possible absolute norms of $3+bx$ are $9,33$ at $\ell=1$
and $9,29,41,45$ at $\ell=2$. Comparing with
$N(D)=2304,1280$ respectively leaves just $b=0,3$ at $\ell=1$,
giving an integral central simple of dimension three.
Thus $a=1$. Unless one of the pairs gives invertible lifts of $X,X^*$,
we must have
$\ell=2$ and $b=1$ throughout. But then $\delta^2=1$ on each
of these four labels. This exhausts the possible order-four
weight under $\mu_8$ averaging, forcing all weight onto $\mu_8$.
The imaginary part $\pm4$ cannot be canceled in the vanishing
first moment since primitive eighth roots give a multiple of
$\sqrt2$ over $\Q$.
We have proved in both cyclic cases that $X$ lifts to an
invertible $L$ of twist $\kappa=\pm i$. Its powers are unique
lifts of the invertibles by trivial grading. For the monodromy
bicharacter $M$, balancing with $L^{-1}$ gives $M(L,L)=\kappa^2$.
Thus $\theta_{L^j}=\kappa^{j^2}$.

\emph{Excluding $(8,8,8)$.}
Write $w_A=(b_A-a_A)^2$, omitting indices in sums, and let
$I_0$ be the indicator sum on integral simples weighted by
dimensions, $J=\nu_2(U)+\nu_2(V)$. On $e=e_P-e_{P'}$,
$Se=\sqrt5(b-a)/20$. Thus
\[
       \sum w=160,\qquad
       \sum w\theta^2=8\sqrt5(J-I_0)
\]
by $e^t ST^2 S e=2(y_P-y_{P'})$. The averaged measure is
$\mu_5$-invariant by \eqref{eq:insertion} for $e$ and the
combination giving $b-a$. At most four fifths of the weight
has 5-primary order exactly five. The normalized Galois
projection of $\theta^2$ onto $\Q\sqrt5$ vanishes elsewhere,
and has modulus at most $\sqrt5/4$ there, with equality only
if $\theta^{20}=1$, by the Gauss sum and the rational trace
of the prime-to-five part. In case of equality in the total
bound every charged coset must contain four points of exact
5-primary order five. Their prime-to-five part is then of
order dividing four, as is that of the fifth point.
Thus $I_0-J\le4$, with equality forcing $\theta^{20}=1$
wherever $w>0$. Here $\nu_2(T_0)=1$ also follows immediately
from $[UU^*:T_0]=1$ and Lemma~\ref{lem:symmetricend}.
For the Klein group $I_0=6$ and $J\le2$. For cyclic $G$
with $U^*=V$ we have $I_0=4$ and $J=0$. Thus both cases
give equality without needing any lift.

For cyclic $G$ with $U,V$ self-dual write $\lambda_A=S_{L,A}/S_{P,A}$
and $L$ also for translation. The four translates of $e$
have disjoint supports since $FP'=1+U+V$, and $L^j e$
has twist $\kappa^{j^2}$ since $\lambda_{P'}=d'(X)=1$.
Using $S L^j e=\lambda^j Se$
and $STS$ gives
\[
 \sum w\lambda^j=160[4\mid j],\qquad
 \sum w\lambda^j\theta=-8\sqrt5\,\kappa^{-j^2}.
\]
In each sector of $\lambda$ the averaged measure remains
$\mu_5$-invariant, since $\sum w\lambda^j\theta^n\in
\sqrt5\,\Q(\zeta_{4n})$ by insertion of $L^j e$.
At $\lambda=\pm1$ the respective first moments are
$-4\sqrt5(1\pm\kappa^{-1})$. Project onto the quadratic
character modulo five over $\Q(i)$. For each root the sum
of absolute real and imaginary parts after projection is at
most $\sqrt5/4$, nonzero only at 5-primary order five and
maximal only on $\mu_{20}$. Indeed higher dyadic orders
average to zero, and fourth roots only rotate the axes.
Each sector attains $40(4/5)\sqrt5/4$, so has the same
restriction $\theta^{20}=1$ at positive weight. Their combined
second moment vanishes since $L$ negates the squared twists
there and preserves $w$. Thus the remaining weight $80$ has
second moment of modulus at least $16\sqrt5$ since $I_0=4$.
Again there is equality, giving the restriction everywhere.

The integral subcategory is Tambara--Yamagami \cite{TY}
by the fusion rules. Twists over an integral simple have
exactly the same support in its center and in the full center,
by positivity and equality of all indicator moments.
Over invertibles the twists have order dividing four. Over $T_0$ the squared
twists are, up to inversion, $\pm\frac12\sum_{g\in G}q(g)$
for quadratic refinements of the bicharacter, with a common
sign \cite[\S4.3]{GNN}. For Klein these are fourth roots
(real for an alternating form, otherwise products of two
$(1\pm i)/\sqrt2$). All twists thus lie in
$\mu_8\cup\mu_{20}$. The $\mu_8$ average for $\delta^2$
cannot charge a nontrivial five-part, since it would charge
order forty. Hence eight units occur at primitive eighth
roots, by uniformity on $\mu_8$. The second moment belongs
to $\Q(i)\cap t\Q=\{0\}$. In the first moment compare coefficients
in $\Q(i)\oplus\zeta_8\Q(i)$ to see that opposite primitive
eighth roots have equal weights. Taking imaginary parts in
the second shows that all four have weight two. But there
$a=b$ is even, since only $T_0$ contributes to $a$, so
$\delta$ is even, impossible.

For cyclic $G$ the refinements
$q(j)=\zeta_8^{m j^2}i^{lj}$ with $m$ odd give half-sums
$1,1,\zeta_8^m,-\zeta_8^m$. Thus the twists outside
$\mu_{20}$ lie in a single primitive-sixteenth $\mu_4$-coset.
The $\mu_8$ average of $\delta^2$ forces all its weight there,
since dyadic order eight is absent. The fourth moment
$\pm16i$ contradicts membership in $t\Q(i)$.

\paragraph{The cyclic case at $(6,6,12)$.}
Write $V,W=XV,Z$ for the simples of dimensions $2,2,x$,
where $V^2=1+g+V$, $x=6+4\sqrt3$ and $D=24+12x$.
Take the central lift $L$ of $X$ with twist $i$ (conjugating
if necessary), and put $h=L^2$. The Tannakian involution
$h$ gives $\cC=\cD^{\langle\alpha\rangle}$, where $\cD$ has
six invertibles and two simples $Y,Y'$ of dimension $u=x/2$.
Indeed $g$ pairs the four invertibles and fixes $V,W,Z$,
so each of the latter becomes a free $\alpha$-orbit of two
simples. The lift $L$ centralizes $h$,
so descends to a central invertible $c_0$ of order two and
twist $i$. We use the same symbol for its underlying object.
The group of six has a central involution, hence is cyclic.
Here $\alpha$ acts by inversion, since it fixes only $1,c_0$. Its order-three
subgroup $\Gamma$ fixes both $Y,Y'$, whereas $c_0$ exchanges
them. Indeed a fixed simple would force $\theta_{c_0}^2=1$
by Lemma~\ref{lem:invertible-induction}, since the central lift
belongs to $I(c_0)$. In particular
\[
       YY^*=Y'Y'^*=\sum_{t\in\Gamma}t+3Y+3Y'
\]
by dimension and $\alpha$-symmetry, since $Y'=c_0Y$ and
$\dim\cD=12+12u=8\sqrt3\,u$.

\emph{Lifting the order-three subgroup.}
Work first in $Z(\cD)$, writing $d_A=\dim A$ and
$\Delta_A=[FA:Y]-[FA:Y']$. The commutative ring gives the
unit-induction list
\[
\begin{array}{c|cccc}
     &1 & A_0 & H,H' & B_1,\ldots,B_4\\ \hline
 d   &1 & 1+2u & 1+u & 2+2u
\end{array}.
\]
Indeed besides the dimension pair, two characters have
$c_0=-1$, $\Gamma=1$, $Y=-Y'$ of modulus $\sqrt3$,
and four are nontrivial on $\Gamma$ and vanish on $Y,Y'$.
Thus for $z=e_H-e_{H'}$ we have $|Sz|=|\Delta|/\sqrt{12}$
entrywise, so $\sum\Delta^2=24$.

Let $t$ generate $\Gamma$, $n=I(t)$ and $n'=I(t^{-1})$.
By Lemma~\ref{lem:invertible-induction}, at each cube root
$n$ has dimension $4+4u$, split equally between the two
monodromy signs for $c_0$ by \eqref{eq:insertion}, since
$\Hom(c_0,t^j)=0$. The translates $c_0 I(t^j)$
miss twist one, as their twists gain a factor $\pm i$.
Thus each $FB_j$ contains $1$ and one other invertible
$t^{\pm1}$. Two have $t$ by $\langle n,I(1)\rangle=2$,
exhausting its twist-one dimension.

In each of the four remaining sectors (two primitive roots
and two signs), comparison of constant terms gives
$\sum n_A(n_A+n'_A)=2$, since only $t,t^{-1}$ can occur
among the invertibles. Thus we have one label shared with
$n'$ of dimension $2+2u$, or two labels each containing $t$
alone among invertibles. Exactly two sectors are shared,
since $\langle n,n'\rangle=2$ by \eqref{eq:induction-transform}.
Unless $t$ lifts to the center each of the four unshared
labels therefore has dimension $1+u$, and likewise over
$t^{-1}$. Together with $H,H'$
and all ten $c_0$-translates these use twenty squares of
$\Delta$. All other labels over invertibles have even
$\Delta$ by their dimensions. No remaining $|\Delta|=2$
is possible since translation by $c_0$ reverses monodromy
sign and preserves $|\Delta|$. Thus four further labels
have $|\Delta|=1$ and dimension $bu$ for $b$ odd, giving
$b=1$ by $b\mid\dim\cD/u=8\sqrt3$. But Verlinde gives
\[
 \|z^2\|^2=\sum_A |(Sz)_A|^4(\dim\cD/d_A)^2
       =\tfrac43\left(20u^2/(1+u)^2+4\right)=76/3,
\]
impossible. Thus $t$ lifts with primitive third-root twist.

\emph{The odd sector.}
The lifts of $\langle t,c_0\rangle$ form a nondegenerate
pointed factor $\mathcal T$ in $Z(\cD)$, of order six.
They are unique since $\cD_{\rm ad}=\cD$. Let $\mathcal N$
be its centralizer, stable under $\alpha$.

Write $a,b$ for the numbers of lines and nonlines in a
restriction to $\cD$, counting multiplicity. In $\mathcal N$
we have
\[
 \sum b^2=28,\qquad \sum\Delta^2=4.
\]
Indeed the first sum on $Z(\cD)$ is the squared norm of
$I(Y+Y')$, hence $4(u^2+(u')^2)=168$ by the characters.
Both sums divide by six under projection.
An $\mathcal N$-label occurs $a$ times in projected unit
induction, once for each line in its restriction. Those lines
are distinct and their lifts have equal twists. Hence $1,A_0$
and the two $H$-labels project to four distinct labels,
and the four $B$-labels to two further labels. The latter
are fixed by $\alpha$, since the possible pairs of lines are
$\{t,t^{-1}\}$ and $c_0\{t,t^{-1}\}$ and both monodromy
signs with $c_0$ occur among the four. The first two labels
are fixed as well.

The six labels use fourteen squares of $b$ and at least
two of $\Delta$. All others have dimension $bu$ with
$b\mid4\sqrt2$ by modular integrality, so $b=1,2$. Since
$\Delta\equiv b\bmod2$, we obtain two labels $r,r'$ of
dimension $u$ exchanged by $\alpha$ and three of dimension
$2u$. Thus at least five labels are fixed. For a fixed $J$
put $f_J=(S_{r,J}+S_{r',J})/(2S_{1,J})$ in $\mathcal N$.
On projected unit induction the average evaluates $(Y+Y')/2$,
so gives $u,u'$ and four zeros. By the squared norm of the
average row, using $\dim\mathcal N=32u^2$ and
$(1+2u)u'=-u$, we have
\[
          \sum_{J\ {\rm fixed}} |f_J|^2
             \le u^2+(u')^2+(16-2)/4=91/2 .
\]

In $Z(\cC)$ call the labels of monodromy $-1$ with $h$
odd. The even category is $Z(\cD)^{\langle\alpha\rangle}$
by \cite[Theorem~3.5 and Corollary~3.7]{GNN} applied to
$\cD\rtimes C_2$, Morita equivalent to $\cC$. The sign
is $h$ and the image of $L$ is $c_0$ by uniqueness of the
respective central involutions. Let $R$ be the equivariant
simple on $r+r'$, of dimension $x$.

The $L$-orbits on odd labels are free since $h$ reverses
their twists. Multiplication by $R/2$ on their orbit sums
therefore has a nonnegative integral matrix $K$ since $hR=R$.
The modular $S$-matrix identifies this space isometrically,
after normalizing the sums, with the $h$-antisymmetric space
on labels centralizing $L$. A basis there consists of the
differences of the two lifts of the fixed $J$ above. Indeed
a free $\alpha$-pair gives an $h$-fixed label and only the
unit among the fixed labels of $\mathcal T$ centralizes $c_0$.
After forgetting equivariance the double braiding gives the
eigenvalues $f_J$. Thus $K$ has size at least five and
$\Tr(KK^t)\le91/2$.

On the odd part $\sum d_A d_A'=0$ and $\sum d_A^2=D^2/2$
by row orthogonality with the opposite $h$-translates.
For $d_A=a+bx$ this gives
$\sum(a^2,ab,b^2)=(144,72,84)$. The orbit of the odd
four-label $B$ with $(a,b)=(6,3)$ exhausts the first sum.
The orbit dimensions divided by $x$ are $(2\sqrt3,t)$
with $t^tt=12$ and $t_i=1,2$ since $t_i\mid8\sqrt3$.
Size at least five permits at most two twos.
The dimension eigenvector
of eigenvalue $u$ for both $K$ and $K^t$ gives
\[
          K=\begin{pmatrix}3&t^t\\t&U\end{pmatrix},
          \qquad Ut=3t.
\]
There are at least four ones, and each such row of $U$ has
squared norm at least two. At a two it is at least three.
Thus $\Tr(KK^t)\ge 9+24+8+6=47$, a contradiction.\hfill$\square$
   \subsection{Restrictions at five}
\label{sec:q-five-columns}
We now assume no static multiplicity exceeds three and there
is at most one four. Write
\[
        f_1\le f_2\le f_3\le h\le k
\]
for the five static codegrees, $\mathcal I$ for the induction
labels, $Z=S(e_P+e_{P'})/2$ as before. In this calculation a
quadratic character pair of codegree $f$ has discriminant
$\delta$ with $|\delta|\le f$, $|\delta|\mid2f$ and
$|\delta|\mid f$ if imaginary. At a sole imaginary pair
$f/|\delta|$ is square. See the row-difference argument
in Theorem~\ref{thm:r17-nine-gauss}. A cubic orbit
has conductor squared dividing $f^3$ by the projected-order
discriminant. In particular such an orbit is impossible at
five since no cyclic cubic field ramifies at five alone.

\begin{lemma}\label{lem:q-five-columns}
If five occurs then $v_5(D)=1$. At most two fives occur and
they must be conjugate over $\Q(\sqrt5)$ if five does not
split in $K$. Define $q$ by the following rules.
\begin{enumerate}
\item Set $q=1$ for a unique five with no other multiple of five.
\item Set $q=2$ for conjugate fives over $\Q(\sqrt5)$ if
all other static character fields are disjoint from $\Q(\sqrt5)$.
\item Otherwise set $q=0$.
\end{enumerate}
For $q>0$ let $w$ sum the $q$ five-labels. Then $\beta=5Sw$
has induction entries $q,q$ on $P,P'$, three on each of
the five-labels and zero elsewhere. For all $q$,
\[
                     Q\ge 2s-1+q/5 .
\]
\end{lemma}
\begin{proof}
At a rational five-row $J$ write $b=5Se_J$. The induction
entries are $1,1,z,x_1,\ldots,x_4$, $z=b_J$.
Then $\sum x_i=3-z$ and $2+z^2+\sum x_i^2\le5+4z$ by
the first twist moment. The block of $J$ needs one totally
ramified companion with sum $5-z$. Thus some $x_i$ or the
Perron entry one equals $5-z$, or two equal entries give
that sum. Indeed the only possible local degrees are one and
two by the conductor restriction. This gives $z=3,4$,
hence $v_5(D)=1$ by $z\equiv D/5$ at five.

Each other five-entry is congruent to $z$ modulo five by the
principal central congruence. With at least one other five the
sum and square tests give, up to order,
\[
    (3;-2,0,1,1),\quad (4;-1,-1,0,1),\quad(4;-1,0,0,0).
\]
The last requires a single Perron companion, hence splitting
and just two fives. The first two attain the twist bound.
Thus only primitive fifth roots occur off induction on the
support of $b$. Pairing $b$ with $Z$ gives zero, with first
moment one, hence pairing $4/5$ on induction. The first
pattern misses this by the reciprocal of the zero-entry
codegree. The second requires $2/r+1/g=2/5$ for the second
$-1$ and the zero, respectively. Here $5\mid r$ since
$r b_r/5$ is integral. With $g\ge4$ only $r=10,g=5$
is possible, contradicting the five-entry congruence.
This also excludes a triple, since a triple includes a
rational line. The $q=1$ formula follows by the same
integrality on the other entries and the sum.

For conjugate fives let $\beta=5Sw$ sum both columns
even if $q=0$. It has common integral entry $l$ on them,
two on $P,P'$ and three remaining integers $x_i$. We have
\[
  2l+\sum x_i=6,\qquad 2(l-2)^2+\sum x_i^2\le10
\]
by the first moment. Hence $1\le l\le4$ and $2D/5\equiv l$
at five, proving the valuation. At $q=2$ the $x_i$ are even
by symmetry and the field intersections. The list is
\[
  (1;0,2,2),\quad(2;0,0,2),\quad(3;-2,0,2),\quad(3;0,0,0).
\]
In the first and third the twist bound is attained, requiring
pairing $8/5$ with $Z$ on induction. The first gives
$8/5-2/f_0$ instead, at the zero-entry codegree $f_0$.
The third requires $2/f_-+1/f_0=2/5$, but the principal
congruence gives $-2 f_-/5\equiv3\bmod5$ and thus $f_-\ge30$.
In the second the active line is rational and $2f_+/5\equiv2$
modulo five. Its ordinary block must include both five-labels
and both Perron labels, since the five-pair requires sum ten
in its block. This contradicts the single-companion assertion of
Lemma~\ref{li:conductor} for that line.

For the inequality use the positive semidefinite form
$I+\Re V-2\Re S$ on the twist-one diagonal invariants by
Lemma~\ref{lem:r23-two-vacuum-moments}. The diagonal at
$z=(e_P+e_{P'})/\sqrt2$ is $1+Q-2s$.
For $q>0$, $Vw$ agrees with $Sw$ on twist-one entries by
the coprime formula, replacing two by a unit congruent to
it on the five-primary support. The diagonal at $w/\sqrt q$
is $2/5$, with entry $-\sqrt{2q}/5$ against $z$. This proves
the result.
\end{proof}

 \subsection{Bounding the last codegree}
\label{sec:q-five-arithmetic}

\begin{proposition}\label{prop:r23-single-list}
Under the hypotheses of Section~\ref{sec:q-five-columns},
$k<3000$. The possible frames have the following parameters,
with discriminants of the nonrational static fields in
codegree order.
\[
 \begin{array}{c|c|c|r|r}
 c&(f_1,f_2,f_3,h,k)&\text{fields}& n&j\\\hline
 5&(4,5,5,16,16)&5&6&2\\
 5&(5,5,8,8,8)&5,-8&6&2\\
 8&(4,8,8,16,16)&-4,-8&2&1\\
 12&(4,8,8,8,12)&8&4&2
 \end{array}
\]
\end{proposition}
\begin{proof}
Use the archived prefix and frame generators
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/7ab30b82726fc46669bf592c4d589b83044e5cc2/manuscripts/revised/verification/rank7-v4/baseline/arithmetic_certificate/q_five_arithmetic.py}{\nolinkurl{q_five_arithmetic.py}} and \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/7ab30b82726fc46669bf592c4d589b83044e5cc2/manuscripts/revised/verification/rank7-v4/baseline/arithmetic_certificate/q_five_frames.py}{\nolinkurl{q_five_frames.py}}
with the two new checks \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/7ab30b82726fc46669bf592c4d589b83044e5cc2/manuscripts/revised/verification/rank7-v4/checks/tail.py}{\nolinkurl{tail.py}} and \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/7ab30b82726fc46669bf592c4d589b83044e5cc2/manuscripts/revised/verification/rank7-v4/checks/one.py}{\nolinkurl{one.py}}.

\paragraph{Size bounds.}
At $(4,5,5,6,6)$ the field tests leave rational sixes and
either rational or conjugate fives. The frame calculation
below gives two frames in the former case, both failing
integrality, and none in the latter. Hence $s\ge17/420$.
Since $T_n\ge\sqrt{c+4}$ and $cs^2(T_n-2)\le T_n+2$, we
have $c<780$. Also $f_1\le9$ by \eqref{eq:q-static-scale}.

We first prove $h<600$, with $h<200$ at $(4,5,5)$.
If $h\ge600$, $s\ge7/20-2/600$ forces $c=5,8$, and at
eight the first three must be $(4,5,5)$. For all the bounds
below use $p\le1/(h^2 s-2/s)$, since
$D+D'\ge L^2s$ and $D'<2/s$.
At $(4,5,5)$ already $h\ge200$ gives $c=5,8$.
The fives are conjugate. The determinant test is
\begin{equation}\label{eq:q-five-det}
           cB_n\prod f_i\prod_\delta|\delta|
                               \ \text{square},
\end{equation}
using the Gram determinant of the dimension plane and the
static discriminants, once per quadratic orbit.
Here $n$ is even since $5\mid T_n-2$ and $u$ has order
two or six at five. If $h,k$ gave a further pair over
$\Q(\sqrt5)$, the squareclass would be $c$, impossible.
Thus $q=2$. By Lemma~\ref{lem:q-five-columns},
$Q\ge2s-3/5$, contrary to \eqref{eq:sq-window}.
Indeed $s\ge.34$, whereas $4s+Q<1.39$ at five and
$2s+Q<.754$ at eight.

Now take $c=5,h\ge600$, so $4s+Q<1.358$. In the case
$(4,5,6)$ the rational six-line must have a single totally
ramified dyadic companion by Lemma~\ref{li:conductor}.
The Perron field is inert, and four has the wrong valuation.
Thus the companion lies among $h,k$. From the block indicator
identity and evenness at six this requires
\[
              1/6\le 2/600+\sqrt{14/600},
\]
which fails. In all other cases $4s+Q>1.4$ by the first
lower bound of \eqref{eq:sq-window}. For reproducibility
the following pairs of lower bounds $s_*,F_*$ on
$s,4\sum_i f_i^{-2}$ suffice.
\[
\begin{array}{c|cc}
 (f_1,f_2,f_3)&s_*&F_*\\\hline
 (4,5,7)&.4038&.49\\
 (4,5,\ge8)&.4216&.41\\
 (4,6,6)&.4133&.47\\
 (4,\ge6,\ge7)&.4371&.25\\
 (5,5,\ge6)&.43&.32
\end{array}
\]
Indeed use $M\le2-2s_*^2-F_*$, after which
$8s-3+4(1-s)^2/(2-2s_*^2-F_*)$ increases with $s$.
At $f_1\ge5,f_2\ge6$ the size bound already fails.

\paragraph{Static spectra.}
Take sorted entries with these bounds, allowing the fields
at the start of Section~\ref{sec:q-five-columns} and using
Lemma~\ref{lem:q-five-columns}. With $j$ entries left and next
entry $f$ use $s\ge1-\sum_{\rm fixed}1/f_i-j/f$ and $L\ge f$
in \eqref{eq:q-static-scale}. Impose \eqref{eq:q-five-det}.
At each prime dividing $L$ match all local lines of valuation
one disjointly to totally ramified factors with integral
combined reciprocal mass, by Lemma~\ref{li:conductor}. We allow
arbitrary masses on a split Perron pair and both unramified
splitting types on a cubic orbit.

For $k<3000$ take $k=h$ separately. Otherwise the last row
is rational, so \eqref{eq:q-five-det} fixes $k=Cw^2$ for a
squarefree $C$ at each parity and choice of the preceding
fields. Apply the height tests of Section~\ref{sec:q-static-tools},
retaining all progressions with the same entries, fields
and parity as one record. We can thin out the first four
entries before choosing $k$. With $s_0=1-\sum_{i=1}^4 1/f_i$,
test \eqref{eq:q-static-scale} and \eqref{eq:sq-window}
on $[s_0-1/h,s_0]$ using the prefix lcm and dropping
$1/k^2$. Use the size bound for $p$ only when its denominator
is positive. For two fives at nonsplit five with no other
prefix multiple of five use also $Q\ge2s-3/5$ since a new
pair over $\Q(\sqrt5)$ is impossible.

For $k\ge3000$ we have $s\ge7/20-1/6-1/3000$, hence $c\le29$.
Keep $k=Cw^2$ symbolic. Apply \eqref{eq:sq-window} on
$[s_0-1/3000,s_0]$, now using $L\ge3000$.
For each prime dividing $C$ or the prefix lcm put
\[
 d_0=\max_{i\le4}v_p(f_i),\quad e=v_p(k),\quad
 d_*=\max(d_0,e),\quad a_*=v_p(s)+d_* .
\]
Require $e\equiv v_p(C)\bmod2$, and $e\le1$ at five when five
occurs. At odd $p$ require $a_*=0$ and, at odd index, that
$T_n\equiv2\bmod p^{d_*}$ admit an odd index.
At two take $b=v_2(T_n+2)$ and $b'=v_2(T_n-2)$ from the
doubling calculation, allowing arbitrary $b'$ in the last
class. Require
\[
  2a_*\le b,\qquad d_*\le b',\qquad
  v_2(N(D))=b+2(d_*-a_*)\ge v_2(c).
\]
Keep $e,v_2(N(D))$ at two in the record. Require local
matching as above, independently at each prime.

For clarity, all these local tests have short finite ranges.
At odd $p$ with $e=1$ or $d_0$, try all nonzero square units
modulo $p$ in the variable part of $k$. Else one unit suffices.
This tests cancellation in $s$ at equal valuation and all
possible matches with lines of valuation one. Indeed such a
match requires valuation $-1$ for the reciprocal mass of
the partner, with specified leading residue. For the Perron
pair this mass, if nonsplit, is $s$. At two take square units
$1\bmod8$ modulo $2^{1+\max\lfloor b/2\rfloor}$, enough
to determine $a_*$ up to the allowed cap and test these
matches. It suffices to go through $e=\max(2,d_0)+2$.
Above $\max(2,d_0)$ one has $a_*=0$, the matches stabilize
and the index conditions can only strengthen. At two the
last entry has $2e<v_2(N(D))$ and every prefix valuation is
smaller still. Other primes may be ignored.
The finite and symbolic counts are respectively $287$ and
$311$, with only $c=5,8$ in the symbolic part.

\paragraph{Three sevens with a four.}
Seven symbolic records and three finite cubic records have prefix
$(4,7,7,7)$, with $c=5,8$ and either a pair over
$\Q(\sqrt{-7})$ or a cubic orbit of conductor seven.
For the former take $b=7Se_J$ at the rational seven.
The other two seven-entries are equal to an integer $x$,
congruent to $l=b_J$ modulo seven. The four-entry vanishes.
With $z$ at $k$ we have
\[
       l+2x+z=5,\qquad 2+l^2+2x^2+z^2\le7+6l .
\]
Thus $l=1,2,6$ and $z\ne0$, so $v_7(D)=1$ and $7\mid k$
by the principal congruence and $7\mid kz$. This contradicts
the even valuation of $k$ in \eqref{eq:q-five-det}.

For the cubic orbit take $b$ equal to seven times the sum
of the three columns. Its common seven-entry $l$ satisfies
\[
               3l+z=15,\qquad 3(l-3)^2+z^2\le30 .
\]
Hence $(l,z)=(4,3),(5,0)$, giving $v_7(D)=1$ by
$l\equiv3D/7$. This time $k$ must be divisible by seven
by \eqref{eq:q-five-det}, hence of valuation one. But the
block of the cubic orbit already needs both Perron labels
to give $b$-sum $21$, leaving no possible single companion
for the rational $k$-row. The two remaining symbolic cubic
records have $c=5$ and prefix $(5,7,7,7)$. The odd
evaluations give $Q\ge1-1/5-3/7-\sqrt{7/3000}$,
contrary to \eqref{eq:sq-window}.
\paragraph{Orthogonal frames.}
Use signed permutations of the six nonunit columns.
For a rational row take an integral vector of squared norm
$f$ starting with one. For a quadratic orbit with squarefree
radicand $r$ take $(x\pm\sqrt r\,y)/a$ where $a=2$ for
$r\equiv1\bmod4$, $a=1$ otherwise. Take integral $x,y$
starting with $a,0$ of squared norms $a^2f/2,a^2f/(2|r|)$,
with matching parity at $a=2$. Require all these directions
mutually orthogonal. After each vector, one can identify partial
frames by sorting the columns up to sign. For large rows
solve the linear equations first and then a quadratic in the
last free variable. For symbolic $k$ omit its row.

Write $P_0$ for projection off the chosen directions,
$H=P_0e_0/(P_0)_{00}$ and $\mathcal U=\operatorname{im}P_0
\cap e_0^\perp$. The remaining rows lie in $H+\mathcal U$
and are real. Thus duality, fixing real directions and
negating imaginary ones, must be a signed permutation.
Where $\mathcal U$ vanishes the corresponding entry of $H$
must be a nonzero integer. At modulus one on a self-dual
simple the true indicator is positive, since its involution
fixes a simple in odd rank and Lemma~\ref{lem:symmetricend}
applies.

\paragraph{Testing a prefix with $k\ge3000$.}
Use the signs just described and write $b_i=\sum\chi(\nu)$
on each chosen orbit. Apply Section~\ref{sec:q-projections}
including \eqref{eq:q-bessel}, omitting the unknown summand
in the latter, and \eqref{eq:sq-window} on the interval for $s$.
If $z$ denotes the last row then
\[
 \left|Q-1+\sum_{\rm chosen}b_i/f_i\right|
       =|z\cdot\nu|/k\le\sqrt{\|P_0\nu\|^2/3000}.
\]
For two conjugate fives with no further static field
containing $\Q(\sqrt5)$ use $Q\ge2s-3/5$. At $c=5$ with
every even static row rational, exactly two rows of dyadic
valuation one, if present, must form a block by
Lemma~\ref{li:conductor}. Require
$(b_i-1)/f_i+(b_j-1)/f_j=0$ when both are known. A row
of codegree at most ten cannot pair with $k$, since
$k/10>1+\sqrt{7k}$. This leaves $144$ choices of record
and frame, with $45$ records and $60$ distinct frames
including the field data.

\paragraph{Four columns and the last row.}
We bound the last codegree using four simple dimensions. Put $P_0=\Pi+zz^{\mathsf t}/k$,
$s_0=(P_0)_{00}=a_0'/b_0'$ in lowest terms, and
$W=N(D)$, $H_*=W/k^2\in\Z$ since $k\mid D$.
We work in any column signs, using absolute values for
$v_i$. The projection $P_0$ has rank three. Write $\omega$
for the primitive integral exterior triple spanning its image
in exterior degree three, and $N=\|\omega\|^2$. Thus
\[
 N=\mathop{\rm lcm}_{|J|=3}\operatorname{den}\det(P_0)_{J,J},
 \qquad NP_0\ \text{integral},\qquad \Delta\mid Nk .
\]
Indeed the principal minors are $\omega_J^2/N$ and the
entries of $NP_0$ are pairings of contractions of $\omega$.
Contraction by $z$ gives an integral multiple of the primitive
bivector of the dimension plane, of squared norm $Nk$.

Choose four indices $I$ with $p_i=(P_0)_{0i}$, $|p_i|>1/50$ and
$C_{i0}>0$ for all $i\in I$, and $C_{ij}>0$ for distinct
$i,j\in I$, where
\[
 C_{ij}=N\big((P_0)_{ii}(P_0)_{jj}-(P_0)_{ij}^2\big),
 \qquad R=\mathop{\rm lcm}_{i\in I}\prod_{j\in I-\{i\}} C_{ij}.
\]
Such a choice exists in each of the $60$ frames. Then
\begin{equation}\label{eq:four-product}
                     \prod_{i\in I}d_i\ \mid\ R D .
\end{equation}
In fact fix a prime ideal, and reduce modulo any power
dividing $d_i$ and $d_j$. The contraction $u$ of $\omega$
at $i,j$ has $u^2=C_{ij}$. Contracting $d\wedge\omega=0$
shows $d\wedge u=0$ modulo that power, so $u\equiv u_0d$.
By Frobenius divisibility $D\equiv0$, and therefore
$C_{ij}\equiv0$. Take $i$ of largest valuation. Its entry
divides $D$ and every other valuation is bounded by that of
$C_{ij}$. This proves \eqref{eq:four-product} prime by prime.

Choose $I$ so that for $b=1,2$ each difference
$\big||p_i|-bs_0\big|$ is zero or exceeds $4/3000$.
This is checked in every frame and forces
$v_i\ne0$. Otherwise $d_i$ is integral with $|d_i|\le1/\sqrt s<3$
and $|p_i-s_0d_i|=|z_i-d_i|/k\le4/3000$ by Perron domination.
Equality $p_i=s_0d_i$ gives $z_i=d_i$ and $C_{i0}=0$.

Put $x=\sqrt{W/\Delta}$. We claim
\[
 H_*\le M=\left\lceil R^2N^2\prod_{i\in I}
                           \frac{s_0}{|p_i|-1/50}\right\rceil .
\]
For $x\le1000$ use $H_*\le x^2N/k$ and check $3000M\ge10^6N$.
Otherwise $|sa_i-p_i|=|z_i|/k\le1/\sqrt{3000}$ and
$t/x=\sqrt{1-4/(T_n+2)}>.9999$, since $T_n+2=Ws^2>500^2$.
The constant term in \eqref{eq:fd-norm} has modulus at most $1/s$.
Hence
\[
 s_0|N(d_i)|\ge |sa_i|t-1\ge (|p_i|-1/50)x .
\]
Multiply and use \eqref{eq:four-product} with $\Delta\le Nk$.
Now $k\mid T_n-2$ and $T_n+2=H_*(s_0k-1)^2$ give
$k\mid (b_0')^2(H_*-4)$. If $H_*=4$, $n$ is even and
$T_{n/2}+2=2s_0k$. Thus $2a_0'b_0'CB_{n/2}$ must be square.
Neither parity of $n/2$ works on the even-index records.

Thus $T_n+2\le M(b_0')^4(M+4)^2$.
Minimizing over $I$ gives $n\le218$ for $c=5$ and $n\le86$
for $c=8$. Test parity, $T_n+2\ge(3000s_0-1)^2$ and
$\operatorname{lcm}(f_1,f_2,f_3,h,C)\mid T_n-2$. The $795$ record-index
pairs use only $47$ traces.

Write $T_n+2=B_n X^2$ with $X>0$. Then $H_*=B_n J^2$ for
a positive integer $J$ and
\[
                J\mid b_0' X,\qquad k=\frac{b_0'(X+J)}{a_0'J}.
\]
Of $625688$ divisor trials, four give integral $k\ge3000$
of the required squareclass dividing $T_n-2$. All have $c=5$,
prefix $(4,5,8,20)$, $n=60$ or $180$ and $k=9000$.
But $k\mid D$ and $v_5(k)=3$, contradicting $v_5(D)=1$ by
Lemma~\ref{lem:q-five-columns}. The calculation in
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/7ab30b82726fc46669bf592c4d589b83044e5cc2/manuscripts/revised/verification/rank7-v4/checks/tail.py}{\nolinkurl{checks/tail.py}} checks all supplied trace factors
by multiplication and Lucas primality certificates.
\paragraph{Finite calculation.}
Return to all $287$ records with $k<3000$. Three cubic records have the prefix $(4,7,7,7)$
just excluded. The fourth is $(5,7,7,7,1372)$ at $c=5$.
Here $Q\ge1-1/5-3/7-\sqrt{7/1372}>.29$, impossible in
\eqref{eq:sq-window} with $p\le 2/(sL^2)$.

For the remaining $283$ records take the full orthogonal
frames described above. The procedure in \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/7ab30b82726fc46669bf592c4d589b83044e5cc2/manuscripts/revised/verification/rank7-v4/checks/one.py}{\nolinkurl{checks/one.py}}
uses both orientations of the primitive direction $v$,
choosing column signs so $v_i\ge0$, with $H_i>0$ integral
when $v_i=0$. Require duality without signs. In the notation of
Section~\ref{sec:fd-plane}, $a=H$ and $j$ is now integral.
If $B/s$ is not integral or the line $H+\Q v$ has no
lattice point, discard the choice. For the latter test,
$H-(w\cdot H)v$ must be integral for $w\cdot v=1$.
No remaining frame has disjoint supports.

Choose $i$ minimizing $G_i$ subject to $H_iv_i\ne0$.
For every signed divisor of $G_i^2$ compute $j$ by
\eqref{eq:fd-norm}, retaining positive integers. This removes
the unit exponent from the reconstruction. Test $T=2+\Delta j^2$,
the traces and norms of Section~\ref{sec:fd-plane}, and
$T=T_n$ on an allowed progression by the trace recurrence.
Use \eqref{eq:fd-triple} with $t=j/s$ and the static rows
to test nonnegative integral multiplication. For the second
indicators require the signs and parity of
Section~\ref{sec:q-two-terminal}, the values at odd codegrees,
\eqref{eq:sq-window} with $p\le s/T$ and the actual squared
column bounds \eqref{eq:q-operators}, as there.
\[
\begin{array}{lr@{\qquad}lr}
\text{frames}&3093&\text{quotient and height checks}&79\\
\text{orientations}&4764&\text{nonnegative integral tables}&9\\
\text{trials for }j&307&\text{tables with indicators}&4
\end{array}
\]
As in Section~\ref{sec:q-repeat}, these are search records.
The count of four is by frame and height. Both sign choices
at $(4,5,5,16,16)$ are retained. This proves the proposition.
\end{proof}
 \subsection{The two tables of dimension \texorpdfstring{$720+320\sqrt5$}{720 + 320 sqrt(5)}}
\label{sec:q-twins}

\begin{theorem}\label{thm:r23-two-sixteen}
Neither of the following tables has a pseudo-unitary realization.
Put $r=\sqrt5$ and $\alpha=5+2r$. The common rows,
in the basis $1,I,J,P,Y,W,Z$, are
\[
\begin{array}{c|rrrrrrr}
 d&1&2\alpha-2&2\alpha-2&2\alpha-1&\alpha&\alpha&2\alpha\\
 d'&1&2\alpha'-2&2\alpha'-2&2\alpha'-1&\alpha'&\alpha'&2\alpha'\\
 B_\pm&1&(1\pm r)/2&(1\mp r)/2&-1&0&0&0
\end{array}
\]
and the last three rows are either
\[
\begin{array}{c|rrrrrrr}
 8 &1&0&0&1&1&1&-2\\
 8 &1&0&0&1&-1\pm\sqrt{-2}&-1\mp\sqrt{-2}&0
\end{array}
\quad\text{or}\quad
\begin{array}{c|rrrrrrr}
 4 &1&0&0&1&-1&-1&0\\
16 &1&0&0&1&1\pm2&1\mp2&-2 .
\end{array}
\]
\end{theorem}
\begin{proof}
We use the columns of codegree five to locate two lifts of $P$,
then count constituents of their four products together. Here $D=80d_P$ and $1/D+1/D'=9/40$.
Both rings are simple. Character inversion gives
\[
   P^2=(1,4,4,4,2,2,4),\qquad I^2=(1,4,3,3,2,2,4)
\]
and $J^2$ by interchange. Each of $YY^*,WW^*,Z^2$ contains
$I$.

We first rule out a braiding directly. By simplicity and
nonintegrality it would be modular \cite[Theorem~5.2]{LPRinterp}.
A column at $X$ must have codegree $D/d_X^2$, ruling out
the first table since $D/d_Y^2=16$. In the second table
$S_{IY}=0$ and $S_{PY}=S_{1Y}$. Apply balancing to
\[
 IY=2I+2J+2P+Y+W+2Z,\qquad PY=IY+Y,\qquad IJ=2IY-I-J.
\]
The last two identities give $\theta_P=1$ and
$\theta_I^{-1}+\theta_J^{-1}=-(1\pm r)/2$. Thus the first gives
$\theta_Y+\theta_W+4\theta_Z\in\{-6,2\}$. Equality in the
triangle or reverse triangle inequality forces
$\theta_Y^2=\theta_W^2=\theta_Z^2=1$.
Put $x_i=d_i\theta_i^2$. Then $(N_Z-2N_Y)x=0$, since this
matrix kills $d$ and its $I,J$ columns vanish. But
$\nu_2(X)=x^*N_X x/D$ by \eqref{eq:insertion} in the center
$\cC\boxtimes\cC^{\rm rev}$, all simples being self-dual.
This gives $\nu_2(Z)=2\nu_2(Y)$, impossible.

Hence the center is simple by \cite[Theorem~5.1]{LPRinterp},
so two nonunit simple objects there cannot centralize each other.

Write $0,Q,B_+,B_-$ for the induction labels of the four
common rows. For a central simple $H$ with
$FH=(e,i,j,p,y,w,z)$ put
\[
 q_H=d(FH)/D,\quad q'_H=d'(FH)/D',
 \qquad u_H=2e+i+j-2p,\quad v_H=i-j.
\]
Identify labels with coordinate vectors and put $b=B_++B_-$.
Then $u=5Sb$ and $v=rS(B_+-B_-)$. These columns have
five-primary twist support, while the last three columns
have dyadic support. Their mixed $S$-entries vanish by
$S^2$ and $STS$. On $0,Q$ all five static evaluations are
one. On a dyadic induction label of codegree $f$ we have
$e=1$, $i=j=p-1$ by the mixed vanishing, and
$d(FH)=(80/f)d_P$. Comparing the rational coefficients
in the basis $1,\alpha$ gives $p=1+16/f$.

\emph{Two extra labels at twist one.}
On $0,Q,B_+,B_-$ the entries of $u$ are $2,2,3,3$ by the
induction sum and conjugation. The corresponding $v$ entries
are $0,0,h,-h$ with $h$ odd since $u\equiv v\bmod2$.
The squared norm of $v$ is ten and its first twist moment
is $2rh$. Averaging the latter over Galois gives zero.
Thus the squared weight at twist one equals a quarter of
that at primitive fifth roots and is at most two. This
forces $h=\pm1$, and the other eight units of weight are
at primitive fifth roots. From the first moment they occur
four each at one inverse pair of roots. At either such
root $\sum v_H q_H=0$. Indeed the whole twisted pairing
vanishes by $STS$, the two induction contributions cancel,
and the roots are linearly independent over $\mathbb R$ in
$\mathbb C$. Thus at each root there are four entries $\pm1$.

The squared norm of $u$ is fifty with first moment thirty.
At order at least $25$ a nonzero entry would be even and
have at least ten distinct square translates of the twist
with the same absolute entry by modular Galois symmetry.
Induction already uses $26$ units, so this is impossible.
The cyclotomic polynomial now gives squared weight four
at each primitive fifth root and $34$ at twist one.
At the distinguished inverse pair of roots $|u_H|=1$
on the support of $v$ by parity. At each of the other
two there is one entry of absolute value two.
Off induction at twist one there are precisely two labels
$D_1,D_2$ with $u\ne0$, each with $|u|=2$.

The mixed moment $\sum u_H q_H\theta_H^j$ is two for
$j=1,2,3,4$. Indeed replace $j$ by a unit modulo the
exponent in its class modulo five. Bruhat decomposition
gives $ST^j S b=T^{-1/j}S b$ since $b$ is fixed by the
diagonal group. The untwisted pairing is zero. Thus
$\sum u_H q_H=-2/5$ at each primitive root and $8/5$
at twist one. The induction contribution there is $33/20$.
Write $u_a=u_{D_a}$ and $q_a=q_{D_a}$, so
$\sum_a u_a q_a=-1/20$. If $u_1=2$ and $u_2=-2$, put
$t=80q_1$. Both $t$ and $80q_2=t+2$ divide $16$ in the
algebraic integers by evaluating the central characters
of $D_1,D_2$ on $B_+$. The products $u_a q_a$ are permuted
by Galois since both entries acquire the same label sign.
Now $FD_1$ has $i=j=p+1$. Writing $l=y+w+2z$ gives
\[
   t=5l-15p-16+2r(4p+4-l).
\]
If rational, $t=5p+4\ge4$, impossible for two positive divisors
of $16$ differing by two. Otherwise $t'=-t-2$, so
$t=-1+2mr$ for a nonzero integer $m$. Its norm is odd
of absolute value greater than one, again impossible.
Thus $u_1=u_2=-2$. Each restriction contains $P$ since
$i=j=p-1$, and together they have dimension $2d_P$.
Hence $FD_1=FD_2=P$.

\emph{The simple lifts at fifth roots.}
At primitive fifth roots the three dyadic evaluations vanish.
Together with $e=0$ this gives in both tables
\[
       p=2y=2w=z,\qquad 80q_H=-8u_H+2r(p+2u_H).
\]
At either nondistinguished root the unique nonzero $u_H$
is $-2$ by positivity. At each distinguished root the two
mixed sums with $q$ give $\sum uv=\sum vp=0$ and
$\sum up=-8$. Hence two entries have $v=u$ and two
have $v=-u$. Within each pair $\sum up=-4$, so at most
one has $p=0$. These $p=0$ entries are exactly the lifts
of $I$ and $J$ there. Each is self-dual by uniqueness
at its root. Its entire $S$-row lies in $K=\Q(r)$.
Indeed an automorphism fixing $K$ has square exponent one
modulo five and fixes all induction entries at that label.
The sign is positive by the vacuum entry. Character inversion
and uniqueness show that the label is fixed.

In fact $I$ has at most one lift in total. Two would be
at inverse roots. Their product forgets to $I^2$ so it
contains one induction constituent, distinct from the unit.
The $Q$ label exceeds its dimension. A five-label would
exhaust the product since $D/5=d_I^2$. Then the factors
centralize each other by balancing, impossible.
The induction constituent is therefore dyadic, consuming
at least two of the three copies of $P$. In the remainder
$p\le1$ and $u=3$. The only contributions with nonzero
$u$ are from the $D_a$ and the lifts of $I,J$. Hence the
number of the latter, counted with multiplicity, is odd.
Every other twist in the product is dyadic. Indeed a twist
neither dyadic nor a fifth root forces all static evaluations
zero by the support calculation. Then $i=j=p=2y=2w=z$,
impossible at $p\le1$. Now the balancing sum of the twisted
normalized dimensions in this product lies in $K$ by the
row-field assertion and the inverse twists of its factors.
Inversion on fifth roots fixing all dyadic roots forces equal
counts of the lifts at the two inverse roots. This contradicts
oddness. The same proof applies to $J$.

\emph{Counting all four products.}
Put $A=D_1+D_2$ and
\[
                 L=0_{\rm vac}+Q+2b-A .
\]
This vector is fixed by $S$. Indeed if $u^{(1)}$ denotes
the twist-one part of $u$, then $2L=u^{(1)}+b$. Applying $S$
to $u^{(1)}=\frac15\sum_{j=0}^4 T^ju$ gives
$b+u^{(1)}-u/5$ by the same Bruhat identity as above.
Consequently
\[
   (SA)_H=q_H+q'_H+2u_H/5-L_H .
\]
At $0,Q,B_+,B_-,D_1,D_2$ these entries are respectively
$1/40,1/40,-2/5,-2/5,9/40,9/40$.
At any lift $H$ of $I$ or $J$ the entry is $1/5$.

Use the multiplication matrix of the virtual object $L$.
By Verlinde,
\[
  \langle U,L V\rangle
        =\sum_H (L_H/q_H)\overline{(SU)_H}(SV)_H .
\]
For $U=A$ and $V=A$ or a lift $H$ of $I$ or $J$ this gives
\[
 \begin{aligned}
  \langle A,L A\rangle
    &=(D+D')/40^2+20(2/5)^2-160(9/40)^2=-4,\\
  \langle A,L H\rangle
    &=(d_I+d'_I)/40-4/5-80(9/40)(1/5)=-4.
 \end{aligned}
\]
There are no induction constituents in $A^*H$ since
$P$ is distinct from $FH$. Thus $H$ occurs four times
in $A^*A$ by reciprocity, using $A^*=A$.
On induction labels $u$ is bounded above by twice the
coefficient in $L$, and on $D_a$ it is exactly twice
that coefficient. Consequently all remaining constituents
of $A^*A$ must contribute at least
\[
               u(4P^2)-2\langle A,LA\rangle=8+8=16
\]
to $u$. The simple lifts of $I,J$ contribute at most eight.
Every other positive contribution is one and requires
$p\ge2$. But $4P^2$ has just sixteen copies of $P$, and
at least four are already consumed by $D_1,D_2$ since
$\langle A,LA\rangle=-4$. This leaves at most six more
positive contributions, a contradiction.
\end{proof}
 \subsection{The remaining two frames}
\begin{theorem}\label{thm:r23-single-positive}
In Section~\ref{sec:q-five-columns} the only ring is
$K_0(\operatorname{PSU}(3)_5)$.
\end{theorem}
\begin{proof}
At $c=5$ both frames in Proposition~\ref{prop:r23-single-list}
are exactly the tables excluded by Theorem~\ref{thm:r23-two-sixteen}.
In the order there,
\[
             v=(0,2,2,2,1,1,2),\qquad 9H=(9,-8,-8,1,5,5,10).
\]
At $c=12$ the unique frame has $s=7/24$ and $b_{12}=8$.
In the column of $V$ at the rational twelve-label $J$ the
two dimension entries are $2/3$, leaving squared norm $1/9$.
At the four and eight entries the column lies in
$\tfrac12\Z$. Indeed multiplication by twelve gives an even
integer by the rational twelve-row. By symmetry multiplication
by four or eight, respectively, gives a rational algebraic integer.
Thus these entries vanish. The induction
sum gives $V_{JJ}=-1/3$, exhausting the norm.
Applying $S$ at the unit now gives
$(2s-1/12)/3=1/12$, impossible.

At $c=8$ we have $n=2$ and $j=1$.
The resulting tensor agrees entry by entry with the
triality-zero $\mathrm{SU}(3)_5$ Pieri calculation of
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/7ab30b82726fc46669bf592c4d589b83044e5cc2/manuscripts/revised/verification/rank7-v4/baseline/arithmetic_certificate/realized_inventory.py}{\nolinkurl{realized_inventory.py}} under the permutation
$(0,5,6,4,3,2,1)$ from the search order to the catalogue.
\end{proof}
 \section{Quadratic realizations}\label{sec:quadratic-models}
\subsection{Realization of the dihedral extension table}
\begin{theorem}\label{thm:r10-dihedral-corank}
The rank-seven table extending $K_0\Rep(D_{12})$ by a
single simple of dimension $6+4\sqrt3$ has a unitary realization. In this realization the
integral fusion subcategory is tensor equivalent to $\Rep(D_{12})$.
\end{theorem}
\begin{proof}
Take a unitary near-group category $\mathcal N$ of type $C_3+6$
\cite[Theorem~10.19 and Remark~10.21]{IzumiNear}. For existence,
use positive $\alpha$-induction for $\mathrm{SU}(3)_9\subset (E_6)_1$
\cite[I, Theorem~4.2 and III, \S6.4, arXiv pp.~49--50]{BE}.
In row-length notation $(2,1),(3,0),(3,3)$ induce the same simple
$\rho$, and $(4,2)$ induces $2\rho+\alpha_1+\alpha_2$,
where the marked sectors $\alpha_a$ form $C_3$.
Inducing the adjoint square
$(2,1)^2=\mathbf1+2(2,1)+(3,0)+(3,3)+(4,2)$ gives
$\rho^2=\sum_a\alpha_a+6\rho$, so $\alpha_a\rho=\rho$
by reciprocity. This is the example of Liu and Snyder
\cite[before Definition~10.1]{LiuYB}. Put $d=\FPdim(\rho)=3+2\sqrt3$.
Use Izumi's endomorphism model \cite[Example~13.10]{IzumiNear}.
Conjugation by $\operatorname{Aut}_{\rho,0}(\mathcal O_9)$
gives a strict action on $\mathcal N$ before passing to
tensor-isomorphism classes \cite[\S13.1]{IzumiNear}. This group
is dihedral of order sixteen, generated by $r=(-1,R(\pi/4))$
and $s=(1,L)$, with $R$ a plane rotation and $L$ a reflection.
The first coordinate acts on $C_3$. All functors fix $\rho$ strictly.

The subgroup $\Gamma=\langle r^2,rs\rangle$ is dihedral of order
eight and $z=r^4$ is its central involution. There is a unique tensor
natural isomorphism $\eta:F_z\to\mathrm{id}_{\mathcal N}$. In fact
$z=(1,-I)$, with $\gamma_{(1,\mathrm{id},-I)}
=\gamma_{(-1,\mathrm{id},I)}$ in the notation of
\cite[Lemma~13.2]{IzumiNear}. The proof there gives
$\eta_{\alpha_a}=1$ and $\eta_\rho=-1$. Uniqueness also follows
from the fusion rule: a tensor automorphism of the identity is the
identity on $\rho$ since $\rho$ occurs in $\rho^2$, and on the
invertibles since they fix $\rho$. Thus $\eta$ commutes with the
$\Gamma$-action and satisfies $\eta\circ F_z(\eta)=1$.

Consider the full subcategory of $\mathcal N^\Gamma$ on equivariant
objects $(T,(u_\gamma))$ satisfying $u_z=\eta_T$. The condition
is preserved by tensor products and duality since $\eta$ is monoidal,
and by direct summands since $\eta$ is natural, so this is a unitary
fusion category. Over the unit it has the four characters of
$\Gamma/\langle z\rangle\cong C_2^2$. The two other invertibles of
$\mathcal N$ form one orbit, with stabilizer $\langle r^2\rangle\cong C_4$.
The two characters of this stabilizer trivial on $z$ give two simples
of dimension two. Here $\alpha_a\alpha_b=\alpha_{a+b}$ strictly
and conjugation preserves the identity product maps. Thus the
integral subcategory is
$(\Vec_{C_3})^{C_2^2}$ for the strict permutation action in which
$rs$ acts by inversion. Evaluation of characters identifies this with
$\Rep(\widehat C_3\rtimes C_2^2)\simeq\Rep(D_{12})$.

Over $\rho$, fixed strictly by all of $\Gamma$, equivariance means an
ordinary representation of $\Gamma$ on the multiplicity space.
Exactly one irreducible, the two-dimensional plane representation,
has $z$ acting by $-1$. It yields the unique exterior simple $X$,
of dimension $2d=6+4\sqrt3$. For integral simple $b$ we have
$bX=Xb=d_bX$, and $X^*=X$. Reciprocity therefore gives
$[X^2:b]=d_b$. The remaining multiplicity is twelve since
$(2d)^2=12+12(2d)$. These are all products in the proposed table.
\end{proof}
The related construction in \cite[Example~13.15]{IzumiNear} uses
$\langle r^2,s\rangle$, which acts trivially on the three invertibles,
and yields the near-group ring of type $(C_2^2\times C_3)+12$.
Here the action by inversion combines the nonidentity elements of
$C_3$ into the orbit responsible for the two-dimensional integral
objects.
\subsection{The two Fibonacci Hecke duals}\label{sec:r23-hecke-module}
\label{sec:r23-hecke-bridge}
\begin{theorem}\label{thm:r23-hecke-dual}\label{thm:r23-hecke-bridge}
Rows $30,33$ have unitary realizations as duals of the positive
Fibonacci Hecke category $\mathcal H=\mathcal C_0(A_3)$
on modules of ranks ten and two respectively. Two inequivalent
rank-two actions are related by a simple module functor $X$
with $XX^*,X^*X$ each the sum of the unit and a simple of
dimension $1+3\phi$, where $\phi=(1+\sqrt5)/2$.
\end{theorem}
\begin{proof}
The rank-ten module of \cite[Theorem~9.1]{MoritaDraft}
has a commutative dual of rank seven and dimension
$D=540+240\sqrt5$. To apply Theorem~\ref{thm:r23-five-twenty-unique},
use the common positive center datum as in the proof of
\cite[Proposition~2.1]{MoritaDraft}. There are exactly seven
twist-one labels. Since the dual is commutative, its induced
unit contains all seven, once each. In the order $0,1,2,3,4,9,10$
of \cite[Appendix~B]{R7NC} their reciprocal formal codegrees
are the entries of the normalized vacuum row
\[
 \frac1{60}(9-4\sqrt5,\,9+4\sqrt5,\,15,\,12,\,3,\,
                       6-2\sqrt5,\,6+2\sqrt5).
\]
Thus the rational codegrees are $4,5,20$ and $D$ occurs just
once. The universal grading group is abelian by commutativity.
A nontrivial character of it would give a second row of codegree
$D$ by twisting the Perron row. This verifies both conditions,
so the uniqueness argument in Section~\ref{sec:q-two} gives row $30$.

For row $33$ use \cite[Corollary~2.2 and its proof]{MoritaDraft}.
The two inequivalent rank-two modules have duals the two even
parts in \cite[Theorem~1.1 and \S7]{R7NC}. The basic subfactor
bimodule transports to a simple functor between them.
Its end on one side is $\mathbf1+X_1$ with $d_{X_1}=1+3\phi$.
The opposite end has the same dimension, contains the unit
once and has remaining dimension $1+3\phi$, the least
nonunit dimension by the same fusion table.

For unitarity, the positive Hecke category is unitary
\cite{HL}. Equip the module categories with unitary models
by \cite[Corollary~3.8]{CGGH}. Their unitary endofunctors give
the full algebraic duals by \cite[Lemma~5.12]{CFHPS}.
\end{proof}

\subsection{The ring of dimension \texorpdfstring{$560+392\sqrt2$}{560+392 sqrt(2)}}
\label{sec:star-construction}\label{sec:star-dual}
\begin{theorem}\label{thm:r22-forty-realized}
Row $31$ admits a unitary realization. Its Frobenius--Perron
dimension is $560+392\sqrt2$ and its largest fusion coefficient
is $N_{TT}^T=10$.
\end{theorem}
\begin{proof}
Use the model in
\cite[Theorem~1.1(2)]{Spider}. In the order
$\mathbf1,X_1,X_2,Y,Y^*,S,T$ of \cite[\S1]{Spider}, its
dimension row has the two entries $2x+1$ first after the unit,
then $x,x$, where $x=2+2\sqrt2$. Character inversion there
gives row $31$ in catalogue order, without a permutation
(\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/7ab30b82726fc46669bf592c4d589b83044e5cc2/manuscripts/revised/verification/rank7-v4/checks/models.py}{\nolinkurl{checks/models.py}}, all $343$ entries).
In particular $T^2=\mathbf1+5(X_1+X_2)+2(Y+Y^*)+8S+10T$.
Only the independent construction in part~(2) is needed.
\end{proof}
\begin{corollary}\label{cor:r22-forty-simple}
Every categorification of the ring in
Theorem~\ref{thm:r22-forty-realized} is simple and admits no
braiding. Its Drinfeld center is simple.
\end{corollary}
\begin{proof}
The directed graph of $Y$ in \cite[equation~(1.1)]{Spider} is
strongly connected. For $X_1,X_2,S,T$ its diagonal entry
is positive, so the product with the dual contains $Y$.
The objects $Y,Y^*$ already generate. This proves simplicity.
Apply Theorem~\ref{thm:r23-uniform-quadratic} and note that
each of the five static rows in \cite[\S1]{Spider}
has a zero, so the dimension
character is the Perron row or its conjugate. Transport any
braiding to the positive conjugate.
Its symmetric center must be trivial or the entire category
by simplicity. The latter would imply integrality by
\cite[Corollary~9.9.25]{EGNO}. Thus the category would be
modular, and the formal codegrees would include
\[
       \frac{560+392\sqrt2}{(2+2\sqrt2)^2}=28+14\sqrt2 ,
\]
contrary to the character table. The last assertion follows from
\cite[Theorem~5.1]{LPRinterp}.
\end{proof}
 \section*{Acknowledgments}
The National Natural Science Foundation of China supported this work (Grant~12471031).
\clearpage
\phantomsection

 \par\medskip
{\small\noindent\textsc{Beijing Institute of Mathematical Sciences and Applications, Huairou District, Beijing 101408, China}\par
\noindent\emph{Email address:} \href{mailto:sebastienpalcoux@gmail.com}{\nolinkurl{sebastienpalcoux@gmail.com}}\par}
\end{document}